\documentclass[11pt,a4paper,oneside]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[margin=27mm,top=26mm,bottom=25mm,headheight=15pt,headsep=8mm,footskip=12mm]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage{newtxtext,newtxmath}
\usepackage{inconsolata}
\usepackage[final,protrusion=true,expansion=true]{microtype}
\usepackage{booktabs,array,longtable,calc,graphicx,enumitem,fancyhdr,titlesec,xcolor,needspace}
\usepackage[unicode]{hyperref}
\usepackage{bookmark}
\usepackage{etoolbox}
\definecolor{ink}{HTML}{182329}
\definecolor{sea}{HTML}{00615B}
\definecolor{midgray}{HTML}{4C5D63}
\definecolor{hair}{HTML}{99AAA9}
\hypersetup{colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,
  pdfauthor={MathLab},pdftitle={Zeros of set partitions counted by large blocks},
  pdfsubject={Strict interlacing, Gamma weights and phase transitions}}
\allowdisplaybreaks[2]
\setlist{itemsep=3pt,topsep=5pt,leftmargin=1.8em}
\newcommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}

\newcommand{\chapshort}{}
\newcommand{\bookpart}{}
\newcommand{\grouphead}[2]{\renewcommand{\bookpart}{#1}\par\vspace*{.5mm}\noindent
 {\sffamily\color{sea}\footnotesize\bfseries\MakeUppercase{#1\quad #2}}\par
 \vspace{2.7mm}\noindent{\color{sea}\rule{18mm}{1.4pt}}\par}
\newcommand{\chapterhead}[3]{\renewcommand{\chapshort}{#2}\section[#2]{#3}\label{ch:#1}}
\titleformat{\section}[hang]{\LARGE\bfseries\color{ink}}{\color{sea}\sffamily\thesection}{.72em}{}
\titleformat{\subsection}[hang]{\large\bfseries\color{ink}}{\textcolor{sea}{\thesubsection}}{.7em}{}
\titleformat{\subsubsection}{\normalsize\itshape}{}{0pt}{}
\titlespacing*{\section}{0pt}{1.4ex}{2.3ex}
\titlespacing*{\subsection}{0pt}{2.4ex plus 1ex minus .3ex}{.65ex}
\titlespacing*{\subsubsection}{0pt}{1.8ex}{.3ex}
\newcommand{\indexpart}[1]{\par\vspace{.55em}{\color{sea}\bfseries\sffamily\small #1}\par\vspace{.25em}}
\newcommand{\indexline}[3]{\noindent\makebox[6mm][l]{\small\sffamily\color{midgray}#1}%
 \hyperref[ch:#2]{\color{ink}#3}\hfill\pageref{ch:#2}\par}

\begin{document}\color{ink}
\thispagestyle{empty}
\pdfbookmark[1]{Title and abstract}{front}
\begingroup\setlength{\parindent}{0pt}\vspace*{3mm}
{\sffamily\bfseries\color{sea}\small COMBINATORICS\quad / \quad RESEARCH MANUSCRIPT\hfill 12 DECEMBER 2026\par}
\vspace{5mm}
{\color{sea}\hrule height 1.1pt}
\vspace{12mm}
{\fontsize{30}{34}\selectfont\bfseries Zeros of set partitions\\[1.2mm] counted by large blocks\par}
\vspace{4.3mm}
{\Large\color{sea}Ordered partitions, Gamma weights and the ordinary limit\par}
\vspace{9mm}
{\large MathLab\quad\normalfont\normalsize Chengyi Fang, research sponsor\par}
\vspace{13mm}
\endgroup\noindent\textbf{Abstract.}
Given a partition of an \(n\)-element set, mark each block of size
at least \(j\) by \(t\) and give a partition with \(b\) blocks
weight \((\kappa)_b/\kappa^b\). For every \(j\ge2\) and
\(0<\kappa\le1\), we prove that the resulting polynomial has
\(\lfloor n/j\rfloor\) simple negative roots. Every window of
\(j+1\) successive rows strictly interlaces in pairs. This uniform
window is sharp. At \(\kappa=1\) all blocks are ordered, settling
the ordered-partition question of Alexandersson. The proof combines
coefficient estimates, a recurrence at an old zero, and polynomial
multipliers for runs of one sign. The finite parts have exact
integer or rational certificates. A second argument extends the
result to all \(0<\kappa\le1+\eta\) for some absolute \(\eta>0\).
We obtain asymptotic expansions at the first roots that remain
uniform when the threshold and the rank grow together.

We then study the ordinary limit and growing thresholds. For \(j\ge2\)
a comparison on every circle distinguishes precisely the cutoffs
through eight. At \(j\sim bW(n)^{3/2}\) we determine the joint law of radius and
angle and the proportion of roots exactly on the real axis, including
competition between tied angular terms. We prove strict interlacing
through the sharp third term of the uniform upper envelope and
locate the earliest failures near odd cubes. In a separate limit, first
taking \(n\) to infinity, we obtain real and nonreal masses as
\(\log(1+\kappa)\) crosses the scale \(\sqrt j\). In the faster
regime the surviving real fraction depends on arithmetic resonances.
For each fixed cutoff and positive finite shape we also identify the
limiting proportion of actual nonreal roots by an angular formula.
Finally, a single bound on the variance gives quantitative strict
interlacing for all positive shapes, including the ordinary limit.
\vfill
{\small\color{midgray}\noindent
\par\medskip
\noindent Chengyi Fang directed the project. AI systems developed the proofs,
code and text. Separate model contexts checked the arguments.
The sponsor has not independently verified the proofs. There has been no external peer review. The computations and their exact scope
are documented in the text and the accompanying archive.\par}
\clearpage
\renewcommand{\chapshort}{Zeros of set partitions counted by large blocks}
\pdfbookmark[1]{Contents}{contents}
\noindent{\LARGE\bfseries Contents\par}
\begingroup
\parindent=0pt
\small\parskip=.8pt
\indexpart{I\quad From the counting model to the sharp window}
\indexline{1}{book-intro}{The counting model and three limits}
\indexline{2}{unit-theorem}{The sharp window and the common edge}
\indexline{3}{gamma-fold}{The interval of simultaneous positivity}
\indexline{4}{gamma-window}{The most distant comparison}
\indexline{5}{two}{Threshold two}
\indexline{6}{three}{Threshold three and the third singularity}
\indexline{7}{three-window}{All three shifts}
\indexline{8}{gamma-cones}{Backward histories at thresholds four through twelve}
\indexline{9}{gamma-medium}{Uniform multipliers from threshold 200}
\indexline{10}{gamma-bridge}{Interval multipliers for the intermediate range}
\indexpart{II\quad Beyond the ordered point and near the first root}
\indexline{11}{above-large}{The delayed recurrence above exponent one}
\indexline{12}{above-unit}{An open neighborhood of the ordered point}
\indexline{13}{unit-edge}{Near the first root to arbitrary order}
\indexline{14}{unit-edge-uniform}{Uniformity in cutoff, rank and shape}
\indexpart{III\quad Ordinary partitions and the transition at nine}
\indexline{15}{ordinary-new}{Pascal induction and singleton weights}
\indexline{16}{ordinary-fourier}{An extremal Fourier inequality}
\indexline{17}{circle-split}{The change of angular maximum at nine}
\indexline{18}{ordinary-contact}{An unbounded singleton weight}
\indexline{19}{ordinary-three}{Two free short-block weights at threshold three}
\indexline{20}{ordinary-signed}{Root signs and the limits of local tests}
\indexline{21}{ordinary-signed-right}{The rightmost root at threshold three}
\indexline{22}{ratio-window}{An explicit window from coefficient ratios}
\indexpart{IV\quad The first failure in the ordinary model}
\indexline{23}{ordinary-transition-outer}{A uniform square-root transition}
\indexline{24}{ordinary-transition-inner}{Displacements at the inner ranks}
\indexline{25}{ordinary-critical-window}{Strict interlacing at the critical threshold}
\indexline{26}{ordinary-first-window}{Two first failures and their ratio}
\indexline{27}{ordinary-resonance}{Early failures near odd cubes}
\indexpart{V\quad The distribution of real and nonreal zeros}
\indexline{28}{bulk}{The full critical band in the ordinary model}
\indexline{29}{phase-mass}{Real mass at the square-root logarithmic scale}
\indexline{30}{fast-shape}{Resonances of odd denominator}
\indexpart{VI\quad Simultaneous changes of cutoff, shape and row}
\indexline{31}{variance-drift}{The gap at a full shift}
\indexline{32}{variance-tail}{Vanishing local variance}
\indexline{33}{variance-compact}{A root entering at an integer length}
\indexline{34}{variance-window}{Quantitative interlacing for every shape}
\indexline{35}{book-notes}{Sources, computations and open questions}
\indexpart{VII\quad Fixed thresholds and finite shapes}
\indexline{36}{branches}{Independence of the moving singularities}
\indexline{37}{physical}{Counting nonreal roots at every finite shape}
\endgroup
\vfill
\noindent\small\textbf{Reading convention.}
Equation and theorem numbers restart in each chapter. Cross-chapter
references use the chapter title or number. Negative roots are ranked from
the right unless otherwise indicated. A constant has an empty list
of roots. A proportion counts multiplicities unless stated otherwise.
\normalsize\par
\clearpage
\grouphead{I}{From the counting model to the sharp window}
\chapterhead{book-intro}{The counting model and three limits}{One statistic and three regimes}
An ordered partition and an ordinary partition have the same allowed block sizes. What changes is the number of arrangements of a fixed collection of blocks. This difference can change the zeros of the enumerator. At threshold nine and size 18420, for example, the ordinary row has a conjugate pair off the axis. The ordered row at the same threshold and size has only simple negative roots. Our first result establishes that the latter behavior persists for every order, every threshold at least two and every shape in \((0,1]\). There is also an open interval of shapes around one on which the same conclusion holds for the entire family.

\subsection{Counting weights}

Let \(X_j(z)=\sum_{1\le h<j}z^h/h!\) and \(Y_j(z)=\sum_{h\ge j}z^h/h!\). Put \(F=X_j+tY_j\). In the exponential generating function, a partition with \(b\) blocks contributes to \(F^b/b!\). Giving it weight \((\kappa)_b/\kappa^b\) therefore yields \[
 G_\kappa(z,t)=(1-F/\kappa)^{-\kappa},\qquad
 G_1=(1-F)^{-1},\qquad G_\infty=e^F .
\] The last expression is a coefficientwise limit. The three formulas count Gamma-weighted, fully ordered and ordinary partitions, respectively. Writing \(D=1-F/\kappa\) gives the exact identities \[
 D\,\partial_zG_\kappa=F'G_\kappa,\qquad
 \partial_zG_\infty=F'G_\infty .
\] The derivative is in the label variable. At finite shape the coefficients in the induced recurrence depend on both the target index and the source index. A normalization by the singleton contribution keeps their ratios under control. In the ordinary limit the term containing \(F\,\partial_zG_\kappa\) disappears, and insertion of a block admits a useful Pascal expansion.

\subsection{From signs to zeros}

A positive coefficient sequence alone gives no sign at a negative mark. At a zero of an old row, however, earlier comparisons restrict the signs of the nearby rows. With weak signs at earlier zeros, changes are separated by at least the cutoff. The search for a counterexample can therefore start at the first failed comparison and work backwards. One must still bound the contribution from every earlier row. Chapters 3 and 4 give two such bounds from the double positive zero of \(D\). Chapter 8 turns a hypothetical failure into a finite family of incompatible linear inequalities.

Chapters 9 and 10 run the same recurrence forward. Treat the negative mark as fixed and break the row values into runs of constant sign. A lower bound for growth well before the end of a run guarantees that the next run lasts long enough. The short terms and delayed terms require different estimates. The two partial sums in the multiplier argument apply these estimates to one linear combination of the recurrence. The separate small-cutoff arguments of Chapters 5--7 compare singularities directly.

Beyond shape one the recurrence reverses a comparison of weights. Chapters 11 and 12 exploit the opposite signs of the error in two different normalizations. This reduces an open-neighborhood question about infinitely many rows and cutoffs to finitely many strict inequalities. Chapters 13 and 14 quantify how the roots closest to the origin approach their limiting position. A root is located to first order on the scale \(N^{-2}\), where \(N=n/j\). Its displacement from one row to the next can be smaller by a factor of order \(n\). We subtract on a common contour to retain this factor even when \(j\) grows much faster than \(N\).

In the ordinary model we can deduce every admissible comparison from the adjacent ones and prove the most distant comparison one step in advance. The classification of all real-rooted thresholds still uses the earlier estimates and certificates in \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/papers/editions/large-blocks/large-blocks.tex}{the fixed-cutoff paper}. For \(j=1\) the usual Touchard polynomial has a root at zero in every positive row. For \(j\ge2\) the constant coefficient is positive. In the latter range the global dominance of the first angular maximum ends precisely between eight and nine. The loss of dominance identifies the competition between arcs. Determining the first row that loses real-rootedness requires additional counting and separation of the zeros.

\subsection{Which limit is being taken?}

Three operations recur in the second half of the manuscript. Fixing the cutoff and increasing the row, letting the cutoff grow with the row, and taking a large-shape limit after the row limit give different questions. The critical scales already distinguish the last two.

For ordinary partitions put \(r e^r=n\). In the critical regime \(j/r^{3/2}\to b>0\), a lattice of nearby angular choices has a quadratic cost. The limiting fractional part of \(j/r\) selects the available centers. A switch in the minimizing center gives an atom of the angular distribution. At a tie the angle alone loses information. We separate roots on the negative axis from roots approaching it from above and below.

For finite Gamma shape take the row limit first. The point \(\rho=\log(1+\kappa)\) is the positive singularity at mark one. When \(\rho\sim c\sqrt j\), the phase is now \(2\pi j/\rho\) modulo \(2\pi\). The relevant branches satisfy a Lambert equation. The same issue of competition arises, this time through maxima of logarithmic potentials. At still larger logarithmic shape the number of relevant branches may grow without bound. Chapters 29 and 30 count real zeros before taking the outer limit.

Chapters 23 through 27 return to the first row at which a comparison fails. At the ordinary endpoint an earlier row can lose a pair of real zeros even when the last window strictly interlaces. A second optimization tracks what happens as one moves backwards in the row number at fixed cutoff. The first failure of a strict window precedes the first nonreal row. Both have the same asymptotic lower envelope. It is approached along a sparse set of cutoffs near half of an odd cube.

Chapters 31 through 34 allow simultaneous variation of all three parameters. When the complete standard deviation is at most a constant times the cutoff, even the smallest relative shift and the most distant crossing have uniform positive lower bounds after scaling. These two comparisons require different estimates at the same zero.

These distinctions matter also at a finite row. The \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-nine/ordered/gamma-collisions.md}{collision certificates} isolate local double roots in one cluster even when other roots are nonreal. A collision inside an already nonreal region need not change membership in the set of completely real rows. The classification of that set for general shapes above one remains open.

\clearpage
\chapterhead{unit-theorem}{The sharp window and the common edge}{The sharp window and the common edge}
For a set partition \(\pi\) let \(B(\pi)\) count its blocks and \(K_j(\pi)\) count its blocks of size at least \(j\). With the rising factorial \((a)_b=a(a+1)\cdots(a+b-1)\), put \[
 R_{n,j}^{(a)}(t)=\sum_{\pi\vdash[n]}\frac{(a)_{B(\pi)}}{a^{B(\pi)}}
                    t^{K_j(\pi)},\qquad R_{0,j}^{(a)}=1.
\]

\textbf{\color{sea}Theorem 1.} For all integers \(j\ge2,\ n\ge0\) and all real \(0<a\le1\), the zeros of \(R_{n,j}^{(a)}\) are simple and negative. Write them as \(0>r_{n,1}>\cdots>r_{n,d_n}\), \(d_n=\lfloor n/j\rfloor\). For every \(1\le e\le j\), \[
 r_{n+e,i}>r_{n,i}\quad(1\le i\le d_n),\qquad
 r_{n,i}>r_{n+e,i+1}\quad(1\le i<d_{n+e}).
\] The list is empty when \(d_n=0\). The largest window guaranteed at every starting index consists of \(j+1\) successive rows, even after discarding any finite prefix.

At \(a=1\) each partition receives weight \(B(\pi)!\). This orders all blocks and gives the conjecture of \href{https://www.symmetricfunctions.com/realRootedOpenProblems.htm\#openProblemsSetPartitions}{Alexandersson} as a special case. The proof below also gives a route to that case independent of the separate \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/partition-zeros/ordered/all-orders.md}{ordered proof}.

\subsection{Normalization and sign test}

Write \[
 X_a(z)=\sum_{h=1}^{j-1}a^{h-1}z^h/h!,\qquad
 Y_a(z)=z^j\sum_{l\ge0}\frac{j!(az)^l}{(j+l)!},\qquad
 D_b(z)=1-X_a(z)+bY_a(z).
\] The exponential formula, or direct expansion by total number of blocks, gives \[
 \frac{a^n}{n!}R_{n,j}^{(a)}(t)=[z^n]D_b^{-a},
 \qquad b=-\frac{a^{j-1}t}{j!}.                                    \tag{1}
\] The nonnegative powers of \(t\) through \(d_n\) have positive coefficients, as seen by using \(i\) blocks of size \(j\) and singletons. No larger power occurs.

Throughout the proof we return to the same comparison. At a root \(t\) of row \(m\ge j\), the value of row \(m-1\) has sign \((-1)^{i-1}\) if this is the \(i\)-th root from the right and the preceding pair strictly interlaces in the stated direction. If the next \(e\)-th row has sign \((-1)^i\) at every such root, there is a new root to the right of the largest one and in each old gap. A degree increase gives a final root on the left by the leading sign. This accounts for the entire degree, giving simplicity and the required order.

\subsection{Proof of Theorem 1}

All the component proofs below include their finite checks. There are two kinds of infinite induction. One starts at the old root and bounds its possible histories backwards. The other keeps the mark fixed and proves a lower bound on the length of a run of one sign. Both use the recurrence obtained from \(D_b z(D_b^{-a})'+azD_b'D_b^{-a}=0\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  \textbf{Cutoffs two and three.} Apply the \hyperref[ch:two]{two-shift theorem} and the \hyperref[ch:three-window]{three-shift theorem} with its \hyperref[ch:three]{adjacent comparison}. In their coordinates the polynomial variable is \(-b\) in (1). For the small rows the arguments use exact elimination. For the other rows they compare coefficients at a conjugate pair of singularities, retaining the contribution of the third singularity at cutoff three.
\item
  \textbf{Cutoffs four through twelve.} Apply the \hyperref[ch:gamma-cones]{backward history theorem}. Through row \(8j\), adjacent resultants have no zero on the closed unit shape interval in the polynomial normalization \(a^{n-1}R_{n,j}^{(a)}(j!y/a^{j-1})\), \(n\ge1\). Its boundary at zero is the \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-nine/ordered/strong-mixing.md\#the-circle-limit}{circular tiling model}. At a root of any subsequent old row, including \(m=8j\), the \hyperref[ch:gamma-fold]{exact common positive interval} bounds \(1/b\). Earlier comparisons constrain the signs in the history. Integer combinations of recurrence inequalities exclude every possible failure of the adjacent sign test. The \hyperref[ch:gamma-window]{delayed comparison} then gives all shifts, so the induction can continue.
\item
  \textbf{Cutoffs eleven through 199.} Use the \hyperref[ch:gamma-bridge]{interval multiplier theorem}. Choose the unique \(\rho>0\) such that \(X_a(\rho)=1\), and put \(x=a\rho\). Then \(\sum_{h=1}^{j-1}x^h/h!=a\). The transformation \(z\mapsto\rho z\) in (1) replaces the mark \(-b\) by \(-b\rho^j\) and multiplies the coefficient by \(\rho^n\). The change of parameter covers every \(0<a\le1\), since \(0<x<.694\) in this range of cutoffs. On closed cells of the \(x\)-interval, finite multipliers exclude a first violation of the growth inequality inside a sign run. A run starting with a zero entry includes the extra strict step for the last shift. The sign test applies by induction on the later row. The \hyperref[ch:gamma-medium]{large cutoff proof} supplies the common identities and notation. All bounds requiring \(j\ge200\) are replaced in the interval argument.
\item
  \textbf{Every cutoff from 200.} Take \(\lambda=a\) in the \hyperref[ch:gamma-medium]{variable-coefficient multiplier theorem}, with the same \(\rho,x\) and mark \(-b\rho^j\) as above. The multiplier now has an explicit formula. Its choices separate the initial row, where a normalized coefficient can, as \(a\) decreases to zero, approach \(j\), from subsequent sign runs. The proof bounds the terminal geometric series uniformly in \(j\).
\end{enumerate}

These ranges cover every integer \(j\ge2\), with two different inductions at \(11,12\) sharing the recurrence and the common positivity theorem. All changes of polynomial variable from \(t\) to \(-b\) or \(-b\rho^j\) have a positive slope independent of the row. Finally \(d_{qj-1+e}-d_{qj-1}\ge2\) for every \(q\ge1\) and \(e\ge j+1\), excluding any longer uniform window. \(\square\)

\subsection{All fixed ranks approach the same edge}

\textbf{\color{sea}Theorem 2.} Fix \(j\ge2\). In the positive coordinate \(b=-a^{j-1}t/j!\), the \(i\)-th smallest root magnitude decreases strictly with \(n\ge ij\) to \[
 b_*(a)=\max_{z>0}\frac{X_a(z)-1}{Y_a(z)} .
\] For each fixed \(i\ge1\) this convergence is uniform over \(0\le a\le1\). At \(a=0\) use the \(i\)-th smallest positive root of \(C_n(-b)\) from the circular tiling model. In this case \(b_*(0)=(j-1)^{j-1}/j^j\), by maximizing \((z-1)/z^j\).

\emph{Proof.} For positive \(a\), strict decrease follows from Theorem 1. At zero use the circular tiling theorem cited above, equivalently the coefficients of \(-\log D_b\) at \(a=0\), multiplied by \(n!\). The \hyperref[ch:gamma-fold]{common interval theorem} excludes every \(b\le b_*(a)\) on the nonnegative axis. Fix \(b>b_*(a)\) and count the root magnitudes strictly below \(b\) in each row. These integers are nondecreasing. If bounded they would stabilize. Once the count is \(k\) forever, equality to \(b\) can occur only at rank \(k+1\), and strict decrease permits this at most once. Thus stabilization would give eventually constant strict sign at \(b\), contrary to the infinitely many positive and negative coefficient values given by the same interval theorem, including its logarithmic case. The counts therefore tend to infinity. This proves the asserted limit for each rank.

The normalized row polynomials at positive indices extend polynomially in \(a\) through zero, with simple roots and fixed degrees there. Every fixed-rank magnitude is continuous on \([0,1]\) once that rank exists. The maximizing point in the formula for \(b_*\) is continuous by the continuous strictly increasing integral equation (1) of the interval theorem, including at zero. Hence \(b_*\) is continuous. Dini\textquotesingle s theorem gives the uniform assertion. \(\square\)

\subsection{Evidence and scope}

The proof is computer assisted. The computations concern finite prefixes and inequalities that are independent of the row number once the induction begins. The interval and integer checks do not use a numerical approximation to any root as a proof of reality.

{ 
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\linewidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Cutoffs
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Evidence
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
2 & \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/partition-zeros/verification/two.log}{Exact bounds and eliminations} \\
3 & \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/partition-zeros/verification/three-window.log}{Prefix} and \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/partition-zeros/verification/three-bounds.log}{bounds} \\
4--12 & \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/partition-zeros/verification/gamma-start.log}{Prefix}, \href{https://github.com/F1Justin/MathLab/tree/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/partition-zeros/ordered/gamma}{trees}, \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/partition-zeros/verification/gamma-cones.log}{solver-free replay} \\
11--199 & \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/partition-zeros/verification/gamma-bridge.log}{Closed-interval checks} \\
200 and above & \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/partition-zeros/verification/gamma-medium.log}{Uniform bounds} \\
Auxiliary arguments & \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/partition-zeros/verification/gamma-fold.log}{Common edge} and \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/partition-zeros/verification/gamma-window.log}{delayed comparison} \\
\end{longtable}
}

The \href{https://hexagonmath.org/pdf/2612.00306v1\#page=2}{earlier Gamma paper} contains the circle limit and a small-shape interval at each fixed cutoff. The \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/partition-zeros/ordered/all-orders.md\#scope-and-reproducibility}{ordered references} and the \href{https://github.com/ProgramComputer/open-math-research/blob/1bbb9d75ce0c8d1917d1b019fa155a6e85e948df/topics/ordered-large-blocks/sharp-edge.tex\#L119-L131}{sharp ordered edge} treat exponent one. At that point ProgramComputer gives the sharper fixed-rank limit including the constant at order \(n^{-2}\). There is also a \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-ten/ordered/quadratic-two-edges.md}{two-edge result at cutoff two} on compact positive shape intervals. The conclusion here includes strict monotonicity in every row and uniform convergence down to shape zero. The first transition above shape one is a separate question.

\clearpage
\chapterhead{gamma-fold}{The interval of simultaneous positivity}{The interval of simultaneous positivity}
For integers \(j\ge2\), \(0\le\lambda\le1\), set \[
 X(z)=\sum_{k=1}^{j-1}\lambda^{k-1}z^k/k!,\qquad
 U(w)=\sum_{k\ge0}\frac{j!}{(j+k)!}w^k,\qquad Y(z)=z^j U(\lambda z).
\] Write \(D_b=1-X+bY\). The row of exponent \(a>0\) at the negative mark \(-b\) is \([z^n]D_b^{-a}\). The scale and exponent can vary independently. The original Gamma family is obtained by taking \(a=\lambda=\kappa\in(0,1]\), replacing the EGF variable by \(\kappa z\) and taking \(b=-t\kappa^{j-1}/j!\). In formulas, \[
 [z^n]D_b(z)^{-\kappa}
 =\frac{\kappa^n}{n!}\,R_{n,j}^{(\kappa)}(t),\qquad
 R_{n,j}^{(\kappa)}(t)=n![s^n]\left(
 1-\frac{\sum_{k=1}^{j-1}s^k/k!+t\sum_{k\ge j}s^k/k!}{\kappa}
 \right)^{-\kappa}.
\]

\textbf{\color{sea}Theorem.} Put \[
 b_*=\max_{x>0}\frac{X(x)-1}{Y(x)} .
\] For every \(0\le b\le b_*\), each nonconstant coefficient of \(-\log D_b\) is strictly positive. In particular all coefficients of \(D_b^{-a}\) are strictly positive for every \(a>0\), including at the double positive zero of the denominator when \(b=b_*\). For each \(b>b_*\) and each \(a>0\), infinitely many coefficients of \(D_b^{-a}\) are positive and infinitely many are negative. The same two conclusions hold for \(-\log D_b\) in the latter range.

Thus for fixed \(j,\lambda,a\) the intersection of the positivity sets of \textbf{all} rows on \(b\ge0\) is \([0,b_*]\). Every finite prefix stays positive on a slightly larger interval by continuity. Every interval \((b_*,b)\) with \(b>b_*\) contains zeros from infinitely many distinct rows, by the intermediate value theorem.

For \(a=\lambda=1\), \href{https://github.com/ProgramComputer/open-math-research/blob/main/topics/ordered-large-blocks/sharp-edge.tex}{ProgramComputer\textquotesingle s lower-edge theorem} already gives the precise interval, the unique nearest double pole at the endpoint and infinitely many rows with a zero just beyond it, in the normalization \(q_j^*=j!b_*\). In the case \(x\ge1\) below we use the same partial sums. The logarithmic assertion and the multiplier for \(x<1\) allow the exponent to be arbitrarily small or large independently of the scale. For \(j\ge4,\ 0<\lambda\le1\) the \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/partition-zeros/ordered/fixed-shapes.md}{fixed-cutoff argument} describes the continuation of the nearest singularities past the double zero.

\subsection{The double zero}

The maximum is positive and attained in the interior, since the ratio is negative near zero, eventually positive and tends to zero at infinity. At a maximizer \(x\), \(D_{b_*}(x)=D_{b_*}'(x)=0\). Write \(D=D_{b_*}\), \(w=\lambda x\). From \[
 D'(z)-\lambda D(z)=-(1+\lambda)
+\left(\frac{\lambda^{j-1}}{(j-1)!}+jb_*\right)z^{j-1}
\] we obtain \[
 j b_* x^j=x\left(1+\lambda-\frac{w^{j-1}}{(j-1)!}\right),\qquad
 1=(1+\lambda)x\int_0^1 e^{-w t}(1-t^{j-1})\,dt .                  \tag{1}
\] The second right side is strictly increasing in \(x\), by changing variables to \(xt\). Thus \(x\) is unique. The differentiated identity gives \(D''(x)=(1+\lambda)(j-1)/x>0\).

If \(x\ge1\), the nonconstant coefficients of \(D(xz)/(1-z)\) are nonpositive. Indeed the partial sums of coefficients of \(D(xz)\) first decrease through degree \(j-1\), then increase to zero. This already proves strict positivity of all nonconstant coefficients of \(-\log D\), by the contribution of \(-\log(1-z)\).

Assume \(x<1\), so \(\lambda>0\) by (1). Write \(\rho=\log(1+\lambda)/\lambda\), \(\delta=1-x\). Substituting the first identity of (1) into \(D(x)=0\) gives \[
 w=\log(1+\lambda)+\log(1+wU(w)/j).
\] Since \(w<1\) we have \[
 x\ge\frac{j\rho}{j-1},\quad
 w\le\frac{.694}{1-1/j-1/j^2},\quad
 .693<\rho\le1,\quad 1\le(1+\lambda)\rho<1.39,\quad
 (1+\lambda/2)\rho\ge1.                                           \tag{2}
\] For the first bound, use \(U(w)\ge1+w/(j+1)\) and \(\log(1+y)\ge2y/(2+y)\), giving \(\log(1+wU(w)/j)\ge w/j\) since \(2j\ge j+1+w\). For the second bound, use \(U(w)\le1+1/j\) by the geometric series. The remaining bounds follow from monotonicity of \(\rho\) and \((1+\lambda)\rho\), the same logarithm inequality, and \(.693<\log 2<.694\) from \(2\sum_{k\ge0}3^{-2k-1}/(2k+1)\). In particular \(j\ge4\).

\subsection{A multiplier for the delay}

Define \[
 P(z)=D(xz)/(1-z)=\sum_{i\ge0}d_i z^i,\qquad A=b_* x^j U(w)>0 .
\] Then \(d_0=1,\ d_1=\delta\), and \[
 d_i=-A+x\sum_{k=i+1}^{j-1}\frac{w^{k-1}}{k!}\quad(0\le i<j).
\] From \(i=j-1\) onward the \(d_i\) increase strictly to zero. In particular \[
 \sum_{i\ge0}d_i^+\le(1+\lambda)\rho .                              \tag{3}
\] For \(i<j\) bound each positive part by the corresponding partial sum of \(1-\sum_{k\ge1}\lambda^{k-1}(\rho z)^k/k!\) through degree \(i\). These sums are nonnegative and their total over all \(i\) is \(\rho e^{\lambda\rho}\).

For \(2\le i\le j-1\), \[
 d_i-\delta d_{i-1}\le-\frac{x(1+\lambda)\rho}{1.39(j-1)}.          \tag{4}
\] Indeed the differences on the left first decrease and then increase, since the change to the next one has sign \(\delta-w/(i+1)\). At \(i=2\) the left side is \(-x(w/2-\delta)\le-x/(j-1)\) by (2). At \(i=j-1\) it is at most \(-xA\). By (1)--(2), \[
 A\ge\frac{x(1+\lambda)}{j}\left(1-\frac1{(j-1)!}\right)
     \ge\frac{(1+\lambda)\rho}{1.39(j-1)} .
\]

Choose \(2\le h\le j-2\), put \(m=j-h-1\), and take \(\epsilon<1\) so that \[
 \frac{x}{A}\sum_{k=h+1}^{j-1}\frac{w^{k-1}}{k!}\le\epsilon,\qquad
 q:=\frac{\delta}{x(1-\epsilon)}
       \le\min\left\{\frac12,\frac{m}{1.39(j-1)}\right\}.           \tag{5}
\] Explicit choices are given below. With \(\beta=xq/m\), let \[
 H(z)=1-\delta z+\beta\sum_{r=2}^{j-h}z^r .
\] Every nonconstant coefficient of \(PH\) is nonpositive. The linear one vanishes. For \(2\le i<j\) use (3), (4) and (5). For \(i\ge j\) and \(2\le r\le j-h\), we have \[
 d_{i-r}\le-(1-\epsilon)|d_{i-1}|.
\] Indeed \(i-r\ge h\). From \(h\) through \(j-1\) the entries are at most \(-(1-\epsilon)A\), and from \(j-1\) onward they increase to zero. Thus the coefficient of degree \(i\) is at most \(d_i+\delta|d_{i-1}|-\beta m(1-\epsilon)|d_{i-1}|=d_i<0\).

It remains to show strict positivity for \(\log(H/(1-z))\) in every positive degree, since \[
 -\log D(xz)=\log(H/(1-z))-\log(PH).
\] Write \(H=(1-\delta z)(1+K)\). The coefficients of \[
 K=\beta\frac{\sum_{r=2}^{j-h}z^r}{1-\delta z}
\] are nonnegative and \(K(1)=q\). Each coefficient of \(zK'\) is at most \((m+1)\beta/x=(1+1/m)q\), since the coefficients of \(K\) are bounded by \(\beta/x\) through degree \(m+1\) and decrease geometrically thereafter with ratio \(\delta<.307\). Therefore for \(n\ge1\), \[
 n[z^n]\log\frac{H}{1-z}
 \ge 1-\delta^n-\sum_{\ell\ge1}[z^n]z K'K^{2\ell-1}
 \ge 1-\delta^n-\frac{(1+1/m)q^2}{1-q^2}>0,
\] using \(m\ge1,\ q\le1/2\) and \(1-.307>2/3\).

\subsection{Constants in (5)}

The first left side in (5) is at most \[
 \frac{j w^h}{(1+w)(h+1)!(1-w/(h+2))(1-1/(j-1)!)} .               \tag{6}
\] This uses (1), \(U(w)\ge1\), \(\lambda\ge w\) and the factorial tail bounded by a geometric series. The expression increases with \(w\). The table uses (2), so \(x\ge x_0,\ w\le w_0\).

{ 
\begin{longtable}[]{@{}lllll@{}}
\toprule\noalign{}
\(j\) & \(h\) & \(x_0\) & \(w_0\) & \(\epsilon\) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
4 & 2 & .924 & 1 & .54 \\
5 & 2 & .866 & .92 & .50 \\
6 & 2 & .8316 & .87 & .525 \\
7--10 & 3 & .770 & .83 & .16 \\
11--15 & 3 & .7425 & .78 & .20 \\
16--20 & 3 & .729 & .75 & .24 \\
\(\ge21\) & \(\lceil j/6\rceil\) & .693 & .75 & .05 \\
\end{longtable}
}

For each finite range, use the largest \(j\) in the numerator of (6), and the smallest one in the factorial in the denominator. For the final range use \(j\le6h\) and \(1-1/(j-1)!\ge.999\). The resulting bound decreases from its value at \(h=4\). The left side defining \(q\) is bounded by \((1-x_0)/(x_0(1-\epsilon))\). For the finite ranges the minimum of \(m/(j-1)\) is at their first index. For \(j\ge21\) use \(m/(j-1)\ge1-(j+5)/(6(j-1))\ge47/60\). These substitutions give (5). The \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/partition-zeros/ordered/check_gamma_fold.py}{rational checker} checks the table, its unbounded last range and the constants in (2)--(5).

\subsection{Both sides of the endpoint}

For \(0\le b<b_*\), the identity \[
 -\log D_b=-\log D-\log(1-(b_*-b)Y/D)
\] preserves strict positivity, since \(1/D=\exp(-\log D)\). Exponentiation after positive rescaling proves the coefficient assertion for \(D_b^{-a}\).

For \(b>b_*\), \(D_b\) has no positive real zero, yet it has a complex zero. To see the latter, if \(D_b=e^g\) for an entire \(g\) with \(g(0)=0\), then \(\Re g(z)\le C(1+|z|)\) by the defining series. On \(|z|=R\) the mean of \(\Re g\) is zero, so its mean absolute value is at most \(2C(1+R)\). Its Fourier coefficients give \(|[z^k]g|\le4C(1+R)R^{-k}\), forcing \(g\) affine. This contradicts the displayed differential identity for \(D_b\), whose right side is a nonconstant polynomial. Both \(D_b^{-a}\) and \(-\log D_b\) consequently have finite Taylor radius and continue analytically along the positive axis. By Pringsheim\textquotesingle s theorem, neither can have coefficients of one weak sign beyond any finite index, as one may first subtract a polynomial and change sign.

\subsection{The nearest singularity through the endpoint}

At \(b=b_*\) let \(P=D(xz)/(1-z)\) and take \(H=1\) if \(x\ge1\). The entire function \(B=1-PH\) has nonnegative coefficients and \(B(0)=0,\ B(1)=1\). Their positive support has greatest common divisor one. Indeed for \(\lambda>0\) it contains every sufficiently large integer by the strict tail estimates. For \(\lambda=0\), (1) gives \(x=j/(j-1)>1\), hence \([z]B>0\). The triangle inequality and its equality condition now exclude \(B(z)=1\) on the closed unit disk except at \(1\). It follows that \(x\) is the unique minimum-modulus zero of \(D\).

For \(0\le b<b_*\), put \(C=(b_*-b)Y/D\), which is analytic on \(|z|<x\). Its coefficients are positive in every degree from \(j\) onwards. On \((0,x)\) it increases from zero to infinity, crossing one at a unique \(r\) with \(C'(r)>0\). Apply the same argument to \(C(rz)\). Since \(D_b=D(1-C)\), the unique minimum-modulus zero of \(D_b\) is \(r\), and it is simple.

\clearpage
\chapterhead{gamma-window}{The most distant comparison}{The most distant comparison follows in advance}
Let \(j\ge4\), \(0\le\lambda\le1\), and \(a>0\). Use the independent scale and exponent of the \hyperref[ch:gamma-fold]{positive interval theorem}. Write \[\begin{gathered}
 X(z)=\sum_{h=1}^{j-1} p_h z^h,\qquad p_h=\lambda^{h-1}/h!,\\[2pt]
 Q(z)=\sum_{l\ge0} q_l z^l,\qquad q_l=\frac{j!\lambda^l}{(j+l)!},
 \qquad F_n(y)=[z^n](1-X(z)-y z^j Q(z))^{-a}.
\end{gathered}\] For the original Gamma rows take \(a=\lambda=\kappa\in(0,1]\), \(y=t\kappa^{j-1}/j!\). Then \(F_n(y)=\kappa^n R_{n,j}^{(\kappa)}(t)/n!\). The degree of \(F_n\) is \(\lfloor n/j\rfloor\), with positive coefficients from the constant term through that degree, by using singletons and blocks of size \(j\).

\textbf{\color{sea}Theorem.} Suppose the rows through index \(N\ge0\) have simple negative zeros and every existing root, ranked from right to left, moves strictly right at each consecutive step in this prefix. Then strict directed interlacing holds for every pair in the prefix at distance \(1,\ldots,j\). The row \(F_{N+1}\) also has simple negative zeros and, if \(N+1\ge j\), strictly interlaces \(F_{N+1-j}\) in this direction. Constants have empty root lists.

In particular, at a first failure of the full window the new row still has simple negative zeros. Only strict rightward movement of the existing ranks needs to be proved at each step. Neither an upper bound on the exponent nor a relation between the exponent and scale is needed.

The \href{https://github.com/PerAlexandersson/RealRooted/issues/1773\#issuecomment-6311422841}{delayed induction of Alexandersson} and the \hyperref[ch:ordinary-new]{strict ordinary comparison} concern the exponential family of ordinary partitions. Here a degree-one multiplier and a weighted maximum estimate handle a variable-coefficient delay.

\subsection{A bound read backwards from a zero}

Suppose \(F_m(-b)=0\) with \(m\ge j,\ b>0\). Put \(D(z)=1-X(z)+b z^jQ(z)\) and \(C(z)=\pm D(z)^{-a}=\sum C_k z^k\), choosing either common sign and taking \(C_k=0\) for \(k<0\). Let \(x\) be the unique maximizing point in \[
 b_*=\max_{u>0}\frac{X(u)-1}{u^j Q(u)}.
\] The \hyperref[ch:gamma-fold]{positive interval theorem} gives \(b>b_*\). We use \(w=\lambda x\), \(R=3x\) and \[
 b_* x^j=\frac{x}{j}\left(1+\lambda-\frac{w^{j-1}}{(j-1)!}\right),
 \quad x>.693\frac{j}{j-1},\quad w\le1,\quad
 1+\lambda-\frac{w^{j-1}}{(j-1)!}\ge1.                            \tag{1}
\] For the lower bound on \(x\) when \(x<1\) see (2) of that proof. When \(x\ge1\) use \(j\ge4\). To check the other bounds, if \(\lambda=0\) they are immediate. Otherwise use the increasing function \((1+\lambda)u\int_0^1 e^{-\lambda u t}(1-t^{j-1})\,dt\) whose value at \(x\) is one. At \(u=1/\lambda\) its value is at least \(2\int_0^1 e^{-t}(1-t^3)\,dt=2(15/e-5)>1\). Also \(x\le j/(j-1)\). Indeed at \(u=j/(j-1)\) the same function is at least \((1+\lambda)\exp(-\lambda j^2/(2(j^2-1)))\ge1\), by Jensen\textquotesingle s inequality for the probability density \(j(1-t^{j-1})/(j-1)\) and \(\log(1+\lambda)\ge\lambda\log 2\). Thus \(w^{j-1}/(j-1)!\le w/6\le\lambda\).

We claim that the maximum of \[
              Z_k=(k+aj)R^k |C_k|,\qquad 0\le k\le m,              \tag{2}
\] is attained in \(m-j,\ldots,m-1\). In fact it is positive and \(Z_m=0\). Suppose it is attained at \(k\le m-j-1\) and write \(n=k+j,\ s=\lambda/(j+1)\). Use the coefficient of degree \(n\) in \[
               (1-sz)\big(D\,z C'+a zD' C\big)=0 .               \tag{3}
\] This first-degree multiplier cancels most of the delayed tail. In detail, let \(d_h=[z^h]D\), with \(d_{-1}=0\). The coefficient multiplying \(C_\ell\), where \(\ell=n-h\ge0\), is \[
             d_h(\ell+ah)-s d_{h-1}(\ell+a(h-1)).
\] At \(h=j\) this is at least \(b(k+aj)\), since \(d_{j-1}\le0\). For \(h=0,1\) its absolute value divided by \(\ell+aj\) is at most \(1,1+s\), respectively. For \(2\le h<j\) its absolute value is \[
 \frac{p_h}{j+1}\big((j+1-h)\ell+ah(j+2-h)\big)
       \le p_h\left(1-\frac{h-1}{j+1}\right)(\ell+aj).
\] For \(h=j+l\), \(l\ge1\), the coefficient is \[
                 \frac{bq_l}{j+1}\big((1-l)\ell+a(2-l)(j+l)\big).
\] Divide the absolute value by \(b(\ell+aj)\). The result is at most \(q_1/j\) for \(l=1\) and \((l-1)(1+l/j)q_l/(j+1)\) for \(l\ge2\). Multiplying the coefficient equation by \(R^k/(bZ_k)\) now yields \[
 \begin{aligned}
 1&\le S+T,\\
 S&=\frac{1+(1+s)R+\sum_{h=2}^{j-1}
                 (1-(h-1)/(j+1))p_hR^h}{b R^j},\\
 T&=\frac{q_1R}{j}+\sum_{l\ge2}
         \frac{l-1}{j+1}\left(1+\frac lj\right)q_lR^l .            \end{aligned}\tag{4}
\]

By (1), at \(j=4\), \[
 S\le\frac4{81}\left(\frac1{.924}+3.6+.8\frac{3^2}{2}
                                       +.6\frac{3^3}{6}\right)<.543.
\] Here \(p_hR^h/x=3^h w^{h-1}/h!\). For \(j\ge5\), use \[
 S\le\frac5{243}\left(\frac1{.693}+3.5+e^3-4\right)<.434 .
\] Since \(\lambda R\le3\), the bound on \(T\) is largest at \(j=4\), by the factorial ratios. There \[
 T\le\frac3{20}+\frac65\sum_{l\ge2}\frac{(l-1)3^l}{(l+3)!}<.44 .
\] For instance sum through \(l=8\) and use a geometric upper bound of ratio \(1/3\) thereafter. The bounds on \(e\) above use \(e<2.72\) by the exponential series. Thus (4) is impossible, proving the claim. The \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/partition-zeros/ordered/check_gamma_window.py}{rational checker} verifies these constants.

\subsection{The signed delayed term}

Suppose now that \(C_{m-1},\ldots,C_{m-j}>0\). We claim \[
       \sum_{l=1}^{m}q_l\big(m-l+a(j+l)\big)C_{m-l}\ge0 .          \tag{5}
\] At \(\lambda=0\) it is zero. Otherwise multiply by \(R^m\); the absolute terms become \(v_l Z_{m-l}\) with \[
 v_l=q_lR^l\left(1+\frac{al}{m-l+aj}\right).
\] For \(1\le l<m\), \(v_{l+1}/v_l\le3/j<1\) by dropping the parenthesis in the denominator and bounding the next one by \(1+(l+1)/j\). The first \(j\) terms are positive, and together are at least \(v_j\max_k Z_k\) by (2).

If \(m\le j+1\) the tail costs strictly less than this amount. Otherwise put \(k=m-j\ge2\). In \(v_{j+1}/v_j\), the ratio of the parentheses equals \[
 1+\frac{a(k+aj+j)}{(k-1+aj)(k+2aj)}
 \le 1+\frac1j+\frac{aj}{2(1+aj)^2}\le\frac{11}{8}.
\] Consequently \[
 \frac{\sum_{l>j}v_l}{v_j}
 \le \frac{11}{24}+\sum_{r\ge2}(2+r/4)3^{-r}
 =\frac{11}{24}+\frac7{16}<1 .
\] Here each factorial ratio after position \(j\) costs at most \(3/(2j+1)\le1/3\). This proves (5), strictly at \(\lambda>0\).

\subsection{The window}

Induct on the later index \(n\le N+1\). For \(n<2j\) the nonconstant rows have degree one, so the comparisons through \(N\) follow by transitivity, and the farthest comparison to a constant is automatic. For \(n\ge2j\), set \(m=n-j\). At a root of \(F_m\) choose the common sign so \(C_{m-1}>0\). The prior comparisons give \[
 C_{m-1},\ldots,C_{m-j}>0,\qquad
 C_{m+1},\ldots,C_{m+j-1}<0.
\] In the coefficient of degree \(m+j\) of \(D\,zC'+azD'C=0\), the short contribution to \((m+j)C_{m+j}\) is therefore strictly negative. The delayed contribution is \(-b\) times (5), since \(C_m=0\). Hence \(C_{m+j}<0\).

At the \(i\)-th root of \(F_m\) from the right, the unadjusted sign of \(F_{m-1}\) is \((-1)^{i-1}\). Thus \(F_n\) has sign \((-1)^i\) there. Its degree is one larger, and the signs at zero and minus infinity give exactly one root in each required open interval, proving simplicity and the farthest comparison. This also covers \(n=N+1\).

For \(n\le N\) the same-rank roots move strictly right by hypothesis. The next-rank roots of \(F_n\) lie strictly to the left of the corresponding roots of \(F_{n-j}\) by the farthest comparison, hence also to the left of those of all intervening rows. This finishes the induction.

At the first failed adjacent step the two rows strictly follow the same row \(F_{n-j}\) when \(n\ge2j\). Thus their common ranks are confined to corresponding gaps of this row, including exterior gaps. For \(n<2j\) there is at most one rank. In particular on a continuous parameter path from a successful finite prefix, the first loss of strictness involves an adjacent common negative zero of the same rank. To see this, take the earliest failed step at the boundary parameter. The preceding prefix is still strict, and the extra-row assertion gives simple roots in the new row. Their order varies continuously there, so some same-rank inequality must become equality.

\clearpage
\chapterhead{two}{Threshold two}{Threshold two}
For a partition of \([n]\) with \(b\) blocks let \(k\) count its nonsingleton blocks. Give it weight \((a)_b/a^b\), using a rising factorial, and let \(R_n(t)\) be the weighted sum of \(t^k\).

\textbf{\color{sea}Theorem.} For every \(0<a\le1\) and every \(n\ge0\), \(R_n\) has \(\lfloor n/2\rfloor\) simple negative roots. For both \(s=1,2\), \(R_n,R_{n+s}\) strictly interlace, with the later rightmost root farther right. Constant rows have empty root lists.

For \(a=1\) see also \href{https://www.symmetricfunctions.com/realRootedSetPartitions.htm}{Abdelli and the ordered literature}. The \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-nine/ordered/schubr-audit.md}{ordered endpoint} and the \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-ten/ordered/quadratic-interlacing-window.md}{small-shape interval} were known. The \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-ten/ordered/quadratic-unit-shape-interlacing.md}{uniform eventual theorem} gave no numerical onset. Here one two-dimensional transfer works even at the coalescing poles and as \(a\downarrow0\). Its inverse is controlled by switching the sign of an exponent. No estimates of the distance between roots are needed.

\subsection{Where a first contact can occur}

Set \[
 P_n(a,x)=a^{n-1}R_n(2x/a)=\frac{n!}{a}[w^n](1-w-xw^2U(aw))^{-a},
 \qquad U(v)=2(e^v-1-v)/v^2 .
\] Take \(n\ge1\). By the \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-nine/ordered/strong-mixing.md}{circle limit}, \(P_n\) extends polynomially to \(a=0\) with full degree and positive leading and constant coefficients. Both shifts interlace strictly there. The same two coefficient signs persist throughout. For a fixed pair starting at \(n\ge2\) a first loss of strict interlacing along this path forces a common negative root. In fact even a double root of one member traps a root of the other between its two approaching roots. The cases starting at 0 or 1 involve only constants and a linear row.

Write \(x=-ba^2/2,\ b>0\) and \(v=aw\). Then the denominator is \[
 D(v)=1-v/a+b(e^v-1-v).
\] There can be no row zero if \(D\) has a positive real zero \(r\). Indeed \(D(rz)/(1-z)\) has constant term 1 and strictly negative coefficients in every positive degree, by summing the omitted positive tail at \(r\). Its power \(-a\), multiplied by \((1-z)^{-a}\), has positive coefficients.

When \(D\) has no positive real zero, use the \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-ten/ordered/quadratic-all-shapes-asymptotic.md\#the-nearest-roots-of-the-denominator}{elementary Lambert parametrization}. For clarity put \[
 \alpha=a(b-1)/(ab+1),\quad T=(a+\alpha)e^{-\alpha}/(1+a).
\] The equation is \((v+\alpha)e^{-(v+\alpha)}=T\) with \(-a<\alpha<1\). There are no nonpositive real zeros either, hence \(T>1/e\). In the upper half-plane \(y=\Im v\) satisfies \[
 v+\alpha=y\cot y+iy,\qquad (y/\sin y)e^{-y\cot y}=T,\qquad \sin y>0.
\] There is one solution in each \(2l\pi<y<(2l+1)\pi,\ l\ge0\), by the positive logarithmic derivative \(((y\cot y-1)^2+y^2)/y\) and endpoint limits. All are simple. Write the first as \(h e^{i\theta}\), \(h>0,\ c=\cos\theta\). Its real part is positive by \(e^{\Re v}\sin y=(1+1/(ab))y\). Thus \(0<c<1\). Factor \[
 D(hz)=Q(z)H(z),\qquad Q(z)=1-2cz+z^2,\qquad H(0)=1 .
\]

\subsection{The cofactor at every negative mark}

The coefficient \(H_1=[z]H\) satisfies \[
                 h/5 < H_1\le h/3,\qquad h\le(5/3)c.                 \tag{1}
\] Indeed the two roots are \(p=hc+iy,\bar p\). Dividing the exponential minus its linear interpolant by \((v-p)(v-\bar p)\) gives the second divided difference. Integrating the exponential on the interpolation simplex gives \[
 H(z)=\frac{\int_0^1 e^{htz} e^{hc(1-t)}\sin(y(1-t))/y\,dt}
             {\int_0^1 e^{hc(1-t)}\sin(y(1-t))/y\,dt}.
\] This also follows by first integrating between the two conjugate nodes and then integrating in \(t\). In particular \(H_1/h\) is the mean of \(t\) for a positive density. Comparing linear terms gives \(H_1=2c-h/a>0\), whence \(h\le2c\) and \(y=h\sin\theta\le1\). In \(u=1-t\), the density relative to \(u\,du\) is proportional to \(e^{hcu}\operatorname{sinc}(yu)\). This ratio is increasing since \(1-s\cot s\le 2s^2/5\) on \([0,1]\) (use \(\sin s-s\cos s\le s^3/3,\ \sin s\ge5s/6\)) and \(hc\ge h^2/2\). Relative to \(u e^{2u}\,du\) it is decreasing. The two comparison means of \(t\) are \(1/3\) and \(2/(e^2+1)>1/5\). These monotone density comparisons follow by integrating the product of differences of two monotone functions against two independent copies. Finally \(2c=h/a+H_1\ge6h/5\).

The entire function \(H\) has order at most one. Hadamard factorization with genus-one factors gives, for \(k\ge2\), \[
 |[z^k]\log H|\le\frac2k\sum_{l\ge1}(h/(2\pi l))^k
              \le \frac{10}{3k}(5c/18)^k .
\] Indeed the other poles of the reciprocal have imaginary parts in the unscaled variable exceeding \(2\pi l\) in absolute value, and \(\zeta(2)<5/3\). Write \(v_i=[z^i]H^{-a}\). By exponentiation, for either sign and \(i\ge1\), \[
 |[z^i]H^{\pm a}|\le a c^i V_i,\qquad
 V(z)=\sum V_i z^i=\exp\left(\frac{5z}9+\frac{10}3
                  \sum_{k\ge2}\frac{(5z/18)^k}{k}\right).            \tag{2}
\]

\subsection{A uniformly invertible two-row transfer}

Put \(b_m=(a)_m/m!\), \(g_m=[z^m]Q^{-a}/b_m\) and \(F_m=[z^m]D(hz)^{-a}/b_m\). In these expressions coefficient extraction precedes division by \(b_m\). Thus \[\begin{gathered}
 g_{m+1}=2c g_m-(1+\epsilon_m)g_{m-1},
 \quad\epsilon_m=\frac{a(1-a)}{(m+a)(m+a-1)},\\[2pt]
 F_m=\sum_{i=0}^m v_i q_{m,i}g_{m-i},\qquad q_{m,i}=b_{m-i}/b_m.
\end{gathered}       \tag{3}
\] The exact relation is \(F_m=(h/a)^m aP_m(a,x)/(m!b_m)\) for \(m\ge1\). The recurrence follows by differentiating \(Q^{-a}\) and dividing by the rising factorial coefficients. For \(m\ge1\) one has \(1+\epsilon_m=m(m+2a-1)/((m+a)(m+a-1))\), including \(\epsilon_1=(1-a)/(1+a)\). The state \(u=(g_n,g_{n+1})^t\) is nonzero by backwards iteration to \(g_0=1\).

We bound two linear maps on arbitrary real states \(u\), extending (3) backwards as far as \(g_0\) and forwards once. Their first output is \(F_n\). Their respective second outputs are \[
           F_{n+1},\qquad \frac{F_{n+2}+(1+\epsilon_{n+1})F_n}{2c}.
                                                                    \tag{4}
\] A common zero for the relevant shift would give a kernel vector. Use the maximum norm on states and the corresponding maximum absolute row-sum norm on matrices.

The comparison map is \(M=\sum_{i\ge0}v_i S^i\), where \[
                  S=\begin{pmatrix}2c&-1\\1&0\end{pmatrix}.
\] This is the backward shift for the recurrence with \(\epsilon_m=0\). Its powers have norms at most \(2i+1\) by \(|\sin((l+1)\theta)/\sin\theta|\le l+1\). The inverse of \(M\) is obtained by using the coefficients of \(H^a\) in place of \(v_i\), since both expansions converge absolutely and multiply to the identity. Consequently \[
              \|M^{-1}\|\le\sum_{i\ge0}(2i+1)V_i<29/5 .             \tag{5}
\] For the second expression in (4), its comparison version agrees termwise with the second row of \(M\), since a solution \(p\) of the constant recurrence satisfies \(p_{n+2-i}+p_{n-i}=2c p_{n+1-i}\) at all integer indices.

Take \(N=22,\ n\ge N\). Define \[\begin{gathered}
 e_l=\begin{cases}1&l=1,\\1/(4l(l-1))&l>1,\end{cases}
 \quad A_i=\begin{cases}i/[4(N-i)]&1\le i<N,\\i&i\ge N,\end{cases}
 \quad L_i=\max(N,i),\\[2pt]
 B_i=\prod_{k=1}^i(1+(i-k+1)e_{L_i-k+1}).
\end{gathered}\] Here \(\epsilon_l\le e_l\). For \(m\ge N,\ 1\le i\le m\), \(a|q_{m,i}-1|\le A_i\). If \(i<m\) bound the product of \(\ell/(\ell-1+a)\) over \(m-i<\ell\le m\) by \(1+(1-a)i/(m-i)\), using convexity in \(a\) and the endpoint values. For \(i=m\), \(a q_{m,m}\le m\).

For \(\|u\|\le1\) let \(p_n,p_{n+1}\) be the same state, propagated by the constant recurrence. For any backward distance \(0\le d\le\min(i,n)\), \[
 |g_{n-d}|\le(2i+1)B_i,\qquad
 |g_{n-d}-p_{n-d}|\le(2i+1)(B_i-1).                                  \tag{6}
\] To see this first use the actual distance \(d\) and \(n\) in place of \(i,L_i\) in the product. The exact identity with \(U_l(c)=\sin((l+1)\theta)/\sin\theta\) is \[
 g_{n-d}=p_{n-d}-\sum_{k=1}^d U_{d-k}(c)\epsilon_{n-k+1}g_{n-k}.
\] Move the term \(k=d\) to the left. Inductively bounding the terms with \(k<d\) gives the first inequality, already with the product through \(d-1\), by expanding a product as one plus the sum of each increment times the preceding product. Substitution in the full sum gives the second, now with the product through \(d\). In comparing products, count factors from the terminal end. Their weights are \(l+1\) at offsets \(0\le l<d\) with denominator index \(n-d+1+l\ge L_i-i+1+l\). This proves (6) even when \(i>n\).

For any of \(m=n,n+1,n+2\) and \(i\ge1\), the term involving \(g_{m-i}\) is therefore covered by (6), or is the unchanged state coordinate \(g_{n+1}\). With the extra multiplier \(1+\epsilon_{n+1}\) when present, the absolute error in that term against \(v_i p_{m-i}\) is at most \[
       c^i V_i(2i+1)\big((1+A_i)B_i(1+e_{N+1})-1\big).
\] Indeed, writing \(X=1\) or \(1+\epsilon_{n+1}\), use \[
 a|qXg-p|\le a q X|g-p|+a(qX-1)|p|,\qquad a(qX-1)\le(1+A_i)X-1.
\] If \(i>m\) only the comparison term remains and \(A_i\ge1\). The zeroth terms match exactly, including in (4) by (3). For the sum in the numerator of (4) the factor \(c^i\) pays for division by \(c\). Each map consequently differs from \(M\) in norm by at most \[
       \sum_{i\ge1} V_i(2i+1)\big((1+A_i)B_i(1+e_{N+1})-1\big)<1/6.  \tag{7}
\] The product of (5) and (7) is less than one. Both maps are invertible.

The \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/partition-zeros/ordered/check_two.py}{rational checker} sums (5) and (7) through 50. For the rest, \(V_i\le16/2^i\) from \(V(2)<16\), bounding \(1/k\) by \(1/3\) for \(k\ge3\) in the exponent. Also \(B_i\le2i\) by using \(L_i=i\) as an upper bound on the product and telescoping with \(1+1/(l-1)\) for \(l\ge2\). Either summand is bounded by \(384i^3/2^i\), summed with its first remaining successive ratio.

\subsection{The initial rows}

For \(2\le n<22,\ m=n+1,n+2\), the same checker evaluates the Sylvester resultant \(C(a)=\operatorname{Res}_x(P_n,P_m)\) exactly. The \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-nine/ordered/finite-width-recurrence.md}{width-two recurrence} in these coordinates is, with \(D_x=x\partial_x\), \[
 P_1=1,\quad P_2=1+a+2x,\quad
 P_{l+1}=(a+l+(a+1)D_x)P_l+l(2ax+(2x-a)D_x)P_{l-1}\quad(l\ge2).
\] Thus \(\deg_a[x^k]P_l\le l-1-k\). With \(d=\lfloor n/2\rfloor,\ e=\lfloor m/2\rfloor\), each determinant monomial has \(e,d\) factors respectively and sum of mark indices \(de\), by column sums in the Sylvester matrix. Hence \(\deg C\le D=e(n-1)+d(m-1)-de\). Fraction-free integer determinants at \(0,\ldots,D\) and Newton interpolation yield \(D!C\). Every coefficient through degree \(D\) of \[
             D!(1+u)^D C(u/(1+u))
\] has the same strict sign for each pair. This includes the value at \(a=1\) through the top coefficient. The \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/partition-zeros/verification/two.log}{run} records the signs and the hashes of the complete integer vectors. This excludes all remaining first contacts and proves the theorem.

\subsection{Two independent parameters}

\textbf{\color{sea}Corollary.} For \(0<a,\eta\le1\) independent, the rows \([w^n](1-w-xw^2U(\eta w))^{-a}\) have simple negative roots and strict interlacing for both shifts when \(n\ge22\). In the geometric part replace \(a\) by \(\eta\) in \(v=\eta w,\ b=-2x/\eta^2\) and in the formulas for \(D,\alpha,T\). The estimate (1) needs only \(\eta\le1\), while (2)--(7) use only the exponent \(a\). Start at \(\eta=a\) and vary \(\eta\), using the same first-contact argument since the degree and endpoint signs persist. The small-row resultants above address only \(\eta=a\).

On the diagonal the \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-ten/ordered/quadratic-shape-boundaries.md}{previous openness theorem} at one now also gives the entire interval \(0<a<1+\delta\) for some \(\delta>0\), with no numerical value claimed for \(\delta\).

\clearpage
\chapterhead{three}{Threshold three and the third singularity}{Threshold three and the third singularity}
Let \(U_j(z)=\sum_{r\ge0}j!z^r/(j+r)!\). Separate the exponent \(a\) and the scale \(s\) by setting \[
 P_n(a,s,x)=\frac{n!}{a}[w^n]
   (1-w-sw^2/2-xw^3U_3(sw))^{-a},\qquad n\ge1 .
\] On the diagonal this gives \(P_n(a,a,x)=a^{n-1}R_{n,3}^{(a)}(6x/a^2)\).

\textbf{\color{sea}Theorem.} For \(0<a\le1\) and every \(n\ge0\), the Gamma rows \(R_{n,3}^{(a)},R_{n+1,3}^{(a)}\) have simple negative zeros and strictly interlace, with the later rightmost zero farther right. Constants use the empty-root convention. For \(n\ge40\) the result holds on the independent rectangle \(0<a,s\le1\) for \(P_n,P_{n+1}\). The proof in this latter range uses only explicit inequalities.

The extra singularity at cutoff three is a negative real zero of the denominator. Its modulus approaches that of the principal conjugate pair for large negative marks. We retain its contribution in the coefficient integral and use a direct estimate of the leading term where the three moduli nearly coincide. At the other end the conjugate pair coalesces. There the relevant quantity is the angle between two integrals at consecutive orders.

The \href{https://research.luminaryoddities.org/all-research?edition=1&paper=interlacing-windows-ordered-set-partitions-large-blocks}{ordered result of Schubr} includes \(a=s=1\), with shifts through three. An earlier \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-ten/ordered/small-shape-all-fixed-cutoffs.md}{small rectangle} works for all shifts up to the cutoff. The \hyperref[ch:three-window]{full window} extends the argument to both longer shifts.

\subsection{Reduction to a common zero}

Along \((ta,ts)\), \(0<t\le1\), both rows extend polynomially to \(t=0\) with positive leading and constant coefficients, of fixed degrees \(\lfloor n/3\rfloor,\lfloor(n+1)/3\rfloor\). At zero they are positive multiples of the \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-nine/ordered/strong-mixing.md}{circular rod rows}, which strictly interlace. At a first loss of strict interlacing a common negative zero is necessary. Even if a single row acquires a double zero, a zero of the other row is trapped between the two approaching zeros. No zero can escape through zero or infinity.

At \(x=-bs^3/6<0\), substituting \(v=sw\) gives the denominator \[
 D(v)=1-\frac{v+v^2/2}{s}+bY(v),\qquad
 Y(v)=e^v-1-v-v^2/2=v^3U_3(v)/6 .
\] We will exclude simultaneous vanishing of consecutive coefficients of \(D^{-a}\) for every \(b>0\).

\subsection{Locating the conjugate pair}

For \(0<\theta<\pi/3\) put \(\zeta=e^{i\theta},\ c=\cos\theta\). We seek a zero \(p=h\zeta\) for some positive \(b\). If \(\alpha=\arg U_3(h\zeta)\) and \(3\theta+\alpha<\pi\), the condition for \((p+p^2/2-s)/Y(p)\) to be positive real is \[
 s=h\,\frac{\sin(2\theta+\alpha)}{\sin(3\theta+\alpha)}
       +\frac{h^2}2\,\frac{\sin(\theta+\alpha)}{\sin(3\theta+\alpha)} .
                                                                  \tag{1}
\] Indeed the imaginary parts of numerator and denominator are both positive, and (1) sets their cross product to zero.

On \(0\le h\le7/6\), \(\alpha\) starts at zero and increases strictly. Use \(U_3(z)=\int_0^1 3(1-t)^2e^{zt}\,dt\). More generally, for a probability measure on \([0,1]\), write \(J(z)=\mathbb E e^{zt}\). The tilted expectation at a real \(x\) uses density proportional to \(e^{xt}\). With \(t,t'\) independent under that tilt, put \(d=t-t'\). At \(r\zeta=x+iy\) one has \[
 \frac{d}{dr}\arg J(r\zeta)=
 \frac{\mathbb E_x[(t+t')\sin\theta\cos(yd)/2+
                        dc\sin(yd)/2]}{\mathbb E_x\cos(yd)} .       \tag{2}
\] This follows by multiplying the logarithmic derivative by the conjugate denominator. The numerator is positive for \(0\le y<\pi/2\) unless the measure is concentrated at zero.

Both sine ratios in (1) increase with \(\alpha\). At \(\alpha=0\) the solution \(h_0\) satisfies \(2c h_0+h_0^2/2=s(4c^2-1)\). Its positive root increases with \(c\) since \(h_0<2sc\). Thus \(h_0\le\sqrt{10}-2<7/6\). The right side of (1) reaches \(s\) before \(h_0\), or before the sine denominator vanishes if this happens first. This gives a unique continuous choice \(h(\theta)\) in that interval.

As \(\theta\downarrow0\), \(h\) tends to the unique positive \(h_*\) in this range satisfying \[
 s=h_*+h_*^2/2-(1+h_*)Y(h_*)/Y'(h_*).
\] In (1) the limiting value of \(\alpha/\theta\) is \(h U_3'(h)/U_3(h)\), increasing in \(h\) by the positive tilted mean and its variance. This gives existence and uniqueness by the same increasing-ratio argument, or by taking subsequences in (1). Also \(h_*>s\). For \(h_*\le1\), use \(Y'/Y=3/h_*+U_3'/U_3<3/h_*+1\) and \(h_*/2\le(1+h_*)/(3+h_*)\). For \(h_*>1\) the claim is immediate.

Consequently the continuous \(b=(p+p^2/2-s)/(sY(p))\) tends to \(b_*=(1+h_*)/(sY'(h_*))\) at this end and to infinity as \(\theta\uparrow\pi/3\), since \(h_0\to0\). Every \(b>b_*\) is covered. For \(0<b\le b_*\), \(D(h_*)\le0\), so \(D\) has a positive zero \(r\ge h_*>s\). In \(D(rz)/(1-z)\) the linear coefficient is \(1-r/s<0\) and every subsequent coefficient is the negative of the remaining positive tail of \(D(rz)\). It follows that \(D(rz)^{-a}\) has strictly positive coefficients.

\subsection{The third zero and the cofactor}

Take \(b>b_*\) and the pair \(p,\bar p\) just constructed. There is a negative zero \(-l\), since \(D(-\infty)=-\infty\). Set \(\lambda=h/l,\ Q(z)=1-2cz+z^2,\ V=2c-1\). Then \[
             D(hz)=Q(z)(1+\lambda z)H(z),\qquad H(0)=1 .
\] Here \(H(z)=\mathbb E e^{htz}\) for a probability distribution with joint density on \(t+u+v=1,\ t,u,v\ge0\) proportional to \[
                  u e^{hcu-lv}\operatorname{sinc}(h u\sin\theta).
                                                                  \tag{3}
\] Here \(\operatorname{sinc}(x)=\sin(x)/x\) with value 1 at zero. Indeed the quotient by the three zero factors is a constant times the third divided difference of the exponential at \(hz,p,\bar p,-l\). Use the \href{https://arxiv.org/abs/math/0502036}{Genocchi--Hermite simplex integral} and integrate over the division of the total weight \(u\) between the conjugate nodes. The formula for complex nodes also follows by expanding the exponential and integrating monomials. The density is positive in the interior since \(h<7/6\).

Write \(q=\mathbb E t,\ q_2=\mathbb E t^2/2\). Then \[
  1/5<q\le1/3,\qquad q_2\le1/12,\qquad
           H(r)\le U_2(hr)\quad(r\ge0).                            \tag{4}
\] In fact \(e^{hcu}\operatorname{sinc}(h u\sin\theta)\) is increasing in \(u\). For \(0\le x\le7/6\), \(1-x\cot x\le x^2/2\) follows from \(\sin x-x\cos x\le x^3/3\) and \(\sin x\ge x-x^3/6\). Also \(h\sin^2\theta/2\le7/16<c\). Thus at fixed \(v\) the conditional \(t\) is stochastically bounded above by \((1-v)T\), where \(T\) has density \(2(1-T)\) on the unit interval. This proves the upper bounds. For the lower bound, put \(u=(1-t)w,\ v=(1-t)(1-w)\) in (3). Relative to \((1-t)^2e^{-7t/6}\), the density of \(t\) is increasing, as seen for each \(w\) before integration. The comparison mean exceeds \(1/5\). With \(\beta=7/6\), the cubic lower and quadratic upper Taylor bounds on \(e^{-\beta t}\) give the lower bound \[
 \frac{1/12-\beta/30+\beta^2/120-\beta^3/630}
      {1/3-\beta/12+\beta^2/60}>1/5.
\]

The linear and quadratic coefficients of \(D(hz)\) give \[
 2c-\lambda=h(1/s+q),\qquad
 2c\lambda-1=h^2\left((1/2-q)/s-q^2+q_2\right).
\] The last right side is positive and at most \((2c-\lambda)^2/4\), since \(s(3/10+13s/300)/(1+s/5)^2<1/4\) for \(0<s\le1\). Consequently \[
 \frac1{2c}\le\lambda\le1-\frac{2V}7,\qquad
 \lambda\le1-\frac{3V}5\quad(V\le1/4),\qquad
 h/s\le2V,\quad h\le5V/3,\quad h\sin\theta<1/2 .                  \tag{5}
\] For the first upper bound substitute \(\lambda=1-2V/7\) in \(2c\lambda-1-(2c-\lambda)^2/4\). The value is positive for \(0<V\le1\), and the function increases up to \(2c\). Also \(2c-\lambda\le2V\), hence \(\lambda\le(1+V^2)/(1+V)\), proving the second upper bound. The last inequality uses \(h\le5(4c^2-1)/(12c)\). The maximum of \((4x-1)^2(1-x)/x\) on \([1/4,1]\) is at \(x=(1+\sqrt3)/4\) and is below \(36/25\).

\subsection{Two end intervals}

Assume \(n\ge40\) from now on. We first show that the coefficient of order \(n\) alone is nonzero at each end.

\textbf{Nearly equal moduli, \(nV\le4/5\).} Put \(p_0=h/s\) and \(\tau=bh^3/6\). Then \(p_0\le2V\le1/25,\ h\le1/30\), and the equation at \(\zeta\) gives \[
 \tau\ge(1-p_0-p_0^2/2)/U_3(h)>9/10
\] by \(U_3(h)\le(1-h/4)^{-1}\). Write \(n=3d+r,\ 0\le r\le2\) and \(b_k=(a)_k/k!\). The coefficient of \(D(hz)^{-a}\) is \[
 \sum_{k=0}^d (-\tau)^k b_k p_0^{n-3k} C_{k,n-3k},
 \quad
 C_{k,m}=[z^m]U_3(sz)^k(1-z-sz^2/2)^{-k-a}.
\] Here \(C_{d,r}\ge d^r/r!\). For \(m=n-3k\), put \(W=3(n+1)/4\). Then \(C_{k,m}\le W^m/m!\), with an extra factor \(a\) allowed when \(k=0\). Indeed \(U_3(sz)\) is majorized coefficientwise by \((1-z/4)^{-1}\), in turn majorized by \((1-3z/2)^{-1/6}\) by comparison of logarithms. The logarithm of \((1-z-sz^2/2)^{-1}\) is bounded coefficientwise by that of \((1-3z/2)^{-1}\). It suffices to check \(s=1\), when the power sums of the two roots of \(x^2=x+1/2\) start at 1 and 2 in degrees 1 and 2, and the same recurrence bounds them by \((3/2)^m\). Thus \[
 C_{k,m}\le (3/2)^m(7k/6+a)_m/m!\le W^m/m!
\] by the arithmetic mean of the rising factors. For \(k=0\) use \((a)_n\le a n!\) and \(n!\le((n+1)/2)^n\).

For \(k=d-\ell\ge1\), \(b_k/b_d\le d/k\le\ell+1\), and for \(k=0\), \(b_0/b_d\le d/a\). Since \(W/d<5/2\) and \((Wp_0)^3/\tau<21/10\), the term at \(d-\ell\) divided in magnitude by the term at \(d\) is at most \[
  \frac{(\ell+1)r! (5/2)^r(21/10)^\ell}{(r+3\ell)!}.
\] For \(\ell=1\) this is at most \(7/10\), and the successive ratio is below \(1/30\). The term at \(d\) dominates.

\textbf{Nearly coalescing pair, \(\theta\le n^{-2}\).} In this interval \(h/s>1\). Otherwise \(h\le s\le1\), so \(\alpha\le h\sin\theta\,U_3'(hc)/(\cos(h\sin\theta)U_3(hc))
 \le\theta/2\), using \(U_3'(hc)\le (1-hc/4)^{-2}/4\). In (1) the numerator after division by \(h\) is at most \(5\theta/2+3\alpha/2\), while the denominator is at least \(0.999(3\theta+\alpha)\). This contradicts \(s/h\ge1\).

Put \(\delta=D(h)=Q(1)(1+\lambda)H(1)\). We have \(0<\delta\le4\theta^2\), by (4) and \(U_2(x)\le1+x/3+x^2/(12(1-x/5))\le1+x/2\) for \(0\le x\le7/6\). Set \[
 D_0(z)=D(hz)-\delta z^2=(1-z)(1-T(z)).
\] As \(h/s>1\), \(T(0)=0\) and all coefficients of \(T\) are nonnegative by the same tail argument as at a positive zero. Moreover \[
 T(1)=1+D_0'(1)
  =1+\delta\left(-1+\frac{\lambda}{1+\lambda}+\frac{H'(1)}{H(1)}\right)
  \le1+\delta ,
\] since \(H'(1)/H(1)\le h\). Hence \([z^m]D_0^{-1}\le(m+1)(1+\delta)^m\), by induction on the coefficients of \((1-T)^{-1}\). For \(L_m=[z^m]D_0^{-a}\), convolution with \((1-z)^{-a}\) gives \(L_{n-r}\le(n/a)L_n\) for \(0\le r\le n\), since \(b_{m+r}/b_m\ge b_r\ge a/n\) whenever \(1\le r\le n\). Expand \((D_0+\delta z^2)^{-a}\) in powers of \(\delta z^2\). As \(b_k\le a\) for \(k\ge1\), the relative change in coefficient \(L_n\) is at most \[
 n\sum_{k\ge1}\left(\delta(n+1)^2e^{n\delta}\right)^k<1 ,
\] using \(\delta\le4n^{-4}\) and \(n\ge40\). The coefficient stays positive.

\subsection{Three radial integrals}

Assume now \(nV>4/5,\ \theta>n^{-2}\). Choose \(R\in\{1.85,2.05\}\) with \(|1-\lambda R|\ge0.05\), possible by \(\lambda\ge1/2\). On \(|z|\le R\), \[
 |H(z)|\ge \cos(hR/2)\,\mathbb E e^{ht\Re z}
 \ge\cos(hR/2)e^{-hR/3}>0.15 .
\] The first inequality rotates the integrand by half its largest possible phase, and the second uses (4) and Jensen\textquotesingle s inequality. Thus there are no further zeros in this disk.

For \(m\ge n\) let \(\nu_m\) be the probability measure on \([1,\infty)\) with density \[
 \frac{\sin(\pi a)}{\pi b_m}(u-1)^{-a}u^{-m-1}
\] for \(0<a<1\), and the point mass at 1 for \(a=1\). The substitution \(v=1/u\) gives the beta distribution with parameters \(m+a,1-a\) in the first case. Hence \[
 \begin{aligned}
 \int (u-1)\,d\nu_m&\le1/(m-1),\qquad
 \int (u-1)^2\,d\nu_m\le2/((m-1)(m-2)),\\
 \nu_m\{u>r\}&\le r^{-m}\quad(r>1),\qquad
 d\nu_{m+1}=\frac{m+1}{m+a}\,\frac{d\nu_m}{u}.                   \end{aligned}\tag{6}
\] The tail inequality uses the increasing density ratio of the beta law to \(\operatorname{Beta}(m,1)\).

Use the branches continued from zero with radial cuts from \(\zeta,\bar\zeta,-1/\lambda\). Put \[
 \begin{aligned}
 B(u)&=(1-u\zeta^2)^{-a}(1+\lambda u\zeta)^{-a}H(u\zeta)^{-a},\\
 M_m&=\int_{1\le u\le R} B(u)\,d\nu_m,\qquad
 N_m=\int_{1\le u\le\lambda R}
            [Q(-u/\lambda)H(-u/\lambda)]^{-a}\,d\nu_m.
 \end{aligned}
\] An integral over an empty interval is zero. Coefficient extraction gives \[
 \frac{[z^m]D(hz)^{-a}}{b_m}
  =2\Re(\zeta^{-m}M_m)+(-\lambda)^m N_m+E_m,\qquad
 |E_m|\le200m\,1.85^{-m}.                                        \tag{7}
\] Indeed on the two banks of a cut from a root \(z_0\), putting \(z=uz_0\) gives a jump of \(2i\sin(\pi a)(u-1)^{-a}\) in the singular factor with the coefficient-contour orientation. The small circles vanish for \(a<1\). At \(a=1\) ordinary residues give exactly the indicated point masses. For the outer arc, subtract 1 before integration. There \(0.85^2\cdot0.05\cdot0.15\le |D(hz)|\le(1+R)^3e^{hR}\) and the continued argument has magnitude at most \(3\pi+hR<12\). For modulus \(d\le1\) use \(d^{-a}-1\le a(d^{-1}-1)\), and for \(d\ge1\) use \(1-d^{-a}\le a\log d\). Adding the phase error \(12a\) gives \(|D(hz)^{-a}-1|\le200a\). Now use \(b_m\ge a/m\).

\subsection{Separated angles}

Let \(V\le4/5\). Two uniform estimates are \[
 \frac{N_m}{|B(1)|}\le e^{2V},\qquad
 \frac{|M_m-B(1)|}{|B(1)|}
 \le R^{-m}+\frac{1}{m-1}
 \begin{cases}
  3,&V\le1/4,\\
  6,&1/4<V\le4/5 .
 \end{cases}                                                     \tag{8}
\] For the first, \(Q(-u/\lambda)\ge3+V\), \(H(-u/\lambda)\ge e^{-hR/3}\), and \[
 2\sin\theta\,|1+\lambda\zeta|
 \le\sqrt{(3-2V-V^2)(3+V)}\le3+V,\quad
 |H(\zeta)|\le1+h/2 .
\] Use \(h(1/2+R/3)\le2V\) from (5). For the second, on \(1\le u\le R\) the two linear factor moduli in \(B(u)\) increase, and \(|H(u\zeta)|\ge0.86\,H(uc)\) by \(R h\sin\theta\le1.025\). Logarithmic differentiation yields \[
 \frac{|B'(u)|}{|B(1)|}
 \le\frac{1+h/2}{0.86}
       \left(\frac1{2\sin\theta}+\frac1{\sqrt3}+\frac{h}{0.86}\right).
\] Here \(\lambda/|1+\lambda\zeta|\le1/\sqrt3\). The last display is below 3 for \(V\le1/4\) by \(h\le5/12\), and below 6 for \(V\le4/5\) by \(h\le7/6,\ c\le9/10\). Integration using (6) proves (8).

At either \(m=n\) or \(n+1\), replacing the right side of (7) by \(2\Re(\zeta^{-m} B(1))\) costs at most \[
 |B(1)|\left(\lambda^m e^{2V}+
       \begin{cases}6/39,&V\le1/4,\\12/39,&1/4<V\le4/5\end{cases}
       +0.001\right).
\] The last term covers \(2R^{-m}\) and the outer arc since \(|B(1)|\ge1/7\). If \(V\le1/4\), then \(\lambda^m e^{2V}\le e^{-0.55nV}<0.65\) by (5) and \(nV>4/5\). If \(1/4<V\le4/5\), this term is at most \(\exp(-(2n/7-2)/4)<0.10\). In both cases the quantity in parentheses is below \(\sqrt{1-V}=2\sin(\theta/2)\). Of two cosines with arguments separated by \(\theta\in(0,\pi/3)\), at least one has absolute value at least \(\sin(\theta/2)\). Thus the two coefficients cannot vanish together.

\subsection{Small angles}

It remains to consider \(V>4/5\), so \(0<\theta<0.452\). Write \(B(u)=w(u)e^{i\phi(u)}\) with a continuous argument on \([1,R]\). We claim that \(w\) is decreasing, \(\phi\) has range of length at most \(\pi/2\), and \[
                        \phi'(u)\ge-3\sin\theta.                   \tag{9}
\] For \(H(u\zeta)\) apply (2) to the law (3) at \(r=hu\). Now \(y=hu\sin\theta\le1.025\). Since \(\mathbb E_x d^2=2\operatorname{Var}_x(t)\le1/2\), the argument derivative in \(u\) lies between zero and \[
       h\sin\theta\frac{1+hu/4}{1-y^2/4}<2.6\sin\theta .
\] The real part of the same logarithmic derivative is positive. In the analogue of (2) its numerator before the factor \(h\) is \(\mathbb E_x[(t+t')c\cos(yd)/2-d\sin\theta\sin(yd)/2]\), bounded below by \(\mathbb E_x[(t+t')/2]\cos(\theta+y)>0\). Thus \(w\) decreases. The argument derivative of \(1+\lambda u\zeta\) is between zero and \(\sin\theta/(2+2c)\). The argument of \((1-u\zeta^2)^{-a}\) increases, with total increase at most \(a(\pi/2-\theta)\) even up to infinity. The other two factors have decreasing arguments with total variation together at most \(3(R-1)\sin\theta<\pi/2\). These facts prove (9) and the range bound.

Set \(M=M_n,\ L=\int_{[1,R]}B(u)u^{-1}d\nu_n\), \(W=\int_{[1,R]}w(u)d\nu_n\). The sector bound gives \(|M|\ge W/\sqrt2\). Under the probability measure \(w\,d\nu_n/W\) restricted to \([1,R]\), the first two moments of \(u-1\) are bounded by (6), since the weight with its truncation is decreasing. Hence \[
 |L/M-1|\le\sqrt2/(n-1),\qquad
 \Im(L\bar M)\le \frac{6 W^2\sin\theta}{(n-1)(n-2)} .               \tag{10}
\] For the second bound let \(u,v\) be independent under this probability measure. The imaginary part divided by \(W^2\) is half the expectation of \((1/u-1/v)\sin(\phi(u)-\phi(v))\). Only a decrease of \(\phi\) between the smaller and larger argument can contribute positively, by the range bound. Its contribution is bounded using (9) by \(3\sin\theta\,(u-v)^2\) inside the expectation. Now use \(\mathbb E(u-v)^2\le2\mathbb E(u-1)^2\).

It follows that \(Z=\zeta^{-1}L/M\) satisfies \[
   \Im Z\le-\sin\theta\left(1-\frac{\sqrt2}{n-1}
                  -\frac{12}{(n-1)(n-2)}\right)
          <-0.95\sin\theta,\qquad |Z|<1.04 .
\] Here \(N_m\le1\) because \(Q(-u/\lambda)H(-u/\lambda)
\ge(3+V)e^{-hR/3}>1\). Put \(\eta=(27/35)^n+200n\,1.85^{-n}\), using \(\lambda\le27/35\) from (5). At a common zero, (6)--(7) applied to both rows imply for \(A=\zeta^{-n}M\) \[
             |\Re A|\le\eta/2,\qquad |\Re(ZA)|\le\eta/2 .
\] The second bound multiplies the later row by \((n+a)/(n+1)\). Solving these two real inequalities gives \(|M|\le1.2\eta/\sin\theta\). But \(n^2\eta<0.06\) at \(n=40\) and decreases thereafter, while \(\sin\theta>0.95/n^2\). This would imply \(|M|<0.08\). On \(1\le u\le1.1\) the three factor moduli \(|1-u\zeta^2|,\ |1+\lambda u\zeta|,\ |H(u\zeta)|\) are bounded by \(1,2,2\), respectively, using \(0.1+2\sin\theta<1\) and \(U_2(1.1h)\le(1-1.1h/3)^{-1}\). Thus \(W\ge(1-1.1^{-n})/4\) by (6), contradicting \(|M|\ge W/\sqrt2\). This finishes the proof on the independent rectangle for \(n\ge40\).

\subsection{The initial Gamma rows}

For \(3\le n<40,\ m=n+1\), the \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/partition-zeros/ordered/check_three.py}{integer checker} computes the resultant \(C(a)\) of \(P_n(a,a,x)\) and \(P_m(a,a,x)\) in \(x\). Its recurrence is the \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-nine/ordered/finite-width-recurrence.md}{width-three specialization} with \(\beta=1/a,\ t=6x/a^2\), multiplied by \(a^m\) in the step from row \(m\) to row \(m+1\). This polynomial identity extends to \(a=0\). Write \(d=\lfloor n/3\rfloor,\ e=\lfloor m/3\rfloor\). Then \[
       \deg C\le D=e(n-1)+d(m-1)-2de .
\] Indeed \(\deg_a [x^k]P_n(a,a,x)\le n-1-2k\) follows directly from the partition weights after scaling. Each nonzero Sylvester determinant term uses \(e\) coefficients of the first polynomial and \(d\) of the second, with total mark index \(de\) by the sum of column indices. As in the \hyperref[ch:two]{cutoff-two argument}, integer evaluation at \(0,\ldots,D\) and polynomial interpolation give a positive multiple of \(C\). The \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/partition-zeros/verification/three-window.log}{exact replay} verifies that the coefficients through degree \(D\) of the corresponding multiple of \((1+u)^D C(u/(1+u))\) have one strict sign for each pair. This excludes every common root on \(0<a\le1\), including \(a=1\) by the leading coefficient. The remaining pairs involve only constants and at most a linear row. The first-contact argument proves the stated all-order conclusion on the diagonal.

\clearpage
\chapterhead{three-window}{All three shifts}{All three shifts at threshold three}
\textbf{\color{sea}Theorem.} For \(0<a\le1,\ n\ge0,\ r\in\{1,2,3\}\), the rows \(R_{n,3}^{(a)}\) and \(R_{n+r,3}^{(a)}\) have simple negative roots and strictly interlace with the later rightmost root farther right. Constants use the empty-root convention. At \(n\ge40\) this holds throughout the independent rectangle \(0<a,s\le1\) for the polynomials \(P_n(a,s,x)\) defined in the \hyperref[ch:three]{consecutive proof}.

Keep the notation and equation numbers of that proof. We need to exclude common zeros for shifts \(r=2,3\). The circular rod rows have both strict shifts at the origin of the deformation. The arguments at a positive denominator zero, at \(nV\le4/5\), and at \(\theta\le n^{-2}\) each exclude a zero of the earlier row alone. We take \(n\ge40,\ nV>4/5,\ \theta>n^{-2}\) below.

\subsection{Small angles}

For \(V>4/5\), put \(M=M_n\) and \[
 L_r=\int_{[1,R]} B(u)u^{-r}\,d\nu_n,\qquad Z_r=\zeta^{-r}L_r/M .
\] Repeating (10) with the Lipschitz bound \(r\) for \(u^{-r}\) gives \[
 |L_r/M-1|\le\frac{r\sqrt2}{n-1},\qquad
 \Im(L_r\bar M)\le\frac{6r W^2\sin\theta}{(n-1)(n-2)}.
\] Here \(W=\int_{[1,R]} |B|\,d\nu_n\) and \(|M|\ge W/\sqrt2\). Since \(r\theta<3(0.452)<\pi/2\), it follows that \[
 |Z_r|<1.11,\quad
 \Im Z_r\le-\sin(r\theta)\left(1-\frac{r\sqrt2}{n-1}
                   -\frac{12r}{(n-1)(n-2)}\right)<-0.86\sin(r\theta).
\] At a common zero (7) gives \(|\Re A|,|\Re(Z_r A)|\le\eta/2\), where \(A=\zeta^{-n}M\) and \(\eta=(27/35)^n+200n\,1.85^{-n}\). Indeed the later equation is multiplied by \(\int u^{-r}\,d\nu_n=(n+a)_r/(n+1)_r\le1\). Solving the two inequalities gives \[
 |M|\le1.4\,\eta/\sin(r\theta)<0.09
\] by \(n^2\eta<0.06,\ \sin(r\theta)\ge\sin\theta>0.95/n^2\). This contradicts \(|M|\ge(1-1.1^{-n})/(4\sqrt2)\).

\subsection{Separated phases}

For \(V\le4/5\), (7)--(8) approximate each normalized coefficient at \(m=n,n+r\) by \(2\Re(\zeta^{-m}B(1))\), with absolute error less than \(0.81|B(1)|\) for \(V\le1/4\) and \(0.41|B(1)|\) otherwise. These estimates in the consecutive proof hold for every \(m\ge n\). The larger absolute model value divided by \(|B(1)|\) is at least \(2\min(\sin(r\theta/2),\cos(r\theta/2))\), by the sum of squares of the two cosines.

For \(r=2\), this lower bound is at least 1 when \(V\le1/4\) and at least \(2\sqrt{0.19}\) when \(1/4<V\le4/5\). For \(r=3,\ 1/4<V\le4/5\), use \[
  2\cos(3\theta/2)=V\sqrt{3+V},\qquad
  2\sin(3\theta/2)=\sqrt{4-V^2(3+V)} .
\] Both exceed \(0.41\). This leaves the case \(r=3,\ V\le1/4\), where the model phase difference approaches \(\pi\).

\subsection{Cancellation at the three-step shift}

Put \(B_0=|B(1)|,\ A=\zeta^{-n}M_n\). By (8), \[
 |A|>0.92 B_0,\qquad
 \lambda^n N_n/B_0\le\lambda^n e^{2V}<0.65 .
\] At a zero of the earlier row (7) gives \(|\Re A|<0.36|A|\) and hence \(|\Im A|>0.93|A|\). For \(\delta=\pi-3\theta\), the bounds (5) imply \[
 \sin\delta=(2+V)V\sin\theta\ge1.7V,\qquad
 0\le\cos\delta-\lambda^3\le3V .
\] Indeed \((2+V)^2(3-2V-V^2)=12+V(4-9V-6V^2-V^3)\ge12\) on this interval. Also \(\cos\delta=1-V^2(3+V)/2\) and \(1/(1+V)\le\lambda\le1-3V/5\). In particular \(\lambda^3\le1-3V/5\le\cos\delta\). Thus \[
 \left|2\Re\{(\zeta^{-3}+\lambda^3)A\}\right|
  > 2(0.92)\big(1.7(0.93)-3(0.36)\big)V B_0>0.92 V B_0.           \tag{11}
\]

Add \(\lambda^3\) times the normalized coefficient at \(n\) in (7) to the one at \(n+3\). The negative real singularity now contributes only \((-\lambda)^{n+3}(N_{n+3}-N_n)\). The difference of this sum from the real quantity inside the absolute value in (11) is bounded by \[
 2|M_{n+3}-M_n|+\lambda^{n+3}|N_{n+3}-N_n|+
                    |E_{n+3}|+\lambda^3|E_n|.                     \tag{12}
\]

For a bounded Lipschitz function \(f\) on \([1,\infty)\), \[
 \left|\int f\,d\nu_{n+3}-\int f\,d\nu_n\right|
 \le 3\,\mathrm{Lip}(f)\,\frac{n+3}{(n-1)^2(n-2)} .
\] In fact the difference is the covariance with \(u^{-3}\) divided by \(\int u^{-3}\,d\nu_n\ge n/(n+3)\). Use two independent copies and \(\operatorname{Var}_{\nu_n}(u)
 =n(1-a)/((n+a-1)^2(n+a-2))\). At \(a=1\) the variance is zero.

Extend each integrand in \(M_m,N_m\) constantly after its upper endpoint. For \(M_m\) the Lipschitz constant is at most \(3B_0\) by the derivative estimate in (8), and the extended modulus is at most \(5B_0\). For \(N_m\) the extended modulus is at most \(e^{2V}B_0\) and the absolute logarithmic derivative on the original interval is at most \(2/u+h/\lambda<3\), since \(Q(-u/\lambda)\) is a quadratic with positive coefficients and \(|H'(-u/\lambda)|\le hH(-u/\lambda)\). This interval is nonempty since \(\lambda R\ge(4/5)1.85=1.48\).

By the tail bound (6), (7), \(B_0\ge1/7\), and \(\lambda^n e^{2V}<0.65\), (12) divided by \(B_0\) is at most \[
 9(2+0.65)\frac{n+3}{(n-1)^2(n-2)}
 +(20+2800n)1.85^{-n}+4(1.48)^{-n}
 <0.91 V .
\] For the last inequality multiply the upper bound by \(5n/4\) and use \(nV>4/5\). Each resulting summand decreases for \(n\ge40\) and their sum at 40 is below \(0.91\). This contradicts (11) at a common zero and proves the remaining shift.

\subsection{Finite orders}

The \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/partition-zeros/ordered/check_three.py}{same resultant checker} tests \(m=n+r\), \(r=1,2,3\), for \(3\le n\le39\) on \(s=a\). The degree bound \(e(n-1)+d(m-1)-2de\), with \(d=\lfloor n/3\rfloor\) and \(e=\lfloor m/3\rfloor\), is independent of the shift argument. The \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/partition-zeros/verification/three-window.log}{full-window replay} records one strict sign for the transformed resultant coefficients of each pair. The cases \(n<3\) involve at most one linear row. The same first-contact argument now gives all three shifts in every Gamma row.

The \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/partition-zeros/ordered/check_three_bounds.py}{rational bounds checker} covers the numerical inequalities in the two analytic proofs.

\clearpage
\chapterhead{gamma-cones}{Backward histories at thresholds four through twelve}{Backward histories at thresholds four through twelve}
\textbf{\color{sea}Theorem.} For \(4\le j\le 12,\ 0<a\le1\), every Gamma row \(R_{n,j}^{(a)}(t)\), \(n\ge0\), has simple negative roots. For every \(1\le e\le j\), the later row \(R_{n+e,j}^{(a)}\) strictly interlaces the earlier one, with each existing rank farther right. We number roots from right to left and use the empty list for a constant.

The \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/partition-zeros/ordered/ordered-cones.md}{ordered-point argument} bounds histories that could lead to failure at a negative zero. Three modifications allow a continuum of exponents. We normalize by the coefficients for the singleton model. A difference of two delayed equations controls the earliest part of an arbitrarily long history. Finally we only test the adjacent comparison, by the \hyperref[ch:gamma-window]{window implication}.

\subsection{The row recurrence}

Write \(X=\sum_{h=1}^{j-1}a^{h-1}z^h/h!\), \(Q=\sum_{l\ge0}a^l j!z^l/(j+l)!\) and \(D=1-X+bz^jQ\). The change of variable is \(b=-ta^{j-1}/j!\). Thus \([z^n]D^{-a}=a^n R_{n,j}^{(a)}(t)/n!\). Put \(d_n=(a)_n/n!\), and write \(C_n=[z^n]D^{-a}/d_n\). For \(1\le h\le n\) set \[
 g_{n,h}=\frac{n-h+ah}{n}\frac{d_{n-h}}{d_n}.
\] Equating coefficients in \(D z(D^{-a})'+azD'D^{-a}=0\) gives \[
 C_n=\sum_{h=1}^{j-1}\frac{a^{h-1}}{h!}g_{n,h}C_{n-h}
     -b\sum_{l\ge0}\frac{a^lj!}{(j+l)!}g_{n,j+l}C_{n-j-l}.       \tag{1}
\] Terms with negative source index are omitted throughout. Crucially \(g_{n,1}=1\), and for \(1\le h<n\) \[
 \frac{g_{n,h+1}}{g_{n,h}}=
 1+\frac{a(1-a)h}{(n-h-1+a)(n-h+ah)}\in[1,1/a].                 \tag{2}
\] The upper bound follows by substituting \(n=h+1\) in this decreasing function of \(n\), giving \((h+1)/(1+ah)\).

\subsection{Starting the induction}

Use \(M=8j\). For the prefix check let \(y=-b\), \(W_n(y)=n![z^n]D^{-a}/a\) for \(n\ge1\). For each \(h<n\) the term in the recurrence for \(W_n\) is \[
 \left(\binom{n-1}h+a\binom{n-1}{h-1}\right)W_{n-h}
 \begin{cases}
  a^{h-1},&h<j,\\
  j!a^{h-j}y,&h\ge j.
 \end{cases}
\] The \(h=n\) term is the same case factor alone. In particular the coefficients are polynomials in \(a\) with integer coefficients. The coefficient of \(y^k\) has degree at most \(n-1-(j-1)k\). Degrees in \(y\) are always \(\lfloor n/j\rfloor\), with positive coefficients through the full degree, including at \(a=0\) by taking the last term with step 1 or \(j\), and building with these steps.

For \(j\le n<M\), put \(d=\lfloor n/j\rfloor,\ e=\lfloor(n+1)/j\rfloor\). The resultant in \(y\) of \(W_n,W_{n+1}\) has degree at most \[
 B=e(n-1)+dn-(j-1)de
\] in \(a\). Indeed the Sylvester determinant uses \(e,d\) coefficients respectively, with total \(y\)-index \(de\), by the scaling \(y\mapsto sy\). The \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/partition-zeros/ordered/gamma/prefix_gamma.py}{prefix checker} evaluates it at the integers \(0,\ldots,B\), interpolates after multiplication by \(B!\), and checks an additional point \(B+1\). For that interpolant \(f\), every coefficient of \((1+u)^B f(u/(1+u))\) has one strict sign. The convolution in the script multiplies coefficient \(k\) by \(B!(B-k)!\). Hence no adjacent pair has a common zero on the unit interval.

At \(a=0\) the rows of positive index are the \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-nine/ordered/strong-mixing.md\#the-circle-limit}{circular tiling polynomials} times \((n-1)!\), because \(W_n=n! [z^n](-\log(1-z-yz^j))\) at that endpoint. Their strict window is proved in the cited argument. Moving up to any \(0<a\le1\), neither degree nor constant term can be lost. At a first failure of strict interlacing, a multiple zero would trap a zero of the other row, giving a common zero as well. The pairs with a constant row are automatic. This proves adjacency through \(M\) and hence the full prefix by the window implication.

\subsection{Histories at a zero}

Induct on the old index \(m\ge M\). At a zero of row \(m\) orient all \(C_n\) by a common sign so \(C_{m-1}>0\). Then \(C_{m-1},\ldots,C_{m-j}>0\), and \(C_m=0\). It suffices to show \(C_{m+1}<0\) at every such zero by the directed root count in \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/partition-zeros/ordered/all-orders.md}{the ordered proof}, followed by the window implication. As in the \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/partition-zeros/ordered/ordered-cones.md}{sign history argument}, counting the roots strictly to the right assigns weak signs to the remaining entries such that two sign changes are at least \(j\) steps apart. The initial \(j\) signs are strict because the comparisons through \(m\) are strict.

Use a closed shape segment \([u,v]\subset[0,1]\), retaining \(a>0\). The \hyperref[ch:gamma-fold]{common positivity theorem} gives an upper bound on \(w=1/b\) at such a root. For any rational \(x>0\) with \(X_u(x)>1,\ vx<j+1\), where \(X_u\) uses \(u\) in place of \(a\), one may take \[
 0<w<\frac{x^j}{X_u(x)-1}
       \left(1+\frac{vx}{j+1}\frac1{1-vx/(j+2)}\right).
\] The script chooses \(x\) by bisection, checks these two hypotheses and rounds the bound up. A rational scale \(0<R<j+1\) is used on a subinterval \(L\le w/R^j\le H\) with \(H>0\).

Normalize \(Y_i=R^{-i}C_{m-i}/N\) for \(0\le i\le m\), where \(N=\sum_{i=1}^{j-1}R^{-i}C_{m-i}>0\). Extend by zeros past \(m\). Let \(Z_i=bR^jY_i,\ T_i=bR^j Z_i\). Put \(P_h=R^h/h!,\ Q_l=R^l j!/(j+l)!\). With \(n=m-i\), each of \((U,V)=(Y,Z),(Z,T)\) satisfies \[
 \sum_{h=1}^{j-1}P_h a^{h-1}g_{n,h}U_{i+h}-U_i
   =\sum_{l\ge0}Q_l a^lg_{n,j+l}V_{i+j+l},\qquad i<m.             \tag{3}
\]

\subsection{Uniform bounds into the unobserved past}

Here \(i+j\le m\). Divide (3) by \(g_{n,j}\) and call the new left side \(S_i\). Its absolute coefficient sum is at most \[
 A_0=1+\sum_{h=1}^{j-1}P_h v^{h-1}
\] by (2). On the right the first coefficient is 1 and the rest are \(t_{i,l}=Q_la^lg_{n,j+l}/g_{n,j}\le Q_l\). If \(\sum_{l\ge1}Q_l<1\), the first admissible bound is \(A_0/(1-\sum_{l\ge1}Q_l)\).

We give a second bound that also works at larger \(R\). If \(n\ge j+1\), subtract \(t_{i,1}\) times the next divided equation. The coefficient at \(V_{i+j+1}\) cancels. Write \(c=1-a\) and \(B=n-c(j+1)\). For \(2\le l\le n-j\), \[
 \frac{t_{i,l}}{t_{i,1}t_{i+1,l-1}}=
 \frac{j+1}{j+l}\left(1+
   \frac{ac(l-1)}{B(B-a-c(l-1))}\right)
 \ \in\ \left[\frac{j+1}{j+l},1\right].
\] Indeed \(B\ge l-1+a(j+1)\) and \(B-a-c(l-1)\ge a(j+l-1)\). The parenthesis is at most \(1+1/(j+l-1)\). Thus the new absolute coefficient is at most \(Q_l(l-1)/(j+1)\), since \(t_{i,1}t_{i+1,l-1}\le Q_1Q_{l-1}\).

On the left the coefficient of \(U_{i+1}\) increases by at most \(R/(j+1)\). For \(2\le h<j\) the portion subtracted from the original positive coefficient, as a fraction of that coefficient, is \[
 \frac{h}{j+1}\frac{g_{n,j+1}g_{n-1,h-1}}{g_{n-1,j}g_{n,h}}
 =\frac{h}{j+1}\left(1+\frac a{n-1-cj}\right)
                  \left(1-\frac a{n-ch}\right)
 \le\frac hj<1.
\] At \(h=j\) a new coefficient of magnitude at most \(R P_{j-1}v^{j-2}/(j+1)\) appears. Hence put \[
 A_1=A_0+\frac R{j+1}(1+P_{j-1}v^{j-2}),\qquad
 E=\sum_{l\ge2}Q_l\frac{l-1}{j+1}.
\] If \(n=j\), use the undifferenced equation alone, with no tail. This proves the second admissible bound \(A_1/(1-E)\) when \(E<1\).

More precisely use the smaller available bound, rounded upwards to \(A\). The verifier bounds \(Q\)-tails by summing finitely and then using a geometric majorant starting at \(K+2\), with ratio \(R/(j+K+3)\). The sum defining \(E\) uses the same majorant and its iterated tails. It requires \(HA<1\). Taking maxima at \(i+j\ge s+j\) in the selected divided equation gives \[
 \max_{k\ge s+j}|V_k|\le A\max_{k\ge s}|U_k|
\] for \(s=0,j\) respectively. The new short coefficient at \(h=j\) is on the \(U\) side. Since \(|Y_i|\le1\) for \(i<j\) and \(Y_i=(w/R^j)Z_i\), a larger maximum would contradict \(HA<1\). We have proved \[
 |Y_i|\le1,\qquad |Z_i|\le A\ (i\ge j),\qquad
 |T_i|\le A^2\ (i\ge2j).                                          \tag{4}
\]

\subsection{Intervals at the retained indices}

For \(2j\le K<M\) retain the entries in (4) through \(K\). Use \(Y_0=0,\ \sum_{i=1}^{j-1}Y_i=1\). Define \[
 D_0=M-K,\quad r=\max_{u\le t\le v}t(1-t),\quad
 G_1=1,\qquad G_{h+1}=G_h
 \left(1+\frac{rh}{(D_0+u)(D_0+1+uh)}\right).
\] When \(n-h\ge D_0\), (2) gives \(1\le g_{n,h}\le G_h\). Thus the following intervals apply to retained entries: \[
 \begin{aligned}
 P_h a^{h-1}g_{n,h}&\in
   P_h[u^{h-1},\min(1,v^{h-1}G_h)],\\
 Q_l a^lg_{n,j+l}&\in Q_l[u^l,\min(G_j,v^lG_{j+l})].
 \end{aligned}                                                        \tag{5}
\] For omitted entries it still suffices to use \(Q_lG_j\) on the right, by (2) at \(n-j\ge D_0\). Impose (3) at \(0\le i\le K-j\) and, when the second level is used, \(j\le i\le K-j\), respectively. The allowable absolute errors are \(G_j A^d\sum_{l>K-i-j}Q_l\) at levels \(d=1,2\). For \(U=(w/R^j)V\) at retained indices impose the two inequalities \(LV\le U\le HV\) at a positive sign and their reversals at a negative sign. At an unassigned sign use \(|U-(L+H)V/2|\le(H-L)A^d/2\).

\subsection{The failure inequality}

At \(n=m+1\), multiply (1) by \(-R/N\). If \(C_{m+1}\ge0\), then necessarily \[
 Z_{j-1}+\sum_{i=j}^K Q_{i-j+1} a^{i-j+1} g_{m+1,i+1}Z_i
 -\sum_{h=1}^{j-2} P_{h+1}a^h g_{m+1,h+1}Y_h
 \le 2AG_j\sum_{l\ge K-j+2} Q_l.                                   \tag{6}
\] Here we used \(g_{m+1,j}\ge1,\ Z_{j-1}\ge0\), and even one copy of the displayed tail suffices. In (5) for the long terms we may further increase the upper endpoint by a factor \(1+1/(i+1)\), keeping the same relaxation as for the ordered point. For \(Z_{j-1}\) substitute the lower bound \(Y_{j-1}/H\).

When the sign at \(2j-1\) is assigned negative, use the second level and additionally impose (6) with a different lower bound for \(Z_{j-1}\). Namely (3) with \(i=j-1,\ n=m-i\) gives \[
 Z_{j-1}\ge
 \sum_{h=1}^{j-1}P_h a^{h-1}g_{n,h}Z_{j-1+h}
 -\sum_{l=1}^{K-2j+1}Q_l a^l g_{n,j+l} T_{2j-1+l}
 -G_j A^2\sum_{l\ge K-2j+2}Q_l .
\] This discards \(-g_{n,j}T_{2j-1}\ge0\). All coefficients satisfy (5), since every retained source index in the original time direction is at least \(m-K\ge D_0\).

\subsection{Proof objects}

Each shape segment has its own tree of subdivisions of the mark interval and of the weak signs. The first \(j\) signs are positive. After a final run of length \(s\), all permitted continuations of length \(j\) consist of \(k\) copies of its sign followed by \(j-k\) copies of the opposite sign, with \(\max(0,j-s)\le k\le j\). The tree checks every such child when it splits signs. The scale may be chosen separately on each piece. At a leaf write each necessary linear inequality with interval coefficients in the form \(\sum c_i x_i\ge d\). For \(c_i\in[p,q]\) and \(x_i\ge0\) use \(q x_i\), for \(x_i\le0\) use \(p x_i\), and otherwise use \((p+q)x_i/2+(q-p)A^k/2\) at level \(k\). These are upper bounds, so the resulting inequalities remain necessary.

With the resulting rational system \(Lx\ge f,\ u'\le x\le v'\), each leaf supplies nonnegative integer multipliers \(z\) satisfying \[
 z^\top f>\sum_i\max(u'_i(z^\top L)_i,v'_i(z^\top L)_i).
\] The \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/partition-zeros/ordered/gamma/verify_gamma.py}{independent verifier} reconstructs all rows and boxes from the data and checks every strict inequality. Consequently every leaf excludes failure. Together with the prefix, this proves the theorem with no upper bound on \(n\).

\subsubsection{Reproduction}

From \href{https://github.com/F1Justin/MathLab/tree/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/partition-zeros/ordered/gamma}{the certificate directory}, run

\texttt{python3\ -B\ prefix\_gamma.py\ 4,8\ 5,8\ 6,8\ 7,8\ 8,8\ 9,8\ 10,8\ 11,8\ 12,8}

\texttt{python3\ -B\ verify\_gamma.py\ 4\ 5\ 6\ 7\ 8\ 9\ 10\ 11\ 12}

The \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/partition-zeros/verification/gamma-start.log}{prefix receipt} uses python-flint 0.9.0. The \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/partition-zeros/verification/gamma-cones.log}{induction receipt} uses only the Python standard library. The verifier clears exact denominators once per branch type after mapping each interval box to unit size. For a column with sign yet unknown and scaled coefficient interval \([p,q]\), doubling the row gives coefficient \(p+q\) and subtracts \(q-p\) from the required right side. At a fixed sign one uses twice the corresponding endpoint. The two inequalities for a shared mark are ordered according to the weak sign of the column. The optional flag \texttt{--direct} constructs the unscaled rational system at each leaf instead.

\href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/partition-zeros/ordered/gamma/find_gamma.py}{find\_gamma.py} is optional. It can propose new trees with HiGHS (highspy 1.16.1 and NumPy 2.2.4) if given the cutoffs as arguments. Use an empty directory containing copies of both the search and verification scripts and verify the resulting files exactly. Search attempts on coarser intervals can fail before subdivision. The proof uses only the trees that pass the independent verifier. File digests are in the induction receipt.

\href{https://hexagonmath.org/pdf/2612.00306v1\#page=2}{Earlier work} established a small-shape interval for each fixed cutoff. The \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/partition-zeros/ordered/all-orders.md\#scope-and-reproducibility}{ordered-point precedents} concern exponent and scale equal to one. Here every positive shape up to one is covered for the displayed cutoffs.

\clearpage
\chapterhead{gamma-medium}{Uniform multipliers from threshold 200}{Uniform multipliers from threshold 200}
\textbf{\color{sea}Theorem.} Let \(j\ge200,\ n\ge0\) be integers, \(0<a\le1\) and \(0\le\lambda\le a\). Choose the unique positive \(\rho\) for which \(X(1)=1\), where \[
 x=\lambda\rho,\quad X(z)=\sum_{h=1}^{j-1}p_hz^h,\quad
 p_h=\rho x^{h-1}/h!,\qquad
 Q(z)=\sum_{l\ge0} q_l z^l,\quad q_l=j!x^l/(j+l)! .
\] At \(\lambda=0\) this gives \(\rho=1\). The rows \[
                   [z^n](1-X(z)-y z^j Q(z))^{-a}
\] have simple negative roots and strictly interlace at all distances \(1,\ldots,j\), with the later rightmost root farther right. Constants have the empty root list. At \(\lambda=a\) the original Gamma mark \(t\) corresponds to \(y=t a^{j-1}\rho^j/j!\).

This extends the \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/partition-zeros/ordered/ordered-medium.md}{ordered multiplier} to variable recurrence coefficients. We use different partial sums of the same multiplier for the short and the delayed terms. The coefficients that change with the row number are monotone on the short side. For the delay we keep a separate lower bound on growth, including the exceptional position at the start of the entire sequence. \href{https://github.com/F1Justin/MathLab/blob/458a1d7b592f87041e135d529ff733e067d9965a/research/phase-eleven/partition-zeros/ordered/check_gamma_medium.py}{The rational verifier} checks the numerical inequalities.

\subsection{Weights and bounds}

Fix \(y=-b<0\). Put \(d_n=(a)_n/n!\), and let \(C_n\) denote the row value divided by \(d_n\), with \(C_0=1\) and zero extension to negative indices. Use \[
 \begin{gathered}
 g_{n,h}=\frac{n-h+ah}{n}\frac{d_{n-h}}{d_n}\quad(1\le h\le n),
 \quad B_v=g_{v+j,j},\qquad
 L_v=\sum_{l=0}^v q_l g_{v+j,j+l} C_{v-l},\\
 P(z)=\frac{1-X(z)}{1-z}=\sum_{i=0}^{j-2}P_i z^i,\quad
 W=PC,\qquad \mu=P(1).
 \end{gathered}
\] Omit terms with negative indices. Logarithmic differentiation gives for \(n\ge1\) \[
 \begin{aligned}
 C_n&=\sum_{h=1}^{j-1}p_hg_{n,h} C_{n-h}-bL_{n-j},\\
 W_n-W_{n-1}&=e_n-bL_{n-j},\qquad
 e_n=\sum_{h=1}^{j-1}p_h(g_{n,h}-1) C_{n-h}.                         \end{aligned}\tag{1}
\] For the short weights we have \[
 \begin{gathered}
 .693\le\rho\le1,\quad x\le\min(a,.694),\quad \rho\ge1-x/2,\qquad
 1\le\mu\le1.39,\quad \rho\mu\le1,\quad P'(1)<.49,\\
 P_i=\sum_{h>i}p_h\le p_{i+1}/\rho,\qquad
          \mu\ge1.382-2(\rho-.693).                                \end{gathered}\tag{2}
\] Indeed \(\sum_{h=1}^{j-1}x^h/h!=\lambda\) and \(\rho=1/\sum_{h=1}^{j-1}x^{h-1}/h!\), so the smallest \(\rho\) and largest \(x\) occur at \(\lambda=1\). The mean \(\mu=\sum h p_h\) is at most \(x/(1-e^{-x})\) by extending the distribution to the full factorial series. This upper bound increases in \(x\) and at \(.694\) is less than \(2\cdot .694\) since \(e^{.694}>2\). The inequality \(\rho\mu\le1\) follows by comparing coefficients through degree \(j-2\) in \[
            \sum_{h=0}^{j-2}x^h/h!\ \le\
                  \left(\sum_{h=1}^{j-1}x^{h-1}/h!\right)^2.
\] Also \(2P'(1)=X''(1)\le x\mu\), and the factorial ratios give the bound for \(P_i\). For the last inequality in (2) use \[
 \rho\ge\frac{x}{e^x-1}\ge1-\frac x2+\frac{x^2}{12}-\frac{x^4}{720}
      \ge .923-x/3,\qquad
 \mu=\rho+x-xp_{j-1}.
\] For the polynomial lower bound multiply by \(e^x-1\). After subtracting \(x\), the coefficients through degree four vanish and the coefficient at \(n\ge5\) is \(-(n-3)(n-5)(n-6)(n+8)/(720n!)\). Use the limiting expressions at zero.

We recall the following weight facts from \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/partition-zeros/ordered/gamma-large.md}{the Gamma recurrence} and the \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/partition-zeros/ordered/gamma-direct.md}{initial weight estimate}. We use only their algebraic estimates below. \[
 \begin{gathered}
 g_{n,1}=1,\quad 1\le g_{n,h}\le h,\quad
          g_{n+1,h}\le g_{n,h},\\
 B_v\ge1,\quad B_v\le1+j/v\ (v>0),\qquad
      1\ge B_{v+1}/B_v\ge(v+a)/(v+1),\\
 B_0\le j,\quad B_0/j\le e^{a^2} j^{-a},\qquad
 B_1/B_0=(1+aj)/(j+a),\qquad
                  \sum_{v=0}^{m-1}B_v\le m+j\quad(1\le m\le j).
                                                                    \end{gathered}\tag{3}
\] For the last bound, \(B_v\le1+a d_v/d_j\) and \(a\sum_{v=0}^{j-1}d_v=j d_j\). Consecutive coefficients in \(L_v\), in increasing \(l\), have ratio at most \(1/j\): the factor \(q_{l+1}/q_l\le a/j\) offsets the possible factor \(1/a\) in \(d_{v-l-1}/d_{v-l}\), while the linear numerator decreases. At \(x=0\) every coefficient after the first is zero.

Write \(\eta=.4\), \(p_h^*=p_hg_{j,h}\), and set \(p_h=0\) outside \(1\le h<j\). We use \[
 \sum_h(p_h^*-p_h)\le j^{-2}\min(.25,.34x),\qquad
          \sum_h h\eta^{-h}(p_h^*-p_h)\le24/j^2.                     \tag{4}
\] In fact \[
 \frac{g_{n,l+1}}{g_{n,l}}=
 1+\frac{a(1-a)l}{(n-l-1+a)(n-l+al)}.
\] For \(h\le j/4\) this gives \(g_{j,h}\le\exp(2h(h-1)/(9j^2))\le1+.23h(h-1)/j^2\). Use \(\sum h(h-1)p_h\le x\mu\) and, with \(z=x/\eta\), \(\sum h^2(h-1)\eta^{-h}p_h\le\eta^{-1}z(z+2)e^z\). For \(h>j/4\) the larger remainder, multiplied by \(j^2\), is at most \(16x\sum_{h\ge51}h^4(2.5)^h/h!<.001x\).

By \hyperref[ch:gamma-fold]{the exact positive interval}, all coefficients are positive when \(0<b\le\beta\mu/j\), where \(\beta=.365\). Indeed evaluate the fold ratio in these scaled coordinates at \(z=j/(j-1)\). Convexity gives \(X(z)-1\ge\mu/(j-1)\), while \(Q(z)\le(1-.694 z/(j+1))^{-1}\) and \(z^{j-1}<e\). Henceforth assume \(bj>\beta\mu\).

\subsection{Signs and a run}

Start the first run at zero. At the first later opposite entry or zero, start a new run and reverse the sign. For a run starting at \(s\), orient the entire sequence so the run is nonnegative. If \(s>0\), assume the previous run had at least \(j\) positions and ended strictly. Let \(C^+\) agree with this oriented sequence from \(s\) onward and vanish earlier. Denote by \(L^+\) the delay applied to \(C^+\). With \(\tau=.005\), \[
        A_v=L^+_{s+v}-L_{s+v}\ge0,\qquad
                      A_{v+1}\le\tau A_v\quad(v\ge0).                \tag{5}
\] This is immediate for \(s=0\). Otherwise the maximum of \(2^n|C_n|\) through \(s-1\) occurs among the last \(j\) entries. At any earlier maximizer, solve (1) at \(n+j\) for \(bB_n C_n\). The ratio bounding the result is at most \[
                  \frac{j(1+2e^{2x})}{\beta 2^j}+\frac{2}{j-2}<1
\] by \(g_{n+j,h}\le h\) and the coefficient bound for \(L_n\). In \(A_v\), the contributions of \(C_{s-h}\) for \(1\le h\le j\) have nonnegative sign. The larger lags have total absolute magnitude at most \((2/j)/(1-2/j)\) times their sum: compare the largest \(2^{-h}|C_{s-h}|\) on the first \(j\) indices with the remaining terms using the ratio \(1/j\) of successive weights. For a fixed older index, the coefficient as \(v\) increases by one has ratio at most \(x/j\). Indeed \(g_{n+1,h+1}/g_{n,h}\le1+1/h\), which multiplies \(x/(h+1)\) for \(h\ge j\). Thus the ratio in (5) is at most \(x/(j-4)\).

Put \(g=s+j-1,\ H=PC^+\). Define the forcing \[
     f_n=C_n^+-\sum_{h=1}^{j-1}p_h g_{n,h} C^+_{n-h}+b L^+_{n-j}
\] with the same omission of negative indices. For \(n\ge s+j\) the short terms all come from indices at or after \(s\), so \[
                           f_n=b A_{n-s-j}.                         \tag{6}
\] For \(s>0\) write \(G_l=\sum_{v=s}^l f_v^+\) on \(s\le l\le g\), where \(u^\pm=\max(\pm u,0)\). Our induction at the beginning of the run requires \[
 \begin{aligned}
 & C_s\ge0,\quad C_{l+1}>0,\quad C_{l+1}\ge\eta C_l
                                            &&(s\le l<g),\\
 & \sum_{v=s}^l f_v^-\le.156G_l
                                            &&(s>0,\ s\le l\le g).
 \end{aligned}                                                       \tag{7}
\] If \(C_s=0\) we also require \(C_{s+j}>0\). For \(s=0\), use the unforced short recurrence through \(g\). In that range \(\rho\le C_l\le\mu\), since comparison with \(D=(1-X)^{-1}\) gives the lower bound and the expansion in powers of \(X\), with \(d_k/d_l\le l/k\), gives \(C_l\le[z^{l-1}]X' D\le\mu\) for \(l\ge1\). Here \(\rho\le D_l\le1\) follows by the usual renewal induction using \(p_h\ge \rho P_{h-1}\). Thus (7) holds on the first run.

For \(s>0\) we necessarily have \(s\ge j\). The short propagation from a unit entry at any position from \(s\) onward has its first \(j\) values between \(\rho\) and \(1.002\), by comparison with \(D\) and the row sum bound \((1+.25/j^2)^j<1.002\) from (4). Consequently (7) implies for \(s>0\) \[
             .53G_l\le C_l\le1.002G_l,\qquad H_l\ge.84 G_l
                                        \quad(s\le l\le g).         \tag{8}
\] For the last inequality sum the recurrence for \(H\), whose short errors on the retained entries are nonnegative. On the initial run \(H_l=W_l\ge1\) through \(g\).

Suppose the run ends at \(t\ge g\). Our aim is \[
                    C_{i+1}\ge\eta C_i\quad(s\le i\le t-j+2).       \tag{9}
\] Assume a first failure at \(i\ge g\) and put \[
                  p=i+1-j,\qquad M=i+j-2=p+2j-3\le t.
\]

\subsection{The first two blocks}

For any \(g\le v\le i\), \(v<w\le\min(v+j,t)\), put \(E=\sum_{l=v+1}^w e_l,\ T=\max_{v\le l\le w}W_l\), and \(d=v-g\). All these short errors are nonnegative. For entries at or after \(v\) use \(C_l\le W_l\) and the first bound in (4). For entries before \(v\) use \(C_{v-k}\le\eta^{-k}W_v\) on this run by minimality of \(i\). At each lag \(h\) at most \(h\) steps involve such earlier entries. Hence \[
 E\le(.25/j)T+(24/j^2)W_v,\qquad
 T\le W_v+E+b A_d/(1-\tau).
\] This yields \(E\le.003(W_v+bA_d)\). From (1) and \(W_w>0\) we obtain \[
                 b\sum_{k=v+1-j}^{w-j} L_k^+
                              \le1.01(W_v+b A_d).                  \tag{10}
\] At the failure, \(b L_p>(\rho-\eta)W_i\) by \(p_hg_{i+1,h}\ge\rho P_{h-1}\) and \(C_i\le W_i\). Taking \(v=i,w=M\) in (10) therefore gives \[
        \sum_{k=p+1}^{p+j-3} L_k^+<K(\rho)L_p^+,\qquad
        K(\rho)=\frac{1.01}{\rho-\eta}-.99<2.46 .                   \tag{11}
\] Indeed \(L_p=L_p^+-A_{p-s}\) and \(0\le A_{p-s}<L_p^+\).

We exclude (11) for \(s\le p\le s+j+2\). First assume \(p\le g-20\). If \(s>0\), (3) and (8) give \(L_p^+\le2.02G_p\), while each of the next 20 terms is at least \(.53G_p\). For \(s=0\) use \(L_p^+\le1.4B_p\) and \(L_k^+\ge\rho\) through \(g\). When \(p>j/2\), \(B_p\le3\) and the next 20 terms suffice. For \(1\le p\le j/2\) use \[
 B_p/j\le B_1/j\le(a+1/j)e^{a^2}j^{-a}
                 \le1/j+1/(4.29e)<.092 .
\] Indeed \(\log j>5.29\) and \(a^2\le a\). At least \(j/2-1\) of the following entries are in the initial block. At \(p=0\), \(L_0^+=B_0\) and the next \(j-3\) terms suffice by (2), (3) and the following bounds:

{ 
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2500}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Range
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(\rho\) lower bound
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(K(\rho)\) upper bound
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(B_0/j\) upper bound
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(a\le.1\) & .95 & .86 & 1 \\
\(.1<a\le.3\) & .85 & 1.26 & .60 \\
\(.3<a\le1\) & .693 & 2.46 & .23 \\
\end{longtable}
}

Here \(e^{a^2}j^{-a}\) decreases in \(a\).

It remains to consider \(g-20<p\le g+3\) in this part of the proof. Now \(M\ge g+j\). We claim \[
       W_{v+h}\ge .2 W_v\qquad
          (g\le v\le g+3,\ 1\le h\le56).                            \tag{12}
\] Split the sum on the left in (10) for \(w=g+j\) into its first \(h\) terms and the rest, denoted by \(S_1,S_2\) before multiplication by \(b\). For \(s>0\), use (8) on these indices in the initial block of the run. Each of the first terms is at most \(2.02G_{v+h-j}\), and each later one at least \(.53G_{v+h-j}\). For \(s=0\) use \(S_1\le1.4(j+59)\) by (3) and \(S_2\ge\rho(j-59)\). Hence \[
 S_2\ge k S_1,\qquad
 k=\min\left(\frac{.53(j-59)}{2.02\cdot56},
                \frac{.693(j-59)}{1.4(j+59)}\right).
\] Use \(W_{v+h}\ge W_v-bS_1+bA_{v-g}\) and (10) to obtain (12) since \(1-1.01/(1+k)>.2\).

On \(I=[p+1,p+56]\) we have \[
 \mu\sum_{l\in I} L_l^+\ge\mu\sum_{l\in I} C_l
          \ge \sum_{l\in I}H_l-.49\max_{s\le l\le p}C_l             \tag{13}
\] by \(P'(1)<.49\), counting contributions entering from the left. In the table below, the third column bounds each \(H_l\) on \(I\) from below. The last two columns bound the maximum and \(L_p^+\) from above. All three are in units of the quantity in the first column after the case description.

{ 
\begin{longtable}[]{@{}lllll@{}}
\toprule\noalign{}
Case & Unit & \(H_l\) & Maximum & \(L_p^+\) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(p\le g,\ s=0\) & \(1\) & .2 & 1.39 & 2.97 \\
\(p\le g,\ s>0\) & \(G_p\) & \(.2\cdot.84\) & 1.002 & 2.02 \\
\(p>g\) & \(W_p\) & .2 & 7 & 2.08 \\
\end{longtable}
}

The first two lines follow from (8), (12) and the initial bounds, using \(B_p\le1+j/(j-21)\) for the first. For the last line (12) gives \(W_v\le5W_p\) for \(g\le v\le p\). The earlier entries are at most \(1.39 W_g\) by (8) or the initial bounds. Thus \(L_p^+\le2(1+7/(j-1))W_p\). Every line in (13) contradicts (11).

\subsection{A variable-coefficient multiplier}

We now have \(p\ge s+j+3\). Set \[
            r=j-3,\qquad N=2j-2,\qquad V_l=C_l^+-\eta C_{l-1}^+ .
\] Thus \(V_l\ge0\) for \(l\le i\), whereas \(V_{i+1}<0\). Consider \(\sum_{n=0}^N c_n f_{M-n}\) with the following coefficients. First set \[
 c_0=1,\qquad
 c_n=\sum_{h=1}^n c_{n-h}p_hg_{M-n+h,h}\quad(1\le n<r).
                                                                    \tag{14}
\] Use \(Z_n=c_n+\eta Z_{n-1}\) with \(Z_{-1}=0\). For \(r\le n\le N\) specify \(Z_n\) instead, and recover \(c_n\) by the same equation. Write \(a_0=.395,\ \sigma=.409\) and \[
 \ell_n=\begin{cases}
 0 & n<j,\\
 .34+.4\min(n-j,2)+\sigma(n-j-2)_+ & n\ge j .
 \end{cases}
\] First form the tentative coefficients \(\widehat Z_n\), keeping \(\widehat Z_n=Z_n\) for \(n<r\). Take \[
 \begin{aligned}
 \widehat Z_r&=.025,\\
 \widehat Z_n&=\max\{a_0-\ell_n/j,\ .11/j,\ \eta\widehat Z_{n-1}\}
                                  &&(r<n<N),\\
 \widehat Z_N&=.3\widehat Z_{N-1}.
 \end{aligned}                                                       \tag{15}
\] Use \(Z_n=\widehat Z_n+\eta^{r+2}\mathbf1_{n=r+2}\) through \(N\). The extra term covers the geometric coefficient when \(p_2=0\). Put \(c_n=0\) for \(n>N\), so \(Z_n=\eta^{n-N}Z_N\) there. For the delayed terms put \(J_0=1\) and define \[
 J_n=c_n+\theta_n J_{n-1}\quad(1\le n\le N),\qquad
 \theta_n=\begin{cases}.393& n\le r,\\ .26& n>r.\end{cases}
 \qquad J_n=\eta^{n-N}J_N\quad(n>N).
\] Use zero extension for both sequences. We prove below \[
 \begin{gathered}
       c_r<0,\qquad J_n\ge0,\qquad
       \eta^n+\sum_{h=1}^{j-1}p_h^* Z_{n-h}\le
                     Z_n+\frac{\beta\mu}{j}J_{n-j}\quad(n>r),\\
       c_N+\sum_{h=1}^N \tau^h c_{N-h}^+\le0.                      \end{gathered}\tag{16}
\]

\subsubsection{Application of the multiplier}

Since \(M-N=p-1\ge s+j+2\), (5) and (6) imply \(\sum_{n=0}^N c_n f_{M-n}\le0\) by the last bound in (16). We show that the same sum is strictly positive.

First consider just the short part of \(f\), including \(C^+\). Its coefficient at \(C_M^+\) is one. Its coefficients at \(C_{M-n}^+\), \(1\le n<r\), vanish by (14). At \(n=r\) the coefficient is \(-T<0\) by \(c_r<0\). Expand each \(C_l^+\) as \(\sum_{k\ge0}\eta^k V_{l-k}\). After subtracting \(C_M^+\), the contribution at \(V_{M-r}\) is still \(-T\). At \(V_{M-n}\) for \(n>r\) it is at least \[
                    Z_n-\eta^n-\sum_h p_h^* Z_{n-h}.               \tag{17}
\] Indeed, for a fixed \(h\le n\), write \(k=n-h\). The lag-\(h\) part before multiplication by \(-p_h\) is \[
       \sum_{l=0}^{\min(k,N)} c_l\eta^{k-l}g_{M-l,h}
                   \le g_{j,h} Z_k .
\] The successive partial sums of \(c_l\eta^{k-l}\) are \(\eta^{k-l}Z_l\ge0\), and \(g_{M-l,h}\) increases with \(l\) and is at most \(g_{j,h}\), proving this inequality by subtraction of successive partial sums.

For the delay put \(t_k=M-j-k\), so \(t_N\ge s+2\), \(t_0=i-2\), and \(t_{r-1}=p+1\ge j\). For \(k<N\), \(v=t_k\), the earlier growth comparisons give \[
 L_v^+-\theta_{k+1}L_{v-1}^+\ge V_v .
\] Indeed \(L_v^+\ge B_v C_v\), \(L_{v-1}^+\le B_{v-1} C_{v-1}/(1-1/(j\eta))\). The choice of \(\theta_{k+1}\) is at most \(\eta(1-1/(j\eta))(v-1)/v\) by \(v\ge j\) for \(k<r\) and \(v\ge3\) otherwise. Apply (3). Thus \[
 \begin{aligned}
 \sum_{k=0}^N c_k L_{t_k}^+
   &= \sum_{k=0}^{N-1} J_k(L_{t_k}^+-\theta_{k+1}L_{t_k-1}^+)
                    +J_N L_{t_N}^+\\
   &\ge \sum_{k=0}^{N-1}J_k V_{t_k}+J_N C_{t_N}
    =\sum_{k\ge0}J_k V_{t_k}.                                      \end{aligned}\tag{18}
\] Combining (16)--(18) with \(bj>\beta\mu\) gives the lower bound \(C_M-T V_{i+1}>0\), since \(M-r=i+1\).

\subsubsection{Coefficient verification}

For \(0<n<r\), comparison of (14) with the ordinary renewal gives \[
 \rho\le D_n\le c_n\le D_n+.002,\qquad D_n\le1-\rho(\mu-1).
\] Indeed \(c_n\le(1+.25/j^2)^j<1.002\) by (4), and the difference from \(D_n\) is bounded by \(1.002\cdot.25n/j^2\). For the last bound use \(PD=(1-z)^{-1}\) and \(D_0=1\). The tail ratios give \(P_{n+l}\le P_n P_l\), since \(P_i/p_{i+1}\) decreases by the factorial formula. Thus \(\rho\sum_{l>n}P_l\le\rho P_n(\mu-1)\le(1-\rho)P_n\) by (2), as required. To start the bound on \(Z\), take \(Z_0=1\le K\) using (2), then use \(Z_n=c_n+\eta Z_{n-1}\) for positive \(n\). Consequently \[
 Z_n\le K=\frac{1.002-\rho(\mu-1)}{.6}\le1.67\quad(n<r),\qquad
                         (1-\rho)K+.025\rho<.3947.                 \tag{19}
\] For the latter, putting \(u=\rho-.693\), (2) gives \(K\le(1.002-.693\cdot.382+1.386u)/.6\). The resulting quadratic upper bound decreases from \(u=0\). Also \(c_r<0\) and \[
       J_r\ge Z_r-\frac{(\eta-.393)1.67}{1-.393}>.005 .
\] Indeed \(Z_n-J_n=(\eta-.393)Z_{n-1}+.393(Z_{n-1}-J_{n-1})\) through \(r\). All \(c_n\) with \(r<n<N\) are nonnegative. The correction to \(Z_{r+2}\) can decrease only \(c_{r+3}\), which is at least \(.395-.34/j-\eta(.395+\eta^{j-1})>0\).

On \(r<n<N\), the sequence \(\widehat Z_n\) is nonincreasing from \(\widehat Z_{r+1}=a_0\) and its successive drops are at most \(\sigma/j\). Indeed each new tentative coefficient is the maximum of a fixed floor, a line of slope \(-\sigma/j\) after the first three drops, and \(\eta\) times its predecessor. The maximum preserves the bound on adjacent differences by induction. Thus \(\widehat Z_{n-h}-\widehat Z_n\le(\ell_n-\ell_{n-h})/j\) for \(n-h>r\) whenever \(n\ge j+3\) and the slope is constant on those steps. For an interval including one of the earlier steps the same bound holds, as the drops at the first three steps are exactly the prescribed increments of \(\ell\). In particular for \(r<n<N\), \(m=n-r\le j\), \[
 \sum_h p_h^*\widehat Z_{n-h}-\widehat Z_n\le
 \frac1j\sum_h p_h(\ell_n-\ell_{n-h})
 -(a_0-.025)p_m+(K-a_0)P_m
 +\frac{1.67}{j^2}\min(.25,.34x).                                  \tag{20}
\] This follows by comparing with the level \(a_0\) at indices at or before \(r\), then using (4). For \(m\le j-1\), \(P_m/p_m\le(1-\rho)/\rho\) when \(p_m>0\). Hence the two middle terms are at most \(-.0003p_m\) by (19). When \(p_m=0\) they vanish. At \(m=1,2\) the error in (20) is bounded by \(.0003p_m\), using \(p_2=\rho x/2\). At \(m=1\) the spare margin exceeds \(\eta^{r+1}\). At \(m=2\) the adjustment in \(Z_{r+2}\) covers \(\eta^{r+2}\) exactly. Thus (16) holds on these two steps.

For \(n=j+k,\ 0\le k<r\), \(J_k\) is at least the sequence starting at one and continuing by \(z\mapsto\rho+.393z\). We have \[
      \beta\mu J_k-\sum_h p_h(\ell_n-\ell_{n-h})>.004 .
\] At \(k=0\) the sum equals \(.34\). At \(k=1\) it is \(.4+.34(1-\rho)\); use \(\mu\ge2-\rho\) and concavity of \(\beta(2-\rho)(\rho+.393)\). At \(k=2\) it is at most \(.4\mu\) and \(\beta J_2>.408\). For \(3\le k<r\) the sum is at most \(.409\mu\) and \(\beta J_k>.413\). The last error in (20) is at most \(.4175/j^2\). Including the adjustment and the geometric term adds at most \(3\eta^{j-1}\) on these steps, since \(\sum p_h^*\le1+.25/j^2\). This proves the middle bound of (16) for \(r<n<j+r\).

\subsubsection{The end of the multiplier}

We record the following bounds: \[
 Z_{N-h}=.11/j\ (1\le h\le5),\qquad
 j Z_{N-h}\le.11+.409(h-5)_+\ (1\le h\le j).
                                                                    \tag{21}
\] Indeed at \(h=7,6,5\) the linear term after multiplication by \(j\) is \((a_0-\sigma)j+\sigma(h+2)-.322\). It is at most \(.56,.16,0\), respectively. Before reaching \(h=7\), the linear term, when above the floor, can be exceeded by the geometric alternative only if it is less than \(\eta\sigma/(1-\eta)<.273\). Once the line drops below .56, the maximum after this scaling is at most .56 at that step and thereafter. Thus at \(h=7\) the bound .56 holds, at \(h=6\) the bound .224 holds and from \(h=5\) the floor applies. The slope bound gives the second inequality through \(h=j-2\). At \(h=j-1,j\) use \(Z_{r+2}=a_0+\eta^{r+2}\) and \(Z_{r+1}=a_0\) directly.

In particular \(c_{N-1}=.066/j,\ c_N=-.011/j\) and \(J_N\ge(.26\cdot.066-.011)/j>.006/j\). Also \(c_{N-h}^+\le2h/j\) for \(h\ge2\), by (21) through \(h=j\) and by \(c_n\le1.002\) at earlier indices. Thus \(.11\tau+2\sum_{h\ge2} h\tau^h<.011\) proves the last bound of (16). All the \(J_n\) are now nonnegative.

At \(n=N-1=j+r\), (21) gives \[
 j\left(\sum_l p_l^* Z_{n-l}-Z_n\right)
 \le .409\sum_{l\ge5}(l-4)\frac{.694^{l-1}}{l!}
             +\frac{.25}{j^2}(.11+.409j)<.0016 .
\] Here the right side includes the full error from (4). This is smaller than \(\beta\mu J_r>.001825\), with room for \(j\eta^n\). This step is where the choice \(Z_r=.025\) preserves a strictly positive contribution.

At \(n=N+h,\ h\ge0\), we have \(Z_n=.033\eta^h/j\). For \(h=0\), the same estimate bounds \(j\sum_l p_l^* Z_{n-l}\) by \(.11+.0016\), while \(\beta\mu J_{j-2}\ge\beta(a_0-.025\eta)\). For \(1\le h\le j/4\), use \(Z_{n-1}\le.033/j\) to bound this sum after multiplication by \(j\) by \[
                .033\rho+.11(1-\rho)+.0016<.060 .
\] At \(k=n-j=j-2+h\), we have \(J_k\ge c_k>.17\). Indeed \(Z_k\ge a_0-\sigma/4\) here and the preceding term is at most \(Z_k+\sigma/j+\eta^{j-1}\). Thus \(\beta\mu J_k>.062\).

For \(h>j/4\), the short sum is at most \[
 \frac{\eta^h}{j}\sum_l l p_l(.11+\sigma l)\eta^{-l}
 \le\frac{25\eta^h}{j}
\] by (21), the geometric tail and \(g_{j,l}\le l\). For \(k=n-j<N\) the last four coefficients give \[
 J_k\ge(.26/\eta)^3(Z_k-\eta^4 Z_{k-4})
 \ge\frac{(.26/\eta)^3}{j}\big(.11-\eta^4(.11+4\sigma)\big)
 >.017/j.
\] For \(k\ge N\) use \(J_k>.006\eta^{h-j}/j\). Both bounds suffice since \(26j\eta^{j/4}<.002<.006\beta\). This includes the geometric term of (16) and completes (9).

\subsection{Passing to the next run}

Write \(s'=t+1,\ u=s'-j\). In the old orientation set \[
 S_k=\sum_{1\le h<j-k}p_{h+k}g_{s'+k,h+k}C_{s'-h},\qquad
 F_k=bL_{u+k}-S_k\qquad(0\le k<j).
\] Then \(F_0=-C_{s'}\ge0,\ 0<S_0\le bL_u\), and \[
                S_k\le (1+k/j)\frac{x^k}{(k+1)!}S_0 .              \tag{22}
\] Compare corresponding terms using \(d_{s'}/d_{s'+k}\le(s'+k)/s'\) and \((s'-h+a(h+k))/(s'-h+ah)\le1+k/s'\).

Suppose first that \(u\ge j-2\). The growth bounds in (9) apply through \(u+2\). For \(v=u+1,u+2\) we have \(L_v^+\ge B_v C_v,\quad L_{v-1}^+\le1.013 B_{v-1}C_{v-1}\). As in (18), using the sharper factor \(1/(1-1/(j\eta))\) before rounding, (3) gives \(L_v^+\ge.393L_{v-1}^+\). This comparison persists for \(L\) by (5). Furthermore \(A_{u-s}\le1.013B_uC_u\) and \[
 L_{u+1}\ge\left(\eta\frac{j-2}{j-1}-1.013\tau\right)B_u C_u ,
 \qquad A_{u-s}\le3L_{u+1}.
\]

If \(0\le u\le j-3\), the run is initial and \(A\) vanishes. Now \(C_{v+1}\ge\rho C_v\) through the initial block, so \[
        x L_u\le1.008 L_{u+1},\qquad L_{u+2}\ge.343L_{u+1}.
\] Indeed \(L_v\le B_v C_v/(1-1/(j\rho))\) there, \(x/\rho=\lambda\le a\), and \(a B_u/B_{u+1}\le a(u+1)/(u+a)\le1\), including \(u=0\). Also \(B_{u+2}/B_{u+1}\ge1/2\).

In either case put \(T=bL_{u+1}>0\). Equations (5), (22) give \[
 F_1\ge.11T,\qquad F_2\ge.18T,\qquad
 \sum_{k=3}^{j-1} F_k^-<.045T,\qquad
                  \max_{3\le k<j} F_k^-<.037T .                    \tag{23}
\] For the first two, use \(L_u/L_{u+1}\le1/.393\) in the first case, or the displayed bounds on \(xL_u\) and \(L_{u+2}\) in the second. The latter also uses \(1.008\cdot.694^{k-1}\le.694^k/.393\) for \(k\ge1\). For the others, the cost in units of \(T\) at step \(k\) is at most \[
              \frac{(1+k/j).694^k}{.393(k+1)!}+3\tau^k .
\] The first summand from \(k=3\) onward has consecutive ratio at most \((1+1/j).694/5\). All retained terms of the old delay are nonnegative through \(u+j-1=t\).

In the new orientation \(Y_k=-C_{s'+k}\), the initial forcing at \(s'+k\) is precisely \(F_k\) by (1). Every initial prefix has total negative forcing at most .156 times the positive forcing, since a negative term can first occur at step three and \(.045/.29<.156\). The impulse bounds used in (8) now give \(Y_1>0\) and \(Y_k\ge.53\cdot.29T\) for \(2\le k<j\). At steps one and two, \(Y_k\ge\rho Y_{k-1}\), and thereafter \(Y_k\ge\rho Y_{k-1}-.037T>\eta Y_{k-1}\) through \(k=j-1\). This proves (7) for the new run. If \(Y_0=0\), (5) for this run implies its delay at \(s'\) is nonpositive, giving \(Y_j>0\) from the short terms. Thus every zero is followed by \(j\) strict entries of the sign opposite to the preceding entry.

Induct on the later row as in the \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/partition-zeros/ordered/ordered-medium.md\#directed-interlacing}{ordered argument}. The rows have positive leading and constant coefficients and degree \(\lfloor n/j\rfloor\). At the negative roots of the earlier row, the sign of the later one alternates by the run argument. Counting the successive gaps gives all roots, their simplicity and the stated orientation.

\clearpage
\chapterhead{gamma-bridge}{Interval multipliers for the intermediate range}{Interval multipliers for the intermediate range}
\textbf{\color{sea}Theorem.} For every integer \(11\le j\le199\), every \(0<a\le1\), and every integer \(n\ge0\), let \[
 R_{n,j}^{(a)}(t)=n![z^n]\left(1-\frac1a\left(
      \sum_{h=1}^{j-1}\frac{z^h}{h!}
         +t\sum_{h\ge j}\frac{z^h}{h!}\right)\right)^{-a}.
\] These rows have \(\lfloor n/j\rfloor\) simple negative zeros. For each shift \(1\le d\le j\), rows \(n,n+d\) strictly interlace, with the later rightmost root farther right when both are nonconstant. Constants have empty root lists.

We use the diagonal \(\lambda=a\) of the \hyperref[ch:gamma-medium]{Gamma multiplier argument}. The finite verification uses only intervals in the shape parameter and integer arithmetic. The \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/partition-zeros/ordered/check_gamma_bridge.py}{checker} constructs each multiplier from its inequalities. Run \texttt{python3\ check\_gamma\_bridge.py} without arguments to check every cutoff from 11 through 199.

Use the notation \(x,\rho,X,Q,p_h,q_l,g_{n,h},B_v,C_n,L_v,P_i,\mu,W_n\) of that argument. In particular \(x=a\rho\), \[
 a=\sum_{h=1}^{j-1}\frac{x^h}{h!},\qquad
 p_h=\rho\frac{x^{h-1}}{h!},\qquad
 \rho^{-1}=\sum_{h=1}^{j-1}\frac{x^{h-1}}{h!}.
\] The positive changes \(z\mapsto xz\) and \(y=t a^{j-1}\rho^j/j!\) give the normalized generating function \((1-X(z)-y z^j Q(z))^{-a}\). For a negative mark write \(y=-b\). For \(j\ge11\), \(0<x<.694\) since the sum through six at .694 exceeds one. The tail probabilities \(P_i=\sum_{h>i}p_h\) increase with \(x\), by comparing ratios of the weights at two points. Thus \(\rho\) decreases, and \(\mu=\sum P_i\) and \(P'(1)=\sum iP_i\) increase. Put \(z=j/(j-1)\). By the \hyperref[ch:gamma-fold]{exact positive interval} we can suppose \[
 b>\beta,\qquad
 \beta=\frac{P(z)}{(j-1)z^j(1+xz/(j+1)/(1-xz/(j+2)))}.              \tag{1}
\] Indeed the upper bound for \(Q(z)\) follows by geometric summation after degree one, and \(X(z)-1=P(z)/(j-1)\).

\subsection{Averages and positive impulses}

We give details of the additional estimates used in the verification. For \(u\ge0,\ h\ge1\), set \(\delta=a(1-a)\). Direct division gives \[
 \frac{g_{u+h+1,h}}{g_{u+h,h}}
 =1-\frac{\delta h(h-1)}{(u+ah)(u+1)(u+h+a)},\qquad
 \frac{g_{u+h,h}}{g_{u+h+1,h}}
 =1+\frac{\delta h(h-1)}{(u+1+ah)(u+a)(u+h)}.                     \tag{2}
\] The checker bounds \(B_0=j/\prod_{l=1}^{j-1}(1+a/l)\) separately. It obtains \(B_j\) and the short weights by \[
 \frac{g_{n,h+1}}{g_{n,h}}=
  1+\frac{\delta h}{(n-h-1+a)(n-h+ah)}
\] starting with \(g_{n,1}=1\), and uses (2) backwards for \(B_{j-1},\ldots,B_1\). Each is also at most \(B_0\).

Write \[
 e_h=p_h(g_{j,h}-1),\quad E=\sum e_h,\quad U=(1+E)^j,\quad
 D_n=[z^n](1-X(z))^{-1},\quad D=1-\rho(\mu-1).
\] For \(n\ge1\), \(\rho\le D_n\le D\). The lower bound uses \(p_h\ge\rho P_{h-1}\) in the renewal recursion. For the upper bound, \(P_i/p_{i+1}\) decreases with \(i\) on its support, hence \(P_{n+l}\le P_nP_l\). The identity \(\sum_{i=0}^nP_iD_{n-i}=1\) gives \[
 D_n\le 1-\rho\sum_{i=1}^nP_i-(1-\rho)P_n
      \le 1-\rho(\mu-1)
\] since \(\rho\mu\le1\), by comparing coefficients in \(\sum_{h=0}^{j-2}x^h/h!\le(\sum_{h=1}^{j-1}x^{h-1}/h!)^2\). A unit impulse at a position at least \(j\) propagates under the short recurrence through ages \(0\le n<j\) with coefficients between \(D_n\) and \(D_n+(1+E)^n-1\). Indeed the excess at age \(n\) is bounded by the maximum earlier excess plus \(E(1+E)^{n-1}\). Thus the upper bound is \(U\) at every age, and \(U_1=D+U-1\) at positive ages.

For the initial run the following bound holds through \(j-1\). \[
 C_0=1,\quad \rho\le C_n\le I=aD+(1-a)\mu\quad(1\le n<j).           \tag{3}
\] For \(1\le k\le n\), the quotient of normalizers \(d_k/d_n\le(n/k)^{1-a}\le a+(1-a)n/k\), by \(1+a/h\ge(1+1/h)^a\) for the successive factors. Expand in powers of \(X\). Summing with these two majorants gives \(aD_n+(1-a)[z^{n-1}]X'(z)/(1-X(z))\le I\).

\subsection{Signs and the delayed comparison}

Use the sign runs starting at \(s\), orientation, \(g=s+j-1\), truncation \(C^+\), retained delay \(L^+\), forcing \(f\), \(G_l=\sum_{v=s}^l f_v^+\), and \(H=PC^+\) as in \hyperref[ch:gamma-medium]{the large-cutoff argument}. Given the previous run of length at least \(j\) with last entry strict, we have \[
 A_v=L_{s+v}^+-L_{s+v}\ge0,\qquad A_{v+1}\le\tau A_v,
 \qquad \tau=\frac{x}{j+1}\frac{2j+1}{2j-3}.                         \tag{4}
\] For \(s=0\) these differences vanish. For \(s>0\) the same maximum argument applies, using the checked inequality \[
 \frac{1+\sum_{h=1}^{j-1}h\,2^h x^{h-1}/h!}{\beta 2^j}
                      +\frac2{j-2}<1 .
\] Indeed successive weights in \(L_v\) have ratio at most \(1/(j+l+1)\) from lag \(l\) to \(l+1\), since \(x\le a\) offsets the possible factor \(1/a\) from the normalizers. After the first \(j\) older entries the maximum argument bounds the absolute remainder by \(w/(1-w)\) times their nonnegative sum, where \(w=2/(2j+1)\). Each fixed older index has coefficient ratio at most \(x/(j+1)\) when \(v\) increases by one, because \(g_{n+1,h+1}/g_{n,h}\le1+1/h\) and \(h\ge j+1\). Combining the bounds proves (4). Thus \(f_n=b A_{n-s-j}\) whenever \(n\ge s+j\).

Fix the verified \(\eta\) for this parameter cell and put \(V_k=C_k^+-\eta C_{k-1}^+\). The following improvement is useful at small cutoffs. Whenever \(v\ge j-2\) and \(V_k\ge0\) through \(v+1\), \[
 L_{v+1}^+-\theta L_v^+\ge\sum_{l\ge0}q_l V_{v+1-l},\qquad
 \tau<\theta\le\eta(1-\Delta),                                    \tag{5}
\] where \(t=1/(j\eta)<1\) and \[
 \Delta=\frac{t^{j-2}}{1-t}
   +\sum_{l=0}^{j-3}t^l
      \frac{\delta h(h-1)}{(u+ah)(u+1)(u+h+a)},
 \qquad h=j+l,\quad u=j-2-l .
\] To see this, insert \(C_{v+1-l}^+=V_{v+1-l}+\eta C_{v-l}^+\) in the new delay. The weight loss on \(C_{v-l}^+\) is bounded by (2) at \(u=j-2-l\) for \(l<j-2\), and by one thereafter. Relative to \(B_vC_v^+\), each old term is at most \(t^l\), by the growth assumption. This also holds as an undivided inequality when the leading term vanishes. The total loss before multiplication by \(\eta\) is at most \(\Delta L_v^+\). Each new weight on \(V\) is at least \(q_l\), proving (5).

\subsection{Constants for the transition}

The constants below specify the induction hypothesis as well as the passage to the next run. At the start of a run assume \[
 C_s\ge0,\quad C_{k+1}>0,\quad V_{k+1}\ge0\quad(s\le k<g),\qquad
        \sum_{v=s}^l f_v^-\le\nu G_l\quad(s>0,\ s\le l\le g).       \tag{6}
\] If \(C_s=0\), also require \(C_{s+j}>0\). At every later start retain the preceding transition\textquotesingle s scale \(T>0\) and the individual bounds \(f_{s+1}\ge d_1'T, f_{s+2}\ge d_2'T, f_{s+k}^-\le w_kT\) for \(3\le k<j\), with constants specified below. The first run satisfies (6) by (3) and \(\rho>\eta\). For \(s>0\), (6) gives \[
       L_0'G_l\le C_l\le U G_l,\qquad H_l\ge\alpha G_l,\qquad
        L_0'=\rho-U\nu>0,\quad \alpha=1-\nu>0                      \tag{7}
\] on the initial block. This follows from the short impulse bounds and nonnegative short errors. On the first run \(H_l\ge1\) there.

Suppose this run ends at \(t'\ge g\). Put \(s'=t'+1\) and \(u=s'-j\). We prove below \[
                V_{i+1}\ge0\qquad (s\le i\le u+1).                \tag{8}
\] Given (8), write in the old orientation \[
 S_k=\sum_{1\le h<j-k}p_{h+k}g_{s'+k,h+k}C_{s'-h},\qquad
             F_k=b L_{u+k}-S_k \quad(0\le k<j).
\] Then \(F_0=-C_{s'}\ge0\), \(0<S_0\le bL_u\), and \[
 S_k\le r_k\frac{x^k}{(k+1)!}S_0,\qquad
 r_1=1+\frac1{4(j-1)j},\quad
 r_k=1+\frac{k(k-1)}{(j-1)(j+k-1)}\quad(k\ge2).                    \tag{9}
\] Indeed at \(h=1\), writing \(n=s'\), the ratio between the two \(g\)\textquotesingle s is at most \[
 \frac{1+ak/(n-1+a)}{1+ak/(n+k-1)}
 =1+\frac{ak(k-a)}{(n-1+a)(n+k-1+ak)}
\] by multiplying the \(k\) factors \(1+a/(n+l)\) in the denominator. At \(h\ge2\) the ratio is at most \(1+k/n\), and the factorial ratio supplies a further factor \(2/(k+2)\).

If \(u\ge j-2\), (4), (5), (8) give \(L_{u+1}\ge\theta L_u>0\), \(L_{u+2}\ge\theta L_{u+1}\), and \((\theta-\tau)A_{u-s}\le L_{u+1}\). Otherwise the run is initial. The first-block growth ratio is at least \(\rho\), whence \(L_v\le B_v C_v/(1-1/(j\rho))\) through \(j-1\). Use \(B_{v+1}/B_v\ge(v+a)/(v+1)\ge a\), and also \(B_{u+2}/B_{u+1}\ge1/2\), to get \[
 x L_u\le\frac{j\rho}{j\rho-1}L_{u+1},\qquad
             L_{u+2}\ge\tfrac12(\rho-1/j)L_{u+1}>0.
\] Set \(T=b L_{u+1}\), \[
 m_l=x/\theta,\quad m_e=j\rho/(j\rho-1),\quad m=\max\{m_l,m_e\},\quad
 w_k=\frac{m r_k x^{k-1}}{(k+1)!}
        +\mathbf1_{k\ge3}\frac{\tau^k}{\theta-\tau},
\] \[
 d_1'=1-w_1,\qquad
 d_2'=\min\{\theta-m_l r_2 x/6,(\rho-1/j)/2-m_e r_2 x/6\}.
\] Then \(F_1\ge d_1'T, F_2\ge d_2'T, F_k^-\le w_k T\) for \(k\ge3\). The checker verifies positivity of both lower bounds, and uses \[
 M_0=d_1'+d_2',\qquad \nu=\frac{\sum_{k=3}^{j-1}w_k}{M_0},\qquad
 (\rho-\eta)\left(\rho M_0-U\sum_{l=3}^{k-1}w_l\right)>w_k
                                                       \quad(3\le k<j).
\] In the new orientation \(F_k\) is exactly the initial forcing. These inequalities give (6) by the impulse bounds, since at each step \(k\ge3\) the preceding entry is at least the parenthesized quantity times \(T\). At steps one and two use \(\rho>\eta\). When \(F_0=0\), apply (4) at the new start to obtain the extra strict step from the positive short contribution. This proves the transition subject to (8).

\subsection{Excluding an early growth failure}

Suppose (8) first fails at \(i\ge g\). Write \[
         p=i+1-j,\qquad M=i+j-2=p+2j-3\le t'.
\] For \(g\le v\le i,\ v<w\le\min(v+j,t')\) the short errors on the steps from \(v+1\) to \(w\) have sum bounded by \[
 jE\max_{v\le k\le w} W_k+F W_v,\qquad
 F=\sum_{h=2}^{j-1} e_h\sum_{k=1}^{h-1}\eta^{-k}.
\] Indeed the earlier entries \(C_{v-k}\) cost at most \(\eta^{-k}W_v\), and each occurs at most once for a given lag. All errors are nonnegative. Put \[
 D_0'=\frac{1+F}{1-jE},\quad
 D_1'=\frac1{(1-\tau)(1-jE)},\quad
 K=\max\{D_0'/(\rho-\eta),D_1'\}-1.
\] The recurrence for \(W\), (4), and \(W_w>0\) give \[
 b\sum_{k=v+1-j}^{w-j} L_k^+
                \le D_0'W_v+D_1'b A_{v-g}.                        \tag{10}
\] For detail, the maximum appearing in the error bound is at most \(W_v\) plus the error sum and \(bA_{v-g}/(1-\tau)\), giving the same bound on that entire expression. At a failure we have \(b L_p>(\rho-\eta)W_i\), by \(p_h\ge\rho P_{h-1}\). Taking \(v=i,w=M\) and using \(L_p^+=L_p+A_{p-s}\) yields \[
                \sum_{h=1}^{j-3}L_{p+h}^+<K L_p^+.                 \tag{11}
\]

Here are the finite checks that contradict (11) for \(s\le p\le s+j\). Put \(z_0=1/j,\ z_1=x/j\) and define \[
 T_0=B_0,\qquad T_k=B_k I_k,\quad
 I_0=1,\quad I_k=I+z_0 I_{k-1}\quad(1\le k<j).
\] On the first run \(L_k^+\le T_k\) there by (3). On later runs, successive weights in the retained part of the delay have ratio at most \(z_1\), since the earlier index is at least \(s\ge j\) and the quotient of normalizers is at most \(1+1/j\). In particular \(L_{s+k}^+\le B_j U G_{s+k}/(1-z_1)\) for \(0\le k<j\).

When \(M\ge g+j\), for \(d=0,1\) with \(g+d\le i\) and \(1\le h\le j-3\), put \[
 \gamma_h(d)=
 \begin{cases}
 \max\{0,1-D_0'A/(A+B)\} &s=0\text{ or }D_1'A\le A+B,\\
 0 &\text{otherwise},
 \end{cases}
\] where the two bounds are \[
 \begin{array}{c|cc}
       & A & B\\ \hline
 s=0 & \sum_{l=d}^{d+h-1}T_l & (j-d-h)\rho \\
 s>0 & B_j(hU_1+U-U_1)/(1-z_1)&(j-d-h)L_0'.
 \end{array}
\] Then \[
                     W_{g+d+h}\ge\gamma_h(d)W_{g+d}.              \tag{12}
\] In (10), take \(v=g+d,w=g+j\). The first \(h\) summands of the retained delay total at most \(A\), and the rest at least \(B\), in units of one if \(s=0\) and \(G_{s+d+h-1}\) otherwise. For the later runs, bound each retained \(C_l\) by \(U_1 G_l+(U-U_1) f_l^+\). Summing over the prefix of length \(h\) and the geometric weights proves the bound on \(A\). The rest follows from (7). Thus the first \(h\) summands carry at most \(A/(A+B)\) of the total, also valid when the total vanishes. On these steps \(W\) gains at least \(bA_d\) from the removed history. This absorbs \(D_1'bA_d A/(A+B)\) under the stated condition, and \(A_d=0\) on the initial run. Inequality (10) now yields (12).

For an interval \(\mathcal I=[p+1,p+j-3]\) write \(C^*=\max_{s\le k\le p} C_k\), and put \[
 \epsilon=\sum_{l=1}^{j-2}(z_0^l-P_l)_++\frac{z_0^{j-1}}{1-z_0}.
\] Choose \(0\le q\le\min\{q_1,\mu-1\}\). By counting contributions to \(H\) from before this interval and comparing the delay coefficients with \(P_l\), \[
 \mu\sum_{l\in\mathcal I}L_l^+\ge
   (1+q)\sum_{l\in\mathcal I} H_l-[(1+q)P'(1)-q\mu]C^*,\qquad
 L_p^+\le B_p(H_p+\epsilon C^*).                                   \tag{13}
\] For the first inequality retain \(C_l+q C_{l-1}\) in \(L_l^+\). Each interior entry covers its contribution to \((1+q)\sum H_l\). At the right endpoint use \(\mu\ge1+q\). The total weight of the incoming entries is bounded by \((1+q)P'(1)\). At \(C_p\) one can deduct \(q\mu\) since its full incoming weight in that bound, \((1+q)(\mu-1)\), is at least as large. For \(p=s+k\), \(0\le k<j\), put \(m=g-p\). First check directly whether \[
 \min(m,j-3)\rho>K T_k\quad (s=0),\qquad
 \min(m,j-3)L_0'>K B_j U/(1-z_1)\quad(s>0).
\] These comparisons use only entries through \(g\). When this direct test fails the checker requires \(k\ge2\), so \(M\ge g+j\), and applies (13). The table gives upper bounds \(C',L'\) on \(C^*,L_p^+\), and a lower bound \(A'\) on the sum of \(H_l\) on \(\mathcal I\), in the stated units. Set \[
 Y=\min(m,j-3)+\sum_{h=1}^{(j-3-m)_+}\gamma_h(0),\qquad
            c=1-\frac{\sum_{l=k+1}^{j-1}w_l}{M_0\alpha}.
\] Here the sum defining \(c\) is needed only at \(k\ge2\). \[
 \begin{array}{c|c|ccc}
    &\text{unit}& C' & L' & A'\\ \hline
 s=0&1&\max(1,I)&T_k&Y\\
 s>0&H_p&U/\alpha&B_j(1+\epsilon C')&cY
 \end{array}
\] Indeed on later runs \(G_p\ge M_0T\), using the transition that started this run. Thus the negative forcing after position \(p\) within its initial block costs at most \((1-c)H_p\). This gives the lower bound through \(g\), and (12) gives the rest.

For \(p=g+1\), use units of \(W_p\). Take \(C'\) from the corresponding row of the table and divide it by \(\gamma_1(0)>0\). Here (12) compares \(W_g\) with \(W_p\). Set \(L'=B_j(1+\epsilon C')\) and \(A'=\sum_{h=1}^{j-3}\gamma_h(1)\). In every use of (13) the checked inequality is \[
                (1+q)A'-[(1+q)P'(1)-q\mu]C'>\mu K L',
\] contradicting (11).

\subsection{The late multiplier}

Suppose \(p\ge s+j+1\) and put \(r=j-3, N=2j-2\), so \(M-N=p-1\ge s+j\). Use coefficients \(c_0=1\) and \[
 c_n=\sum_{h=1}^n c_{n-h}p_h g_{M-n+h,h}\quad(1\le n<r).
\] Set \(c_n=0\) for \(n>N\) and use zero extension for negative indices. Define \[
 Z_n=c_n+\eta Z_{n-1},\qquad J_n=c_n+\theta J_{n-1}\quad(n\le N),
 \qquad J_n=\eta J_{n-1}\quad(n>N),
\] continuing \(Z_n=\eta Z_{n-1}\) after \(N\). The certificate has \(Z_n,J_n\ge0, c_r<0\), and \(c_n\ge0\) except at \(r,N\). It satisfies \[
 \begin{aligned}
 c_N+\sum_{h=1}^N\tau^h c_{N-h}^+&\le0,\\
 \eta^n+\sum_{h=1}^{j-1}(p_h+e_h)Z_{n-h}
   &\le Z_n+\beta\sum_{l\ge0} q_l J_{n-j-l}
                                  \qquad(n>r).                      \end{aligned}\tag{14}
\] For \(s=0\) we replace \(c_N\) by zero. The first inequality is then unnecessary because \(f_{M-n}=0\) on the whole support. The second holds in both cases, with the corresponding \(Z,J\).

For \(s>0\), (4) and the first inequality imply \(\sum_{n=0}^N c_n f_{M-n}\le0\). Consider its short contributions. The coefficient at \(C_M^+\) is one, the next \(r-1\) coefficients vanish, and at \(C_{M-r}^+\) the coefficient is \(-T'<0\). Remove \(C_M^+\) and expand using \(C_l^+=\sum_{k\ge0}\eta^k V_{l-k}\). At \(V_{M-r}\) the coefficient is still \(-T'\), and at \(V_{M-n}\) for \(n>r\) it is at least \[
               Z_n-\eta^n-\sum_h(p_h+e_h)Z_{n-h}.
\] Indeed for each short lag, the partial sums of \(c_l\eta^{n-h-l}\) are nonnegative, and \(g_{M-l,h}\) increases with \(l\) and is at most \(g_{j,h}\). Summation by parts gives this bound.

Write \(t_k=M-j-k\). When \(s>0\), \(t_N\ge s\ge j\). At each \(k<N\), (5) applies to \(L^+_{t_k}-\theta L^+_{t_k-1}\), since \(t_0=i-2\). Telescope with coefficients \(J_k\), and use \(L^+_{t_N}\ge\sum q_l C^+_{t_N-l}\). The delayed contribution before multiplication by \(b\) is at least \[
                   \sum_{k,l\ge0} J_k q_l V_{M-j-k-l}.             \tag{15}
\] For \(s=0\), use (5) only through \(k=r-1\), since \(t_r=p\ge j\). The remaining terms \(J_r L_{t_r}^++\sum_{k=r+1}^N c_k L_{t_k}^+\) have nonnegative coefficients. Use \(L_v^+\ge\sum q_l C_{v-l}^+\) on these terms, which gives (15) with \(\eta\) in place of \(\theta\) past \(r\), and hence implies (15) as written. Combining (14), (15) and (1) gives the strictly positive lower bound \(C_M^+-T' V_{i+1}\), a contradiction. This proves (8).

\clearpage
\subsection{Constructing and checking the coefficients}

The checker works in multiples of \(10^{-22}\) with directed rounding. At a fixed \(j\) it starts with \([0,.694]\), bisecting until a single \(\eta\) works throughout each closed cell. It can discard a cell only if the lower bound of the shape exceeds one. The checks above use upper bounds for costs and lower bounds for gains. In (1) the checker evaluates \(P(z)\) at the lower endpoint of the cell and uses an upper bound for \(Q(z)\) from its upper endpoint.

For the multiplier, bound \(D_n\) recursively by \(D_n=1-\sum_{h=1}^nP_hD_{n-h}\), intersecting with \([\rho,D]\) for \(n\ge1\). For \(n<r\) use \(D_n\le c_n\le\min(U,D_n+nUE)\), by the same impulse comparison as before. This gives upper bounds for \(Z_n\) and lower bounds for \(J_n\). At \(r\) set \(Z_r\) equal to the computed upper bound for \(Z_r-J_r\) obtained by iterating \[
 Z_k-J_k=(\eta-\theta)Z_{k-1}+\theta(Z_{k-1}-J_{k-1}).
\] Check \(Z_r<\eta\rho\), so \(c_r<0\) and \(J_r\ge0\). For \(r<n<N\) choose \(Z_n\) as the maximum of \(\eta Z_{n-1}\), \(1/(20j)\), \(\mathbf1_{n=r+1}/5\), and the lower requirement on \(Z_n\) in the second inequality of (14), rounding each upwards. The exact coefficient is \(c_n=Z_n-\eta Z_{n-1}\). The variables \texttt{c} and \texttt{cost} in this step bound it from below and above, respectively. For the normalized short sum, use the identity \[
 \sum_h p_h z_{n-h}
  = z_{n-1}+\sum_{h=1}^{j-2}P_h(z_{n-h-1}-z_{n-h}),
\] first replacing every \(Z\) by its upper bound \(z\). This retains normalization even on wide cells.

Take \(c_N\) to be minus an upper bound for the positive sum in the first inequality of (14). For \(n\ge N\) enclose both variants by using this negative value for lower bounds and zero for upper bounds. Verify nonnegativity and (14) through \(n=N+j\), using only \(q_0 J_N\) in the last delayed comparison. Each term at that last step scales by \(\eta\) thereafter when keeping only \(q_0\), so this covers the infinite tail.

Every zero is now followed by \(j\) strict entries of sign opposite to its predecessor. The \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/partition-zeros/ordered/ordered-medium.md\#directed-interlacing}{degree and sign argument} gives simple negative roots and the directed strict comparisons at all distances \(1,\ldots,j\).

\clearpage
\grouphead{II}{Beyond the ordered point and near the first root}
\chapterhead{above-large}{The delayed recurrence above exponent one}{The delayed recurrence above exponent one}
Take an integer \(j\ge2\). Fix \(A\ge1\). Take \(1\le a\le A\), \(0\le\lambda\le101/100\). Write \(x=\lambda\rho\), where \(\rho>0\) is fixed by \[
 X(1)=1,\qquad X(z)=\sum_{h=1}^{j-1}p_hz^h,\quad
 p_h=\rho x^{h-1}/h!,\qquad U(z)=\sum_{r\ge0}q_rz^r,\quad
 q_r=j!x^r/(j+r)!.
\] At a negative mark put \[
 C_n=[z^n](1-X(z)+b z^jU(z))^{-a}/d_n,\qquad
 d_n=(a)_n/n!,\qquad b>0.
\] The division is after coefficient extraction. Use \(C_n=0\) for negative indices.

\textbf{\color{sea}Theorem.} There are finite \(J,B\), depending only on \(A\), such that when \(j\ge J,\ jb\ge B\), any zero \(C_m=0\) with \(m\ge0\) forces the next \(j\) coefficients to have a common strict sign.

This covers a case excluded from the \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/partition-zeros/ordered/gamma-large.md}{unit exponent argument}. Its first delayed weight can now tend to zero as a power of \(j\). We retain this weight at the beginning of a run and switch to unnormalized coefficients for backward sums. All estimates below are uniform along arbitrary sequences \(j\to\infty,\ jb\to\infty\). This proves the stated quantifiers by contradiction. The implicit constants may depend on \(A\). We write \(u\lesssim v\) for \(u\le C_A v\) for nonnegative quantities, and \(\asymp\) for both bounds.

\subsection{Two normalizations}

For large \(j\) we have \[
 0\le x\le .7,\qquad .69\le\rho\le1,\qquad
 P_i=\sum_{h>i}p_h\le p_{i+1}/\rho \quad(0\le i\le j-2).
\] Indeed \(\sum_{h=1}^{j-1}x^h/h!=\lambda\), so the upper bound follows from the first five terms at \(.7\). The minimum of \(\rho=1/\sum_{h<j,\ h\ge1}x^{h-1}/h!\) occurs at the largest \(\lambda\), and there \(\rho\ge\log(2.01)/1.01>.69\). The tail comparison follows by decreasing ratios. Extend \(p,P\) by zeros beyond their supports. Both have bounded moments of every fixed order.

Use the weights \[
 g_{n,h}=\frac{n+(a-1)h}{n}\frac{d_{n-h}}{d_n}\quad(1\le h\le n),
 \quad B_v=g_{j+v,j},\qquad
 L_v=\sum_{r=0}^v q_r g_{j+v,j+r} C_{v-r}.
\] Set \(L_v=0\) for \(v<0\). We have \(g_{n,1}=1\), and \[
 \frac{g_{n,h+1}}{g_{n,h}}=
 1-\frac{a(a-1)h}{(n-h-1+a)(n-h+ah)}.
\] Thus \(0<g_{n,h}\le1\), increasing weakly with \(n\) at fixed \(h\), and \(1-g_{n,h}\lesssim h^2/n^2\) by summing through \(h\le n/2\) and using the trivial bound thereafter. In particular \[
 0<B_v\le1,\qquad B_v\asymp\left(\frac{v+1}{v+j+1}\right)^{a-1},
 \qquad 1\le B_{v+k}/B_v\lesssim (k+1)^{A-1}.                        \tag{1}
\] Here \(d_l\asymp(l+1)^{a-1}\) follows by summing \(\log(1+(a-1)/i)\). Successive coefficients of \(L_v\) in order of increasing \(r\) have ratio at most \(1/j\), using zero extension if \(x=0\).

Define \[
 W_m=\sum_i P_i C_{m-i},\qquad W^*_m=\sum_i P_i d_{m-i} C_{m-i},
 \qquad E_m=\sum_{l=0}^m 10^{-l}|C_{m-l}|.
\] Omit negative indices in all sums. The part of \(L_{m+k}\) coming from indices strictly before \(m\) is bounded in absolute value by \(10 B_{m+k} j^{-k-1} E_m\). Including \(m\) itself gives the bound \(B_{m+k}j^{-k}E_m\). For \(n\ge1\) logarithmic differentiation gives \[
\begin{aligned}
 C_n&=\sum_{h<j} p_h g_{n,h} C_{n-h}-bL_{n-j},\\
 W_n-W_{n-1}&=\sum_{h<j}p_h(g_{n,h}-1)C_{n-h}-b L_{n-j},\\
 W^*_n-W^*_{n-1}
 &=\sum_{h<j}p_h\frac{(a-1)h}{n}d_{n-h}C_{n-h}-b d_n L_{n-j}.
                                                                    \end{aligned}\tag{2}
\] On nonnegative short histories the two short errors have opposite weak signs. This lets us use the second line for upper estimates and the third line for lower estimates.

With \(b=0\), \(C_n\asymp1\) and \(C_n\le1\) throughout. Indeed the short row sums are in \([\rho,1]\) and at least \(1-O_A(n^{-2})\), including the omitted tail \(h>n\). The products of these lower bounds, using \(\rho\) whenever larger, are bounded away from zero. A unit impulse at any index \(s\ge j\) propagates under the short recurrence to every age \(0\le i<j\) with weights in \([.68,1]\) for large \(j\). For \(g=1\) the renewal lower bound is \(\rho\), by \(p_i\ge\rho P_{i-1}\) and induction. The total loss over \(j\) steps is \(O_A(1/j)\) by the row sums.

\subsection{The start of each run}

The initial run starts at zero. Each subsequent run starts at the first zero or strictly opposite sign following its predecessor. For a new run starting at \(s\), write \(Y_i\) for \(C_{s+i}\) multiplied by the new sign. Thus \(Y_0\ge0\). The initial positive run has length \(j+o(j)\). Indeed the first \(j\) terms are unchanged. If positivity persists to \(j+\lfloor\epsilon j\rfloor\) for fixed \(0<\epsilon<1\), the second line of (2) gives a decrease of \(W\) of order at least \(jb\) over the latter half of those additional steps, by (1) and \(C_i\asymp1\) for \(i<j\). This contradicts \(W_{j-1}=O(1)\). While positive the initial terms are bounded above by 1 by comparison with \(b=0\).

We prove that each subsequent run has length in \([j,2j-3]\), that \(Y_0=0\) implies \(Y_j>0\), and that \[
 Y_i>0,\qquad Y_i\ge Y_{i-1}/2,\qquad
 \max_{0\le l\le i}Y_l\le 2Y_i,\qquad E_{s+i-1}\le K Y_i
                 \quad(1\le i<j).                                  \tag{3}
\] Here \(K\) is a sufficiently large fixed constant depending only on \(A\). Errors \(o_K(1)\) vanish for fixed \(K\). We will choose \(K\) from bounds independent of it and then take \(j,jb\) sufficiently large. No estimate depends on the number of runs.

Let the previous run start at \(s_0\), change signs throughout so it is positive after its start, and put \[
 D=s-s_0,\quad u=s-j,\quad Z_h=C_{s-h}\ (1\le h\le D),\quad
 R=C_{u+1},\quad F=b B_{u+1}R .
\] We have \(s_0\le u\le s_0+j-3\). By (3) or the initial short recurrence, \[
 R>0,\quad C_u\le2R,\quad C_{u+2}\ge R/2,\quad E_u\le K R.
\] For \(0\le k<j\) put \[
 V_k=B_{u+k}C_{u+k},\qquad
 S_k=\sum_{h=1}^D p_{h+k}g_{s+k,h+k} Z_h,\qquad
 f_k=bL_{u+k}-S_k.
\] Terms with \(h+k\ge j\) are omitted. These are the forcings of the short recurrence for \(Y_k=-C_{s+k}\), with \(Y_0=f_0\ge0\). The tail bound at \(u\) gives \(S_0\le bL_u\le(2+o_K(1))F\). By (1), the total negative error in replacing \(bL_{u+k}\) by \(bV_k\) for a lower bound, \(0\le k<j\), is \(o_K(F)\). The ratio of the short weights at steps \(k,0\) gives \[
 S_k\le(1+Ak/j)\frac{.7^k}{(k+1)!} S_0,
\] using \(d_s/d_{s+k}\le1\). Since \(B\) is nondecreasing, \(bV_1=F,\ bV_2\ge F/2\), and hence \[
 f_1\ge .25 F,\quad f_2\ge .25 F,\quad
 \sum_{k\ge3} f_k^-\le.05F,\qquad \sum_{k\ge0}S_k\le 3F .            \tag{4}
\] These sums end at \(j-1\). For example \(\sum_{k\ge3}.7^k/(k+1)!<.017\) and \(\sum_{k\ge0}.7^k/(k+1)!<1.46\). Write \(G_i=\sum_{k=0}^i f_k^+\). Impulse propagation gives \[
 .58 G_i\le Y_i\le G_i,\qquad
 Y_i\ge .03 b\sum_{k=0}^i V_k\quad(1\le i<j).                       \tag{5}
\] Indeed \(G_i\ge.50F\) from \(i=2\) and there is no earlier loss. For the second estimate use \(G_i\ge\max(.25 F,b\sum_{k=0}^i V_k-4F)\). This proves the comparison with earlier maxima in (3). For \(i=1,2\), \(Y_i\ge .69 Y_{i-1}\). Later \(Y_i\ge .69Y_{i-1}-.05 F\ge Y_{i-1}/2\), since \(Y_{i-1}\ge .29F\). If \(Y_0=0\), \(L_s\ge0\) in the previous sign convention. Indeed when \(x>0\) the term at \(u+1\) in this sum is proportional to \(R\), and after dividing by its weight the absolute earlier tail is at most \(E_u/j<R\). At \(x=0\) the sum is zero. The short terms give \(Y_j>0\).

\subsection{Retaining a small first weight}

We show \[
 |L_v|\lesssim B_{u+1}R\quad(s_0\le v\le u),\qquad
 Z_h\lesssim h F\quad(1\le h\le D).                                  \tag{6}
\] For the first estimate, entries from \(s_0\) through \(u\) are \(O_A(R)\) by (3) or the initial bounds. Also \(E_{s_0}=O_A(KR)\) by (3) at \(i=1\) and comparison with \(R\). Use the tail bound at \(s_0\) and (1). This costs \(O_A(K/j)\) in the constant, absorbed for each fixed \(K\).

Put \(i_0=s_0+j-1\le s-1\). By the tail inequality for \(P\), \[
 W^*_{s-1}\le d_s S_0/\rho .
\] For \(i_0\le s-h\le s-1\), sum the third line of (2) backwards, using the first bound of (6) on indices \(u-r,\ 1\le r<h\). This gives \[
 d_{s-h}Z_h\le W^*_{s-h}\le W^*_{s-1}
          + b\sum_{r=1}^{h-1}d_{s-r}L_{u-r}\lesssim h d_s F .
\] The ratio \(d_s/d_{s-h}\) is bounded in this range since \(s/(i_0+1)\le2\). At earlier positions of the run compare to \(C_{i_0}\) by (3) or the initial bounds. This proves (6).

In particular \(E_{s-1}\lesssim F\), since the additional tail is at most \(10^{1-D} E_{s_0}=o_K(F)\) by (1), \(D\ge j\) and \(F\gtrsim j^{-A}R\). Thus \(E_s\le Y_0+O_A(F)\), whereas \(Y_1\ge .69 Y_0+.25 F\). Choose \(K\ge4\) large enough to obtain (3) at \(i=1\), including the initial estimates. The constant in \(O_A(F)\) is independent of this choice once the terms tending to zero for fixed \(K\) are absorbed as above. The last inequality of (3) propagates by \(E_{s+i}=Y_i+E_{s+i-1}/10\) and \(Y_{i+1}\ge Y_i/2\).

\subsection{The length of a run}

Define \[
 T=\sum_{k=0}^{j-1} V_k,\qquad H=\sum_{k=0}^{j-1}(j-k-2)_+ V_k.
\] We claim \(T=o(bH)\). If \(s_0=0\), then \(u=o(j)\). We have \(T\le j\) and \(H\gtrsim j^2\) from \(j/4\le k\le j/2\), by (1) and the initial estimates.

Otherwise \(B_{u+k}\asymp1\), so \(H\gtrsim jR\) using \(k=1\). When \(b\to0\) we have the stronger estimate \(H\gtrsim jR/b\). To see it, choose a sufficiently small fixed \(\delta>0\) depending on \(A\), and put \(M=\lfloor\delta/b\rfloor=o(j)\). In the interval \(u+1\le i\le u+M\), indices up to \(i_0\) have \(C_i\ge R/2\) by (3). At later indices the raw sum satisfies \[
 W^*_i\ge d_{i_0} R/2-O_A(bM d_i R)\gtrsim d_i R
\] by (2), (6) and \(d_i\asymp d_{i_0}\). Indeed the delayed indices are between \(s_0\) and \(u\), and \(u+M<s\). Also \(W_i\ge W^*_i/d_i\) there by nonnegativity. Sum \(C_i\) up to \(i_0\) and \(W_i\) afterwards in that interval. The total is at least a fixed multiple of \(MR\). Each entry in the interval has bounded total weight. Contributions from before \(u+1\) cost only \(O_A(R\sum lP_l)=O_A(R)\), since the earliest contributing index is at least \(s_0\). Thus the entries in the interval sum to at least a constant times \(MR\). This gives the stronger estimate.

For any fixed \(L>0\), terms with \(j-k\ge2+L/b\) contribute at most \(bH/L\) to \(T\). By (6) the rest cost \(O_A(bR(3+L/b)^2)\). Along subsequences with \(b\) bounded away from zero this is \(o(bH)\) by \(H\gtrsim jR\). Along subsequences with \(b\to0\) it is \(o(bH)\) by the stronger estimate and \(jb\to\infty\). Sending \(L\) to infinity proves the claim.

\subsection{Completing the induction}

We have \[
 \sum_{k=0}^{j-1}|L_{u+k}|\lesssim T,\qquad E_{s-1}\lesssim T .
\] For the sum, each retained position \(u+i\) contributes at most \(V_i\) times a convergent sum with terms \(O_A((k-i+1)^{A-1}j^{i-k})\), by (1). Earlier terms cost \(o_K(F/b)\) and \(F/b=V_1\). For the history use \(B_{u+i}\asymp1\) when \(s_0>0\), plus the tail \(10^{1-j}E_u\). At \(s_0=0\) the history is bounded and \(T\gtrsim j\).

Assume positivity from \(Y_1\) through \(Y_{2j-3}\), and use tildes for \(W,L\) in the new sign. In summing (2) the total possible positive contribution of the normalized short errors is \(O_A(F/j^2)\). Only the preceding run can contribute positively. In fact its absolute contribution is bounded by a constant times \[
 \sum_{k\ge0}\sum_{h\ge1}p_{h+k}(h+k)^2 h F/j^2
\] using (6), with \(Z_h\) entering at time \(s+k\). For \(0\le i\le j-3\), the tail bound at \(s-1\) gives \[
 \widetilde L_{s+i}\ge c_A Y_i-O_A(T j^{-i-1})
\] with \(c_A>0\) by (1), since \(s\ge j\). Starting with \(\widetilde W_{s-1}\le0\), the second line of (2) now yields \[
 0<\widetilde W_{s+2j-3}
 \le O_A(bT)-c_A b\sum_{i=0}^{j-3}Y_i
 \le O_A(bT)-c'_A b^2 H<0 .
\] Here \(F\le bT\). In (5) the weights after summation are \((j-k-2)_+\), except that the weight at zero is \(j-3\) instead of \(j-2\). This proves the upper length bound and closes the induction. Every zero is a run start and has the stated strict successors. \(\square\)

\clearpage
\chapterhead{above-unit}{An open neighborhood of the ordered point}{An open neighborhood of the ordered point}
Take integers \(j\ge2,\ n\ge0\), an exponent \(a>0\) and a scale \(\lambda\ge0\). Use the rows \[
 Q_n(y)=[z^n]\left(1-X_\lambda(z)-y z^j U_j(\lambda z)\right)^{-a},
 \quad X_\lambda(z)=\sum_{h=1}^{j-1}\lambda^{h-1}z^h/h!,\quad
 U_j(v)=\sum_{r\ge0}j!v^r/(j+r)! .
\] In the Gamma model \(a=\lambda=\kappa\) and \(y=t\kappa^{j-1}/j!\). A comparison means that both rows have the full number of simple negative roots and strictly interlace, with the later rightmost root farther right. Use the empty-root convention on constants.

\textbf{\color{sea}Theorem.} For each fixed \(A\ge1\) there is a finite \(N(A)\) such that every pair \(Q_n,Q_{n+k}\) with \(n\ge N(A)\) and \(1\le k\le j\) passes the comparison, simultaneously for every \(j\ge2\) and every point of \[
                  99/100\le a\le A,\qquad 0\le\lambda\le101/100.         \tag{1}
\] In particular for all sufficiently large cutoffs, depending only on \(A\), the rectangle has strict windows in \textbf{every} row.

\textbf{\color{sea}Corollary.} There is an absolute \(\eta>0\) such that for \(0<\kappa\le1+\eta\) all Gamma rows, simultaneously at all thresholds, have simple negative roots with the full strict window. The assertion even holds for independent parameters in an open neighborhood of \((1,1)\). In the rectangle (1) for rational \(A\), the set passing all comparisons is relatively open and semialgebraic over the rationals. The same holds if one tests only adjacent comparisons or only simple negative roots. On \(0<\kappa\le101/100\), each of the three diagonal sets is a finite union of relatively open intervals with real algebraic endpoints.

Earlier work gave a \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/first-edge-separation/ordered/full-next-strips.md}{common neighborhood through degree thirteen} for the individual Gamma rows and a \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/partition-zeros/ordered/finite-reduction.md}{finite reduction} on the triangle below one. For the separate ordered results and their sources see the \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/partition-zeros/ordered/all-orders.md}{ordered synthesis}. The extension here allows arbitrarily high degrees and all the comparisons, including independent changes of the scale and the exponent.

The row floor in this result is existential. The number \(101/100\) is a bound for the uniform eventual result. The all-row conclusion uses an unspecified \(\eta\).

\subsection{Common negative marks at large cutoffs}

For a fixed exponent start at \(\lambda=0\), where the \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-ten/ordered/rod-exponent-strip.md}{rod recurrence} proves every comparison. Vary \(\lambda\) continuously in (1). Every coefficient through degree \(\lfloor n/j\rfloor\) is strictly positive by expansion, using only terms of sizes 1 and \(j\) if necessary. For any fixed pair, the first loss forces a common negative mark. Escape to zero or infinity is impossible. Even a collision in just one row traps a root of the other row.

Suppose such marks exist along \(j\to\infty\). Necessarily \(n\ge j\). Choose \(\rho\) by \(X_\lambda(\rho)=1\). Use \(X(z)=X_\lambda(\rho z),\ U(z)=U_j(\lambda\rho z)\) and \(b=-y\rho^j>0\). If \(jb\to\infty\) on a subsequence the \hyperref[ch:above-large]{delayed recurrence} excludes the common mark for \(a\ge1\). For \(.99\le a\le1\) use the \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/partition-zeros/ordered/gamma-large.md}{unit-exponent recurrence} with the following details. Its coefficient and propagation estimates require only \(.69\le\rho\le1,\ \lambda\rho\le\min(.7,a)\), which hold here. The use of \(\lambda/a\le1\) in the first change of sign can be avoided. In the notation of that proof, for every initial \(u\ge0\), \(B_u/B_{u+1}\le1/.99\) by its (1), \(C_u/C_{u+1}\le1/.69\), and \(E_u\le3\). By (4) there \(S_0/F\le1.5\) for large \(j\), including at zero. The two main terms in units of \(F\) are at least 1 and \(.99\cdot .69\). Subtracting the bounds in its (6) and the tail loss gives \(f_1/F>.47,\ f_2/F>.55\), total negative tail below \(.026F\) from index three and \(\sum_{k\ge1}S_k<.68 F\) over the range there. These imply (7). In the subsequent backward estimate at \(u=0\), the original inequality \(F\ge .69^3 a\) uses only \(B_1/B_0\ge a\). The remaining estimates use the same coefficient bounds.

In the remaining case take \(jb\le B\).

If \(n/j\to\infty\), use the \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/partition-zeros/ordered/gamma-poles.md}{bounded-exponent contour argument}. The upper scale 1 there enters the \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/partition-zeros/ordered/poles.md}{pole estimates} only through \(\rho\le1,\ \lambda\rho\le3/4\) and the resulting bounds for the weights and their analytic series. Here \(\lambda\rho\le .7\) for large \(j\), by the first five terms at \(.7\), as in the delayed recurrence. The local limits and the horizontal and outer estimates of the contour argument are therefore unchanged. That argument already allows every bounded positive exponent and arbitrarily small \(k/j\).

It remains to consider bounded \(n/j\). Apply the \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/partition-zeros/ordered/gamma-finite-delay.md}{bounded-length expansion}, for which we give the parameter details. Along a subsequence let \(a\to a_0\in[99/100,A]\), \(n/j\to x\), \((n+k)/j\to y_0\), and \(\beta=jbU(1)/\mu\to u\), where \(H=(1-X)/(1-z)\), \(\mu=H(1)\). Write \(d_m(p)=(p)_m/m!\). For a row index \(l\) between the two indices, normalize its value by \(\rho^l\mu^a/d_l(a)\). The unsigned term of mark degree \(q\ge0\) in this normalized sum at \(y=-b/\rho^j\) equals \[
 \frac{\mu^a d_q(a)b^q}{d_l(a)}
 [z^{l-jq}]\, U^q H^{-a-q}(1-z)^{-a-q}.                           \tag{2}
\] Only boundedly many terms occur. The factor \(U^q H^{-a-q}\) is uniformly bounded and analytic on a disk of radius greater than one, since \(|H-1|\le .62\) on \(|z|\le1.01\). The convolution estimates (1), (2) of the bounded-length proof hold for any bounded range of the powers used here. In its estimate (2), \(d_{m-r}(a)/d_m(a)\le1\) for \(a\ge1\). Below one use the original bound.

For \(l/j\to v\ge1\) the signed sum therefore tends to \[
 Y_{a_0}(v,-u)=1+\sum_{1\le q<v}\frac{(-u)^q}{q!}
                        v^{1-a_0}(v-q)^{a_0+q-1}.
\] An entering \(q\ge1\) term with \(l-jq\ge0\) and \(v=q\) is \(O(((l-jq+1)/j)^{a+q-1})=o(1)\). Thus \(x>1\) and \(u>0\) are necessary. If \(y_0>x\), the \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-nine/ordered/proportional-cutoffs.md}{continuum window} precludes simultaneous zeros since \(y_0\le x+1\). If \(y_0=x\), the exact difference formula (4) of the bounded-length proof applied to (2) gives, after multiplying the forward difference by \(j\), the limit \[
 -u\frac{(x+a_0-1)(x-1)^{a_0-1}}{x^{a_0}}\,
                       Y_{a_0}(x-1,-u)\ne0
\] at any zero of \(Y_{a_0}(x,-u)\). Indeed the entering exponent in the second term of that difference formula is \(a+q-2\) when \(x=q\ge2\), hence at least \(99/100\). The derivative identity and strict continuum window give nonvanishing, taking \(Y=1\) through length one. The convergence holds along every intermediate index, so all those differences have one strict sign. This proves the all-row assertion for sufficiently large cutoffs.

\subsection{Fixed cutoffs}

We need eventual comparisons only for the finitely many remaining cutoffs. Fix any \(j\ge2\). At small \(\lambda\) use the \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-ten/ordered/rod-exponent-strip.md}{small-scale strip} for bounded exponents. Thus we may restrict to a compact subinterval of \((0,101/100]\). Assume common negative marks for \(n\to\infty\) and pass to limits of both parameters and the negative mark in the extended real line, holding \(k\) fixed.

If the mark tends to \(-\infty\), the \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-ten/ordered/exterior-interlacing-window.md}{exterior window} excludes a common zero at every fixed \(j\), with both independent parameters in compact positive intervals. In that notation the scale is \(\kappa=\lambda\), the mark is \(y j!\lambda^{1-j}\) and the exterior variable is \(\lambda(-y)^{-1/j}\).

For bounded marks we use the \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/partition-zeros/ordered/fixed-shapes.md\#excluding-a-common-negative-mark}{fixed-cutoff exclusion}. Its contour argument requires at the limit either a separated simple positive nearest zero, or a separated pair of nearest zeros counted with multiplicities, double positive or conjugate with upper angle strictly below \(\pi/j\). The gap is only required at the limit. At a double zero the nearby pair consists of positive real zeros or a conjugate pair. The cofactor is nonvanishing on the detours by analytic division and compactness. The one- and two-root exclusions then hold for any bounded positive exponent. We check the geometry for the enlarged scale range.

\begin{itemize}
\tightlist
\item
  For \(j\ge4\) the \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/partition-zeros/ordered/fixed-shapes.md\#geometry-of-the-negative-ray}{circle comparison} and continuation there apply unchanged. The restriction on \(c=1+\lambda\) in that argument is \(1<c<3e/4\), so that \(e^R(1-R/4)=c\) has \(0<R<1\). Here \(c\le2.01<3e/4\).
\item
  For \(j=2\) use the \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-ten/ordered/quadratic-all-shapes-asymptotic.md\#the-nearest-roots-of-the-denominator}{Lambert parametrization} with scale \(\lambda\). For negative marks of magnitude below the fold the positive root argument of \hyperref[ch:two]{threshold two} gives strictly positive coefficients. Such marks cannot occur along the sequence. At the fold the nearest double zero is separated, and above it the nearest pair has upper angle strictly below \(\pi/2\). The fold depends continuously on positive scale and has strictly positive mark magnitude.
\item
  For \(j=3\) the following short modification verifies the same assertions with angle bound \(\pi/3\).
\end{itemize}

\subsection{The third singularity with a larger scale}

Use \(s=\lambda,\ v=sz,\ Y(v)=e^v-1-v-v^2/2\) and the denominator \(D(v)=1-(v+v^2/2)/s+\beta Y(v)\), where \(\beta=-6y/s^3\). Follow \hyperref[ch:three]{the angular construction} with \(p=h e^{i\theta},\ c=\cos\theta,\ 0<\theta<\pi/3\). The upper bound there becomes \[
 h\le h_0\le\sqrt{4+6s}-2<6/5 .
\] The derivative of the argument of \(U_3\) remains positive by the same formula (2), since \(6/5<\pi/2\). The construction, including the endpoint equation \[
 s=h_*+h_*^2/2-(1+h_*)Y(h_*)/Y'(h_*),
\] is therefore valid. At positive \(h\le6/5\), the tilted mean \(U_3'(h)/U_3(h)\) starts at \(1/4\) and has derivative at most \(1/4\), the variance bound for support in \([0,1]\). Thus \(Y'/Y\le3/h+11/20\) and \(2-h-(11/20)h^2>0\) throughout this range. Consequently \(h_*>s\). The endpoint \(\beta_*=(1+h_*)/(sY'(h_*))\) is positive. For \(0<\beta\le\beta_*\), use the positive zero \(r\ge h_*>s\) to factor \(D(rz)/(1-z)\) as in the threshold-three proof. All row values are then strictly positive. For \(\beta>\beta_*\) the angular construction supplies the pair at some \(\theta\) by continuity, with \(\beta\to\infty\) at \(\pi/3\).

To check the remaining modulus gap, factor \[
 D(hz)=(1-2cz+z^2)(1+\tau z)H(z)
\] using any negative zero \(-h/\tau\). It exists by the behavior at \(-\infty\). The \hyperref[ch:three]{divided difference representation} has positive density also for \(h\le6/5\), since \(\operatorname{sinc}(h u\sin\theta)>0\) for \(0\le u\le1\). Thus \(H(z)=\mathbb E e^{htz}\) with \(0\le t\le1\), so \(H\) has positive real part on \(|z|\le1\). Put \(q=\mathbb E t\), \(q_2=\mathbb E t^2/2\le q/2\). The first two coefficients give \[
 2c-\tau=h(1/s+q)>0,\qquad
 2c\tau-1=h^2((1/2-q)/s-q^2+q_2)
                 \le (s/2)(2c-\tau)^2 .
\] Indeed \((1/2-q)/s-q^2+q_2\le1/(2s)\le(s/2)(1/s+q)^2\). If \(\tau\ge1\), we would have \(0<2c-1\le(s/2)(2c-1)^2\) with \(2c-1\le1\) and \(s<2\), impossible. Hence \(\tau<1\). The argument holds also at \(\theta=0\) with repeated nodes. There \(D(h_*)=D'(h_*)=0\) and \((1+\tau)H(1)>0\), so the zero is exactly double. For a bounded sequence of marks that could give zeros, the angles stay away from \(\pi/3\) along compact positive scale ranges: there \(h\to0\), and the numerator \(p+p^2/2-s\) stays away from zero while \(Y(p)\to0\). The limiting factorization therefore has the required strict gap. Taking the largest of the row thresholds for the finitely many cutoffs left after the large-cutoff argument finishes the proof of the theorem.

\subsection{Consequences for the all-row region}

For rational \(A\ge1\), the only remaining tests in (1) have \(2\le j\le n<N(A)\). Each is an open condition relative to the rectangle and is semialgebraic over the rationals by the \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/partition-zeros/ordered/finite-reduction.md}{finite reduction}. The same proof works separately for all rows and for adjacent comparisons. By the \hyperref[ch:unit-theorem]{unit theorem} the ordered point passes every one of these tests. Taking \(A=2\) gives a full neighborhood of \((1,1)\) and an extension of the entire unit diagonal. Combining with the unit interval gives the stated diagonal conclusions. \(\square\)

\clearpage
\chapterhead{unit-edge}{Near the first root to arbitrary order}{Near the first root to arbitrary order}
Use the notation of the \hyperref[ch:gamma-fold]{common interval theorem}. Put \[
 X(z)=\sum_{m=1}^{j-1}\lambda^{m-1}z^m/m!,\qquad
 Y(z)=z^j\sum_{m\ge0}\frac{j!(\lambda z)^m}{(j+m)!},\qquad
 D_b=1-X+bY .
\] For \(n>0\) and a fixed nonnegative integer \(d\) consider \[
 P_{n,d}(b)=(-\partial_b)^d[z^n]\frac{D_b^{-a}-1}{a}.
\] At \(a=0\) use \(-\log D_b\). At \(a=\lambda>0,\ d=0\), this is the \hyperref[ch:unit-theorem]{Gamma row} in the positive coordinate \(b=-a^{j-1}t/j!\), up to a positive constant. Write \(b_{n,k}\) for the \(k\)-th smallest positive real zero, with \(d\) fixed throughout.

Let \(r\) be the maximizer defining \(b_*=(X(r)-1)/Y(r)\), and set \[
 \alpha=a+d,\quad N=n/j,\quad h=e/j,\quad
 \gamma=\frac{r^2D_{b_*}''(r)}{2j^2},\quad c=\frac{\gamma}{Y(r)},
 \qquad
 L=\frac{d\,rY'(r)}{jY(r)}-\frac{\alpha(j+1+\lambda r)}{3j}.
\] Let \(\xi_k\) be the \(k\)-th positive zero of \[
 \Phi_\alpha(T)={}_0F_1\!\left(;\alpha+\tfrac12;-T^2/4\right).
\] Thus \(\xi_k\) is the \(k\)-th positive zero of \(J_{\alpha-1/2}\). Two special cases are \(\Phi_0(T)=\cos T\) and \(\Phi_1(T)=\sin T/T\).

\textbf{\color{sea}Theorem.} Fix \(j\ge2\) and \(0<A_{\max}<\infty\). All estimates are uniform in \textbf{independent} \(0\le\lambda\le1,\ 0\le a\le A_{\max}\), in the integer shifts \(1\le e\le j\) and in the indicated ranks. Both rows in a comparison use the same \(j,a,\lambda,d\). There is \(\epsilon>0\) such that for large \(N\) the first \(\lfloor\epsilon N\rfloor+1\) positive roots exist and are simple. For \(1\le k\le\epsilon N\), \[
\begin{aligned}
 b_{n,k}-b_* &=
 \frac{c\xi_k^2}{N^2}
 \left[1+\frac{2L}{N}+O\!\left((k/N)^2\right)\right],\\
 b_{n,k+1}-b_{n,k} &=
 \frac{c(\xi_{k+1}^2-\xi_k^2)}{N^2}
 \left[1+\frac{2L}{N}+O\!\left((k/N)^2\right)\right],\\
 b_{n,k}-b_{n+e,k} &=
 \frac{2hc\xi_k^2}{N^3}
 \left[1+\frac{3L-3h/2}{N}+O\!\left((k/N)^2\right)\right].
                                                               \end{aligned}\tag{1}
\] In particular these are relative asymptotics for every \(k=o(N)\). The leading constants at fixed rank in the original row index are \(r^2D_{b_*}''(r)\xi_k^2/(2Y(r))\) for \(n^2(b_{n,k}-b_*)\) and \(e r^2 D_{b_*}''(r)\xi_k^2/Y(r)\) for \(n^3(b_{n,k}-b_{n+e,k})\). For \(d=0\) the first correction in the location is equivalent to replacing \(n\) by \(n+a(j+1+\lambda r)/3\) in the leading term.

More generally, for every integer \(m\ge0\) there are coefficients \(B_{\ell,k}\) independent of \(n,e\), with \[
 B_{0,k}=c\xi_k^2,\quad B_{1,k}=2L c\xi_k^2,\qquad
 |B_{\ell,k}|\le C_\ell c\,\xi_k^{2+\ell}.
\] For \(1\le k\le\epsilon_m N\) and large \(N\), \[
\begin{aligned}
 b_{n,k}&=b_*+\sum_{\ell=0}^m B_{\ell,k}N^{-2-\ell}
                 +O_m\!\left(c\xi_k^2 N^{-2}(k/N)^{m+1}\right),\\
 b_{n,k}-b_{n+e,k}
 &=\sum_{\ell=0}^m B_{\ell,k}
          \big[N^{-2-\ell}-(N+h)^{-2-\ell}\big]
                 +O_m\!\left(hc\xi_k^2 N^{-3}(k/N)^{m+1}\right).    \end{aligned}\tag{2}
\] The companion \hyperref[ch:unit-edge-uniform]{uniform cutoff argument} allows all \(j\ge2\) simultaneously, with constants depending only on \(A_{\max},d\) and the order. In particular the factor \(h\) in the second error is retained even when \(e=1\) and \(j\) grows arbitrarily fast compared with \(N\).

\subsection{Earlier results}

At \(a=\lambda=1\), \href{https://github.com/ProgramComputer/open-math-research/blob/1bbb9d75ce0c8d1917d1b019fa155a6e85e948df/topics/ordered-large-blocks/sharp-edge.tex\#L119-L164}{ProgramComputer, fixed version, lines 119--164} gives the fixed-\(j\) lower-edge constant with \(q=j!b\), the initial positive fraction of simple roots and their consecutive interlacing. Its \href{https://github.com/ProgramComputer/open-math-research/blob/1bbb9d75ce0c8d1917d1b019fa155a6e85e948df/topics/ordered-large-blocks/sharp-edge.tex\#L166-L189}{derivative theorem} already gives the Bessel constants for every fixed \(d\) there. \href{https://doi.org/10.5281/zenodo.24575152}{Schubr, edition 1} uses pole phases for the ordered window. For \(j=2,\ \lambda=0,\ \alpha>0\) the row is proportional to \(b^{(n-2d)/2}C_{n-2d}^{(\alpha)}(1/(2\sqrt b))\) by the \href{https://dlmf.nist.gov/18.12.E4}{Gegenbauer generating function}. Its Bessel limit is classical, by the \href{https://dlmf.nist.gov/18.11.E5}{Jacobi Mehler--Heine formula} of Szegő (1975, Theorem 8.1.1). For fixed \(\alpha>0\) the Jacobi angle expansion of \href{https://dlmf.nist.gov/18.16.E8}{Frenzen and Wong} already uses \(n-2d+\alpha=n+a-d\) in this subfamily. At \(a=1,\ d=0\) in this subfamily the exact answer \(b_{n,k}=1/(4\cos^2(k\pi/(n+1)))\) checks the shift in (1). For \(j=2,\ d=0\) on compact positive parameter intervals, the \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-ten/ordered/quadratic-two-edges.md}{two-edge theorem} gives all three leading terms of (1) at fixed rank. For fixed \(j\ge2,\ a>0,\ 0\le\lambda\le1\) and \(d=0\), combining the earlier \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-ten/ordered/large-fixed-shape-small-cutoffs.md\#an-exact-count-near-a-separated-quadratic-fold}{separated fold lemma} with separation in the \hyperref[ch:gamma-fold]{positivity theorem} already yields the fixed-rank leading term in the location. The \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/partition-zeros/ordered/gamma-poles.md}{bounded-exponent contour lemma} supplies the logarithmic normalization, the scaled Hankel identity and a shift-preserving outer contour estimate. We use these ingredients below. For fixed parameters, the expansion into Bessel functions for two coalescing singularities has a classical antecedent in \href{https://doi.org/10.1007/s00365-004-0562-9}{Wong and Zhao (2005)}, also described in their \href{https://arxiv.org/pdf/2204.09305\#page=9}{survey}. The extra conclusions are the common expansion through zero shape, the simultaneous rank range and the error for the difference of two close rows. No assertion on the far edge is needed.

\subsection{Local coordinates}

The \hyperref[ch:gamma-fold]{common interval theorem} gives strict positivity of \(P_{n,0}\) on \([0,b_*]\). For \(d\ge1\), \[
 P_{n,d}=(1+a)_{d-1}[z^n]Y^d D_b^{-\alpha}
\] is also strictly positive there for \(n\ge jd\). At the endpoint the double zero \(r\) is the unique zero of minimum modulus. In the coordinate \(w=j\log(z/r)\) this leaves, for small positive \(\eta\), only that double zero in \(\Re w\le 2\eta\) in one period. For fixed \(j\), \(\eta\) can be chosen uniformly by compactness in \(\lambda\), continuity of \(r\), and analytic division at the double zero.

There are even analytic functions \(b(\tau),u(\tau)\) such that the two zeros are \(w=u(\tau)\pm i\tau\) and \[
 b(\tau)=b_*+c(\tau^2+O(\tau^4)),\qquad u(\tau)=O(\tau^2).
                                                               \tag{3}
\] Indeed \(((X-1)/Y-b_*)/c\) evaluated at \(re^{w/j}\) is \(-w^2+O(w^3)\). Invert the analytic square root of its negative and evaluate the inverse at \(\pm i y\). The half-difference divided by \(i\) is odd with derivative 1. Invert it to take \(\tau\) as parameter, and take the half-sum as \(u\). This is the local phase construction of the ordered edge. In particular \(b\) is strictly increasing for small positive \(\tau\).

Write \(\sigma=r e^{u(\tau)/j},\ v=w-u(\tau)\) and \[
 f(v,\tau)=D_{b(\tau)}(\sigma e^{v/j})/\gamma
          =(v^2+\tau^2)H(v,\tau),\qquad
 C(v,\tau)=\left(\frac{Y(\sigma e^{v/j})}{Y(\sigma)}\right)^d .
\] Here \(H(0,0)=1\). On a common small bidisk \(H,C\), their reciprocals and all fixed derivatives on smaller bidisks are bounded. Define \[
 A(v,\tau)=C(v,\tau)\left(\frac{H(v,\tau)}{H(0,\tau)}\right)^{-\alpha}
          =\sum_{\ell\ge0} A_\ell(\tau)v^\ell .
\] Then \(A_0=1\), each \(A_\ell\) is even in \(\tau\), and \((A-1)/\alpha\) is uniformly bounded on a smaller bidisk, using continuity at \(\alpha=0\) where \(d=0\). Moreover \[
 A_1(0)=L .
\] Indeed \(H_v(0,0)=f_{vvv}(0,0)/(3f_{vv}(0,0))\), and the differential identity for \(D\) in the common interval theorem gives \(D'''_{b_*}(r)/D''_{b_*}(r)=\lambda+(j-2)/r\).

\subsection{Two rows on a single contour}

Put \(T=N\tau,\ M=N+h,\ p=M/N\). Allow \(h=0\) as well. On a vertical line to the left of the zeros, upward over one period, normalize the coefficient as \[
 F_h(T)=\frac{\Gamma(1+2\alpha)H(0,\tau)^\alpha}{2 M^{2\alpha}}
 \frac1{2\pi i}\int e^{-Mv}
       \frac{\partial_v(C f^{-\alpha})}{\alpha}\,dv.             \tag{4}
\] For \(\alpha=0\) use \(-f_v/f\). This equals the row evaluated at \(b(\tau)\) times a nonvanishing analytic factor. Indeed integration by parts gives the positive multiplier \(M\) of the undifferentiated integral since \(Mj\) is integral. Apply Cauchy\textquotesingle s formula at \(z=\sigma e^{v/j}\), with the branch chosen at the origin. At zero exponent take the limit after differentiation. This is the \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/partition-zeros/ordered/gamma-poles.md\#the-contour-identity}{differentiated contour identity} with the additional analytic numerator for mark derivatives.

Move the contour to \(\Re v=\eta\), detouring around the two rightward cuts. Choose \(\eta\) small enough that the detours lie in the bidisk above. For real \(\tau\) the factorization of the powers matches on the negative real \(v\)-axis, where \(f\), \(H\) and \(v^2+\tau^2\) are positive. It then matches on the detours by continuation, including complex \(\tau\) by continuing from a fixed negative \(v\) to the left of both zeros. On the outer vertical pieces, excluding the detours, the integral in (4) is \(O(e^{-\eta N})\), and its difference from the integral at \(h=0\) is \(O(h e^{-\eta N})\). For fixed \(j\) these follow by boundedness on a compact line and \(|e^{-hv}-1|\le C h\). The common endpoint branches cancel at the top and bottom by periodicity. The proof below uses precisely these two outer estimates, with any fixed exponential rate.

For \(\ell\ge0\) put \[
 W_\ell(T)=
  \left.(-\partial_q)^\ell\{q^{2\alpha-1}\Phi_\alpha(qT)\}\right|_{q=1}.
\] For fixed \(m\ge0\) we claim \[
\begin{aligned}
 F_h(T)&=\sum_{\ell=0}^m
       M^{-\ell} A_\ell(T/N) W_\ell(pT)+E_h(T),\\
 |E_h(T)|&\le C_m V^{-\alpha}(V/N)^{m+1},\\
 |E_h(T)-E_0(T)|&\le C_m (hV/N)V^{-\alpha}(V/N)^{m+1},           \end{aligned}\tag{5}
\] where \(V=1+|T|\), \(0\le\Re T\le\delta N,\ |\Im T|\le1/4\), for sufficiently small fixed \(\delta>0\).

To see this put \(s=Nv,\ Q=s^2+T^2\). On the detours the integrand including differential, apart from the common factor \(\Gamma(1+2\alpha)p^{-2\alpha}/(4\pi i)\), becomes \[
 e^{-ps}\left[-2s Q^{-1-\alpha} A(s/N,\tau)
             + Q^{-\alpha}\frac{A_v(s/N,\tau)}{\alpha N}\right]ds .
                                                               \tag{6}
\] For \(\Re T\le4\) take one rectangular detour enclosing both rays, with left edge \(\Re s=-7\) and sides \(\Im s=\pm7\). Otherwise take separate detours centered at \(\pm iT\), each with relative left edge \(-1\) and sides at relative heights \(\pm1\). The sides stop at \(\Re s=N\eta\). On either type of detour \[
 |Q| \ge c_0 V,\qquad |s|/|Q|\le C_0,\qquad
 |s|\le C_0(V+\max(\Re s,0))
\] for absolute positive constants. These follow from the distances to the two points \(\pm iT\). Replace \(A\) by its degree \(m\) Taylor polynomial in \(v\) and \(A_v\) by the derivative thereof. The errors before the factors in (6) are bounded by \(C_m\alpha |v|^{m+1}\) and \(C_m\alpha |v|^m\), respectively. Integrating against the exponential gives the first error bound in (5). In the difference only \(p^{-2\alpha}e^{-ps}\) changes. Its change is at most \(C(h/N)(1+|s|)e^{-\Re s}\), giving the second error bound. Extending the polynomial terms to infinite rays incurs exponentially small errors with the same difference bound, as do the outer pieces.

For the constant term the \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/partition-zeros/ordered/gamma-poles.md\#the-scaled-hankel-integral}{scaled Hankel identity} gives \[
 \frac1{2\pi i}\int e^{-ps}(-2s)Q^{-1-\alpha}\,ds
   =\frac{2p^{2\alpha}}{\Gamma(1+2\alpha)}\Phi_\alpha(pT).
\] The imaginary argument of the moment generating function in that identity gives our characteristic function. The identity continues to the stated complex neighborhoods by analyticity. The sum of the two separate integrals equals the common one by deformation. The \(\ell\)-th term in (6) uses \(\partial_s(s^\ell Q^{-\alpha})/\alpha\). Integration by parts therefore applies \(p(-\partial_p)^\ell\) to the last display divided by \(p\). After normalization this gives exactly \(p^{-\ell} W_\ell(pT)\). The identity at zero exponent follows by continuity using the bounds for \((A-1)/\alpha\). This proves (5).

\subsection{Uniform rank labels}

The positive zeros of \(\Phi_\alpha\) are simple, satisfy \(\xi_k\asymp k\) and have consecutive gaps bounded above and away from zero, uniformly for \(0\le\alpha\le A_{\max}+d\). We give the estimates used to count the rows. The beta integral or its series gives \(\Phi_\alpha''+(2\alpha/T)\Phi_\alpha'+\Phi_\alpha=0\). On \(T\ge1\) let \(y=T^\alpha\Phi_\alpha(T)\). Then \[
 y''+\left(1+\frac{\alpha(1-\alpha)}{T^2}\right)y=0 .
\] The logarithmic derivative of \(y^2+(y')^2\) in modulus is bounded by \(|\alpha(1-\alpha)|/T^2\). The energy at 1 is bounded above and away from zero by compactness and ODE uniqueness. The phase of \(y'+iy\) has derivative \(1+O(T^{-2})\), giving the large zero and gap bounds. On the remaining compact interval use simplicity and \(\Phi_\alpha(0)=1\). The same equation along short vertical segments bounds \(y,y'\) and every fixed derivative in the strip where \(\Re T\ge1\). On \(|T|\le2\) use the entire series for \(\Phi_\alpha\) and its derivatives directly, with bounds uniform in \(\alpha\). Consequently \(|W_\ell(T)|\le C_\ell V^{\ell-\alpha}\). The function \(|\Phi_\alpha|\) is bounded below by \(c_1 V^{-\alpha}\) on circles of a sufficiently small common radius \(s_0<1/8\) about the positive zeros, by Taylor\textquotesingle s formula and the energy bound. In fact the linear Taylor term dominates the remaining terms on those circles and the same holds at every smaller radius. This lower bound also holds on the real half-axis outside the disks, by the phase estimate and compactness.

Use (5) first with \(m=0,\ h=0\). For small \(\delta\), Rouché\textquotesingle s theorem gives one simple zero per complete disk up to \(\Re T=\delta N\), real by conjugation. Outside the disks on the positive axis there is no earlier zero. Positivity up to \(b_*\) and (3) identify the ranks. On a circle centered at \(\xi_k\) we may use the same lower bounds for \(\Phi_\alpha(pT)\) by decreasing \(\delta\), since \(|pT-T|\le V/N\). The row \(n+e\) also has exactly its \(k\)-th zero in this disk, by the same count in its own coordinate \(pT\) and the \(O(V/N)\) bound on the distance to the corresponding center from (5).

\subsection{A coefficient rule and the paired remainder}

For a small complex \(x\), take the unique zero \(T_{m,k}(x)\) near \(\xi_k\) of \[
 \mathcal R_m(T,x)=\sum_{\ell=0}^m x^\ell A_\ell(Tx) W_\ell(T).
\] It is analytic for \(|x|\le c_m/\xi_k\) by the circle bounds, Rouché\textquotesingle s theorem and simplicity, with \(c_m>0\) small. Set \[
 \mathcal B_{m,k}(x)=b(xT_{m,k}(x)),\qquad
 B_{\ell,k}=[x^{2+\ell}]\mathcal B_{m,k}(x)\quad(0\le\ell\le m).
                                                               \tag{7}
\] Increasing \(m\) preserves these coefficients by the implicit equation. The coefficient bound preceding (2) follows from \(|\mathcal B_{m,k}(x)-b_*|\le Cc\,\xi_k^2|x|^2\) and Cauchy\textquotesingle s inequality. Since \(W_1(\xi_k)=-\xi_k\Phi_\alpha'(\xi_k)\), \(T_{1,k}'(0)=L\xi_k\), which gives the first two coefficients.

Write \(R_h=\mathcal R_m(pT,1/M)\) on the common circle about \(\xi_k\). Both \(R_h\) and \(R_0\) have modulus at least a constant times \(\xi_k^{-\alpha}\). Their difference is \(O_m((h\xi_k/N)\xi_k^{-\alpha})\) by the derivative bounds for \(W_\ell\), as \(pT/M=T/N\). As for the rows, by decreasing \(\epsilon_m\) the zero \(T_{m,k}(1/M)/p\) is the unique zero of \(R_h\) inside the common circle. Hence on this circle (5) gives \[
\begin{aligned}
 |\log(F_h/R_h)|&\le C_m(\xi_k/N)^{m+1},\\
 |\log(F_h/R_h)-\log(F_0/R_0)|
       &\le C_m(h\xi_k/N)(\xi_k/N)^{m+1}.
\end{aligned}
\] Take the branches near 1. By the argument principle and integration by parts, \[
 b_{n+e,k}-\mathcal B_{m,k}(1/M)
    =-\frac1{2\pi i}\oint \frac{b'(T/N)}{N}\log(F_h/R_h)\,dT .
                                                               \tag{8}
\] The derivative factor is \(O(c\xi_k/N^2)\). In particular subtraction at the two rows gives the paired error asserted in (2) before the Taylor expansion of \(\mathcal B_{m,k}\). For the Taylor tail use the circle \(|x|=c_m/\xi_k\) in (7) and restrict \(\xi_k/N\le c_m/2\). The tail after degree \(m+2\) is \(O_m(c\xi_k^2 N^{-2}(\xi_k/N)^{m+1})\) on \([1/(N+h),1/N]\), with derivative bounded by \(N\) times this order there. The interval has length at most \(h/N^2\), proving (2). In particular \(m=1\) gives the location and row difference in (1).

For the within-row gap use (8) with \(m=1,h=0\) before truncating \(b\). Cauchy\textquotesingle s bound on \(T_{1,k}-\xi_k\), bounded by \(s_0\) on \(|x|\le c_1'/\xi_k\), gives \[
 b_{n,k}=b\left(\frac{\xi_k}{N}(1+L/N)\right)
               +O\left(\frac{c\xi_k}{N^2}(\xi_k/N)^2\right).
\] Subtract at consecutive ranks and use \(b'(\tau)=2c\tau+O(c\tau^3)\) from (3) and the uniform gap bounds. This proves the middle line of (1). \(\square\)

\textbf{Logarithmic endpoint.} When \(a=d=0\), every \(A_\ell\) for \(\ell\ge1\) vanishes. For \(1\le k\le\epsilon N\) and some \(\nu>0\) one has \[
 b_{n,k}=b(\xi_k/N)+O(c\,\xi_k N^{-2}e^{-\nu N}),
 \qquad \xi_k=(k-\tfrac12)\pi .
\] Subtracting the corresponding expressions for rows \(n,n+e\) leaves an error \(O(hc\,\xi_k N^{-2}e^{-\nu N})\). Indeed (4) now uses the meromorphic function \(-f_v/f\). The two residues give \(\cos(pT)\) exactly in the normalization of (4), including the limiting double root. Only the outer vertical line remains. The two outer bounds give the asserted errors by (8) with \(m=0\), since the denominators \(\cos(pT)\) stay away from zero on the common circles.

\clearpage
\chapterhead{unit-edge-uniform}{Uniformity in cutoff, rank and shape}{Uniformity in cutoff, rank and shape}
\textbf{\color{sea}Theorem.} In the \hyperref[ch:unit-edge]{finite-edge expansion}, (1), (2) and the logarithmic endpoint estimate hold with the constants, the positive rank fractions and the lower bounds on \(N=n/j\) independent of every integer \(j\ge2\). In particular, for fixed derivative order \(d\), arbitrary \(0\le a\le A_{\max},\ 0\le\lambda\le1,\ 1\le e\le j\), as both \(j\) and \(N\) tend to infinity, \[
\begin{aligned}
 \frac{N^2}{\xi_k^2}\left(\frac{b_{n,k}}{b_*}-1\right)&\longrightarrow\tfrac12,\\
 \frac{N^2(b_{n,k+1}-b_{n,k})}{b_*(\xi_{k+1}^2-\xi_k^2)}
                                      &\longrightarrow\tfrac12,\\
 \frac{N^3(b_{n,k}-b_{n+e,k})}{h b_*\xi_k^2}&\longrightarrow1
\end{aligned}
\] for all \(k=o(N)\), without a comparison between \(j\) and \(N\). Here \(h=e/j,\ \xi_k\) depends on \(a+d\), and each displayed error is \(O(j^{-1}+N^{-1}+(k/N)^2)\).

The ordered case \(a=\lambda=1,\ d=0\) has an earlier \href{https://github.com/ProgramComputer/open-math-research/blob/1bbb9d75ce0c8d1917d1b019fa155a6e85e948df/topics/ordered-large-blocks/joint-inner-zeros.md\#L3-L23}{joint inner-edge theorem of ProgramComputer}. It gives the fixed-rank constant \(\pi^2 k^2/2\) in the centered normalization \(q=j! b\) with divisor \(1+q_*\), and treats consecutive order and competing complex roots. Since \(q_*\to\infty\), the first limit here agrees at that point. Its \href{https://github.com/ProgramComputer/open-math-research/blob/1bbb9d75ce0c8d1917d1b019fa155a6e85e948df/topics/ordered-large-blocks/joint-inner-zeros.md\#L25-L42}{logarithmic rescaling} also yields the same limiting denominator. Differentiating the earlier \href{https://github.com/ProgramComputer/open-math-research/blob/1bbb9d75ce0c8d1917d1b019fa155a6e85e948df/topics/ordered-large-blocks/joint-inner-zeros.md\#L163-L172}{locally uniform sinc limit} in the scaled mark and using the zero count as in the \href{https://github.com/ProgramComputer/open-math-research/blob/1bbb9d75ce0c8d1917d1b019fa155a6e85e948df/topics/ordered-large-blocks/sharp-edge.tex\#L177-L189}{fixed-cutoff derivative argument} also gives the ordered fixed-rank constants at fixed \(d\). The \href{https://github.com/ProgramComputer/open-math-research/blob/1bbb9d75ce0c8d1917d1b019fa155a6e85e948df/topics/ordered-large-blocks/joint-inner-zeros.md\#L75-L139}{analytic phase in that proof} retains the adjacent-row scale and implicitly permits expansion to higher orders for the original ordered rows. The \href{https://github.com/ProgramComputer/open-math-research/blob/1bbb9d75ce0c8d1917d1b019fa155a6e85e948df/topics/ordered-large-blocks/growing-outer-ranks/compact-start.md\#L3-L7}{ordered compact-interval argument} continues the pole count farther. Our assertions concern the positive real roots in \(b\). For the diagonal unit shapes the \hyperref[ch:unit-theorem]{all-row theorem} already identifies the whole spectrum.

\subsection{The common double-zero neighborhood}

Only the local geometry and the two outer estimates in the proof of the finite-edge expansion used fixed \(j\). We verify their uniform versions for large \(j\). All bounds below allow the indicated independent shape and scale ranges.

Let \(\rho\) solve \(X(\rho)=1\) and put \(U(z)=Y(z)/z^j\). The \hyperref[ch:gamma-fold]{double-zero identities} give \[
 b_*r^j=\frac rj\left(1+\lambda-
         \frac{(\lambda r)^{j-1}}{(j-1)!}\right),\qquad
 \gamma=\frac{r(1+\lambda)(j-1)}{2j^2}.
\] We have \(r>\rho\ge\log 2\) and \(r\) bounded above by the maximum of the cutoff-two radii on \([0,1]\), since the integral in the double-zero identity increases with \(j\) at fixed radius. Uniformly on bounded disks \(U=1+O(j^{-1})\), with the same error after any fixed positive number of differentiations by Cauchy\textquotesingle s formula. Thus \[
 X(r)-1=b_*Y(r)=\frac{r(1+\lambda)}{j}(1+O(j^{-1})),\qquad
 \frac{c}{b_*}=\tfrac12+O(j^{-1}),\qquad
 L=d-\alpha/3+O(j^{-1}).                                      \tag{1}
\] Since \(X'\ge1\) on the positive axis, \(r-\rho=O(j^{-1})\). The identity \(X'(z)=1+\lambda X(z)-(\lambda z)^{j-1}/(j-1)!\) then gives \(j\log(r/\rho)=1+O(j^{-1})\).

In the local coordinate \(w=j\log(z/r)\), uniformly on compact sets of \(w,y\in\mathbb C\), \[
 \frac{D_{b_*+cy}(re^{w/j})}{\gamma}
       =2(e^w-1-w)+y e^w+O(j^{-1}).                            \tag{2}
\] Indeed \(Y(re^{w/j})/Y(r)=e^w(1+O(j^{-1}))\). Expand \(X\) at \(r\) using the preceding estimates and the bounded second derivative. The error in (2) has the same order under any fixed number of derivatives on smaller compact sets.

For \(y=0\) the only limiting zero in \(\Re w\le0\) is the double zero at zero. Any other one would satisfy \(\int_0^1 e^{sw}\,ds=1\), impossible by the equality condition for the triangle inequality. Zeros of the limiting denominator with \(\Re w\le1,\ |y|\le1\) lie in a bounded disk by its formula. The same boundedness holds for the exact denominator in one principal period. In fact \(|(b_*+cy)Y(re^{w/j})|=O(1/j)\) throughout this half-strip. The \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/partition-zeros/ordered/poles.md\#scaled-denominator}{renewal factor bound} gives \[
 \left|\frac{1-X(\rho z)}{1-z}\right|\ge\tfrac14
     \qquad(|z|\le1.01)
\] for large \(j\). Apply it at \(z=(r/\rho)e^{w/j}\) to any zero. Then \(|1-z|=O(1/j)\), whence \(|w|=O(1)\) in the stated period.

Choose a small circle about zero and then a positive abscissa separating the limiting double zero at \(y=0\) from all other zeros. Compact convergence and Rouché\textquotesingle s theorem leave just two zeros, counted with multiplicity, to its left for all large \(j\) and all sufficiently small complex \(y\). Their neighborhood admits the coordinate construction of (3) in the finite-edge proof with uniform radii. Indeed the normalized inverse mark is \(-w^2(1+O(w))\) with a common analytic bound on a fixed disk by (2). The square root and both inverse maps have derivative 1 at zero and derivatives within \(1/2\) of 1 on smaller fixed disks, so they are injective there and their images contain common disks. Division by \(v^2+\tau^2\) on a fixed surrounding circle shows that \(H\) and its reciprocal have the required uniform bounds through coalescence. The bounds for \(C\) follow from the formula for \(U\). Thus a common small \(\eta>0\) can be used for the line \(\Re v=\eta\) in (4) of the finite-edge proof, decreasing the allowed radius of \(\tau\) once more so both roots stay strictly to its left. On bounded portions of this line \(|f|\) is bounded away from zero by the same compactness argument.

\subsection{Outer estimates with the mark derivative}

We use the \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/partition-zeros/ordered/gamma-poles.md\#uniform-bound-on-the-outer-vertical-pieces}{outer vertical estimate} for the logarithmically differentiated integrand. We record the changes needed for complex \(\tau\) and the extra numerator \(C\). In the notation of the finite-edge proof, on \(v=\eta+i t\) put \(w_0=j\log(r/\rho)+u(\tau)+v\). The \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/partition-zeros/ordered/poles.md\#scaled-denominator}{scaled denominator} gives \[
 f=F+e^{it}R,\qquad
 F=\frac{1-X(\rho e^{w_0/j})}{\gamma},\qquad
 R=\frac{b(\tau)\sigma^j e^\eta}{\gamma}U(\sigma e^{v/j}).
\] For \(T_0\le|t|\le\pi j\), with \(T_0\) sufficiently large, \[
 |F|\asymp|t|,\qquad F'=O(1),\qquad F''=O(1/j),\qquad
 R=O(1),\qquad R'=O(1/j),\quad R''=O(j^{-2}),
\] where primes here denote \(t\)-derivatives. More precisely \(F=w_0 K_0\), with \(K_0,1/K_0=O(1)\) and \(K_0'=O(1/j)\). This follows by factoring \(1-X(\rho z)\) at 1 as above and using \((e^s-1)/s\) at \(s=w_0/j\) in a small fixed neighborhood of \(i[-\pi,\pi]\). The latter factor has no zero there. These bounds allow the bounded complex shift \(u(\tau)\) and complex \(b(\tau)\) in the entire neighborhood. Similarly \(C=e^{idt}C_0(t)\) and \(C_v=e^{idt}C_1(t)\), where both amplitudes are \(O(1)\) with derivatives \(O(1/j)\).

For the integral difference divided by \(h>0\), insert \[
 \frac{e^{-hv}-1}{h}=-v\int_0^1e^{-shv}\,ds .
\] The basic integral uses 1 instead. Thus it suffices to allow a factor \(V=1\) or \(v\) with a frequency \(N+sh\). In \(-C f_v f^{-1-\alpha}\) the argument of the cited estimate applies unchanged after shifting the frequencies by \(d\) and multiplying the amplitudes by \(C_0\). Indeed \(|R/F|\le1/2\) on these tails, \(V/F\) is bounded with derivative \(O(t^{-2}+j^{-1})\) by the formula for \(K_0\), and the variation of \(F^{-\alpha}\) costs at most \(C\int_{T_0}^\infty\alpha t^{-1-\alpha}dt=O(1)\), including the constant case \(\alpha=0\). Choose the logarithm of \(F\) on each tail consistent with that of \(f\) as in the cited estimate. Complex parameters pose no change in the modulus of real powers.

The remaining term \(C_v f^{-\alpha}/\alpha\) occurs only when \(d\ge1\), hence \(\alpha\ge1\). After multiplication by \(V\) it is \[
 \frac{e^{idt}C_1}{\alpha}\,\frac{V}{F}F^{1-\alpha}
 \left(1-\alpha e^{it}R/F+O(t^{-2})\right).
\] The new power \(F^{1-\alpha}\) has bounded supremum and total variation by the preceding argument with \(\alpha-1\). The last error is absolutely integrable. All other amplitudes are uniformly bounded in supremum and variation, and the frequencies in the two terms of the differentiated integrand are at least \(N-d-2\). One integration by parts bounds their integrals uniformly. The bounded portions of the line obey the same bounds immediately. Restoring \(e^{-N\eta}\) gives the two required errors \(O(e^{-N\eta})\) and \(O(h e^{-N\eta})\). In particular no factor depending on the period length \(2\pi j\) remains.

All hypotheses of the finite-edge proof are now uniform above an absolute cutoff. For the finitely many smaller cutoffs take the weakest constants in the fixed-cutoff proof. Substituting (1) of this note into (1) of the finite-edge expansion gives the three limits claimed above. \(\square\)

\clearpage
\grouphead{III}{Ordinary partitions and the transition at nine}
\chapterhead{ordinary-new}{Pascal induction and singleton weights}{Pascal induction and the singleton weight}
For \(j\ge2\) and \(w_1\ge w_2\ge\cdots\ge w_{j-1}>0\) let \[
 P_n(t)=n![z^n]\exp\left(\sum_{h=1}^{j-1}w_h z^h/h!
                   +t\sum_{h\ge j}z^h/h!\right).
\] Every coefficient through degree \(\lfloor n/j\rfloor\) is positive, as one can take \(k\) blocks of size \(j\) and fill the remaining labels with singletons. The degree cannot be larger. Write \(f\prec g\) for strict directed interlacing of simple negative roots with positive leading coefficients. The newer polynomial \(g\) has the same degree or one more, and its rightmost root comes last. Constant cases have the evident empty root lists. At a root of \(f\) the sign is \(g/f'<0\), and at a root of \(g\) it is \(f/g'>0\). We use the elementary fixed-side sum rule. With compatible degrees, a positive combination of predecessors remains a predecessor, and the same holds for successors. This follows by evaluating at the fixed polynomial\textquotesingle s roots and counting sign changes, using the positive constant and leading terms. A copy of the fixed polynomial can be included if at least one strict comparison supplies the signs.

\textbf{\color{sea}Theorem.} Suppose \(P_k\prec P_{k+1}\) for all \(0\le k<N\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Every pair through row \(N\) at distance at most \(j\) strictly interlaces. For \(N\ge j-1\), the next row already satisfies \(P_{N+1-j}\prec P_{N+1}\). In particular it has simple negative roots before any new adjacent comparison has been made.
\item
  The same statements hold after any increase of \(w_1\), leaving every other weight fixed. Every root in rows \(j,\ldots,N\) moves strictly to the left as \(w_1\) increases.
\end{enumerate}

The proof uses the \href{https://github.com/PerAlexandersson/RealRooted/issues/1773\#issuecomment-6311057429}{Pascal endpoint argument} and \href{https://github.com/PerAlexandersson/RealRooted/issues/1773\#issuecomment-6311422841}{delayed induction}. We prove the distance-\(j\) assertion directly at the new row, including the case when its adjacent edge is unknown. Nonincreasing short weights are handled by positive prefix sums. No large-order estimate enters.

\subsection{The two sums in the insertion rule}

Put \[
 \begin{aligned}
 C_{n,i}&=\sum_{r=0}^i\binom ir P_{n-r},&
 D_n&=C_{n,n},\\
 A_n&=\sum_{r=j-1}^n\binom nr P_{n-r},&
 R_{n,s}&=\sum_{r=0}^s\binom nr P_{n-r}.
 \end{aligned}
\] Unavailable indices contribute zero. The long part \(A_n\) counts a distinguished block after removal of its newest label. We have \[
 D_n=A_n+R_{n,j-2},\qquad
 P_{n+1}=tA_n+w_{j-1}R_{n,j-2}
       +\sum_{s=0}^{j-3}(w_{s+1}-w_{s+2})R_{n,s}.                 \tag{1}
\] For \(n\ge j-1\), put \(m=n-j+1\). Vandermonde\textquotesingle s identity gives the positive representation \[
 A_n=\sum_{i=0}^m\binom{n-i-1}{j-2} C_{m,i}.                      \tag{2}
\] Indeed the coefficient of \(P_{m-r}\) is \(\sum_{i=r}^m\binom ir\binom{n-i-1}{j-2}=\binom n{j-1+r}\), obtained by recording the \((r+1)\)-st smallest member of a \((j-1+r)\)-subset. For \(n\ge j\) the analogous identity for \(P_n'=\sum_{h=j}^n\binom nh P_{n-h}\) uses \(m=n-j\) and \(\binom{n-i-1}{j-1}\).

\subsection{Strict induction}

At the start of the step from \(n\) to \(n+1\) assume the adjacent comparisons through \(n\). Along with the width-\(j\) conclusion through \(n\), maintain, for every \(a<n\), \[
 C_{a,i}\prec P_{a+1}\quad(0\le i\le a),\qquad
 C_{a,k}\prec C_{a,i}\quad(0\le i<k\le a).
\] All lists with upper index below \(j\) consist of constants.

First form the Pascal row at \(n\). Because \[
 C_{n,i}=P_n+\sum_{\ell=0}^{i-1} C_{n-1,\ell},
\] each \(C_{n-1,h}\) for \(h\ge i\) precedes \(C_{n,i}\), by the old comparisons with every summand. Adding the terms \(i\le h<k\) now gives \(C_{n,k}\prec C_{n,i}\) for \(i<k\). The row \(n=0\) is immediate.

Take \(n\ge j-1\) and \(Q=P_m\), \(m=n-j+1\). The degree of \(Q\) is \(\deg P_{n+1}-1\). In (2) the term with \(i=0\) is a multiple of \(Q\), and every other term precedes \(Q\). Thus \(A_n\prec Q\), with empty comparisons for constants. Also \(A_n\prec P_b\) for \(m<b\le n\). Indeed the derivative \(P_n'\) precedes every \(P_b\), \(m\le b\le n\), since it precedes \(P_m\) by its Pascal representation, precedes \(P_n\) by Rolle, and the intermediate roots lie between the endpoint lists by adjacency. The degree of \(P_n'\) is \(\deg P_n-1\), and the intermediate degrees are \(\deg P_n-1\) or \(\deg P_n\). Now \(A_n=P_n'+\binom n{j-1}Q\), with \(Q\prec P_b\). If \(n=j-1\), use constants directly.

In particular every \(R_{n,s}\) for \(0\le s\le j-2\) succeeds \(Q\). At a root of \(Q\), the term \(tA_n\) and the short part of (1) have the same strict sign relative to \(Q'\), namely negative. Hence \(Q\prec P_{n+1}\), even when \(P_n\prec P_{n+1}\) is still unknown. The cases \(n<j-1\) are constant.

For the next Pascal endpoint, \(A_n\prec D_n\) because \(A_n\) precedes every summand of \(R_{n,j-2}\). We also have \(D_n\prec R_{n,s}\), since \(D_n-R_{n,s}\) is a sum of \(A_n\) and rows older than every summand of \(R_{n,s}\). At a root of \(D_n\), substitute \(R_{n,j-2}=-A_n\) in (1). The term \((t-w_{j-1})A_n\) has strictly negative ratio to \(D_n'\), and each remaining term has nonpositive ratio. Thus \(D_n\prec P_{n+1}\).

If the new adjacent comparison is given, it now extends to the entire new window. In decreasing root order the \(i\)-th root of each intermediate row \(P_b\) lies to the left of the \(i\)-th root of \(P_{n+1}\) by adjacency. Whenever \(P_{n+1}\) has an \((i+1)\)-st root, the \(i\)-th root of \(Q\) exists, lies to the right of it, and bounds the intermediate \(i\)-th roots from the left. Likewise all \(C_{n,i}\) have degree \(\deg P_n\), and their roots are bracketed by the corresponding roots of \(D_n\) and \(P_n\). Both endpoints precede \(P_{n+1}\), giving every Pascal comparison needed at the next step. This proves part 1.

The same decreasing-order squeeze used for \(P_n'\) above is as follows. For a root number \(i\) present in the derivative, its right bound is the \(i\)-th root of \(P_m\), hence also that of every later row through \(n\). Its left bound is the \((i+1)\)-st root of \(P_n\), hence also that of any earlier row in which that root exists.

\subsection{Increasing the singleton weight}

Write \(c=w_1\). We have \[
 \partial_c P_a=aP_{a-1}.                                        \tag{3}
\] Induct on the adjacent edge \(P_n\prec P_{n+1}\), assuming all earlier edges persist for \(c\ge w_1\). Part 1 now gives \(Q=P_{n+1-j}\prec P_{n+1}\) on this whole half-line. Both rows of the edge have simple negative roots, and the degree and positive leading coefficient cannot change. A first loss on a compact parameter interval would require a common root \(\alpha\). At that root, \(Q\prec P_n\) and \(Q\prec P_{n+1}\) imply \[
 P_{n+1}'(\alpha)/P_n'(\alpha)>0 .
\] Here \(n\ge j\) since the lower row must have a root. Follow that lower root \(\alpha(c)\). By (3), \(\alpha'=-nP_{n-1}(\alpha)/P_n'(\alpha)<0\). At contact, \[
 \frac{d}{dc}\frac{P_{n+1}(\alpha(c))}{P_n'(\alpha(c))}
   =\frac{P_{n+1}'(\alpha)}{P_n'(\alpha)}\alpha'<0,
\] since the explicit derivative \((n+1)P_n(\alpha)\) vanishes. A negative function cannot first reach zero with negative derivative. This proves part 2.

\subsection{An exact ray criterion}

Fix \(j\ge3\), the nonincreasing weights \(w_2,\ldots,w_{j-1}>0\) and a finite prefix through \(N\ge j+1\). Use \(c\ge w_2\) for the singleton weight and set \[
 {\cal R}_{N}(c)=\prod_{n=j}^{N-1}
      \operatorname{Res}_t(P_n(c,t),P_{n+1}(c,t)).
\]

\textbf{\color{sea}Corollary.} The following three statements are equivalent.

\begin{itemize}
\tightlist
\item
  Every pair of rows through \(N\) at distance at most \(j\) strictly interlaces at \(c\).
\item
  \({\cal R}_{N}(u)\ne0\) for all real \(u\ge c\).
\item
  For every real \(t<0\), each of the polynomials \(u\mapsto P_k(u,t)\), \(j+1\le k\le N\), has no multiple real root in \(u\ge c\).
\end{itemize}

If the unsuccessful set is nonempty, its upper endpoint \(c_*\) is the largest real root of \({\cal R}_{N}\) in \([w_2,\infty)\). At the first failing adjacent pair at \(c_*\), both rows have simple negative roots. Each common root is a transverse intersection of two branches of the same rank from the right.

To prove existence of the successful ray, rescale and pass to the fixed-order limit \[
 c^{-n}P_n(c,c^j t)\longrightarrow
 M_n(t)=n![z^n]\exp(z+t z^j/j!).
\] The limiting recurrence \(M_{n+1}=M_n+\binom n{j-1}tM_{n-j+1}\) gives every strict window inductively. At a root of any \(M_b\), \(n+1-j\le b\le n\), both summands have nonpositive ratio to \(M_b'\), and one is strictly negative. Constants start the induction. The degrees agree with those before taking the limit, so the finite prefix is strict for all large \(c\).

The theorem and openness now show that the unsuccessful set, if nonempty, is exactly \([w_2,c_*]\). At its upper endpoint take the least \(n\) with a failed adjacent comparison. Part 1 of the theorem gives simple negative roots on both sides. Approaching from larger \(c\) shows that failure must be a common root. The shared predecessor \(P_{n+1-j}\) puts both roots in the same interval between successive predecessor roots, allowing the two outside intervals. Their ranks therefore agree. Formula (3) makes the upper velocity zero and the lower velocity strictly negative there. Thus the resultant product vanishes at \(c_*\), and (3) also gives a multiple real root in the singleton variable. Conversely on the successful ray no two adjacent polynomials have any common root, complex or real, and the fixed degrees preclude a resultant zero at infinity. This proves the equivalences. In particular \(c_*\) is algebraic when the other weights are algebraic.

\subsection{Consequences and scope}

\begin{itemize}
\tightlist
\item
  At \(j=2\), \(P_{n+1}=cP_n+t(P_n'+nP_{n-1})\). At a negative root of \(P_n\), the ratio \(P_{n-1}/P_n'\) is positive by the previous comparison. Hence \(P_{n+1}/P_n'<0\) there. Starting at \(P_1=c,\ P_2=c^2+t\) proves adjacency for every \(c>0\). \href{https://github.com/PerAlexandersson/RealRooted/issues/1773\#issuecomment-7183253286}{Alexandersson\textquotesingle s singleton argument} already uses the leftward root motion in this case.
\item
  For \(4\le j\le8\) use the \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/papers/editions/large-blocks/large-blocks.tex\#L391-L397}{ordinary threshold-four result} and the \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/papers/editions/large-blocks/large-blocks.tex\#L795-L823}{extension at 5--8}. The theorem gives full windows at every singleton weight \(c\ge1\).
\item
  At \(j=3,\ c=w_2=1\), it would suffice for \(n\ge8\) to use \(P_{n+1}(\rho)\rho P_n'(\rho)>0\) at every root of \(P_n\). The \href{https://github.com/PerAlexandersson/RealRooted/issues/601\#issuecomment-6108976046}{A355144 report} describes the finite and large-order ranges, and the \href{https://github.com/PerAlexandersson/RealRooted/issues/1773\#issuecomment-6561885840}{assembly audit} records the strict-interlacing step in the proof. The \href{https://github.com/PerAlexandersson/RealRooted/issues/1773}{issue statement} identifies an exported splitness theorem only. We leave this application conditional on the full strict signs. The initial rows \(3,\ldots,8\) are \[
  \begin{gathered}
   4+t,\quad 10+5t,\quad 26+26t,\\
   76+117t+10t^2,\quad 232+540t+105t^2,\quad 764+2445t+931t^2 .
  \end{gathered}
  \] The linear roots are \(-4,-2,-1\) and \(P_6(-1)=-31\). For \((P_6,P_7)\) the signs at \(-5,-1,-1/2\) are respectively \((-,+),(-,-),(+,-)\). The same sign pairs hold for \((P_7,P_8)\) at \(-3,-1,-2/5\), giving the strict start.
\end{itemize}

The algebraic reduction itself uses no ordinary classification as an input. For any fixed \(j,N\), if the strict adjacent comparisons hold at one permissible \(c\), they hold for the entire ray above it. A failure at some \(c\) rules out a successful prefix at any smaller permissible \(c\).

The result does not supply the missing adjacent comparison at the ordinary starting value \(c=1\). In particular a proof of that comparison may concentrate on the signs at the lower row\textquotesingle s roots. Simple negative zeros of the successor and the distance-\(j\) comparison are already consequences of the earlier history.

\href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/partition-zeros/ordinary/check_singleton.py}{Integer reconstruction} and \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/partition-zeros/verification/singleton.log}{receipt} for the starting rows and signs.

\clearpage
\chapterhead{ordinary-fourier}{An extremal Fourier inequality}{An extremal Fourier inequality for exponential tails}
The angular minimum used in the fixed-threshold partition argument admits a proof without interval certificates. It follows from a finite inequality for log-concave sequences.

\subsection{Fourier comparison on an interval}

Let \(p\) range over log-concave probabilities supported on intervals of at most \(N\) consecutive integers, with no internal zeros. Write \(\phi_p(t)=\sum_k p_k e^{ikt}\) and \(D_m(s)=\sin(ms)/\sin s\), with \(D_m(0)=m\). Use \(\operatorname{sinc} x=\sin(x)/x\) with value one at zero.

\textbf{\color{sea}Theorem.} If \(0\le u<2\pi/N,\ u\le v\le\pi\), then \[
 \max_p\frac{|\phi_p(v)|}{|\phi_p(u)|}
   =\max\left\{1,\frac{|D_N(v/2)|}{D_N(u/2)}\right\}.               \tag{1}
\] Thus a point mass or the uniform law on the full grid attains the sharp bound. For nonzero continuous nonnegative log-concave functions on \([0,1]\), with \(\widehat f(b)=\int_0^1 e^{ibt}f(t)\,dt\), the analogue is \[
 \sup_f\frac{|\widehat f(y)|}{|\widehat f(b)|}
   =\max\left\{1,
     \frac{|\operatorname{sinc}(y/2)|}{\operatorname{sinc}(b/2)}\right\}
 \qquad(0\le b<2\pi,\ y\ge b).                                    \tag{2}
\]

\textbf{Proof.} Shift the support into \(\{0,\ldots,N-1\}\). A single site or \(u=0\) is immediate. First \(\phi_p(u)\ne0\), by unimodality. Write \(p\) as a positive combination of indicators of nested superlevel intervals. Each interval of \(m\) sites and center \(d\) contributes \(e^{idu}D_m(u/2)\) with positive amplitude. Centers of nested intervals differ by at most \((N-1)/2\), so these phases occupy an interval of width below \(\pi\). The same layer integral for a continuous \(f\) gives \(\widehat f(b)\ne0\) when \(b<2\pi\).

We give the extremal argument for the required equality constraint, following the discrete localization argument of \href{https://arxiv.org/abs/2004.12005}{Marsiglietti and Melbourne} for log-concave sequences. We impose a phase constraint and prove the reduction here. Fix \(\psi=\arg\phi_p(u)\), \(\omega=\arg\phi_p(v)\), omitting the trivial upper-bound case \(\phi_p(v)=0\), and write \[
 C=\max_{1\le m\le N}\frac{|D_m(v/2)|}{D_m(u/2)}.
\] Maximize \[
 \sum_k q_k\big(\cos(kv-\omega)-C\cos(ku-\psi)\big)
\] over log-concave probabilities on the same grid with interval support and \(e^{-i\psi}\phi_q(u)\) real and nonnegative. This is a compact set, as log-concavity with interval support is expressed by the closed inequalities \(q_s^{r-l}\ge q_l^{r-s}q_r^{s-l}\) for all \(l<s<r\). The nonnegativity constraint is automatically strict by nonvanishing. Among the maximizers choose one maximizing \(\sum q_k^2\).

It is geometric on its support. Otherwise the three functions \(1,k,\log q_k\) are linearly independent there. Choose a nonzero linear combination \(H_k\) such that \(\sum q_kH_k=\sum q_kH_k\sin(ku-\psi)=0\). Keep the masses outside the support zero. Both \(q_k(1\pm\epsilon H_k)\) stay feasible for sufficiently small \(\epsilon>0\). Strict inequalities persist, and at any equality of the adjacent log-concavity test, \(H\) is affine on the three sites, so the positive factors themselves are log-concave there. These two perturbations average to the maximizer, contradicting the choice of the strictly convex tie-breaking functional.

It remains to prove the upper bound in (1) for a geometric progression on \(m\le N\) sites. This implies the maximum objective is nonpositive, and the original \(p\) is feasible. Write the common ratio as \(e^{2a}\) and put \[
 S=\sinh^2(ma),\quad s=\sinh^2(a),\quad
 A(t)=\sin^2(mt/2),\quad B(t)=\sin^2(t/2).
\] Apart from a constant independent of \(t\), its squared modulus is \((S+A(t))/(s+B(t))\). By definition, \(C\ge1\) and \(A(v)B(u)\le C^2 A(u)B(v)\). Also \(|A'(t)|=m|\sin(mt)|/2\le m^2\sin(t)/2=m^2B'(t)\) on \([0,\pi]\), and \(S\ge m^2s\). Thus \[
 s(A(v)-A(u))\le S(B(v)-B(u)).
\] Combining the last two bounds and \(C\ge1\) gives \[
 (S+A(v))(s+B(u))\le C^2(S+A(u))(s+B(v)).
\] Thus \(C\) is the exact upper bound, attained by a uniform law on a maximizing number of sites.

It remains to reduce the maximum to the two endpoint lengths. Write \(\alpha=u/2,\ \beta=v/2\). Suppose \(m<N\) and \(y=|D_m(\beta)|>x=D_m(\alpha)\). Then \(m\ge2\) and \(m\alpha>\pi/2\), since \(D_m\) decreases up to \(\pi/m\) by the decrease of \(s\cot s\), and beyond \(\pi/m\) its absolute value is at most \(1/\sin(\pi/m)<D_m(\pi/(2m))\). Also \((m+1)\alpha<\pi\), so \(x>1\). On \(0\le t\le\pi/2,\ z>1,\ z\sin t\le1\), put \[
 H(t,z)=\cos t-\sqrt{z^{-2}-\sin^2t}
       =\cos t-\sqrt{\cos^2t-(1-z^{-2})}.
\] This is positive and strictly increasing in each variable. The rectangle from \((\alpha,x)\) to \((\beta,y)\) is in its domain. The addition formula gives \[
 \frac{|D_{m+1}(\beta)|}{y}
 \ge H(\beta,y)>H(\alpha,x)
 =\frac{D_{m+1}(\alpha)}x,
\] using \(\cos(m\alpha)<0\) at the last step. Thus once the ratio exceeds one it increases strictly with the number of sites. Since \(m=1\) gives one, this proves (1).

Sample \(f\) at \(k/N,\ 0\le k<N\), at frequencies \(b/N,y/N\). The sample sum is positive for all large \(N\). The Riemann sums converge, and the right side of (1) tends to the right side of (2). This gives the upper bound in (2). Uniform density gives the sinc ratio and the normalized densities \(e^{-kt}\) tend to a point mass as \(k\to\infty\). This gives sharpness.

\subsection{Exact initial ranges}

For \(N\ge3\) set \[
 M_N=\max_{\pi/N\le s\le\pi/2}|D_N(s)|,\qquad D_N(s_N)=M_N,
 \qquad 0<s_N<\pi/N.
\] The largest \(U\) for which \(|\phi_p(v)|\le|\phi_p(u)|\) holds for every such \(p\), \(0\le u\le U\) and \(u\le v\le\pi\), is \(U=2s_N\). For \(N=1,2\) all frequencies through \(\pi\) work. Indeed \(D_N\) decreases strictly on \((0,\pi/N)\) by decrease of \(x\cot x\). The bound \(M_N\le1/\sin(\pi/N)<D_N(\pi/(2N))\) gives \(s_N>\pi/(2N)\). Thus (1) gives the comparison up to \(2s_N\) simultaneously for all lengths. Just above it the uniform law on \(N\) sites fails at a maximizing later frequency.

In the continuous case the largest initial range is \(0\le b\le2s_*\), where \[
 \operatorname{sinc}(s_*)=\max_{s\ge\pi}|\operatorname{sinc}(s)|,
 \qquad \pi/2<s_*<\pi.
\] Indeed sinc decreases to zero in its first interval and the later absolute values are at most \(1/\pi<\operatorname{sinc}(\pi/2)\). Apply (2) with \(b/2\le s_*\). The uniform law on \([0,1]\) fails immediately above this boundary. In particular (2) gives \(|\widehat f(y)|\le|\widehat f(\pi)|\) for \(y\ge\pi\).

\subsection{The first minimum is the only global minimum}

For any integer \(j\ge2\), write \[
 B_j(z)=\sum_{k\ge j}z^k/k!,\qquad
 K_m(z)=\int_0^1(1-t)^m e^{tz}\,dt,\qquad D=z\partial_z .
\] On \(z=Re^{i\theta}=a+iy,\ 0\le\theta\le\pi\), let \(q_B\) be the first positive zero of \(V(\theta)=\Im DB_j(z)\).

\textbf{\color{sea}Theorem.} For every \(R>0\) the unique minimum of \(\Re B_j(Re^{i\theta})\) on the upper semicircle occurs at \(q_B\).

\textbf{Proof.} The beta representations are \[
 B_j=\frac{z^j}{(j-1)!}K_{j-1},\qquad
 DB_j=\frac{z^j}{(j-2)!}K_{j-2}.
\] When \(0<y\le\pi\), both integrals have arguments strictly between 0 and \(y\), and \(\Im(K_{j-2}\overline{K_{j-1}})>0\). Indeed pairing \(s>t\) with its reverse in the double integral leaves the positive factor \((s-t)\sin((s-t)y)\) times a positive weight in the interior. It follows that \[
 \frac{d}{d\theta}\log|B_j(z)|=-\Im(DB_j/B_j)<0                    \tag{3}
\] throughout the portions with \(0<y\le\pi\).

For \(R>\pi\), set \(\beta=\arcsin(\pi/R)\). On the entire interval \(\beta\le\theta\le\pi-\beta\), (2) with \(f(t)=(1-t)^{j-1}e^{at}\) gives \[
 |K_{j-1}(a+iy)|\le |K_{j-1}(a+i\pi)|
                    \le |K_{j-1}(R\cos\beta+i\pi)|.                 \tag{4}
\] For the second inequality the modulus at height \(\pi\) increases with \(a\). To see this, write the squared modulus in midpoint coordinates \(s=(t+u)/2,\ v=(t-u)/2\) as \[
 4\int_0^1 e^{2as}\int_0^{\min(s,1-s)}
 ((1-s)^2-v^2)^{j-1}\cos(2\pi v)\,dv\,ds .
\] The inner integral is positive for \(0<s<1\), by integration by parts against the nonnegative primitive \(\sin(2\pi v)/(2\pi)\) on \([0,1/2]\), since the weight decreases strictly. This proves (4). For \(R\le\pi\), (3) alone applies over the entire open upper semicircle.

Let \(q_0\) be the first positive angle where \(B_j\) is negative real. This exists before \(\min(\pi/j,\beta)\) if \(R>\pi\), and before \(\pi/j\) otherwise. Indeed the angle \(j\theta+\arg K_{j-1}(z)\) starts at zero and is strictly between \(\pi\) and \(2\pi\) at the indicated endpoint. If that endpoint is \(\pi/j\), use \(0<\arg K_{j-1}<y\le\pi\). At a smaller endpoint \(\beta\), use \(\Im B_j(z)=-\sum_{k=1}^{j-1}R^k\sin(k\beta)/k!<0\) since \(y=\pi\), and \(j\beta+\arg K_{j-1}<2\pi\).

At \(q_0\), (3) gives \(V<0\). Every zero of \(V\) in \((0,q_0)\) is a downward crossing. Indeed \(DB_j\) is negative real there, since \(0<j\theta+\arg K_{j-2}<2\pi\). For \(j\theta\ge\pi/2\), differentiate to obtain \[
 V'=\Re D^2 B_j
   =(1+a)\Re DB_j+R^j\cos(j\theta)/(j-2)!<0 .
\] For \(j\theta<\pi/2\), the equation \(j\theta+\arg K_{j-2}=\pi\) gives \(y>\pi/2\). Also \[
 V=Re^a\sin(\theta+y)
       -\sum_{k=1}^{j-1}R^k\sin(k\theta)/(k-1)! .
\] At a zero the first term is positive, so \(\pi/2<\theta+y<\pi\) since \(\theta+y<2\pi\). The first term then decreases strictly while every subtracted summand increases strictly. This proves \(V'<0\) here as well. Since \(V\) starts positive, \((\Re B_j)'=-V\) changes sign exactly once on \((0,q_0)\), from negative to positive. Finally (3) and (4) imply \(|B_j(Re^{i\theta})|<|B_j(Re^{iq_0})|\) for every \(\theta>q_0\). So even the negative real value at \(q_0\) beats every later point. The unique global minimum occurs at the earlier \(q_B\).

This replaces the \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/papers/editions/large-blocks/large-blocks.tex\#L962-L1141}{former angular minimum proof} in the \hyperref[ch:ordinary-contact]{uniform contact theorem}. The separate finite-order estimates used to classify the original rows are unaffected.

\clearpage
\chapterhead{circle-split}{The change of angular maximum at nine}{The change of angular maximum at nine}
For the ordinary unordered partition polynomial put \[
 A(z)=\sum_{h=1}^{j-1}z^h/h!,\qquad B(z)=e^z-1-A(z),\qquad D=z\partial_z .
\] Thus \(P_{n,j}(-x)=n![z^n]\exp(A-xB)\). On the upper semicircle \(z_\theta=R e^{i\theta}\), \(0\le\theta\le\pi\), write \[
 a(\theta)=\Re A(z_\theta),\qquad b(\theta)=\Re B(z_\theta),\qquad
 E(\theta)=\Re e^{z_\theta},\qquad H_x(\theta)=a(\theta)-xb(\theta).
\] Let \(q_B\) be the first positive zero of \(\Im DB(z_\theta)\). The first maximum \(q_x\) is the unique maximizer of \(H_x\) on \([0,q_B]\), possibly zero.

\textbf{\color{sea}Theorem.} For integers \(j\ge2\), the first maximum is the unique upper-semicircle maximum for every \(R,x>0\) exactly when \(j\le8\). For every \(j\ge9\), take \(R=6j/5\), \(L=R^{j-1}/(j-1)!\) and \[
 q=\frac{5\pi}{12j},\qquad \psi=\frac{29\pi}{12j},\qquad
 I_j=\left[q-\frac{1}{125j^2},q\right].
\] For each \(\theta\in I_j\) there is an \(x>0\) with \(q_x=\theta\) and \[
 H_x(\psi)-H_x(\theta) > \frac{0.032(1+x)L}{j}.                 \tag{1}
\] The associated real saddle indices \(n=D(A-xB)(z_\theta)\) fill an interval of length greater than \(0.7(j-1)L/(125j^2)>2\). Thus at least two consecutive integer rows exhibit the loss of dominance at every such threshold, with \(x\) allowed to vary by row.

The \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/priority-frontier/partitions/exact_first_saddle.md}{earlier circle theorem} proved dominance at \(j=5,6,7,8\) and supplied the example \(j=9,\ R=10.76,\ n=60000\). The earlier \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/priority-frontier/partitions/sublogarithmic_alias.md}{sublogarithmic asymptotics} also describe competing angular periods as the threshold tends to infinity. Here the same two angular formulas work for \textbf{all} \(j\ge9\). The calculation uses no partition coefficients. The \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/papers/editions/large-blocks/large-blocks.tex}{published classification} proves the corresponding cutoff for real zeros by separate integral and finite-row arguments. A height comparison alone leaves the phases and cancellation of the Cauchy integral undetermined. In particular (1) makes no assertion about the zeros of the particular rows in this interval. The Touchard case \(j=1\) has no short-block part or first arc of this kind.

\subsection{Removing the tilt from the comparison}

Write \(U=\Im DA(z_\theta)\) and \(V=\Im DB(z_\theta)\). We use the \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/papers/editions/large-blocks/large-blocks.tex\#L1600-L1719}{first-saddle theorem} for every \(j\ge2\). It gives \(q_B<\pi/j\), \(q_B+R\sin q_B<\pi\) and \(U,V>0\) on \((0,q_B)\). There \(U/V\) has strictly positive derivative and increases to infinity. Since \(H_x'=-U+xV\), the first maximum is zero for \(x\le D^2A(R)/D^2B(R)\), and otherwise it is the unique solution of \(x=U/V\) in \((0,q_B)\). At such a solution \(\Re D^2(A-xB)>0\).

For \(j\ge4\), the \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/papers/editions/large-blocks/large-blocks.tex\#L962-L1141}{angular minimum theorem} gives the unique upper minimum of \(b\) in \((0,\pi/j)\). It agrees with \(q_B\). Indeed the minimizer depends continuously on \(R>0\) by uniqueness and compactness. For small \(R\) its angle plus its imaginary coordinate is below \(\pi\). It cannot reach \(\pi\), since at that boundary \(V=\Im(z e^z)-U=-U<0\). We verify the same minimum property for \(j=2,3\) below.

Here is an exact test on each circle. For every \(\phi>q_B\) with \(a(\phi)>a(q_B)\), let \(t\) be the unique angle in \((0,q_B)\) with \(a(t)=a(\phi)\). The strict decrease of \(a\) on the first arc and \(a(\phi)<a(0)\) give existence and uniqueness. Then \[
 \boxed{\quad \text{Dominance for all }x>0
      \quad\Longleftrightarrow\quad E(t)<E(\phi)
      \text{ for every such }\phi .\quad}                            \tag{2}
\] Indeed \(E(t)<E(\phi)\) is exactly \(b(t)<b(\phi)\) at equal \(a\). It puts \(\phi\) below \(t\) for all \(x>0\). Angles with \(a(\phi)\le a(q_B)\) are already inferior to \(q_B\) by the strict minimum of \(b\). Conversely at \(x=U(t)/V(t)\) the angle \(t\) is the first maximum, so strict dominance requires \(b(t)<b(\phi)\).

\subsection{\texorpdfstring{One pair of angles for every \(j\ge9\)}{One pair of angles for every j at least 9}}

Put \(c=5\pi/12\). The angular difference \(2\pi/j\) is one period of the first term of \(B\). Measured backwards from degree \(j\), the short-block weights are \[
 w_s=\frac{R^{j-s}}{(j-s)!\,L},\qquad
 w_1=1,\qquad w_{s+1}=\frac{5(j-s)}{6j}w_s \quad (1\le s\le j),
\] where \(w_{j+1}=0\). Include the constant term, which cancels in the difference. With \(M_k=\sum_{s=1}^j s^k w_s\), subtraction of cosines gives \[
 \Delta_j=\frac{a(\psi)-a(q)}{L}
   =2\sum_{s=1}^j w_s\sin(\pi s/j)
                       \sin\bigl(c-(c+\pi)s/j\bigr).                 \tag{3}
\] For \(0\le u\le1\), \[
 \operatorname{sinc}(\pi u)\sin(c-(c+\pi)u)
             \ge \sin c-(c+\pi)u,\qquad
 \operatorname{sinc}(v)=\frac{\sin v}{v},\quad \operatorname{sinc}(0)=1.
\] In fact the left side is the average over \(-1\le v\le1\) of \(\sin(c-(c+\pi+\pi v)u)\). Use the Lipschitz constant one of sine and \(c+\pi+\pi v>0\). Consequently \[
 \Delta_j\ge\frac{2\pi M_1}{j}
       \left(\sin c-(c+\pi)\frac{M_2}{jM_1}\right),\qquad
 \frac{M_2}{jM_1}=\frac{6M_0/M_1-1}{5}.                            \tag{4}
\] The identity follows by summing \(s w_{s+1}\). The ratio \(M_1/M_0\) increases strictly with \(j\). On the common support the ratio \(w_s(j+1)/w_s(j)\) increases with \(s\), by the successive weight formula. Reweighting therefore increases the mean by the nonnegative covariance of \(s\) and that ratio divided by the mean ratio. The new point \(s=j+1\) increases it strictly.

At \(j=20\) the rational sum gives \(M_2/(jM_1)<0.211\). Hence for \(j\ge20\), (4), \(M_1\ge1\), \(\sin c>0.96\) and \(c+\pi<4.46\) give \(\Delta_j>0.11/j\). For \(j=9,\ldots,19\), respective lower bounds for \(1000\Delta_j\) are \[
 10,\ 174,\ 320,\ 451,\ 566,\ 669,\ 760,\ 840,\ 911,\ 974,\ 1030 .
\] The \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/partition-zeros/ordinary/check_circle_split.py}{rational calculation} uses Machin\textquotesingle s identity and alternating arctangent bounds to enclose \(\pi\) within \(10^{-12}\) of \(3.14159265359\). The degree-40 cosine Taylor polynomial at each argument in (3) before cosine subtraction has error bounded, including the replacement of \(\pi\), by \(8^{42}/42!+(29/12)10^{-12}<3\cdot10^{-12}\). In particular \(\Delta_j>0.08/j\) throughout \(j\ge9\).

The weights give \(M_0<6\) and \(|a'(\theta)|\le6(j-1)L\). Throughout \(I_j\) we therefore have \(a(\psi)-a(\theta)>0.032 L/j\). With \(y=R\sin\theta\) we have \(0<y<\pi/2\), whereas \[
 \frac{5\pi}2<R\sin\psi=\frac{29\pi}{10}\operatorname{sinc}\psi<3\pi
\] by \(\operatorname{sinc}\psi\ge1-\psi^2/6\) and \(\psi\le29\pi/108\). Thus \(E(\theta)>0>E(\psi)\). On the whole interval \(0<j\theta\le c\) and \(j\theta+y<11\pi/12\). The integral \[
 DB(z)=\frac{z^j}{(j-2)!}\int_0^1 (1-u)^{j-2}e^{uz}\,du
\] has positive imaginary part there and at every smaller positive angle. Each term of \(DA\) has argument \(h\theta\in(0,\pi/2)\), since \(1\le h\le j-1\). Hence \(\Re DA>0\), \(U>0\), and \(x=U/V\) gives \(q_x=\theta\). Now \[
 H_x(\psi)-H_x(\theta)
 =(1+x)\bigl(a(\psi)-a(\theta)\bigr)+x\bigl(E(\theta)-E(\psi)\bigr),
\] which proves (1).

\subsection{Integer saddle indices}

On \(I_j\) set \(v=\theta+y\). Then \[
 \pi/2<v<\pi/2+0.146,\qquad \sin v>0.98,\qquad
 j\theta>1.308,\qquad \sin(j\theta)>0.96.
\] For the first lower bound use \(v-\pi/2\ge c/j-(1+R)/(125j^2)-\pi c^2/(12j^2)>0\) from \(\sin\theta\ge\theta-\theta^3/6\). The remaining bounds follow from \(\theta\le c/j\) and the quadratic lower bound for cosine. Since \(\Re(z e^z)<0<\Re DA\), also \(\Re DB<0\). The saddle equation \(U=xV\) gives a real positive index and the bound \[
 0<\frac{n}{1+x}=\Re DA-U\cot v
   =\sum_{h=1}^{j-1}\frac{hR^h}{h!}\frac{\sin(v-h\theta)}{\sin v}
   \le \frac{6(j-1)L}{0.98}.
\] Differentiating the truncated exponential gives the exact curvature \[
 K=D^2(A-xB)=(1+z)n-(1+x)\frac{z^j}{(j-2)!}.
\] In particular \[
 -\Im K\ \ge\ (1+x)(j-1)L\left(0.96R-\frac{3\pi}{0.98}\right)
             >0.7(j-1)L .
\] Along the arc \(x'=\Re K/V>0\) by the first-saddle theorem. Taking the real part of the derivative of \(n\) yields \(n'=-\Im K-x'\Re DB>0.7(j-1)L\). Integration gives the claimed interval length. It exceeds two already at \(j=9\), where \(L>4500\), and increases since \(L_{j+1}/L_j=(6/5)(1+1/j)^j>2\).

\subsection{Two distinct tilts with tied global maxima}

\textbf{\color{sea}Corollary.} At \(R=6j/5\) for every \(j\ge9\) there are at least two distinct positive values of \(x\) for which the first maximum and a point beyond \(q_B\) are both global maxima on the upper semicircle. One such tilt lies below the interval \(x(I_j)\) and one above it.

Indeed the difference \[
 g(x)=\max_{q_B\le\phi\le\pi}H_x(\phi)
            -\max_{0\le\theta\le q_B}H_x(\theta)
\] is continuous as the difference of maxima over fixed compact sets. At \(x=0\) it is negative since \(a\) is maximized uniquely at zero. On \(x(I_j)\) it is positive by (1), since \(\psi>\pi/j>q_B\). Just to the right of \(q_B\) we have \(U>0>V\) by the simple crossing of \(V\) in the first-saddle theorem. Hence there is an \(\epsilon>0\) such that \(H_x\) decreases on \([q_B,q_B+\epsilon]\) for all \(x>0\). On \([q_B+\epsilon,\pi]\) the continuous function \(b-b(q_B)\) has strictly positive minimum, so \(H_x<H_x(q_B)\) there for all sufficiently large \(x\). Thus \(g(x)<0\) again, because \(q_x<q_B\) and \(H_x(q_x)>H_x(q_B)\) for every finite \(x>0\). The intermediate value theorem gives both ties, and that same strict inequality places every tied second maximum strictly beyond \(q_B\).

\subsection{The lower thresholds}

The \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/priority-frontier/partitions/exact_first_saddle.md\#the-genuine-pair-dominates-its-entire-circle}{full-circle comparison for \(5\le j\le8\)} supplies those four cases. Here are direct comparisons for \(2,3,4\).

\textbf{Thresholds two and three.} Put \(u=\Re z\), \(y=\sqrt{R^2-u^2}\). Then \(a=u\) or \(a=u+u^2-R^2/2\), respectively. In both cases \(a\) decreases strictly in angle on the right half of the upper semicircle. On the part of this half with \(y\le\pi\), the function \(b\) increases strictly after \(q_B\). Indeed \(b'=-V\), and in the first sector the first-saddle comparison gives \(V<0\) after its unique zero. For \(\theta+y\ge\pi\), use \(V=Re^u\sin(\theta+y)-U<0\), since \(\theta+y\le3\pi/2\). For \(j=3,\ \theta\ge\pi/3,\ \theta+y<\pi\), the integral for \(DB\) has angles \(3\theta+s y\) between \(\pi\) and \(2\pi\) for \(0<s<1\), giving the same sign. Thus this right-hand arc has the desired minimum of \(b\) and maximum of \(H_x\).

If \(R\ge\pi\), every point with \(y\ge\pi\) is dominated by the right-hand point \(u_0=\sqrt{R^2-\pi^2},\ y_0=\pi\), except for that point itself. Indeed \(|u|\le u_0\), so \(a\) increases on moving to that point (at \(j=3\) the difference is \((u_0-u)(1+u_0+u)\)), and \(E\ge-e^{u_0}\).

It remains to treat \(u\le0,\ y\le\pi\). For \(j=2\) the derivative \(db/du=e^u(\cos y+u\operatorname{sinc} y)-1\) is strictly negative for \(u<0\). The largest allowed \(u\) dominates that interval. For \(j=3\), \(a\) is convex in \(u\) and \(b\) is strictly concave, since \[
 \frac{d^2 b}{du^2}
 = e^u\left(\cos y+(2u+1)\operatorname{sinc} y
        +u^2\frac{\operatorname{sinc} y-\cos y}{y^2}\right)-2<0 .
\] Indeed \(0\le\sin y-y\cos y=\int_0^y t\sin t\,dt\le y^3/3\) on \([0,\pi]\). The bracket is at most \(2+u^2/3<2e^{-u}\) for \(u<0\), with removable quotients at \(y=0\). At \(u=0\), \(\cos y<1\). Both the minimum of \(b\) and the maximum of \(H_x\) occur at endpoints. The endpoint \(u=0\) or \(y=\pi\) is covered above. At \(u=-R\) and \(R\le2\), compare with angle \(\pi/3\). The gain in \(a\) is \(3R/2-3R^2/4\ge0\), and \(b(\pi/3)-b(\pi)<0\). In the difference of the two Taylor series group the terms in blocks starting at \(h=4+6l,\ l\ge0\). The nonzero cosine differences at offsets \(0,1,3,4\) are \(-3/2,3/2,3/2,-3/2\), respectively. Dropping the final negative contribution bounds each group above by \[
 -\frac32\frac{R^h}{h!}
 \left(1-\frac R{h+1}-\frac{R^3}{(h+1)(h+2)(h+3)}\right)<0,
\] since the bracket is at least \(1-2/5-8/210>0\). For \(R\ge2\) use the right-hand point \(y=\min(\sqrt{2R-1},\pi)\). It has \(u\ge R-1\), so its \(a\) is at least the value at \(-R\), and \(E<0<e^{-R}\). This proves both claimed extrema.

\textbf{Threshold four.} On this circle \(a(\theta)=p(u)\) with \[
 p(u)=u+u^2-R^2/2+2u^3/3-uR^2/2,\qquad
 \frac{p(u)-p(w)}{u-w}
  =\frac58+\frac u2-\frac{y^2}{2}
      +\frac23\left(w+\frac u2+\frac34\right)^2 .                   \tag{5}
\] First take \(u=R\cos q_B,\ y=R\sin q_B\). For any later angle its real coordinate \(w\) is smaller than \(u\). When \(w\ge-1/2\) the right side of (5) is at least \((u+2)^2/6-y^2/2>0\). Indeed \(\sqrt3\,y-u=y(\sqrt3-\cot q_B)<2\): for \(\pi/6<q_B<\pi/4\) use \((\pi-q_B)(\sqrt3-\cot q_B)\le (3\pi/4)(\sqrt3-1)<2\) by differentiation, and for smaller angles the expression is nonpositive. If \(R\le12/5\), the first three terms in (5) are already strictly positive for all \(w\), since \(y<u\) and \(y^2-y<5/4\) on \([0,12/(5\sqrt2)]\). In both cases \(q_B\) beats the later angle by the strict minimum of \(b\).

In the remaining range \(R\ge12/5,\ w<-1/2\), take the right-hand trial point with \(y=17/10\), so \(u=\sqrt{R^2-y^2}>1.69\). The first three terms in (5) are positive. Also \(e^u\cos(17/10)<-e^{-1/2}\le E(\phi)\) at the later angle \(\phi\) with real coordinate \(w\), since \(\cos(17/10)<-1/8\) and \(e^{2.19}>8\) by Taylor bounds. Thus the trial increases \(a\) and decreases \(b\). If its angle lies after \(q_B\), its positive real coordinate puts it in the case \(w\ge-1/2\) already covered. Otherwise it is on the first arc. This completes the comparison.

\clearpage
\chapterhead{ordinary-contact}{An unbounded singleton weight}{Uniform interlacing with an unbounded singleton weight}
Fix \(j\ge4\), write \(p=j-1\), and put \[
 A(z)=cz+\sum_{k=2}^{p}a_k z^k/k!,\quad
 B(z)=\sum_{k\ge j} z^k/k!,\quad
 P_n(t)=n![z^n]e^{A+tB}.
\] Let \(c\ge c_0>0\) be arbitrary, and let \((a_2,\ldots,a_p)\) range in a fixed compact subset of \((0,\infty)^{p-1}\).

\textbf{\color{sea}Theorem.} There exists \(N\), independent of these weights, such that for \(n\ge N\) the row \(P_n\) has simple negative roots and \(P_n\prec P_{n+\ell}\) for every \(1\le\ell\le j\).

\textbf{\color{sea}Corollary.} For each fixed \(j\ge4\), with \(a_2=\cdots=a_p=1\), the set of singleton weights \(c\ge1\) giving strict interlacing in every row and at all distances \(1,\ldots,j\) is

\begin{itemize}
\tightlist
\item
  \([1,\infty)\) for \(4\le j\le8\),
\item
  \((c_j,\infty)\) for \(j\ge9\), with \(1<c_j<\infty\) algebraic.
\end{itemize}

More generally the all-row test for the weight family in the theorem reduces to finitely many rows. For nonincreasing fixed short weights and \(c\ge a_2\), the \hyperref[ch:ordinary-new]{finite ray theorem} gives a ray whose boundary, if present, is a transverse adjacent contact.

Indeed the uniform theorem leaves only finitely many pairs, so it suffices to test a prefix through \(N+j\). The finite ray theorem applies to that prefix. At ordinary weights use the existing \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/papers/editions/large-blocks/large-blocks.tex}{classification and interlacing theorem}. For \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/papers/editions/large-blocks/large-blocks.tex\#L211-L216}{every \(j\ge9\)} there is a nonreal root at \(c=1\), which persists off the real axis on a neighborhood of 1. This gives the strict lower bound on \(c_j\). This argument gives neither an effective \(N\) nor numerical values of \(c_j\).

\subsection{A simultaneous test on the negative axis}

The proof adapts the circle and fold arguments in the \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/papers/editions/large-blocks/large-blocks.tex\#L834-L1288}{fixed-threshold proof}. Its global angular input is the \hyperref[ch:ordinary-fourier]{Fourier comparison} showing that \(\Re B(Re^{iq})\) has a unique minimum on \(0\le q\le\pi\) at its first positive stationary angle \(q_B(R)<\pi/j\). The uniform theorem uses no finite verification. Only the numerical split between 8 and 9 in the corollary uses the previous classification.

Set \(t=-x<0,\ F=A-xB,\ D=z\partial_z\). For each choice of weights it suffices to exclude simultaneous zeros \[
 [z^n]e^F=[z^n]g(z)e^F=0,\qquad
 g=B\quad\text{or}\quad g=z^{-\ell},\ 1\le\ell\le j.              \tag{1}
\] The first choice tests a multiple real root, the others test contacts. If (1) is impossible uniformly at large orders, fix any such \(n\) and decrease \(c\) from a large value. Under \(t\mapsto c^jt\) and division by \(c^n\) the limit is the strict rod family with exponent \(z+t z^j/j!\), as proved in the finite ray argument. The degree is constant and the leading and constant coefficients are positive on every compact parameter interval. Real roots can leave the axis only through a multiple root. The order of two real lists can change only at a contact. Thus (1) suffices without counting phase cells or numbering roots.

Suppose to the contrary that (1) holds on a sequence \(n\to\infty\) with the same choice of \(g\). We may take subsequences freely. At the first zero in (1) adding an arbitrary constant to \(g\) and multiplying by a nonzero scalar do not affect the second zero. There are two other exact replacements we use: \[
 \begin{aligned}
 B&\ \rightsquigarrow\
     A'(z)-x z^p/p!-(n+1)/z,\\
 z^{-j}&\ \rightsquigarrow\
     z^{-j}\left(DA(z)-x\{DB(z)-z^j/(j-1)!\}\right).
 \end{aligned}                                                     \tag{2}
\] For the first, use \(B'=B+z^p/p!\) and \([z^n]F'e^F=(n+1)[z^{n+1}]e^F\). For the second apply \([z^{n+j}]DF e^F=(n+j)[z^{n+j}]e^F\). In the small-radius case we also use \[
 B\ \rightsquigarrow\ DA+x(jB-DB),                                \tag{3}
\] by applying \(D\) at order \(n\). In (2) and (3) only the vanishing of the indicated integrals is asserted.

\subsection{The first saddle}

Use the first saddle \(z_*=Re^{iq}\), where \(DF(z_*)=n\), taking the smaller real saddle with \(D^2F(R)\ge0\) when it exists, and otherwise the upper saddle at \(0<q<q_B(R)\). In particular \[
 q+R\sin q<\pi,\qquad \Re D^2F(z_*)>0\quad(q>0).
\] Here is why the construction in the \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/papers/editions/large-blocks/large-blocks.tex\#L1600-L1710}{first-saddle lemma} allows the varying short weights. Put \(V=\Im DB,\ U=\Im DA\). For \(R\le j\) that lemma gives \((V/\sin(jq))'<0\), primes here denoting angular differentiation. Each \(\sin(kq)/\sin(jq)\) increases on the first sector for \(k<j\). For \(R\ge j\), write \(W=\Im(ze^z)\), \(U_0=\sum_{k=1}^p R^k\sin(kq)/(k-1)!\). There \(V=W-U_0\) and the same lemma gives \((\log W)'< k\cot(kq)\) for every \(k<j\) before the first boundary. Thus \(W/U\) decreases and \(1-U_0/W\) decreases, and their product \(V/U\) decreases strictly while positive. This also gives the simple crossing at \(q_B\).

The ratio \(D^2A(R)/D^2B(R)\) decreases from infinity to zero by the ordered supports. For fixed \(x,c,a_k\), take \(q=0\) until this ratio reaches \(x\), then solve \(U=xV\). The real index \(DF\) increases continuously from zero to infinity, since its derivative with respect to \(\log R\) on the nonreal branch is \(\lvert D^2F\rvert^2/\Re D^2F\). At infinity on that branch \(q+R\sin q\to\pi\) by \(xW=U+xU_0\), so \(DF\sim xRe^{R\cos q}\). This gives the asserted saddle for each member of the sequence.

For bounded \(R\) use angular variable \(u=\theta\) and put \(h=1\). For \(R\to\infty\) use \(u=R\theta,\ h=R\). Set \(y=hq\) and \[
 \phi(u)=F(Re^{iu/h})-F(R)-inu/h,\qquad H(u)=\Re\phi(u).
\] The Cauchy integrals have common phase \(\phi\), with multipliers 1 and \(g(Re^{iu/h})\). We give the amplitude and separation estimates before treating the possible coalescence \(y\to0\).

\subsection{Bounded radii}

Pass to \(R\to R_0\ge0\) finite. With \(T=cR+xD^2B(R)\) we have \(T\to\infty\) because \(n\le DA(R)+xDB(R)\). Let \(cR/T\to a,\ xD^2B(R)/T\to b=1-a\). Uniformly with all fixed derivatives on compact complex disks the real height on the circle, analytically extended by its cosine series, has the limit \[
 \frac{H(u)}T\longrightarrow
 a(\cos u-1)-b\,\frac{\Re B(R_0e^{iu})-B(R_0)}{D^2B(R_0)}.       \tag{4}
\] At zero radius the quotient means \((\cos(ju)-1)/j^2\). All phase derivatives of order at least two on such disks are \(O(T)\).

If \(R_0>0\), the only maxima of (4) are the limiting first pair \(\pm y_0\), merged when \(y_0=0\). Indeed the first-arc ratio argument applies to the linear short term alone, and past \(q_B\) both the linear term and the negative tail are bounded by their values at \(q_B\), strictly for positive coefficients. At a real maximum \(a\ge b\); strict loss off zero also follows from \(1-\cos(ku)\le k^2(1-\cos u)\), strict for \(k>1\) and \(0<|u|\le\pi\). If positive critical angles tend to zero, then \(H'(y)=H'(0)=0\) and the differentiated limit (4) force \(a=b\). For \(a=0\) the limiting angle is the first tail minimum. A positive limiting angle has strictly negative second height derivative, including the pure-tail case by the simple crossing at \(q_B\). For \(R_0=0\) the same statements follow from (4) when \(a>0\), since the first minimum of \(\cos(ju)\) occurs at \(\pi/j\) and the linear term decreases. All separated arcs then lose \(\gg T\).

At a positive limiting angle in these cases the two multipliers can be made linearly independent on the conjugate saddles. For a shift use \((R/z)^\ell\), whose imaginary part is nonzero in the limit. For \(B\) use \(B/B(R)\). At \(R_0>0\), \(\Im B>0\) even at \(q_B\): in the beta integral formulas for \(DB\) and \(B\), the mean argument of the factor \(e^{vz}\) under weight \((1-v)^{j-1}\) is strictly smaller than under \((1-v)^{j-2}\). Pair \(v>w\) with \(w>v\) in the imaginary part of the product with the conjugate to see this from \(\sin((v-w)\Im z)>0\) for \(v>w\). Both arguments lie in \((0,\Im z)\); the latter, plus \(jq\), reaches \(\pi\) at \(q_B\). At \(R_0=0,\ a>0,\ y_0>0\) use \(0<jy_0<\pi\). The normalized multipliers and their angular derivatives are bounded.

\subsubsection{Small radii with a pure-tail limit}

Now \(R\to0,\ a=0,\ y\to\pi/j\). Set \(X=xR^j/j!\), so \(X\sim T/j^2,\ n\sim jX\). Put \(d=cR+XR\). The upper and lower principal angles win when \(d\to\infty\). Indeed, up to an additive constant the height is \[
 -X\cos(ju)+cR\cos u-\frac{XR}{j+1}\cos((j+1)u)
       +O(R^2+XR^2).
\] This holds with two derivatives. Each peak near \(\alpha=(2k+1)\pi/j\) moves by \(O(d/X)=o(1)\). Its height is \(X+(cR+XR/(j+1))\cos\alpha+o(d)\) since \(d^2/X=o(d)\). Every secondary peak has relative integral \(O(e^{-\delta d})\): its real curvature is \(\le-\delta X\) in a fixed neighborhood, giving the same \(O(X^{-1/2})\) width as the principal peaks. The rest loses \(\gg X\). Here and below \(\delta>0\) may change.

Shifts \(\ell<j\) retain nonzero limiting imaginary parts. For \(\ell=j\) use the second replacement in (2), multiplied by \(R^j/d\). Its values on the circle equal \[
 \frac{cR\,e^{i(1-j)u}-XR\,e^{iu}}d+o(1).
\] For the derivative use (3) divided by \(d\), giving \[
 \frac{cR\,e^{iu}-XR\,e^{i(j+1)u}/(j+1)}d+o(1).
\] The respective imaginary parts at the upper principal saddle are negative and positive, bounded away from zero. The errors are uniform with one derivative.

If \(d\) stays bounded use the reciprocal formula instead. Set \[
 n=jm+s,\quad 0\le s<j,\quad \lambda=c+m/(j+1),\quad
 v=mj!\lambda^j/x,\quad J(z)=j!B(z)/z^j .
\] Fix \(s\) along the sequence. Then \(v\asymp(\lambda R)^j=O(1)\). After division of \([z^n]e^F\) by \((-x/j!)^m\lambda^s/m!\) the exact polynomial is \[
 Q_{m,s}(v)=\sum_{i=0}^m
 \frac{(m)_{\underline i}}{m^i}(-v)^i
 [w^{ji+s}]e^{A(w/\lambda)}J(w/\lambda)^{m-i}.
\] It tends locally uniformly to \(S_s(v)=\sum_{i\ge0}(-v)^i/(ji+s)!\). Indeed \(J'(0)=1/(j+1)\) and the analytic factor tends to \(e^w\) at fixed \(i\), staying bounded on any fixed circle \(|w|=M\) for all \(i\le m\). Cauchy\textquotesingle s estimate with \(M^j>\sup|v|\) gives dominated convergence. The \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/papers/editions/large-blocks/large-blocks.tex\#L850-L893}{cyclic exponential-section lemma} gives simple positive zeros, disjoint across distinct residues. This excludes a derivative contact by convergence of derivatives at the limiting zero \(v_*>0\), and every shift \(\ell<j\) by the distinct residue of the later row, whose scaled argument tends to the same \(v_*\).

For \(\ell=j\), divide \([z^{n+j}]e^F\) by \((-x/j!)^{m+1}\lambda^s/(m+1)!\) with the \emph{same} \(\lambda,v\). The new sum has numerator \((m+1)_{\underline i}\), unchanged denominator \(m^i\), and one extra factor \(J(w/\lambda)\). If \(m/((j+1)\lambda)\to\gamma\in[0,1]\), then \(m\) times the difference of the sums tends locally uniformly to \[
 vS_s'(v)+\gamma\{jvS_s'(v)+sS_s(v)\}.
\] Indeed \((m+1)_{\underline i}-(m)_{\underline i}
=i(m)_{\underline{i-1}}\) and \(m(J(w/\lambda)-1)\to\gamma w\). The extra bounds \(O(1+i)\) on the Cauchy majorant remain summable, including the term \(i=m+1\) by the falling-factorial difference. At \(v_*\) the displayed expression is nonzero. This rules out (1) throughout the bounded-\(d\) case.

\subsection{Large radii}

Let \(R\to\infty\), so \(h=R\), and set \[
 L=D^2A(R)/R^2\asymp c/R+R^{p-2},\qquad \Lambda=xe^R .
\] In particular \(L\gg R\). Here \(y=Rq\le\pi+o(1)\), since \(q+R\sin q<\pi\). On bounded \(u\)-disks, up to a purely imaginary linear term the phase is \[
 -Lu^2/2-\Lambda(e^{iu}-1)+O((L+\Lambda)/R).
                                                                    \tag{5}
\] This and its differentiated forms follow by Taylor expansion, as \(R(e^{iu/R}-1)=iu+O(1/R)\) and \(x\sum_{k=0}^pR^k/k!\) is \(o(\Lambda/R)\). The real height error is even, so its first derivative at bounded real \(u\) is \(O((L+\Lambda)|u|/R)\).

If \(\Lambda/L\to b<\infty\), take \(T=L\). The limiting height is \(-u^2/2+b(1-\cos u)\). At \(y=0\), the curvature condition gives \(b\le1\). Along positive \(y\) the stationary equation after division by \(y\) gives \(1=b\operatorname{sinc}y_0\) at its limit. Thus the limiting maxima are the indicated pair or the origin: outside \([-\pi,\pi]\) reflection into that interval decreases \(u^2\), and sinc decreases strictly on \([0,\pi]\). A positive \(y_0\) gives strictly negative second height derivative. To check the separated arcs, for \(Y\le |u|\le\pi R/p\) the loss \(A(R)-\Re A(Re^{iu/R})\) is at least \(\delta L u^2\). Beyond this range the two highest powers, with no common angular period inside \(0<|\theta|\le\pi\), and the linear term give a loss \(\gg cR+R^{p-1}\gg LR\). The exponential can gain at most \(2\Lambda\). Choose \(Y\) large after fixing a bound on \(\Lambda/L\). On bounded \(u\)-intervals away from the limiting maxima use (5). This gives loss \(\gg L\) on all separated arcs.

If \(\Lambda/L\to\infty\), take \(T=\Lambda\). The real saddle is impossible, and the stationary equation implies \[
 y\to\pi,\qquad |y-\pi|=O(L/\Lambda+1/R).
\] Indeed (5) gives \(\operatorname{sinc}y=O(L/\Lambda+1/R)\). Near \(y\) the real second derivative is at most \(-\delta\Lambda\). The real exponent has upper envelope \[
 \Re(A(z)+x\textstyle\sum_{k=0}^p z^k/k!)
          +\Lambda e^{R(\cos(u/R)-1)},\qquad z=Re^{iu/R}.
\] At \(y\) the excess of this envelope is \(O(\Lambda(L/\Lambda+1/R)^2)=o(L+\Lambda/R)\). Between \(y\) and \(2\pi\) the envelope drops by \(\gg L+\Lambda/R\), by the quadratic short-term loss and the change in the real coordinate of \(z\). It continues decreasing through \(\pi R/p\). Beyond, the exponential in the envelope is \(O(\Lambda e^{-\delta R})\), while replacing the polynomial part at \(y\) by its positive-axis value costs \(O(L)+o(\Lambda)\). Within \([-2\pi,2\pi]\) and away from fixed neighborhoods of \(\pm\pi\), (5) gives loss \(\gg\Lambda\). Hence all separated arcs lose at least \(\delta(L+\Lambda/R)\gg\sqrt\Lambda\).

For \(\ell\le j\), take multiplier \((R/z)^\ell\). If \(y_0>0\), its imaginary part at \(z_*\) has magnitude \(\asymp 1/R\) and its local \(u\)-derivative is \(O(1/R)\). For the derivative contact when \(\Lambda/L\) is bounded use \(B(z)/e^R\), tending to \(e^{iu}\) on bounded disks. A positive \(y_0\) is strictly below \(\pi\). When \(\Lambda/L\to\infty\), use the first replacement in (2), subtract its value at \(R\), and divide by \(n/R^2\). Indeed \(n=\Re DF(z_*)\asymp cR+R^p+\Lambda R\) since \(y\to\pi\). On bounded \(u\)-disks the nonconstant part of \(A'\) varies by \(O(R^{p-2})\), the \(xz^p\) term by \(O(xR^{p-1})=o(\Lambda/R)\) and \((n+1)/z\) by \(O(n/R^2)\). The imaginary part of \(A'(z_*)\) is nonnegative and the term \(-(n+1)/z_*\) contributes \(\sim\pi n/R^2\) to the imaginary part. Thus the normalized imaginary part stays positive and bounded away from zero and the local derivative is bounded. In all cases these centered multipliers on the full circle grow at most polynomially in \(T\).

\subsection{Local integrals and the fold}

For a separated nonreal pair with \(y\to y_0>0\), the estimates above give \(\Re\phi''(y)\le-\delta T\) and bounded derivatives through third order after division by \(T\). Center the multiplier by subtracting its real part at the saddle and dividing by the imaginary part there. It then has value \(i\) at \(y\) and bounded local derivative. The upper Gaussian integral with multiplier 1 is \[
 Z(1+o(1)),\qquad Z=e^{\phi(y)}\sqrt{2\pi/(-\phi''(y))}.
\] The centered one is \(iZ+o(|Z|)\). This follows by scaling by \(T^{-1/2}\) and the local negative quadratic bound. The lower integrals are the conjugates. The separated arcs are negligible by the losses above, including the width estimate for secondary peaks at small radii. Thus simultaneous zeros would force both real and imaginary parts of \(Z/|Z|\) to tend to zero. An isolated real maximum with strictly negative limiting second derivative instead gives a positive leading Gaussian for the first coefficient alone.

It remains that \(y\to0\) and \(\phi''(0)/T\to0\). Equations (4) and (5) yield, on a fixed small complex disk, \[
 \phi(u)=i A_1u-Ku^2/2+i C_3u^3/6-C_4u^4/24+O(T|u|^5),
 \quad C_3,C_4\asymp T,\quad C_3,C_4>0.                           \tag{6}
\] All displayed coefficients are real. At bounded radii \(a=b=1/2\) and the positive signs follow because \(D^rB(R)/D^2B(R)\ge j^{r-2}\) for \(r=3,4\), while the short part has limiting exponent 1. At large radii \(\Lambda/L\to1\) and both signs follow from (5). The analytic bounds give differentiated Taylor remainders. At \(y=0\) we have \(A_1=0,\ K\ge0\). For \(y>0\) the real and imaginary parts of \(\phi'(y)=0\) give \[
 K=-C_4 y^2/6+O(Ty^4),\qquad A_1=-C_3 y^2/2+O(Ty^4).
\] Near zero each multiplier can, by a real affine change, be normalized to \(G(u)=iu+O(u^2)\), uniformly on a complex disk. For shifts use \((1-(R/z)^\ell)h/\ell\); for the derivative use \((B(z)-B(R))h/DB(R)\). The full-circle bounds remain polynomial.

If \(y=0,\ K/T^{2/3}\to\infty\), the real loss on a small interval is at least \(Ku^2/2+\delta Tu^4\) by evenness. The positive Gaussian approximation at width \(K^{-1/2}\) follows as \(T/K^{3/2}\to0\). If \(y=0,\ K=O(T^{2/3})\), or if \(y>0\) and \(Ty^3=O(1)\), set \(\epsilon=T^{-1/3}\) and pass to limits \[
 A_1\epsilon\to A_*,\quad K\epsilon^2\to B_*\ge0,\quad
 C_3\epsilon^3\to C_*>0.
\] Translate a fixed small interval \([-\eta,\eta]\) to \(\Im u=\epsilon\), with the two short connectors. For \(u=s+i\epsilon,\ |s|\le\eta\), (6) gives \[
 \Re\phi(u)\le C-\delta T^{2/3}s^2-\delta T s^4 .
\] Indeed the cubic supplies \(-C_3\epsilon s^2/2\), the quartic supplies \(-C_4 s^4/24\), and the possible positive quadratic error from \(K<0\) is \(O(T^{1/3}s^2)\). The connectors lose \(\gg T\) for fixed small \(\eta\). Put \(u=\epsilon w\). After scaling the second multiplier by \(1/\epsilon\), dominated convergence gives the two limits \(J(A_*),J'(A_*)\), where \[
 J(a)=\int_{\mathbb R+i}\exp(iaw-B_*w^2/2+i C_*w^3/6)\,dw .
\] They cannot both vanish. Integration by parts yields \(aJ+B_*J'-C_*J''/2=0\). Uniqueness of this linear differential equation would force \(J\equiv0\), contrary to uniqueness of the Fourier transform of the nonzero integrable density on the translated line.

Finally suppose \(y>0,\ Ty^3\to\infty,\ y\to0\). Use the upper path \(u=y+(1+i\delta_0)w,\ -y\le w\le\eta-y\), \(\delta_0=1/2\), together with its reflection \(u\mapsto-\bar u\) and connectors back to \(\pm\eta\). At the common central point \(u=-i\delta_0 y\) the paths join. Taylor expansion about \(y\) gives \[
 \Re(\phi(u)-\phi(y))
 = C_3w^2\left[-\delta_0 y-(3\delta_0-\delta_0^3)w/6
               +O(y^2+y|w|+w^2)\right]
 \le-\delta T w^2(y+|w|).
\] Use \(|w|\le y\) for \(w<0\). On the connector \(u=\eta+iv\) with \(0\le v\le\delta_0\eta\), the derivative of the real height in \(v\) is \(-C_3(\eta^2-v^2)/2+O(T\eta^3)+o(T)\), strictly negative for small fixed \(\eta\) and large \(n\). The original endpoint already loses \(\gg T\). At width \((Ty)^{-1/2}\) the resulting Gaussian has nonzero complex amplitude since \(\phi''(y)=i C_3 y+O(Ty^2)\) and the tilted quadratic has strictly negative real part. Its cubic error on bounded scaled intervals is \(O((Ty^3)^{-1/2})\), and the distance to the joining point in scaled units tends to infinity. Center \(G\) by its real part at \(y\) and divide by \(\Im G(y)\sim y\). Its variation is \(O(|w|/y)\), tending to zero on this scale and dominated by a linear function of the scaled distance. The two conjugate Gaussian argument applies again. The full-circle factor \(1/y\) is harmless since \(1/y=O(T^{1/3})\). This excludes the final possibility in (1) and proves the theorem.

\clearpage
\chapterhead{ordinary-three}{Two free short-block weights at threshold three}{Two free short-block weights at threshold three}
Let \(c\ge c_0>0\), \(0<b_0\le b\le b_1<\infty\) and \[
 P_n(c,b,t)=n![z^n]\exp(cz+bz^2/2+tB(z)),\qquad
 B(z)=e^z-1-z-z^2/2 .
\] Use \(f\prec g\) for strict interlacing of simple negative roots in which the last root on the right belongs to \(g\).

\textbf{\color{sea}Theorem.} There exists \(N=N(c_0,b_0,b_1)\) such that \(P_n\prec P_{n+\ell}\) whenever \(n\ge N\) and \(1\le\ell\le3\). The cutoff is uniform on the entire indicated set of weights.

Thus the \hyperref[ch:ordinary-new]{finite ray criterion} applies to \textbf{all} rows of this family with \(c\ge b\) after testing a finite prefix. Here take \(c_0=b_0\) and test through row \(N+3\). For fixed \(b\), the successful set on that half-line is either \([b,\infty)\) or \((c_*,\infty)\), with \(c_*\) a root of an adjacent resultant in that prefix. For algebraic \(b\) the endpoint is algebraic. This proof does not locate \(N\) or decide the endpoint at \(b=c=1\).

\subsection{Proof}

We extend the \hyperref[ch:ordinary-contact]{uniform contact argument} to \(j=3\). Set \(A(z)=cz+bz^2/2,\ F=A-xB,\ x>0\). As in that argument it suffices to exclude along any sequence \(n\to\infty\) a simultaneous vanishing \[
 [z^n]e^F=[z^n]g(z)e^F=0,\qquad
 g=B\quad\hbox{or}\quad g=z^{-\ell},\quad 1\le\ell\le3.           \tag{1}
\] Indeed the first choice rules out a multiple negative root and the other choices rule out contacts. For fixed \(n,b\) start at large \(c\), where the rescaling \(c^{-n}P_n(c,b,c^3t)\) tends to \(n![z^n]\exp(z+tz^3/6)\). Its strict comparisons follow by the two-term recurrence in the finite ray argument. Degrees, leading coefficients and values at zero cannot degenerate as \(c\) decreases on a compact interval. This continuation needs no order restriction between \(b\) and \(c\).

Take the first saddle \(Re^{iq}\) of \(F(z)-n\log z\), including the real branch, as in the uniform contact proof. The first-saddle construction there uses only \(1\le h<j\) for the short powers, the \hyperref[ch:ordinary-fourier]{angular comparison}, and the \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/papers/editions/large-blocks/large-blocks.tex\#L1600-L1719}{first-sector inequalities} valid for \(j\ge2\). Its bounded-radius proof, including the reciprocal series when \(R\to0\), applies verbatim with \(j=3\). In particular the short terms beyond \(cz\) in the small-radius expansion are \(O(R^2)\) with all fixed angular derivatives. The bounded-radius fold argument uses \(j>1\).

The remaining case is \(R\to\infty\). Put \[
 \begin{gathered}
 u=R\theta,\quad y=Rq,\quad z=Re^{iu/R},\qquad
 \phi(u)=F(z)-F(R)-inu/R,\quad H=\Re\phi,\\
 L=c/R+2b,\qquad \Lambda=xe^R,\qquad M=L+\Lambda/R,\qquad
 d=c+bR-n/R .
 \end{gathered}                                                     \tag{2}
\] Here \(L\ge 2b_0\) can stay bounded. Also \(0\le y\le\pi+o(1)\) by \(q+R\sin q<\pi\) on the upper branch. On fixed complex disks, with all fixed derivatives, we have \[
 \phi(u)=idu-Lu^2/2-\Lambda(e^{iu}-1)
        +\frac{\Lambda}{2R}u^2 e^{iu}
        +O(L/R+\Lambda/R^2).                                     \tag{3}
\] This follows by expanding \(z-R=iu-u^2/(2R)+O(R^{-2})\). The correction \(x(z+z^2/2-R-R^2/2)\) is exponentially small relative to \(\Lambda\). The real part of (3) without its linear term is even. The error in the first derivative of the real part therefore has an extra factor \(O(|u|)\) on fixed real intervals.

Pass to subsequences for the following alternatives.

\begin{itemize}
\tightlist
\item
  If \(\Lambda=O(L)\), then \(d=O(L)\) by \(\phi'(y)=0\).
\item
  If \(\Lambda/L\to\infty\), the real branch is impossible by its curvature condition. The real part of \(\phi'(y)=0\) gives \(\operatorname{sinc}y=O(L/\Lambda+1/R)\), hence \(y=\pi+O(L/\Lambda+1/R)\). The imaginary part gives \(d=-\Lambda+O(M)\).
\end{itemize}

In either case \(n/R^2\asymp M\) by (2). This permits the same normalized local multiplier in all regimes. For the shifts use \[
 G(u)=\frac{R}{\ell}(1-e^{-i\ell u/R}).
\] For \(B\) use \[
 J(z)=A'(z)-xz^2/2-(n+1)/z,\qquad
 G(u)=\frac{J(z)-J(R)}{b-xR+(n+1)/R^2}.
\] Indeed \(B'=B+z^2/2\) and coefficient differentiation give \([z^n]J e^F=x[z^n]B e^F\). The denominator is comparable to \(M\), since \(xR=o(\Lambda/R)\). Both multipliers satisfy \[\begin{gathered}
 G(0)=0,\quad G'(0)=i,\quad G(u)\longrightarrow iu
 \ \text{on fixed complex disks},\\[2pt]
 |G(u)|\le C|u|
 \quad (|u|\le\pi R,\ u\text{ real}).
\end{gathered}                             \tag{4}
\] The last estimate follows from \(|e^{iv}-1|\le |v|\) for real \(v\). Thus (1) forces both integrals \(\int_{-\pi R}^{\pi R} e^{\phi(u)}(1,G(u))\,du\) to vanish.

\subsubsection{Two estimates for the tails}

For \(v=R\sin(u/R)\) and \(w=R(1-\cos(u/R))\) write exactly \[
 \begin{aligned}
 E(u)&=-(c+x)w-(b+x)v^2+\Lambda(1+e^{-w}),\\
 H(u)&=E(u)-\Lambda e^{-w}(1+\cos v).
 \end{aligned}                                                     \tag{5}
\] On \(|u|\le\pi R/2\), \((c+x)w+(b+x)v^2\ge\delta L u^2\) for an absolute \(\delta>0\). On the remainder the loss from the first term alone is at least \(cR\). For \(\Lambda=O(L)\) this controls all tails, since \(cR/L\to\infty\) and \(c\ge c_0\).

Now take \(\Lambda/L\to\infty\). At the principal peak \[
 E(y)-H(y)=O(\Lambda(L/\Lambda+1/R)^2)=o(M).
\] Uniformly on \(2\pi\le |u|\le\sqrt R\), the differences \(w(u)-w(y)\) and \(v(u)^2-v(y)^2\) are bounded below by positive constants times \(u^2/R\) and \(u^2\), respectively. The exponential \(e^{-w}\) is bounded below there. Therefore \[
 H(u)-H(y)\le -\delta M u^2-\delta\Lambda(1+\cos v).               \tag{6}
\] Constants denoted by \(\delta\) may decrease. Since \(dv/du\ge1/2\), the integral of the second exponential on each unit interval is \(O(\Lambda^{-1/2})\), by quadratic comparison at odd multiples of \(\pi\). On \(\sqrt R\le |u|\le\pi R/2\) the loss from \(H(y)\) is at least \(\delta(Lu^2+\Lambda)\), by comparing the envelope at \(y\) and at \(u\). Beyond this interval the loss is at least \(\delta(cR+\Lambda)\) since \(e^{-w}\le e^{-R}\) and \(cR\gg L\) with \(cR/L\to\infty\). Consequently for either multiplier in (4) or 1 the normalized absolute tail, divided by \(e^{H(y)}/\sqrt\Lambda\), on \(U\le |u|\le\pi R\), \(U\ge2\pi\), is bounded by \[
 C\sum_{k\ge\lfloor U\rfloor}(1+k)e^{-\delta M k^2}+o(1).
                                                                    \tag{7}
\] The peak width in (6) matters when \(M\) grows slowly compared with \(\Lambda\).

\subsubsection{\texorpdfstring{Diverging \(M\)}{Diverging M}}

For \(\Lambda=O(L)\) one has \(L\to\infty\). The height divided by \(L\) tends on compact sets to \(-u^2/2+\lambda(1-\cos u)\), where \(\lambda=\lim\Lambda/L\). For the real branch \(H''(0)\le0\) gives \(\lambda\le1\). On the nonreal branch pass to \(y\to y_0\in[0,\pi]\). Divide \(H'(y)=0\) by \(Ly\), using the extra factor of \(y\) in the derivative error of (3), to get \(1=\lambda\operatorname{sinc} y_0\). In particular at the fold the chosen saddle converges to zero. If \(\lambda<1\) there is a single nondegenerate real maximum. If \(\lambda>1\) the two maxima solve \(\operatorname{sinc}u=1/\lambda\) on \([-\pi,\pi]\) and are nondegenerate. Reflection into this interval excludes further maxima. At \(\lambda=1\) the cubic and quartic coefficients in the \hyperref[ch:ordinary-contact]{fold proof} satisfy \(C_3/L,C_4/L\to1\) by (3). The same proof with \(T=L\) now applies. Its hypotheses are the uniform analytic expansion near the origin, the normalized linear term (4), and negligible tails, supplied here by (5). In using that proof the factor \(O(|u|)\) in (4) is integrated against the Gaussian tail bound on \(|u|\le\pi R/2\) and against \(e^{-\delta cR}\) beyond. This avoids a global bound in terms of \(L\) alone.

For \(\Lambda/L\to\infty\), the peaks near \(\pm\pi\) are separated and \(\Re\phi''(y)\sim-\Lambda\) by (3). On \([-2\pi,2\pi]\) outside their fixed neighborhoods the loss is \(\gg\Lambda\). The rest is negligible by (7) with \(U=2\pi\) and \(M\to\infty\). At the upper peak the two Gaussian integrals are proportional to \(1,i\pi+o(1)\), with the same nonzero complex amplitude. The lower peak contributes their conjugates. The two real sums cannot simultaneously vanish.

\subsubsection{\texorpdfstring{Bounded \(M\) and bounded \(\Lambda\)}{Bounded M and bounded Lambda}}

Take limits \(L\to L_*>0,\ \Lambda\to\lambda\ge0,\ d\to a\). Equations (3)--(5) and dominated convergence give the two limits \(I(a),I'(a)\), where \[
 \begin{aligned}
 I(a)&=\int_{\mathbb R}
   \exp(iau-L_*u^2/2-\lambda(e^{iu}-1))\,du\\
 &=\sqrt{2\pi/L_*}\,\exp(\lambda-a^2/(2L_*))\,f_q(s),\\
 q&=e^{-1/L_*},\qquad s=\lambda e^{-(a+1/2)/L_*},\qquad
 f_q(s)=\sum_{k\ge0}\frac{(-s)^k q^{k(k-1)/2}}{k!}.
 \end{aligned}
\] The deformed exponential and the sum over odd peaks in the next case also occur in the \href{https://github.com/PerAlexandersson/RealRooted/issues/601}{A355144 analysis}. The two multipliers in (4) keep both limits usable with unbounded singleton weight and independent pair weight. Expand the last exponential inside the integral and use the Gaussian Fourier transform. The \href{https://arxiv.org/abs/1501.02700}{deformed exponential} has no multiple positive root, as can be seen here directly. One has \(f_q(0)=1,\ f_q'(s)=-f_q(qs)\). If \(s\) and \(qs\) were zeros, Rolle would give a zero between \(q^2s\) and \(qs\). Iterating on successive pairs gives a strictly decreasing sequence whose every second term is at most \(q\) times the preceding pair\textquotesingle s larger term. Its limit is zero, a contradiction. For \(\lambda=0\) the Gaussian is nonzero. For \(\lambda>0\), \(ds/da=-s/L_*\ne0\), so \(I,I'\) cannot vanish together.

\subsubsection{\texorpdfstring{Bounded \(M\) and \(\Lambda\to\infty\)}{Bounded M and Lambda tending to infinity}}

Let \(M\to m>0\) and \(d\bmod 2\to a\bmod 2\). Here \(d+\Lambda=O(1)\). Every fixed odd peak \(u_k=(2k+1)\pi\), \(k\in\mathbb Z\), contributes on the scale \(u=u_k+s/\sqrt\Lambda\). Equation (3) gives, for bounded \(s\), \[
 \phi(u)-2\Lambda-idu_k=-s^2/2-Mu_k^2/2+o(1).
\] In each fixed small neighborhood, (5) gives an integrable Gaussian majorant on this scale because \(v-u=O(R^{-2})\) there and \(\Lambda=O(R)\). Away from the odd peaks in any fixed interval there is a loss \(\gg\Lambda\). Since \(H(y)\le2\Lambda\) and \(M\ge2b_0\), (7) permits passage to the infinite sum. After multiplication by \(\sqrt{\Lambda/(2\pi)}\,e^{-2\Lambda}\), the two integrals tend to \(T(a),T'(a)\) with \[
 T(a)=\sum_{k\in\mathbb Z} e^{-m u_k^2/2}e^{iau_k}.
\] For a short proof of simplicity set \(Q=e^{-4m\pi^2}\) and \[
 \Theta(z)=\sum_{k\in\mathbb Z} Q^{k(k+1)/2}z^k,\qquad
 T(a)=e^{-m\pi^2/2+i\pi a}\Theta(e^{2\pi i a}).
\] The series is holomorphic on \(\mathbb C^\times\), positive at \(1\) and satisfies \(\Theta(Qz)=(Qz)^{-1}\Theta(z)\). Choose \(1<r<1/Q\) such that the circle of radius \(r\) misses the zeros. The circle of radius \(Qr\) also misses them. Its image winds once less around zero by the functional equation. Thus the annulus \(Qr<|z|<r\) has exactly one zero counted with multiplicity. In particular a zero on the unit circle must be simple, excluding simultaneous vanishing of \(T,T'\).

These cases exclude (1) and complete the proof.

\subsection{A finite-order test at an old root}

For \(c\ge b>0\) suppose the strict adjacent comparisons are known through row \(n\) at \(c\). At a root \(t=-x\) of \(P_n\), put \[
 H(u)=P_{n-1}(c+u,b,-x)/P_{n-1}(c,b,-x),\qquad
 I=\int_0^1 H(u)\,du,\qquad r=H'(0)>0 .
\] The \hyperref[ch:ordinary-new]{Pascal lemma} gives \(H>0\) on \([0,1]\). Indeed the binomial expansion of \(P_{n-1}(c+u)\) expresses it as the expectation of \(C_{n-1,K}\) with \(K\sim\mathrm{Bin}(n-1,u)\). This is the \href{https://github.com/PerAlexandersson/RealRooted/issues/1773\#issuecomment-6310932003}{binomial mixture}. Every such row precedes \(P_n(c)\). The lag-two comparison gives the sign of \(r\).

The insertion identity in the singleton variable is \[
 P_{k+1}(c)=(c+x)P_k(c)+(b+x)\partial_cP_k(c)-xP_k(c+1).
\] Apply it at \(k=n-1,n\), using \(\partial_cP_n=nP_{n-1}\), to get \[
 xH(1)=c+x+(b+x)r,\qquad
 \frac{P_{n+1}}{nP_{n-1}}=b+x-xI .
\] Consequently the desired adjacent sign is equivalent to \[
 \frac{H(1)}{I}<r+\frac{c+x}{b+x}.
\] It suffices even that \(H'(u)\le r H(u)\) on \([0,1]\). Indeed, integrating \((uH(u))'\) gives \(H(1)<(1+r)I\). This condition only tests the logarithmic derivative against its initial value on a single interval at an old root. In terms of \href{https://github.com/PerAlexandersson/RealRooted/issues/1773\#issuecomment-7183253286}{Alexandersson\textquotesingle s shift determinant}, writing \(P_k(v)=P_k(v,b,-x)\), it is the sign of \[
 rH(u)-H'(u)=
 \frac{n-1}{P_{n-1}(c)^2}\big(
 P_{n-2}(c)P_{n-1}(c+u)-P_{n-1}(c)P_{n-2}(c+u)\big).
\] The same sufficient condition thus works with two free weights. The argument does not establish that sign in every order.

\subsection{What the upstream report supplies}

The \href{https://github.com/PerAlexandersson/RealRooted/issues/601\#issuecomment-6108976046}{A355144 report} records the all-row splitness theorem and the two certificate ranges \(8\le n\le399\) and \(n\ge400\). The \href{https://github.com/PerAlexandersson/RealRooted/issues/1424}{critical-sign issue, under Consumers} explicitly describes the A355144 product certificate as proved and identifies strict consecutive interlacing as its direct consequence. The \href{https://github.com/PerAlexandersson/RealRooted/issues/1773\#issuecomment-6561885840}{assembly audit} identifies the strict-interlacing lemma used in the proof.

Taking the reported certificate as input gives, at \(b=c=1\), \[
 P_{n+1}(\rho)\,\rho P'_n(\rho)>0
 \qquad(P_n(\rho)=0,\ n\ge8).
\] Since the roots are negative, \(P_{n+1}(\rho)/P_n'(\rho)<0\); the product excludes multiple roots. Alternating signs give one new root between each two old roots and one to the right. If the degree increases, the positive leading term gives the remaining root to the left. The \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/partition-zeros/verification/singleton.log}{small rows} supply the start. The Pascal and singleton-weight lemma now gives all three strict comparisons for every \(c\ge1,\ b=1\).

This last deduction cites the reported product certificate. The \href{https://github.com/PerAlexandersson/RealRooted/issues/1773}{upstream statement} identifies only splitness as a standalone exported all-rank theorem. The \href{https://github.com/sqrt-of-2/real-rooted-oeis-proofs/blob/30ec7debd944e2c96c592b1859d0ed5e60f45f6b/ProofsOeis/A355144FinalAssembly.lean}{downstream source} was inaccessible for direct inspection. The uniform theorem and finite-order test above use no downstream results.

\clearpage
\chapterhead{ordinary-signed}{Root signs and the limits of local tests}{Root signs and the limits of local tests}
Write \(s=j-1\), \(a=j-2\), \(j\ge3\), and use coefficients without factorials in front: \[
 B(z)=\sum_{h\ge j}z^h/h!,\qquad
 C_r(c,t)=[z^r]\exp\left(cz+\sum_{h=2}^s z^h/h!+tB(z)\right).
\] The ordinary choice is \(c=1\). Throughout, \(t=-x<0\), a dot denotes the derivative in \(t\), and negative coefficient indices give zero. For comparison with the earlier-row test in the ordered problem, we keep the entire factorial tail even when imposing a recurrence at just a finite number of rows.

\subsection{Exact decomposition at an old root}

Suppose \(c\ge1\) and the true ordinary rows strictly interlace consecutively through row \(n\ge j\). Take a zero of \(C_n\), write \(d_i=\sigma C_{n-i}(c,-x)\), and choose \(\sigma\in\{-1,1\}\) so that \(\dot d_0>0\). The \hyperref[ch:ordinary-new]{strict window lemma} gives \(d_1,\ldots,d_j>0\). Set \[
 T_i=\sum_{h=1}^a d_{i+h}/h!,\qquad
 H_i=\sum_{h\ge a+1} d_{i+h}/h!=\dot d_i+d_{i+s}/s!,
 \qquad T_{0,\ell}=\sum_{h=1}^\ell d_h/h!.
\] Insertion in the two rows gives \[
 x H_1=c d_1+T_1,\qquad (n+1)d_{-1}=T_0-x H_0 .
\] In particular both \(H_0,H_1\) are positive. Define \[
 M=d_{a+1} H_0-d_a H_1,\qquad
 \Delta_\ell=d_{\ell+1}^2-d_\ell d_{\ell+2}.
\] Then the following identity has positive multipliers on every quantity on the right: \[
 \boxed{\displaystyle
 -(n+1)H_1 d_{-1}
 =c d_1H_0+\frac{T_0}{d_a}M+
 H_0\sum_{\ell=1}^{a-1}T_{0,\ell}
                   \frac{\Delta_\ell}{d_\ell d_{\ell+1}} .}       \tag{1}
\] Indeed the left side is \((c d_1+T_1)H_0-T_0H_1\). Subtract the term with \(M\) and telescope \(d_{h+1}/d_h-d_{a+1}/d_a\).

The sign needed for strict adjacency is positivity of (1). At a failure at least one of \(M,\Delta_1,\ldots,\Delta_{j-3}\) must be \textbf{strictly} negative. The exact amount required is given by the positive first term. For \(m=n-j+2\), the identity \[
 H_i=\sigma\int_0^1\frac{(1-u)^{a-1}}{(a-1)!}
          \big(C_{m-i}(c+u,-x)-C_{m-i}(c,-x)\big)\,du
\] uses the same common sign as above. Thus \(M\) is a single weighted shift determinant at row \(m\). In particular \(j=3\) needs no separate short-distance Turán term. In the notation of the \hyperref[ch:ordinary-three]{earlier threshold-three test} with pair weight one, \(H_0/d_1=I-1\) and \(M/d_1^2=rI-H(1)+1\). The identity extends that test to every cutoff and separates the additional short-distance terms.

The shift determinant and the beta average are from \href{https://github.com/PerAlexandersson/RealRooted/issues/1773\#issuecomment-7182666597}{Alexandersson\textquotesingle s ladder argument} and its \href{https://github.com/PerAlexandersson/RealRooted/issues/1773\#issuecomment-7183253286}{endpoint case}. Here the beta parameter is \(j-2\), the underlying rows all have cutoff \(j\), and the sign is sampled at an ordinary old root. Equation (1) separates the short terms for this particular sampling. It does not assume the unsolved all-order ladder inequality.

\subsection{Failure of local tests even with arbitrarily many differentiated equations}

The next result concerns possible inputs to a root-sign induction. All sign conditions in the result are evaluations at \textbf{one} value of the mark. We do not claim that the auxiliary polynomials have real roots throughout, positive coefficients, or the correct recurrence in the omitted middle rows.

\textbf{Proposition.} Fix \(j\ge3\), any starting length \(K\ge0\), any backward depth \(L\ge j\), and any derivative order \(A\ge2\). There are arbitrarily large \(n\), arbitrarily small \(x>0\), and real polynomials \(V_r(t)\), \(0\le r\le n+1\), with the following properties.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  The rows through \(K\) are the actual ordinary rows \(C_r(1,t)\). Each \(\deg V_r\le\lfloor r/j\rfloor\). In every row the full mark-derivative identity \(\dot V_r=[z^r]B(z)V(z,t)\) holds identically, where \(V=\sum V_r z^r\).
\item
  At \(t=-x\) the complete insertion equations \[
   r V_r=\sum_{h=1}^{s} V_{r-h}/(h-1)!
            +t\sum_{h\ge j} V_{r-h}/(h-1)!                     \tag{2}
  \] hold for \(n-L\le r\le n+1\), including their first \(A-1\) derivatives in the mark. No tail has been discarded.
\item
  At that point \(V_n=0\), \(\dot V_n>0\), and \textbf{\(V_{n+1}>0\)}. For \(0\le i\le L\) the values \(V_{n-i}^{(b)}\), \(0\le b\le A\), are all strictly positive except \(V_n=0\). For \(0\le i<k\le L\), \(0\le b<A\), \[
   V_{n-i}^{(b+1)}V_{n-k}^{(b)}
         -V_{n-i}^{(b)}V_{n-k}^{(b+1)}>0.                     \tag{3}
  \] All zeros among the older scalar values can be assigned signs so that changes of sign are at least \(j\) steps apart.
\item
  The unit shift \(U_r=[z^r]e^z V\) also has positive values in the same window through derivative order \(A-1\). For \(r=n-L,\ldots,n\), \(q\in\{r,r+1\}\) with \(q\le n\), and \(0\le b\le A-2\), it satisfies \[
    V_q^{(b+1)}U_r^{(b)}-V_q^{(b)}U_r^{(b+1)}>0 .
  \] The comparisons (3) hold for the shifted rows through \(b=A-2\) as well.
\end{enumerate}

The construction uses two facts. First, the remote tail can realize any prescribed finite table of values and mark derivatives. Second, one can prescribe such a table satisfying (2) with strict margins in every sign test just listed.

\subsubsection{Interpolation by remote coefficients}

Fix a finite range \(-1\le i\le M\). Prescribe arbitrary numbers \(D_i^b\) for \(0\le b\le A\) in that range. Write \[
 V(z,t)=\exp((t+x)B(z))\sum_{k=-1}^{n}w_k z^{n-k}
          \pmod{z^{n+2}}.
\] Set \(w_i=D_i^0\) in the prescribed range and \(w_{n-r}=C_r(1,-x)\) for \(0\le r\le K\). To arrange \(V_{n-i}^{(b)}(-x)=D_i^b\) for \(1\le b\le A\), the remaining columns have entries \([z^{k-i}]B(z)^b\). The rows of this matrix are independent even on the progression \(k=M+j,M+2j,\ldots\).

Indeed, multiply column \(k\) by \((k+1)!\). As \(k\) increases the entry with indices \(i,b\) has leading part \[
      (k+1)_{\underline{i+1}}\,b^{k-i}.
\] All other parts are polynomials in \(k\) times \(d^k\) with \(1\le d<b\), apart from finitely supported terms. This follows by expanding \(B=e^z-\sum_{h=0}^s z^h/h!\). In a vanishing linear combination take the largest \(b\) and then the largest \(i\) at that \(b\). Division by the displayed leading term contradicts vanishing along the progression.

Consequently a finite set of columns, fixed independently of the data and of \(n\), spans the table. Choose \(n\) so large that the last of those columns precedes \(n-K\) by at least \(j\). Solve on that set and put all other unassigned coefficients equal to zero. This gives the desired derivatives. It also proves the degree bound, the mark identity, and the asserted actual starting rows. If the prescribed scalar values for \(1\le i\le M\) and the true starting values are positive, every possible intervening sign change may be placed at a nonzero column. The gaps between successive such columns at which the sign can change are at least \(j\).

\subsubsection{A table with the wrong forward sign}

Take \(M=L+(A+2)j\), choose the columns and then \(n\) as above, and keep \(n\) fixed. Put \(e_i^b=x^b D_i^b\). Since the long sum in (2) is \(\dot V_{r-1}+V_{r-j}/s!\), the differentiated equations at \(r=n-i\) are exactly \[
 e_{i+1}^{b+1}
 =\sum_{h=1}^s\frac{e_{i+h}^{b}}{(h-1)!}
 -(n-i)e_i^b-\frac{x}{s!}e_{i+j}^b
 + b e_{i+1}^b+\frac{b x}{s!}e_{i+j}^{b-1}.                   \tag{4}
\] Terms with multiplier zero are omitted. Use this formula for \(0\le i\le M-(b+1)j\) in successively increasing \(b<A\). The free entries \(e_0^{b+1}\) are given below. At \(i=-1\) solve (4) instead for \(e_{-1}^b\) using its nonzero multiplier \(-(n+1)\). Unused entries may be filled arbitrarily.

Let \(a=s-1\) as before. With a positive real parameter \(p\) put \[
 F_h=\prod_{v=0}^{h-1}(p-2v),\qquad
 K_0=0,\qquad K_{b+1}=K_b+a+\mathbf1_{s=2}\,b .
\] Specify \(e_0^0=0\), \(e_i^0=F_i\) for \(1\le i\le M\), and \[
        e_0^b=\frac12\,\frac{F_{ab}}{(a!)^b}(1+K_b/p)
                  \quad (1\le b\le A).
\] First evaluate the polynomial recursion (4) at \(x=0\), and let \(p\) tend to infinity. For \(i\ge1\) in the computed range, \[
        e_i^b=\frac{F_{i+ab}}{(a!)^b}
                (1+K_b/p+O(p^{-2})).                           \tag{5}
\] In (4) the term with \(h=s\) gives the leading expression for \(e_{i+1}^{b+1}\). The \(h=s-1\) term contributes \(a/p\) in relative size. The explicit \(b e_{i+1}^b\) contributes \(b/p\) only for \(s=2\); all remaining terms are relatively \(O(p^{-2})\) or smaller, since \(n\) is fixed. This proves (5) by induction, including the step producing \(e_1^{b+1}\) from the exceptional index zero.

The forward value is \[
 (n+1)e_{-1}^0=\sum_{h=1}^a F_h/h!-e_0^1
              =\frac{p^a}{2a!}(1+O(p^{-1}))>0
 \qquad (x=0).
\] For every nonzero denominator needed below, (5) gives \[
 \frac{e_i^{b+1}}{e_i^b}=\frac{p^a}{a!}
 \left(1+\frac{K_{b+1}-K_b-2a(i+ab)-a(a-1)}p
          +O(p^{-2})\right).                                 \tag{6}
\] This includes \(i=0,\ b\ge1\), where the halves cancel. It is strictly decreasing in \(i\) to the order shown, proving (3); the comparison with \(e_0^0=0\) is direct. Also, for \(k=i\) or \(k=i-1\ge0\), the ratio at \((k,b)\) exceeds the one at \((i,b+1)\) by a positive leading difference, since \[
          2a(i-k+a)-\mathbf1_{s=2}>0 .
\] When the denominator \(e_0^0\) occurs, use the cross product directly. These are exactly the unit-shift comparisons at \(x=0\) after continuous rescaling, because \[
       x^{b+1}U_{n-i}^{(b)}
           =e_i^{b+1}+x\sum_{h=0}^s e_{i+h}^b/h!.
\] The shifted pair comparisons follow from (3) at level \(b+1\). Now fix \(p\) large enough for all strict signs and take \(x>0\) sufficiently small. All strict inequalities remain valid by continuity, and the actual starting values are positive. Apply the interpolation argument to \(D_i^b=e_i^b/x^b\). This proves the proposition.

The local obstruction differs from earlier \href{https://github.com/PerAlexandersson/RealRooted/issues/1773\#issuecomment-6312031295}{artificial interlacing windows for ordinary Bell rows} and \href{https://github.com/PerAlexandersson/RealRooted/issues/1773\#issuecomment-6312541615}{artificial two-step packets}. It imposes arbitrarily many genuine recurrence equations and their mark derivatives, but only tests the order signs pointwise. In particular it does not rule out arguments using a global coefficient bound on the tail, a separation estimate on \(x\), or genuine polynomial order on all earlier rows.

\subsection{A second obstruction with positive coefficients and every Pascal control}

Keeping only the scalar equations in (2) allows considerably more control over the global signs. In this version the auxiliary rows have positive coefficients of the correct degree. For the \href{https://github.com/PerAlexandersson/RealRooted/issues/1773\#issuecomment-6310932003}{Pascal comparison} use the same normalization as for \(V\): \[
 Z_{r,k}=\sum_{h=0}^k
       \frac{\binom{k}{h}}{\binom{r}{h}\,h!}\,V_{r-h}
          \quad(0\le k\le r).
\] Thus \(r! Z_{r,k}\) is the usual binomial combination of the unnormalized rows. Say \(F\triangleleft G\) at a point when \(F\dot G-\dot F G>0\) there.

\textbf{Proposition.} Fix \(j\ge3,\ L\ge j,\ K\ge j\). There is an integer \(E>0\) such that for every sufficiently large integer \(n\) one can choose \(V_0,\ldots,V_{n+1}\) as follows, with \(x=n^{-E}\).

\begin{itemize}
\tightlist
\item
  The mark-derivative identity holds in every row and the first \(K+1\) polynomials are the ordinary ones. Every coefficient through the correct degree \(\lfloor r/j\rfloor\) is positive. Equation (2) holds at \(-x\) in rows \(n-L,\ldots,n+1\).
\item
  For every row, \(|V_r(-x)|\le C_r(1,0)\), hence also \(|V_r^{(b)}(-x)|\le C_r^{(b)}(1,0)\) for every \(b\), by the mark identity. Among all rows strictly before \(n\) no value vanishes. For \(j\ge4\) they are all positive. For \(j=3\) there is precisely one change of sign.
\item
  At \(-x\), \(V_n=0,\ \dot V_n\ne0\), and \textbf{\(V_{n+1}\dot V_n>0\)}. Choose a common sign so that \(\dot V_n>0\). In the last \(L+1\) input rows all Pascal values have that sign, except \(Z_{n,0}=0\). At the same point \[
    Z_{r,l}\triangleleft Z_{r,k}\quad(n-L\le r\le n,\ 0\le k<l\le r),
    \qquad Z_{r,k}\triangleleft V_q
        \quad(n-L\le r<q\le n,\ 0\le k\le r).
  \] In particular all ordinary old-row comparisons in the retained window hold at the test point.
\end{itemize}

This statement tests the entire finite Pascal row at each retained index. The extra tests with \(q>r+1\) are pointwise only. The \href{https://github.com/PerAlexandersson/RealRooted/issues/1773\#issuecomment-6310932003}{unrestricted global comparison} already fails for the actual polynomials at \(j=r=3,q=6\). The construction uses a single large coefficient in the remote past, with a much smaller neighbor of opposite sign when \(j=3\).

\subsubsection{Choice of the remote values}

Choose a large integer \(M>L+s+j\), depending only on \(j,L\). Write \(\sigma=1\) for \(s\ge3\), \(\sigma=-1\) for \(s=2\). We specify \(d_i=\sigma V_{n-i}(-x)\) and recover the polynomials by \[
       V(z,t)=\sigma e^{(t+x)B(z)}
                     \sum_{i=-1}^n d_i z^{n-i}\pmod{z^{n+2}}.
\] Set \[
 \beta=\frac{2^{-n}}{\lfloor n/2\rfloor!},\qquad
 \delta=\begin{cases}0&s\ge3,\\ n^{-D}&s=2,\end{cases}
 \qquad \gamma=\frac{\delta}{1-\delta},\quad p=M-\gamma .
\] We choose \(D\) sufficiently large first and \(E\) sufficiently large afterwards. Set \[
 \begin{array}{ll}
 d_M=\beta,\quad
 d_{M+1}=-\delta(M+1)\beta\ \text{if }s=2,&
 d_{M+1}=\beta^2\ \text{if }s\ge3,\\
 d_i=\sigma\beta^2\quad(M+2\le i<n-K),&
 d_{n-r}=\sigma C_r(1,-x)\quad(0\le r\le K).
 \end{array}
\] For \(0\le i<M\) put \(d_i=x\beta w_i\), with \(w_0=0\) and \[
 \begin{aligned}
 v_i&=(p-1+\epsilon)_{\underline{i-1}},\qquad
  w_i=u v_i\quad(1\le i\le s),\\
 \epsilon&=\begin{cases}
       1/2,&s\ge3,\\
       -\gamma(1+\gamma)/(2p),&s=2,
       \end{cases}\\
 w_i&=n^{L+i}\quad(s+L<i<M).
 \end{aligned}
\] The equations (2) at \(r=n-i,\ 0\le i\le L\) determine \(u,w_{s+1},\ldots,w_{s+L}\) by a linear system. The equation at \(r=n+1\) determines \(d_{-1}\).

For use at \(x=0\) after rescaling define \[
 Q_i=\frac{\mathbf1_{M-i\ge j}}{(M-i)!}
       -\frac{\delta(M+1)\mathbf1_{M+1-i\ge j}}{(M+1-i)!},
\] with an absent term interpreted as zero. In formulas for the scaled old derivatives \(\sigma\dot V_{n-i}/\beta\), \(Q_i\) is exactly the contribution of the displayed large coefficient and its negative neighbor. For \(i\le L+s\), \[
 \frac{Q_{i+1}}{Q_i}
       =p-i-\frac{\gamma(1+\gamma)i}{M+1-(1+\gamma)i} .        \tag{7}
\] In particular \(Q_1/Q_0=p\). Here \(M>L+s+j\) keeps both indices inside the factorial range.

\subsubsection{The scaled equations}

Divide (2) by \(x\beta\). At \(x=0\), omit for a moment the contributions from coefficients of size \(\beta^2\) and the actual starting rows. The system becomes triangular: \[
 \begin{aligned}
 uT &= Q_1,\qquad T=\sum_{h=1}^s v_h/(h-1)!,\\
 w_{s+i}/a!&=(n-i)w_i-\sum_{h=1}^{s-1}w_{i+h}/(h-1)!+Q_{i+1}
                      \quad(1\le i\le L).
 \end{aligned}                                                     \tag{8}
\] In particular \(u>0\). The sign of the scaled forward value is the sign of \[
  (n+1)d_{-1}/(x\beta)
     = u B_0-Q_0,\qquad B_0=\sum_{h=1}^{s-1}v_h/h!.
\] It is positive exactly when \(pB_0>T\). Indeed \[
       T-pB_0=1+\sum_{h=1}^{s-1}(\epsilon-h)v_h/h! .
\] For \(s\ge3\) this is negative for large \(M\); for \(s=2\) it equals \(\epsilon<0\) once \(\delta>0\).

We next verify, in the same scaled system, positivity of the \(w_i\) for \(1\le i<M\) and \[
         Q_i w_{i+1}>Q_{i+1}w_i\quad (1\le i<s+L).             \tag{9}
\] For \(i<s\) use \(v_{i+1}/v_i=p-i+\epsilon\) and (7). At \(s=2,i=1\), the lower and upper requirements on \(\epsilon\) are exactly \(-\gamma(1+\gamma)/p<\epsilon<0\).

For the remaining indices it suffices first to put \(\delta=0\) and verify strict signs when \(n\) is large. For \(b\ge0\) and \(1\le r\le s\), the computed entries satisfy \[
 w_{bs+r}=u(a!n)^b\big(f_{b,r}+O(n^{-1})\big),\qquad
 f_{0,r}=v_r,\quad
 f_{b,r}=f_{b-1,r}-\sum_{h=1}^{r-1}
                 (s-1)_{\underline h} f_{b,r-h}.
\] This is just (8) at the leading power of \(n\). Only indices at most \(s+L\) are used. We have \(f_{b,1}=1\), and, for \(r\ge2\), \[
 f_{b,r}=p^{r-1}+
   \left((r-1)\epsilon-\frac{r(r-1)}2-b(s-1)\right)p^{r-2}
                   +O(p^{r-3}).
\] Thus the entries are positive for large fixed \(M\). At \(r=1\) the ratio \(f_{b,2}/f_{b,1}=p-1+\epsilon-b(s-1)\) exceeds \(p-bs-1\) for \(b\ge1\). At \(2\le r<s\) the ratio is \(p-r+\epsilon+O(1/p)>p-bs-r\) for \(b\ge1\). Across two consecutive blocks the ratio grows with \(n\). This proves the remaining strict signs in (9) at \(\delta=0\). Beyond \(s+L\), \(w_i=n^{L+i}\) gives the same strict comparisons as long as \(Q_i>0\) at \(\delta=0\). At later indices all \(Q_i\) vanish in that limit.

\subsubsection{Every Pascal comparison}

Let \(0\le i\le L\), \(r=n-i\), \(H=M-i\), and \[
 b_{k,h}=\binom{k}{h}/\big(\binom{r}{h}h!\big)
 \quad(0\le h\le r).
\] For \(k<l\) and \(v<h\), the two-by-two minors \(b_{k,v}b_{l,h}-b_{k,h}b_{l,v}\) are nonnegative, and strictly positive when \(v\le k,\ h\le l\). This follows from the binomial ratios, including zero entries beyond the support.

In the temporarily reduced system use \(x=0,\delta=0\). The oriented value \(\sigma Z_{r,k}\), divided by \(x\beta\) for \(k<H\) and by \(\beta\) for \(k\ge H\), becomes respectively \[
       \sum_{h=0}^k b_{k,h} w_{i+h},
        \qquad b_{k,H}.
\] The oriented derivative divided by \(\beta\) is \(\sum_{h=0}^k b_{k,h} Q_{i+h}\) in both cases. All these quantities are positive except the value \(Z_{n,0}=0\).

For \(k<l<H\) expand the desired cross product by the two-by-two minors. The other factor is \(Q_{i+v}w_{i+h}-Q_{i+h}w_{i+v}\), nonnegative by (9) and the zero tail of \(Q\). The pair \(v=0,h=1\) supplies a strict sign, except possibly at \(s=2,i=1\) where \(v=0,h=2\) suffices if \(l\ge2\). The only missing comparison uses the pair of indices \(1,2\) alone. For \(k<H\le l\), rescale the cross product by \(\beta^2\); only the product of the derivative at \(k\) and the value at \(l\) remains. For \(H\le k<l\) the minor with \(v=0,h=H\) gives a strict sign, since the derivative uses only indices \(v<H\).

For \(Z_{r,k}\triangleleft V_q\) with \(q>r\), compare instead with \(w_{n-q},Q_{n-q}\). If \(k\ge H\), the same \(\beta^2\) rescaling suffices. If \(k<H\), the termwise comparison is (9) and its transitive consequences. The only remaining equality again uses indices \(1,2\) alone at \(s=2\).

\subsubsection{Restoring the small terms}

Here are details of how the successive parameter choices preserve the strict signs, even as the number of Pascal controls grows. At \(\delta=x=0\) in the reduced system, every strict inequality just used has a lower bound \(n^{-C}\) for some fixed \(C\) and all sufficiently large \(n\). After the displayed rescalings each side is a rational function of \(n,k,l\) of bounded degree and fixed rational coefficients. Only finitely many terms with \(h\le M+1\) occur, and \(0\le k,l\le n\). Clearing the denominators gives the stated bound, uniformly in these integers.

For \(s=2\) restore \(\delta=n^{-D}\) with \(D\) large. The change in the reduced expressions is bounded by a fixed power of \(n\) times \(\delta\), since (8) is triangular with nonzero \(T\) at \(\delta=0\), and the new value at \(k\ge H\) is \(b_{k,H}-\delta(M+1)b_{k,H+1}\). Thus all previously strict signs persist. The two exceptional tests, the forward value and the comparison of indices \(1,2\), are strictly correct by the choice of \(\epsilon\) and (7). The same rational denominator argument gives inverse polynomial margins again, now with \(D\) fixed.

The omitted coefficients of size \(\beta^2\) and the actual starting rows contribute \(O(\beta)+O(2^n/(\beta(n-K-M-1)!))\) in the scaled equations and Pascal formulas at \(x=0\). Indeed \(b_{k,h}\le1/h!\), and convolving with \(B\) costs at most \(2^h/h!\). The bound is smaller than every inverse power of \(n\). Only the Pascal values with \(k\ge H\) can see those remote coefficients directly, and their scaling is by \(\beta\). The triangular inverse in (8) costs at most a fixed power of \(n\). Thus reinstating the omitted terms preserves the signs.

Finally the matrix of the actual scaled system differs from that in (8) by \(O(x)\) entrywise, and its right side changes by at most \(x\) times a fixed power of \(n\). This follows by separating the \(M\) recent terms of the factorial tails, with the true starting rows of bounded fixed degree. The system has fixed dimension. Its inverse and the changes of the rescaled Pascal tests are therefore bounded by a fixed power of \(n\) and by \(x\) times a fixed power of \(n\), respectively, for all sufficiently small inverse polynomial \(x\). Choosing \(x=n^{-E}\) with \(E\) sufficiently large proves the strict signs for the exact equations. We also obtain \(|d_i|\le\beta\) outside the starting rows, by increasing \(E\) if needed.

\subsubsection{Degrees, coefficients, and global magnitude}

The actual starting rows have the stated signs and bounds for small \(x>0\), by their positive coefficients and their first nonconstant term when present. For every \(r\le n+1\), \[
 C_r(1,0)\ge
      \frac{2^{-\lfloor r/2\rfloor}}{\lfloor r/2\rfloor!}
\] by using pairs and at most one singleton. This dominates \(\beta\) for large \(n\), including \(r=n+1\). The mark identity now gives the bounds on all derivatives.

It remains to check the signs of the polynomial coefficients before evaluation. All constant coefficients are positive through row \(n-M-1\) because the coefficients of \(\sigma\sum d_i z^{n-i}\) there are positive. In the remaining rows the total absolute contribution from possibly negative coefficients is at most \((M+2)e^{B(1)}\beta\). The initial coefficient of degree zero is one. Its contribution alone, \([z^r]e^{xB}\), is much larger than \(\beta\) for \(n-M\le r\le n+1\). To see this, fix an integer \(J>\max(j,2(E+1))\), take \(b=\lfloor r/J\rfloor\) blocks of size \(J\) and add the remainder to the last block. Their contribution is at least \[
       \frac{x^b}{b!\,((2J)!)^b}
       \ge \exp\left(-\frac{E+1}{J}n\log n-O(n)\right)
       \gg\beta .
\] Hence \(V(z,0)\) has positive coefficients throughout. Multiplication by \(e^{tB}\) proves all the required degrees and coefficient signs. This completes the second construction.

The two constructions impose different tests. The first allows any fixed number of differentiated equations. The second retains positive coefficients, full Pascal rows in the tested window and the global magnitude bound, but imposes only the scalar equations in that window. A proof using both sets of hypotheses together, or quantitative information from the intermediate recurrence, remains possible.

\clearpage
\chapterhead{ordinary-signed-right}{The rightmost root at threshold three}{The rightmost root at threshold three}
Let \[
 B(z)=\sum_{h\ge3}z^h/h!,\qquad
 C_r(t)=[z^r]\exp(cz+bz^2/2+t B(z)),\qquad c\ge b>0.
\] Assume the rows through \(n\ge4\) have simple negative roots and strictly interlace consecutively, with the newer rightmost root farther right. Write \(-x\) for the rightmost root of \(C_n\).

\textbf{Proposition.} If \[
     \frac cb+\frac{C_{n-2}(-x)}{C_{n-1}(-x)}\ge7,                \tag{1}
\] then \(C_{n+1}(-x)<0\). Condition (1) holds whenever \(n\ge49\max(1,b)\). For \(b=1\) the conclusion holds at every step \(n\ge3\) under the stated prefix assumption, uniformly in \(c\ge1\), using just the initial comparisons through row 49.

Thus a first failure of strict adjacency at \(b=1,\ c\ge1\) must involve a root other than the rightmost. This is a step in an algebraic induction. The earlier \hyperref[ch:ordinary-three]{threshold-three discussion} records the existing full-row analytic and computational results.

\subsection{A discrete quadratic bound}

Set \(d_i=C_{n-i}(-x)\) and denote the derivative in the mark by a dot. Every \(d_i\) with \(1\le i\le n\) is strictly positive: the chosen root lies to the right of every root in an earlier nonconstant row and all leading coefficients are positive. For \(m_h=d_h/h!\), put \[
 H_0=\sum_{h\ge2}m_h,\qquad H_1=\sum_{h\ge3}h m_h,\qquad
 \alpha=d_2/d_1,\quad R=c/b+\alpha .
\] Terms beyond the available rows are zero. The insertion equations at rows \(n,n+1\) give \[
        x H_1=c d_1+b d_2=b d_1R,\qquad
        (n+1)d_{-1}=b d_1-xH_0 .
\] It suffices to show \(R H_0-H_1>0\).

The strict older comparison \(C_{n-2}\prec C_{n-1}\) gives \[
         \alpha\dot d_1-\dot d_2>0.                             \tag{2}
\] Indeed \(C_{n-2}/C_{n-1}\) is a constant plus simple fractions with positive residues. Its derivative is strictly negative away from the poles since \(n-1\ge3\). The same argument applies when \(C_{n-2}\) is constant. By differentiating the exponential, \[
       \dot d_1=\sum_{h\ge4} h m_h,\qquad
       \dot d_2=\sum_{h\ge5} h(h-1)m_h.
\] Take \(q=\lfloor R\rfloor+1\), the first integer \textbf{strictly} larger than \(R\). Subtract \((\alpha\dot d_1-\dot d_2)/q\) from \(R H_0-H_1\). At \(h\ge5\) the coefficient of \(m_h\) is \[
     (h-R)(h/q-1)+(c/b-1)h/q\ \ge\ 0 .
\] The first product is nonnegative because no integer lies strictly between \(R\) and \(q\). The coefficients at \(h=2,3,4\) are respectively \[
    R,\qquad R-3,\qquad R-4-4\alpha/q .
\] For \(R\ge7\) we have \(q\ge8\) and \(\alpha\le R-1\), so the last coefficient is at least \((R-7)/2\). All terms have the required sign. The \(h=2\) term and (2) are strict. This proves the assertion under (1).

\subsection{A bound uniform in the singleton weight}

There are no poles of \(C_{n-2}/C_{n-1}\) between \(-x\) and zero. Its strict decrease, already used in (2), implies \[
       \alpha>C_{n-2}(0)/C_{n-1}(0)=u_{n-1}.
\] Write \(v=c/b\ge1,\ D=\max(1,\sqrt b)\). The coefficients at zero give \(u_0=0\), \(u_k=k/(b(v+u_{k-1}))\). We claim \[
               D(v+u_{k-1})\ge\sqrt k\qquad(k\ge1).             \tag{3}
\] The first case follows from \(Dv\ge1\). At \(k\ge2\) the earlier bounds give \(u_{k-2}\le D\sqrt{k-2}/b\), also true at \(k=2\). Hence \[
 D(v+u_{k-1})\ge Dv+\frac{D(k-1)}{bv+D\sqrt{k-2}}
        \ge Dv+\frac{k-1}{Dv+\sqrt{k-2}}
        \ge 1+\frac{k-1}{1+\sqrt{k-2}}\ge\sqrt k .
\] The penultimate inequality uses that \(y+(k-1)/(y+\sqrt{k-2})\) is increasing for \(y\ge1\). For the last, increase the denominator to \(1+\sqrt k\). Taking \(k=n\) proves the claimed range.

\subsection{\texorpdfstring{Initial comparisons at \(b=1\)}{Initial comparisons at b=1}}

The \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/partition-zeros/ordinary/ordinary-signed-start.py}{integer checker} uses \(c=b=1\) and the distinguished-block recurrence for \(r!C_r\). For each adjacent pair \(A,B\), newer row first, it replaces the pair by \(B,-\operatorname{rem}(A,B)\) up to positive scaling. Every new second polynomial must have degree \(\deg B-1\) and positive leading coefficient until the second entry is constant. Reading the steps backwards, the new second polynomial has positive ratio to \(B'\) at every root of \(B\). Thus \(A/B'<0\) there. The endpoint signs give strict interlacing on the real line. Only the original rows need the negative-root conclusion, which follows from positivity of their coefficients. The \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/partition-zeros/verification/ordinary-signed-start.log}{integer verification} covers the comparisons through row 49.

The \hyperref[ch:ordinary-new]{singleton monotonicity lemma} transfers this finite prefix to \(c\ge1\). At every later step the bound (3) and the discrete quadratic calculation apply under the earlier adjacency hypothesis. They leave the signs at all other root ranks to be proved.

\clearpage
\chapterhead{ratio-window}{An explicit window from coefficient ratios}{An explicit window from coefficient ratios}
For integers \(N\ge j\ge 2\), let \[
 P_{n,j}(c,t)=n![z^n]\exp\left(cz+\sum_{h=2}^{j-1}z^h/h!
                      +t\sum_{h\ge j}z^h/h!\right).
\] Use the directed order in which the newer rightmost root lies farther right. Constant rows have empty root lists.

\textbf{\color{sea}Theorem.} If \[
                  j^2\ge 8N(1+\log(2N)),                         \tag{1}
\] then for every \(c\ge1\), all rows \(0\le n\le N\) have exactly \(\lfloor n/j\rfloor\) simple negative roots. Any two rows in this prefix at distance \(1,\ldots,j\) strictly interlace in the directed order. There is no further lower bound on \(N\).

The main step is a sign test at \textbf{every} old root. We subtract a multiple of the old row from its successor. Of the two resulting alternating tails, the one on the lower powers strictly dominates. To retain strictness even for two close roots of the two rows, the test compares the increments of consecutive coefficient ratios.

The \href{https://github.com/PerAlexandersson/RealRooted/issues/1773\#issuecomment-7139029318}{upstream coefficient argument} gives individual simple negative rows for \(n\ge64\) and \(j(j+1)>24n(1+\log(2n+1))\), as well as for \(n<5j\). The \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/priority-frontier/partitions/growing_threshold.md}{earlier growing-cutoff argument} uses the same translated coefficient coordinates as below. It gives full windows for sufficiently large \(N\) at \(j\ge3\sqrt N\log N\) and individual real-rooted rows further down. The \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/priority-frontier/partitions/coefficient_row_shifts.md}{two-insertion argument} also centers the multiplier at an old zero in its analytic comparison. Its \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/priority-frontier/partitions/logarithmic_window_interlacing.md}{logarithmic-window extension} assumes \(j=o(\sqrt n)\). The \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-ten/ordered/growing-degrees.md}{Gamma concentration} and \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-ten/ordered/all-shapes-growing-degrees.md}{all-shape growing-degree bounds} concern individual rows. Here the finite estimate (1) yields all adjacent signs directly from positive coefficients and their ratios.

\subsection{An adjacent sign criterion}

Let \(f(y)=\sum_{i=0}^d a_i y^i,\ g(y)=\sum_{i=0}^{d'} b_i y^i\) have strictly positive coefficients, \(d'\in\{d,d+1\}\). Put \[
 \lambda_i=a_{i-1}/a_i\ (1\le i\le d),\qquad
 \mu_i=b_{i-1}/b_i\ (1\le i\le d'),
\] \[
 r_i=b_i/a_i \ (0\le i\le d),\qquad
 \eta_i=\log(r_i/r_{i-1})\ (1\le i\le d).
\] Assume the successive \(\lambda_i\)\textquotesingle s and the successive \(\mu_i\)\textquotesingle s each increase by factors greater than \(80\). Assume \(\eta_i>0\) for \(1\le i\le d\) and \(\eta_l\le 2\eta_{l+1}\) for \(1\le l<d\). For \(1\le l\le d\) such that \(l+1\le d'\), suppose \[
 \frac{\mu_{l+1}}{\lambda_l}>
  \frac32\min\left\{1+\frac{\eta_{l+1}}{\eta_l},
                          1+\frac1{\eta_l}\right\},             \tag{2}
\] where the first entry of the minimum is omitted for \(l=d\). Then \(f\prec g\).

Indeed the \(k\)-th root magnitude of \(f\), counted from zero, lies in \((10\lambda_k/11,11\lambda_k/10)\). At the left endpoint the term of index \(k-1\) dominates. The neighboring terms have sizes at most \(10/11\) and \(11/800\) of its size, and beyond those neighbors each further outward step costs a factor at most \(11/800\). At the right endpoint the same argument applies to term \(k\). The intervals are disjoint and the sign changes exhaust the degree. The same proof applies to \(g\).

At such a root \(-x\) evaluate \(g(-x)-r_k f(-x)\). Index \(k\) vanishes. Read the terms on either side outwards from \(k\). The nonempty lower list starts with sign \((-1)^k\), and the upper list, if present, starts with sign \((-1)^{k+1}\). Both alternate. In the lower list the ratio of sizes at \(l-1,l\), where \(1\le l<k\), is \[
 \frac{\lambda_l}{x}\frac{r_k-r_{l-1}}{r_k-r_l}
 \le \frac{\lambda_l}{x}\left(1+\frac{\eta_l}{\eta_{l+1}}\right)
 < \frac{33}{800}.
\] Here \(1-e^{-v}\le v\le e^v-1\) for \(v\ge0\). In the upper list the ratio at \(l+1,l\), \(k<l\le d,\ l+1\le d'\), is \[
 \frac{x}{\mu_{l+1}}\frac{1-r_k/r_{l+1}}{1-r_k/r_l},
\] with \(1/r_{d+1}=0\) if needed. The second factor is at most \(1+1/\eta_l\), since \(r_k/r_l\le e^{-\eta_l}\). When \(l<d\) it is also at most \(1+\eta_{l+1}/\eta_l\), by subtracting 1 from the factor. Thus (2) makes this ratio less than one as well, since \(x<11\lambda_k/10\le11\lambda_l/10\).

It remains to compare the first terms of the two lists. If the upper list occurs, its first magnitude divided by the first lower magnitude is exactly \[
 \frac{x^2}{\lambda_k\mu_{k+1}}\,
 \frac{1-e^{-\eta_{k+1}}}{1-e^{-\eta_k}}
  <\left(\frac{11}{10}\right)^2\frac23=\frac{121}{150}.
\] At a degree jump with \(k=d\), take the numerator of the last fraction to be 1. Indeed \(1/(1-e^{-\eta_k})\le1+1/\eta_k\), while the numerator is at most 1 and, when defined, at most \(\eta_{k+1}\). Thus (2) applies at \(l=k\). The alternating lower sum retains at least \(1-33/800\) of its first term in magnitude, strictly more than the whole upper sum. Hence \(\operatorname{sgn}g(-x)=(-1)^k\). The signs at the old roots, at zero, and at the far left prove the criterion. The constant cases follow from the degrees.

\subsection{A finite ratio estimate for the remaining labels}

First take \(c=1\) and translate \(t=1+y\). With \[
 U(z)=\exp(e^z-1),\quad H(z)=\sum_{a\ge0}\frac{j!z^a}{(j+a)!},
 \qquad A_{m,k}=[z^m]U(z)H(z)^k ,
\] the coefficient of \(y^k\) in \(P_{v,j}(1,1+y)/v!\) is \[
                       a_{v,k}=\frac{A_{v-jk,k}}{k!(j!)^k}.
                                                                    \tag{3}
\] Use \(A_{m,k}=0\) for \(m<0\). For fixed \(k\) the sequence \(A_{m,k}\) is log-concave in \(m\). Here are details to keep the estimate self-contained. Write \(b_m=[z^m]U\). Then \[
 m b_m=\sum_{h=1}^m b_{m-h}/(h-1)! .
\] For \(m\ge1\) let \(E_m\) denote expectation under the probabilities \(b_{m-h}/((h-1)!m b_m)\) on \(1\le h\le m\). If \(m\ge2\) and log-concavity holds through \(m\), the ratio of these probabilities to those at \(m-1\) increases weakly in \(h\) on the common support, with the extra mass at \(m\). Thus \(E_m[1/h]\le E_{m-1}[1/h]\), by pairing the two sums in the difference of expectations. As \[
 \frac{b_{m+1}}{b_m}=\frac{1+m E_m[1/h]}{m+1},
\] and each expectation is at most 1, this proves the next step from \(b_0=b_1=b_2=1\). The coefficients of \(H\) are log-concave by their ratios. Convolution preserves the property because nonnegative sequences on interval supports are log-concave exactly when their lower triangular Toeplitz matrices have nonnegative two-by-two minors. Apply Cauchy--Binet to the product.

For \(N<2j\) the positive-degree rows are linear. For \(j\le v<2j\) their linear coefficient divided by their constant coefficient in the translated variable is \(\sum_{h=j}^v b_{v-h}/(h! b_v)\). This strictly increases at each step by log-concavity and the new term. Translation preserves order and the original rows are positive at \(t\ge0\). This proves adjacency in the linear case.

Suppose now \(N\ge2j\). Set \(R=\log(2N)\) and \(L=\lfloor j/4\rfloor\). By (1), \(j\ge16(1+R)\), \(R>4\) and \(L>4R\). Put \[
                 u_{m,k}=A_{m-1,k}/A_{m,k},\qquad p(u)=u e^u .
\] For \(1\le m\le N,\ 0\le k\le N/j\) we claim \[
          u_{m,k}<R,\qquad m-\tfrac14 <p(u_{m,k})<m+j/4.         \tag{4}
\] The exact insertion identity is \[
 b A_{b,k}
   =\sum_{h\ge1}\frac{A_{b-h,k}}{(h-1)!}
     +k\sum_{h\ge1} h\,[z^h]H\, A_{b-h,k-1},                    \tag{5}
\] where the last term is absent if \(k=0\). Take \(b=m+L-1\). For \(1\le h\le L\), the ratio \(A_{b-h,k}/A_{b,k}\) is a product of \(h\) ratios at indices at least \(m\), hence at least \(u_{m,k}^h\). If \(u_{m,k}\ge R\) then (5) gives \(b\ge R e^R(1-R/L)>N+L\), a contradiction. Indeed the omitted sum of \(R^h/h!\) for \(h\ge L\) is at most \(R e^R/L\). For \(u=u_{m,k}<R\), the same truncation gives \[
 p(u)\le m+L-1+\frac43 R(eR/L)^L<m+L .
\] Here \(L!\ge (L/e)^L\), the successive tail ratios are below \(1/4\), and \((4/3)R(3/4)^{4R}<1\) for \(R>4\). For the lower bound apply (5) at \(b=m\). The first sum after division is at most \(p(u)\) by log-concavity. Since \(H(0)=1\), \(A_{m-h,k-1}\le A_{m-h,k}\). The last sum after division, including its factor \(k\), is bounded by \[
 k\sum_{h\ge1}h(R/(j+1))^h \le \frac{2NR}{j^2}<\frac14 .
\] This proves (4).

\subsection{Separation and the adjacent increments}

Write \(\lambda_{v,i}=a_{v,i-1}/a_{v,i}\). For \(v\le w\le\min(v+1,N)\) and \(i\ge1\) such that both \(\lambda_{v,i},\lambda_{w,i+1}\) exist, let \(M=v-(i-1)j\). Then \[
 \frac{\lambda_{w,i+1}}{\lambda_{v,i}}>
 \frac{15}{16}\exp\left(\frac{2j^2}{3(1+R)(M+j/4)}\right)>80.      \tag{6}
\] Indeed, for \(m\ge0\) in range, \[
  1\le A_{m,k+1}/A_{m,k}
    \le \sum_{h\ge0}(R/(j+1))^h<16/15
\] by (4) and convolution. Apply the lower bound to \(a_{v,i}/a_{v,i-1}\) and the upper bound to \(a_{w,i+1}/a_{w,i}\) in (3). The quotient in (6) is at least \[
 \frac{15}{16}\frac{i+1}{i}
       \prod_{h=0}^{j-1}\frac{u_{M-h,i-1}}{u_{w-ij-h,i}} .
\] All ratio indices are positive. Each numerator index exceeds the corresponding denominator index by \(j\) or \(j-1\), so their \(p\)-values differ by at least \(2j/3\) by (4). Since \(dp/d\log u=(1+u)p(u)\), each log ratio is at least \(2j/[3(1+R)(M+j/4)]\). This proves the first bound. For the second, \(M+j/4\le 9N/8\) and (1) give an exponent at least \(128/27>9/2\), with \((15/16)e^{9/2}>80\).

Use the criterion on rows \(n,n+1\le N\), taking \(a_i=a_{n,i},\ b_i=a_{n+1,i}\). Let \(m_i=n+1-ij\) and \(p_i=p(u_{m_i,i})\) for \(0\le i\le d=\lfloor n/j\rfloor\). Then \(r_i=1/u_{m_i,i}\). From (4), \[
 \tfrac23j\le p_{i-1}-p_i\le \tfrac43j,\qquad
 \eta_i=\int_{p_i}^{p_{i-1}}\frac{dq}{D(q)},\quad
 D(p(u))=(1+u)p(u).
\] Since \(D\) increases, \(\eta_i>0\) and \(\eta_i/\eta_{i+1}\le2\) wherever both exist.

If \(m_l\ge2j\), the index \(l+1\) occurs in the old row and \[
 \frac{\eta_{l+1}}{\eta_l}
 \le 2\frac{D(p_{l-1})}{D(p_{l+1})}
 \le 2\left(\frac{p_{l-1}}{p_{l+1}}\right)^2
 \le 2\left(\frac{m_l+5j/4}{m_l-j-1/4}\right)^2<25 .
\] For the middle inequality use \((1+v)/(1+u)\le v/u\le p(v)/p(u)\) for \(v\ge u>0\). Thus (6) proves (2).

If \(m_l<2j\), then \(p_{l-1}<13j/4\), giving \(\eta_l>1/(5(1+R))\). For \(R\le8\), the bound 80 in (6) exceeds \((3/2)(1+5(1+R))\). For \(R\ge8\) apply (6) with \(M=m_l+j-1<3j\). Its exponent is greater than \[
 \frac{j}{5(1+R)}
 \ge\frac{2e^{R/2}}{5\sqrt{1+R}}\ge\frac34 R .
\] The last comparison holds at 8 and the ratio increases thereafter. Likewise \((15/16)e^{3R/4}>(3/2)(1+5(1+R))\) for \(R\ge8\). This proves (2), including a jump of degree. The same-row cases in (6) give the separate ratio gaps needed by the criterion.

Thus all adjacent rows through \(N\) interlace strictly at \(c=1\). Translation preserves simplicity and direction, and positivity of the original coefficients excludes \(t\ge0\). The \hyperref[ch:ordinary-new]{prefix and singleton theorem} now gives all distances through \(j\) and all \(c\ge1\).

This proof uses no asymptotic input or finite search. Its scale comes from the lower bound on the neighboring ratio gaps in (6). It does not give unrestricted adjacency at a fixed threshold, or an extension of the rightmost-root induction for all histories outside (1).

\clearpage
\grouphead{IV}{The first failure in the ordinary model}
\chapterhead{ordinary-transition-outer}{A uniform square-root transition}{A uniform square-root transition}
For \(j\ge2\) put \[
 P_{n,j}(c,t)=n![z^n]\exp\left(cz+\sum_{2\le h<j}z^h/h!
                   +t\sum_{h\ge j}z^h/h!\right).
\] Order root magnitudes \(x_{n,i}\) from zero, keeping \(c,j\) fixed.

\textbf{\color{sea}Theorem.} For every fixed \(a>0\) there exists \(N_a\) such that for all \(N\ge N_a\), all integers \(a\sqrt N\le j\le N\), and every real \(c\ge1\), every row \(0\le n\le N\) has exactly \(\lfloor n/j\rfloor\) simple negative roots. Whenever \(0\le v<w\le N\) and \(w-v\le j\), \[
                    x_{w,i}<x_{v,i}<x_{w,i+1} .                 \tag{1}
\] Each comparison is required when both indices exist.

For \(c=1\) there is a uniform adjacent displacement estimate. Put \(L=\log n,\ m=n-ij,\ m_0=j^2/(1000L^2)\). As \(n\to\infty\), uniformly for \(a\sqrt n\le j\le n,\ 1\le i\le\lfloor n/j\rfloor\) with \(m\ge m_0\), \[
 \frac{1+x_{n+1,i}}{1+x_{n,i}}
       =1-(1+o(1))\frac{j}{m(1+W(m))},\qquad W(m)e^{W(m)}=m .   \tag{2}
\] For \textbf{all} \(m=n-ij\ge0\) in this range of \(n,j,i\), and uniformly in \(1\le\ell\le j\), the unshifted roots at \(c=1\) satisfy \[
 \log\frac{x_{n,i}}{x_{n+\ell,i}}
  =(1+o(1))\sum_{h=1}^{\ell}
                \log\frac{W(m+h+j)}{W(m+h)} .                   \tag{3}
\] The relative error here is on the logarithmic displacement. This includes the last rank when \(j\) divides \(n\), bounded \(i\), and \(ij^2/(nL)\to\infty\) alike.

The \hyperref[ch:ratio-window]{finite ratio theorem} already gives (1) for \(j^2\ge8N(1+\log(2N))\), with no asymptotic restriction. The \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/priority-frontier/partitions/logarithmic_window_interlacing.md}{earlier window proof} already covers the outer ranks \(ij^2/(nL)\to\infty\) for \(j=O(\sqrt n)\) above the superlogarithmic cutoff. Its \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/priority-frontier/partitions/coefficient_row_shifts.md}{two-insertion method} uses a two-sided coefficient cutoff \(30/d+C_1\sqrt{L/d}+O(1)\). For \(j^2\asymp nL\), even an outer index \(i\to\infty\) may be smaller than that cutoff. Here a finite reference polynomial retains the lower endpoint exactly. We adapt the \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/papers/editions/growing-blocks/growing-blocks.tex}{reference-circle comparison} to two circles very close to one reference root, and apply it also to a scaled difference of rows. Removing that one root factor lets us continue the error bounds to the old zero itself. The \hyperref[ch:ordinary-new]{prefix and singleton theorem} then turns adjacent signs into (1).

\subsection{Adjacent rows and the end of the support}

Fix \(c=1,\ a\sqrt n\le j\le n\). Constants may depend on \(a\). Use \(y=t-1\) and set \[\begin{gathered}
 F_v(y)=P_{v,j}(1,1+y)/v!=\sum_k a_{v,k}y^k,\quad
 a_{v,k}=\frac{C(v-jk,k)}{k!(j!)^k},\\[2pt]
 C(M,K)=[z^M]\exp(e^z-1)H(z)^K,\quad
 H(z)=\sum_{h\ge0}\frac{j!z^h}{(j+h)!}.
\end{gathered}\] For integer \(M<0\) take \(C(M,K)=0\). Write \(D=\lfloor n/j\rfloor\), \(R_{v,k}=a_{v,k-1}/a_{v,k}\). We will locate the old zero of absolute rank \(i\) and show that \(F_{n+1}\) there has sign \((-1)^i\), for every \(1\le i\le D\). The sequences \(C(\cdot,K)\) and \(a_{v,\cdot}\) are log-concave by the convolution arguments in the \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/papers/editions/growing-blocks/growing-blocks.tex}{shifted-coefficient proof}.

Here is the modification to the \hyperref[ch:ratio-window]{finite ratio estimate} needed when \(j^2/(nL)\) is small. Put \(R=\log(2(n+1))\), \(u_{M,K}=C(M-1,K)/C(M,K)\) and \(p(u)=ue^u\). Uniformly for integers \(1\le M\le n+1,\ 0\le K\le(n+1)/j\), \[
 u_{M,K}<R,\quad p(u_{M,K})=M+O_a(\log(2M)),\quad
 \log u_{M,K}=\log W(M)+O_a(1/M).                              \tag{4}
\] Indeed let \(R_M=\log(2M)\), \(J_M=\lceil4R_M\rceil\) and \(b=M+J_M-1\). In the identity \[
 bC(b,K)=\sum_{h\ge1}C(b-h,K)/(h-1)!
        +K\sum_{h\ge1}h[z^h]H\,C(b-h,K-1)
\] the second sum is absent when \(K=0\). Divide by \(C(b,K)\). The first sum through \(h=J_M\) is at least the corresponding truncation of \(p(u_{M,K})\), by log-concavity. For \(M\) sufficiently large, at \(R_M\) the omitted tail is at most \(2R_M(eR_M/J_M)^{J_M}=o(1)\), and \(p(R_M)>b+1\). This gives \(u_{M,K}<R_M\) and \(p(u_{M,K})<M+J_M\). At \(b=M\) the first sum is at most \(p(u_{M,K})\) after division, and the second including \(K\) is at most \(K\sum_{h\ge1}h(R_M/(j+1))^h=O_a(\log(2M))\), using \(C(M-h,K-1)\le C(M-h,K)\). The estimate on \(\log u\) follows by integrating \((\log W)'(q)=1/(q(1+W(q)))\). For bounded \(M\), log-concavity gives \(u_{M,K}\ge u_{1,K}
=1/(1+K/(j+1))\gg_a1\) and the \(h=1\) term at \(b=M\) gives \(u_{M,K}\le M\), which completes (4).

Since \(j/L\to\infty\), (4) yields \(p(u_{M,K})\le M+j/4\). If two first indices differ by \(j\), the corresponding \(p\)-values differ in the same direction by at least \(2j/3\). As \(dp/d\log u=(1+u)p(u)\), \[
 \log\frac{R_{n,i}}{R_{n+1,i}}
 =\log\frac{u_{m+1+j,i-1}}{u_{m+1,i}}
 \ge \frac{2j}{3(1+R)(m+1+5j/4)}\gg \frac{j}{nL}.             \tag{5}
\] For \(v=n,n+1\) and existing \(R_{v,k},R_{v,k+1}\), let \(M=v-(k-1)j\). Convolution with \(H\) puts \(C(M',K+1)/C(M',K)\) between \(1\) and \(1/(1-R/(j+1))\), including \(M'=0\). Hence \[
 \begin{aligned}
 \frac{R_{v,k+1}}{R_{v,k}}
 &\ge (1-R/(j+1))\frac{k+1}{k}
       \prod_{h=0}^{j-1}\frac{u_{M-h,k-1}}{u_{M-j-h,k}}\\
 &\ge (1-R/(j+1))
      \exp\left(\frac{2j^2}{3(1+R)(M+j/4)}\right).             \end{aligned}\tag{6}
\] All first indices of \(u\) in the product are positive.

Suppose \(m<m_0\). For \(k=i-1,i\) wherever (6) applies, \(M+j/4\le m+1+9j/4\le 2m_0\) eventually because \(m_0/j\to\infty\). Thus (6) exceeds \(n^{30}\). On the circles of radii \(R_{v,i}(1\pm8n^{-30})\) the terms of indices \(i-1,i\) have magnitude difference \(8n^{-30}\) times the former term. The other tails start at most \(2n^{-30}\) times the nearer term and decrease geometrically, by log-concavity. Rouché gives counts \(i-1,i\), with missing tails empty. The single zero in each annulus is simple and negative by conjugation and positivity. Equation (5) puts the successor bracket wholly inside the smaller old radius. To see the successor sign there, use log-concavity to obtain \(u_{M,K}\ge u_{1,K}=1/(1+K/(j+1))\gg_a1\). Thus (4) gives \(R_{n,i}/R_{n+1,i}=O_a(L)\). At the old root, in the successor the term of index \(i-1\) has relative size \(R_{n+1,i}/|y|\le1-\Omega_a(j/(nL))\) compared with index \(i\), while all other terms apart from these two cost \(O_a(L n^{-30})\) in total by (6) and log-concavity. This gives the required sign even at \(m=0\) or a jump of degree.

\subsection{A two-variable interpolation}

For \(m\ge m_0\) we have \[
 m\gg_a n/L^2,\quad j\le \sqrt{1000n}\,L,\quad
 v_0=D-i=\lfloor m/j\rfloor\gg_a \sqrt n/L^2,\quad r=W(m)\sim L .
\] Set \[
 d=\frac{j^2}{m(1+r)},\qquad \lambda=\frac{d}{j},\qquad
 c_a/L\le d\le C L,\qquad
 \frac{c_a}{\sqrt n L}\le\lambda\le C_a L/\sqrt n .
\] In particular \(v_0\) exceeds every fixed power of \(L\). We require analytic estimates for \(|s|\le B=L^9\), including the case \(i<B\). First interpolate \(C(M,K)\) in the larger polydisk \[
             |M-m|\le m/L^5,\qquad |K-i|\le\sqrt n .
\] Let \(w=W(M)\) continue the positive branch and put \(T(M)=e^w-1-M\log w\). The equation \(w+\log w=\log M\) gives \(w-r=O(L^{-5})\) by contraction. On \(|z|\le2L\), \(\log H(z)=O(L/j)\) and \((\log H)'(z)=O(1/j)\), by the defining series. Define \[
 C_*(M,K)=\frac{e^{T(M)}H(w)^K}{2\pi}
   \int_{-\pi}^{\pi}\!
   \exp\left(e^{w e^{\mathrm i\theta}}-e^w-\mathrm iM\theta
    +K[\log H(w e^{\mathrm i\theta})-\log H(w)]\right)d\theta .
\] It is holomorphic and equals \(C(M,K)\) at nonnegative integer pairs. Uniformly on the polydisk it has a logarithm \[
 \log C_*(M,K)=T(M)+U(M,K),\quad
 U=K\log H(w)-\tfrac12\log(2\pi M(1+w))+o(1)=O_a(L).           \tag{7}
\] All branches continue from the real center.

For detail, on \(|\theta|\le c_0/L\) the exponent in the integral is \[
 -M(1+w)\theta^2/2+O(mL^2|\theta|^3)+O_a(L|\theta|).
\] Here \(\Re(M(1+w))\asymp mL\), the linear Bell term cancels, and \(|K|=O_a(\sqrt n)\). On \(|\theta|\le L/\sqrt m\) both errors are \(o(1)\). Up to \(c_0/L\) past that cutoff the real part is \(\le-c_1mL\theta^2\) by choosing \(c_0\) small. On the remaining arc, at \(w=r\) the Bell loss is at least \(e^r(1-e^{-r(1-\cos\theta)})\gg m/L^2\). Moving \(w\) and \(M\) changes the Bell exponent including \(-\mathrm iM\theta\) by \(O(m/L^5)\), and the \(H\) term costs \(O_a(L)\). Gaussian integration proves (7), since its relative error is uniformly \(o(1)\) on the entire polydisk. In the half-sized polydisk Cauchy therefore gives \[
             U_M=O_a(L^6/m),\qquad U_K=O_a(L/\sqrt n).         \tag{8}
\]

Throughout \(|s|\le B\), take \(M=m-js,\ K=i+s\). These points, also with \(M\) replaced by \(M+1\), lie in the half-sized polydisk. We use \(T'=-\log W,\ T''=-1/(M(1+W)),\
T'''=O(1/(m^2L))\). Write \(O_a(n^{-1/2}L^{O(1)})\) for bounds with an absolute fixed logarithmic power. From (7)--(8), \[
 \log\frac{C_*(M,K)}{C_*(m,i)}
    =js\log r-ds^2/2+O_a(n^{-1/2}L^{O(1)}).                    \tag{9}
\] Indeed the Taylor error is \(O(j^3B^3/(m^2L))\) and the two variations of \(U\) cost \(O_a(jBL^6/m+BL/\sqrt n)\). The adjacent multiplier satisfies \[
 A(s)=r\,\frac{C_*(M+1,K)}{C_*(M,K)},
 \qquad
 \frac{A(s)-1}{\lambda}=s+O_a(n^{-1/2}L^{O(1)}).              \tag{10}
\] In fact \[
 \log A(s)=\lambda s+
       O_a\left(\frac{L^6}{m}+\frac{(1+jB)^2}{m^2 L}\right)
\] by integrating \(\partial_M\log C_*\) over length one. The error divided by \(\lambda\) is \(O_a(n^{-1/2}L^{O(1)})\), and \(\lambda B^2\) has the same bound. This precision uses the derivative in (8) before dividing by the small adjacent slope.

\subsection{Two circles around a single rank}

Let \(G(y)=\sum_{k=0}^D b_k y^k\) have coefficients \[
 b_k=\mathrm{const}\,\binom Dk \beta^k e^{-dk(k-1)/2},
 \qquad \beta=\frac{r^j e^{d(i-1/2)}}{v_0j!},\qquad b_i=a_{n,i}.
\] The factorial \((i+h)!\) cancels exactly in \(a_{n,i+h}/b_{i+h}\). For all supported integers \(|h|\le B\) that ratio equals \(\Phi(h)\), where \[
 \Phi(s)=
 \frac{C_*(m-js,i+s)}{C_*(m,i)}
 e^{-js\log r+ds^2/2}\,
 \frac{\Gamma(v_0+1-s)v_0^s}{\Gamma(v_0+1)} .
\] The last factor has logarithm \(O((B+B^2)/v_0)\) by Stirling\textquotesingle s formula on \(|s|\le B\). Set \[
 Y(y)=\frac{rF_{n+1}(y)-F_n(y)}{\lambda},\quad
 \Psi(s)=\Phi(s)\frac{A(s)-1}{\lambda}-s,\quad
 \mathcal D=y\partial_y .
\] Then \(\Phi-1,\Psi\) are analytic on \(|s|\le B\), and (9)--(10) give \[
          \sup_{|s|\le B} (|\Phi(s)-1|+|\Psi(s)|)
                      =O_a(n^{-1/3}).                          \tag{11}
\] At the supported offsets the coefficients of \(F_n-G\) and \(Y-(\mathcal D-i)G\) are respectively \(b_{i+h}(\Phi(h)-1)\) and \(b_{i+h}\Psi(h)\). No extension of \((i+s)!\) to the left of the support is used.

Write \(-\rho_1,\ldots,-\rho_D\) for the roots of \(G\), in increasing order of modulus. They are simple negative and \(\rho_{k+1}>e^d\rho_k\). Indeed with \(q=e^{-d}\), adding one input factor \(1+\beta y\) replaces the deformed polynomial \(Q\) by \(Q(y)+\beta yQ(qy)\). For old moduli \(p_k\) with \(p_k/q<p_{k+1}\), the signs give one new modulus in \((0,p_1)\), in every \((p_k/q,p_{k+1})\), and in \((p_{\rm last}/q,\infty)\). These exhaust the degree and preserve the gaps, starting with degree one. Also with \(\widetilde R_i=b_{i-1}/b_i\), \[
       (1-q)\widetilde R_i\le\rho_i\le\widetilde R_i/(1-q).
\] In the elementary symmetric sums of inverse moduli, remove the largest index of an \(i\)-subset for the upper bound and add one missing index at most \(i\) to each \((i-1)\)-subset for the lower bound. The resulting sums of inverse moduli or moduli are geometric upper bounds with ratio \(q\).

Put \(\varepsilon=L^{-4}\) and use both circles \(|y|=u_\pm=\rho_i e^{\pm\varepsilon}\). On either, writing \(u=|y|\), \[
 \frac{|G(y)|}{G(u)}\ge
 \tanh(\varepsilon/2)\prod_{\ell\ge1}
       \tanh((\ell-1/2)d/2)^2
 \ge \tanh(\varepsilon/2)e^{-\pi^2/(2d)}\ge e^{-O_a(L)}.         \tag{12}
\] The first bound follows from the individual root factors, since \(\varepsilon<d/2\). By concavity, the midpoint sum of \(\log\tanh(x/2)\) is at least its integral \(-\pi^2/4\) divided by \(d\), as in the reference-circle proof. On both circles, \[
 |(\mathcal D-i)^p G(y)|
      \le (e\max(p,M_*))^p|G(y)|,\qquad M_*=O_a(L^4),\quad p\ge1. \tag{13}
\] To check this, assign the \(i\) factors of \(e^{-w}\) in \(e^{-iw}G(ye^w)/G(y)\) to the roots numbered \(1,\ldots,i\), where \(i\) in \(e^{-iw}\) denotes the integer rank. Each resulting factor differs from one for \(|w|\le1\) by at most \(e|w|\) times \(1/|1+y/\rho_k|\) for \(k\le i\), or \(|y/\rho_k|/|1+y/\rho_k|\) for \(k>i\). The exceptional factor at \(k=i\) costs \(O(|w|/\varepsilon)\) on either circle. The remaining bounds sum to \[
 O\left(|w|\sum_{\ell\ge1}\frac1{e^{(\ell-1/2)d}-1}\right)
          =O_a(|w|L\log(2L)).
\] The product has modulus at most \(e^{M_*|w|}\). Cauchy with radius \(\min(1,p/M_*)\) proves (13).

We claim, on both circles, \[
    |F_n-G|+|Y-(\mathcal D-i)G|\ll_a n^{-1/3}|G|.               \tag{14}
\] For either multiplier of (11), take its Taylor polynomial \(Q\) of degree \(J=\lceil L^6\rceil\). The coefficient of \(s^p\) is \(O_a(n^{-1/3}B^{-p})\), so (13) gives \(|Q(\mathcal D-i)G|\ll_a n^{-1/3}|G|\). For \(|h|\le J\) the summed Taylor remainder in the coefficient comparison costs \(O_a((J/B)^{J+1})G(u)\). Both rows and \(G\) have the same support there, including any left truncation.

For the tails, \(|\log(u/\widetilde R_i)|=O_a(\log(2L))\), and the reference log-curvature is at least \(d\). Thus at \(|h|\ge J\) its term relative to \(b_i u^i\) is at most \[
 \exp\big(O_a(|h|\log(2L))-d|h|(|h|-1)/2\big)\le e^{-dh^2/3}.
\] Even multiplied by \(1+|h|+|Q(h)|\) this is at most \(e^{-dh^2/4}\), since the extra logarithm is \(O(JL)\) on \(|h|\le n\) and \(dJ^2\gg_a L^{11}\). At each supported cutoff \(\pm J\) and its inward neighbor the true terms for \(F_n,r F_{n+1}\) are within a factor two of the reference by (9)--(11). The outward reference ratio into the cutoff is at most \(\exp(O_a(\log(2L))-d(J-1))=o(1)\). Thus log-concavity of each row gives a geometric bound with ratio at most \(1/2\) from there on, also for any extra top term of the successor. An unsupported left cutoff has no tail. The factor \(1/\lambda\) costs at most \(O_a(\sqrt n L)\). All tails and the central remainder together are \(o(n^{-1/3})|G(y)|\) by (12). This proves (14).

\subsection{Continuing the comparison through the old root}

By (13)--(14) and \(\lambda L^4=o(1)\), both \(F_n\) and \(r F_{n+1}=F_n+\lambda Y\) differ from \(G\) by \(o(|G|)\) on both circles. Their respective counts are \(i-1\) on the inner circle and \(i\) on the outer circle. Hence each has exactly one simple negative zero in this annulus, of the stated absolute rank.

Let \(H_i(y)=G(y)/(1+y/\rho_i)\). It has no zero on the closed annulus. Since \(|G/H_i|\le3\) on its boundary, (14) and the maximum modulus principle give throughout the annulus \[
 \frac{F_n}{H_i}=1+y/\rho_i+O_a(n^{-1/3}),\qquad
 \frac{Y}{H_i}=\frac{(\mathcal D-i)G}{H_i}+O_a(n^{-1/3}).
                                                                    \tag{15}
\] On its negative real segment, \[
 \frac{(\mathcal D-i)G}{H_i}
 =-1+(1+y/\rho_i)
       \left(\frac{\mathcal D H_i}{H_i}-(i-1)\right)
 =-1+O_a(\varepsilon L\log(2L)).
\] Indeed the centered logarithmic derivative is bounded by the sum over the nonexceptional root factors used in (13), uniformly on this segment. Also \(\operatorname{sgn}H_i=(-1)^{i-1}\) there. Thus \(F_{n+1}\) has sign \((-1)^i\) at the old root.

For (2), write \(y=-\rho_i s\) on this segment and let \(s_0,s_1\) mark the old and new zeros. By (15) both satisfy \(s_b=1+O_a(n^{-1/3}+\lambda)=1+o(\varepsilon)\). On \(|s-1|\le\varepsilon/3\), Cauchy\textquotesingle s estimate on the first error in (15) gives derivative \(O_a(n^{-1/3}/\varepsilon)=o(1)\) in \(s\). The derivative of \(F_n/H_i\) is therefore \(-1+o(1)\). At \(s_1\) this quotient is \(-\lambda Y/H_i=\lambda(1+o(1))\). The mean value theorem gives \(s_1-s_0=-\lambda(1+o(1))\). The shifted magnitude ratio is \(s_1/s_0\), proving (2).

\subsection{Exhaustion and the displacement at every rank}

The circle counts for every \(i=1,\ldots,D\) label the old roots by absolute rank among all complex roots with multiplicity. Thus they give \(D\) distinct simple negative roots. The successor signs at these roots alternate starting with a negative sign, while its value at zero is positive. They force one root in every intervening interval starting from zero, and one more beyond the last old root if the degree jumps, by the leading sign. This exhausts the successor degree. Positivity of the original polynomials at \(t\ge0\) puts all shifted roots below \(-1\). Translation therefore preserves the rank order and yields strict adjacent interlacing in \(t\).

For \(M=m+1\), let \[
 \Delta(M,j)=\log\frac{W(M+j)}{W(M)}
            =\int_M^{M+j}\frac{dq}{q(1+W(q))}>0.
\] We first prove the adjacent version of (3) for shifted magnitudes. If \(m\ge m_0\), then \(j/m\le 1000L^2/j=o(1)\), so \(\Delta(M,j)=(1+o(1))j/(m(1+W(m)))\), and (2) applies. If \(m<m_0\), both brackets and (4)--(5) give \[
 \log\frac{1+x_{n,i}}{1+x_{n+1,i}}
   =\log\frac{u_{M+j,i-1}}{u_{M,i}}+O(n^{-30})
   =\Delta(M,j)+O_a(1/M).
\] For \(M<L^2\), \(\Delta(M,j)\to\infty\) uniformly since \(W(M+j)\gg_a L\) and \(W(M)=O(\log L)\). For \(M\ge L^2\), the integral is \(\gg j/((M+j)L)\), so the relative error is \(O_a(L/j+L/M)=o(1)\). Thus in both cases the adjacent logarithmic displacement is \((1+o(1))\Delta(M,j)\).

For any \(n\le v\le n+j\) we have \(j\ge(a/\sqrt2)\sqrt v\). Apply the adjacent estimate at the same rank in each intervening row, now with \(a/\sqrt2\). All summands are positive, so summing preserves the uniform relative error even for \(\ell=j\). Finally, in these rows (4) with \(K=0\) gives \[
 \frac1{1+x_{v,1}}
 \le\frac{a_{v,1}}{a_{v,0}}
 =\sum_{h=j}^v\frac{C(v-h,0)}{h!\,C(v,0)}
 \le\sum_{h\ge j}\frac{(\log(4n+2))^h}{h!}=o(1).
\] The first inequality uses the factorization into the roots just proved. The change from \(\log(1+x)\) to \(\log x\) has derivative \((1+x)/x=1+o(1)\) uniformly throughout the intervening range. The mean value theorem proves (3) in the original coordinate.

\subsection{Full prefixes}

For \(a\sqrt N\le j\le N\), every adjacent pair through \(N\) with old row \(n\ge j\) has \(j\ge a\sqrt n\) and \(n\ge a\sqrt N\to\infty\), so the preceding bounds hold simultaneously. Earlier rows are constant or the successor is linear. The prefix and singleton theorem gives (1) for every \(c\ge1\), with no additional asymptotic condition on \(c\).

\textbf{\color{sea}Corollary.} There exist absolute constants \(A,N_0>0\) such that for every \(N\ge N_0\) and every integer \(A(\log N)^{3/2}\le j\le N\), the full simple-root and interlacing conclusion (1) holds for every \(c\ge1\).

Otherwise, for each positive integer \(b\) choose a counterexample with \(N\ge b\) and \(j\ge b(\log N)^{3/2}\). Thus \(N\to\infty\) and \(j/(\log N)^{3/2}\to\infty\). Select an offending adjacent edge at \(c=1\) by the prefix theorem. Its lower index \(n\ge j\) tends to infinity, and \(j/(\log n)^{3/2}\to\infty\). Pass to a subsequence where \(j/\sqrt n\) is bounded below positively or tends to zero. The first case contradicts the adjacent proof above and the second the \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/priority-frontier/partitions/logarithmic_window_interlacing.md}{earlier logarithmic-window theorem}. The corollary gives no explicit constant \(A\). The displacement estimates (2)--(3) here assume \(c=1,\ j\ge a\sqrt n\).

\clearpage
\chapterhead{ordinary-transition-inner}{Displacements at the inner ranks}{Displacements at the inner ranks}
Let \(P_{m,j}(t)\) count set partitions of \([m]\), with a factor \(t\) for each block of size at least \(j\). Write \(W(n)e^{W(n)}=n\), and suppose \[
 (\log n)^{3/2}=o(j),\qquad j=o(\sqrt{n\log n}),\qquad
 D_0=\frac{n(1+W(n))}{j^2}.
\]

\textbf{\color{sea}Theorem.} Fix \(C>0\). For either \(\sigma=0\) or \(\sigma=1\), write the initial zeros of \(P_{m,j}(\sigma+x)\) as \(-x_{m,i}\), ordered by increasing modulus \(x_{m,i}>0\). Throughout \(n\le m\le n+j\), the first \(\lfloor CD_0\rfloor+1\) zeros are simple and negative for sufficiently large \(n\). Uniformly for \(n\le v<w\le n+j\) and \(1\le i\le CD_0\), \[
 x_{w,i}<x_{v,i}<x_{w,i+1},\qquad
 \frac{x_{v,i}-x_{w,i}}{x_{v,i}}
       =(1+o(1))\frac{(w-v)j}{n(1+W(n))}.                 \tag{1}
\] For any integer sequence \(k/D_0\to c\in(0,\infty)\), each row has a circle about zero enclosing precisely \(k\) zeros counted with multiplicity, exhausted by \(k\) distinct negative zeros.

The \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/priority-frontier/partitions/growing_inner_airy.md}{Airy} and \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/priority-frontier/partitions/lambert_inner_circles.md}{Lambert} arguments used \(j=o(\sqrt n)\) to absorb a factor \(j\) in discarded integrals. We retain the quadratic loss up to angular distance of order \(1/W(n)\). Differentiating a continuous row parameter then gives a relative estimate even for consecutive rows. The \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/papers/editions/growing-blocks/growing-blocks.tex}{previous full window} already gives strict interlacing at every rank for \(j=o(\sqrt n)\) above the logarithmic scale. The earlier Airy calculation also gives a displacement for \(i=o(D_0^{2/11})\). Here we allow all ranks up to an arbitrary fixed multiple of \(D_0\) and the larger cutoff range in the theorem.

\subsection{The integral and the discarded arcs}

Put \(\mathcal D=z\,d/dz\), \[
 B(z)=\sum_{h\ge j}\frac{z^h}{h!},\quad
 A(z)=e^z-1-(1-\sigma)B(z),\quad
 \mathcal D A(r)=n,\quad D=\frac{\mathcal D^2 A(r)}{j^2},
\] \[
 f(v)=\frac{A(r e^{v/j})-A(r)-nv/j}{D},\qquad
 b(v)=\frac{B(r e^{v/j})}{B(r)}.
\] Here \(r=W(n)+o(1)\), \(D\sim D_0\to\infty\). The tail \(B\) and any fixed number of its angular derivatives are \(o(n^{-M})\) for each fixed \(M\) on \(|z|\le2\log n\), by Stirling and a geometric tail bound. On fixed complex disks with all fixed derivatives, \[
               f(v)\to v^2/2,\qquad b(v)\to e^v .
\] Indeed \(f(0)=f'(0)=0,\ f''(0)=1,\ f'''(v)=O(r/j)\), and \(B(z)=(z^j/j!)(1+O(r/j))\) for \(|z|\le 2r\).

For real \(0\le a\le1\) introduce the entire function \[
 L_a(s)=\frac1{2\pi}\int_{-i\pi j}^{i\pi j}
       e^{D(f(v)+s b(v))-av}\frac{dv}{i}.
\] At \(a=\ell/j\), the coefficient formula gives \[
 \frac{P_{n+\ell,j}(\sigma+Ds/B(r))}{(n+\ell)!}
       =\frac{e^{A(r)}}{j r^{n+\ell}}L_a(s).
\] For every real \(a\), \(L_a(\bar s)=\overline{L_a(s)}\). Use fixed endpoints in every deformation, attaching horizontal segments at heights \(\pm\pi j\). This allows nonintegral \(aj\) and differentiation in \(a\).

Take \(v=u+it\) with bounded real \(u\), and bounded \(s\). Relative to any chosen reference height \(D H\), \(H\) bounded and real, we have for a sufficiently large fixed \(Y\) and small fixed \(\eta\) \[
 D\{\Re(f(v)+s b(v))-H\}\le
 \begin{cases}
   -cDt^2 & Y\le |t|\le\eta j/r,\\
   -c n/r^2 & \eta j/r\le |t|\le\pi j .
 \end{cases}                                                   \tag{2}
\] For \(\rho=r e^{u/j}\), \(\mathcal D^2 A(\rho)\sim j^2D\), \(\mathcal D^4 A(\rho)=O(n(1+r)^3)\). The real Taylor loss of \(A(\rho e^{it/j})\) from \(A(\rho)\) is at least \(0.4Dt^2\) in the first range. In the second, with \(\theta=t/j\), the loss is at least \[
 e^\rho(1-e^{-\rho(1-\cos\theta)})-o(1)\gg n/r^2.
\] This dominates \(D\) since \(r^3=o(j^2)\). Also \(f(u)=O(1)\) and \(|b(u+it)|\le b(u)=O(1)\), proving (2) including the end segments.

In particular a factor bounded by \(D^p(1+|t|)^m\), for fixed nonnegative \(p,m\), leaves the integrals over these arcs bounded after division by \(e^{DH}\) by \[
 O\left(D^p\int_Y^\infty(1+t)^m e^{-cDt^2}\,dt
          + D^p(1+j)^{m+1}e^{-cn/r^2}\right)=o(D^{-K})           \tag{3}
\] for every fixed \(K\). The factor \(e^{-av}\) is uniformly bounded. The same conclusion holds on bounded arcs with fixed positive height loss. The first integral in (3) is essential when \(D\) grows arbitrarily slowly.

\subsection{A circle with an exact argument count}

Let \(s=\lambda e^{i\omega}\), \(0\le\omega\le\pi\), with \(\lambda\) in a compact subinterval of \((1/e,\infty)\), and write \(E_\omega=f+s b\). The limiting primary saddle \(u-iy\) solves \(v+s e^v=0\). At zero angle it is \(-W(\lambda)\). For \(0<\omega\le\pi\) it is uniquely specified by \[
 0<y<\omega,\quad u=-y\cot(\omega-y),\qquad
 \lambda=\frac{y\exp(y\cot(\omega-y))}{\sin(\omega-y)} .
\] The logarithmic derivative of the right side in \(y\) is \((1+y\cot(\omega-y))^2/y+y>0\). The lower limit of \(\lambda\) is zero for \(\omega<\pi\) and \(1/e\) for \(\omega=\pi\), and the upper limit is infinite. At \(\omega=0\) the simple saddle continues with \(y'(0)=W(\lambda)/(1+W(\lambda))\), giving the same branch. Its limiting curvature has real part \(1-u\ge1-y\cot y>0\) for \(y>0\).

At real coordinate \(u\) the limiting height up to a constant is \(-t^2/2+\lambda e^u\cos(\omega+t)\). Reduction to \([-\pi,\pi]\) and reflection to \(t\le0\) can only increase it. On \(t=-h\), \(0<h<\omega\), the derivative in \(h\) is \(-h+\lambda e^u\sin(\omega-h)\), with \(\sin(\omega-h)/h\) strictly decreasing. Indeed \(\sin z+h\cos z>0\) for \(z=\omega-h\), since for \(\cos z<0\) it is bounded below by \(\sin z+(\pi-z)\cos z>0\). The derivative is negative for \(\omega<h\le\pi\). Thus the primary saddle is the unique maximum for \(\omega<\pi\), also directly at zero. At \(\pi\) the two maxima are conjugate and \[
        u=y\cot y,\qquad \lambda=\frac{y e^{-y\cot y}}{\sin y}.
                                                                    \tag{4}
\]

The exact primary saddle \(v_1(\omega)\) continues analytically along the semicircle and slightly beyond, by simple inversion and compact convergence. Near \(\pi\) set \(v_2(\omega)=\overline{v_1(2\pi-\omega)}\), and put \[
 Z_h(\omega)=D E_\omega(v_h)-a v_h-\tfrac12\log E_\omega''(v_h)
\] with the principal logarithm. Uniformly for \(0\le a\le1\), \[
 \sqrt{2\pi D}\,L_a(s)=
       e^{Z_1}(1+o(1))+
       {\bf1}_{\omega\ge\pi-\delta}e^{Z_2}(1+o(1))
           +o(|e^{Z_1}|).                                       \tag{5}
\] Away from \(\pi\), integrate along the vertical through \(v_1\). Within fixed small \(\delta\) of \(\pi\), use the lower vertical through \(v_1\) and the upper through \(v_2\), joined at height zero. The connector has a uniform strict loss from both saddles by the gap at \(\pi\) and continuity. All bounded arcs outside fixed peak neighborhoods have a strict loss by the maximum calculation, and (3) treats the remaining arcs. At each peak the Taylor remainder is \(O(D|v-v_h|^3)\) and the real quadratic decay is uniform. Gaussian integration at scale \(D^{-1/2}\) gives (5).

At the negative endpoint, \[
 D^{-1}\Im Z_1(\pi)\longrightarrow
       \chi(y)=y(1-y\cot y),
\] from the limiting action \(v^2/2-v\). Both \(\lambda\) in (4) and \(\chi\) are strictly increasing in \(y\in(0,\pi)\), and \(\chi\) ranges from zero to infinity. Choose the compact \(\lambda\)-interval to bracket \(c\pi\) in this limit. For every \(a\), choose \(\lambda\) by continuity with \(\Im Z_1(\pi)=k\pi\) as a real equality, \(k/D_0\to c>0\).

At \(\pi\), \(\partial_\omega\Re E_\omega(v_1)\to-y<0\) by stationarity. Hence near \(\pi\), after reducing \(\delta\), \(|e^{Z_2-Z_1}|\le e^{-c_1 D(\pi-\omega)}\). For \(\pi-\omega\le T/D\), its phase is \(-2k\pi+O(D(\pi-\omega)^2)\) since reflection cancels the first imaginary derivative and second derivatives are \(O(D)\). Outside this final interval the ratio, when present, has modulus below \(1/4\) for sufficiently large fixed \(T\). Thus (5) divided by \(e^{Z_1}\) lies in the right half-plane and is positive real at both endpoints. The argument change on the upper semicircle is \(k\pi\), since \(Z_1(0)\) is real. Conjugation and the argument principle give \(k\) zeros inside and none on the circle, also for the interpolated entire functions.

\subsection{The fold and the first roots}

Write \(E=f-\lambda b\) for \(s=-\lambda\). Fix \(y_1<\pi\) above all endpoint values of \(y\) used in the count. The lower saddle has the form \(v_-=u_n(y)-iy\), \(0\le y\le y_1\), with \(\lambda=\lambda_n(y)\). Indeed, for \(X=f'/b'\), \[
 -\Im X(u-iy)/y\longrightarrow
       e^{-u}(\cos y-u\sin y/y)
\] with all fixed derivatives, including at zero. Its limiting \(u\)-derivative is strictly negative at \(u=y\cot y\). Implicit inversion gives even real analytic \(u_n\) and \(\lambda_n(y)=X(v_-)\) converging with derivatives to (4). Consequently \(\lambda_n'(y)\asymp y\), including near zero by evenness and the positive limiting second derivative. Also \[
 \beta(y)=-\Im b(v_-)\asymp y,\qquad
       \lambda_n(y)\beta(y)/y=1+o(1)                             \tag{6}
\] uniformly, by the differentiated convergence and (4). The quotient in (6) at \(y=0\) uses its continuous extension.

Put \(u_c=u_n(0)\), \(\lambda_c=\lambda_n(0)\), \(b_1=b'(u_c)\), \(\kappa=-E'''(u_c,\lambda_c)\), \(q=(D\kappa/2)^{1/3}\). Here \(E'(u_c)=E''(u_c)=0\) at \(\lambda_c\), and \(u_c\to1,\ \lambda_c\to e^{-1},\ b_1\to e,\ \kappa\to1\). Use \[
 \lambda=\lambda_c+\frac{q\xi}{Db_1},\qquad
 H_a(\xi)=q e^{a u_c-D E(u_c)}L_a(-\lambda).
\] For bounded complex \(\xi\), uniformly for \(0\le a\le1\), \[
 H_a(\xi)\to F(\xi)=\mathrm{Ai}(-\xi),\qquad
 \partial_\xi H_a\to F',\qquad q\partial_a H_a\to F'.           \tag{7}
\] Use \(v=u_c+z/q,\ z=-1+it'\). The normalized exponent is \(-z^3/3-\xi z+O((|z|^4+|z|^2)/q)\) on bounded sets. The row factor \(e^{-a z/q}\) acquires the factor \(-z\) under \(q\partial_a\). On \(|t'|\le\epsilon q\), the modulus is bounded by \(C\exp(-c(t')^2+C|t'|)\) before this extra factor. At \(\lambda_c\), the second derivative on the real line at \(u_c-1/q\) is \(\kappa/q+O(q^{-2})\), the fourth derivative tends to \(-1\), and the exponent at \(t'=0\) is bounded. The even Taylor expansion of the real part gives the Gaussian bound, with the \(\xi\)-perturbation costing \(O(1+|t'|)\). On bounded arcs with \(|\Im v|\ge\epsilon\) the limiting fold loss is \(t^2/2-(1-\cos t)>0\), \(t=\Im v\). On longer arcs (3) applies, including the derivative factor \(q|v-u_c|\le Cq(1+|t|)\) and the measure factor \(q\). The Airy integral on \(\Re z=-1\) gives (7), with the \(\xi\)-derivative also following from analytic convergence.

Let \(0<\alpha_1<\alpha_2<\cdots\) be the simple positive zeros of \(F\). Each fixed such zero gives a unique simple real zero \(\xi_i(a)=\alpha_i+o(1)\) nearby by (7) and conjugation. Implicit differentiation gives \[
  \xi_i'(a)=-(1+o(1))/q,\qquad
  \frac{d}{da}\log\lambda_i(a)=-(1+o(1))/D,                     \tag{8}
\] where \(\lambda_i(a)=\lambda_c+q\xi_i(a)/(Db_1)\) and \(b_1\lambda_c\to1\). The rank identification follows from the count below.

\subsection{Phase cells and their derivatives}

Let \(v_+=\overline{v_-}\). For \(y>0\) define \[
 G_a(y)=D\Im E(v_-)-\tfrac12\arg E''(v_-)+ay,\qquad
 N_a(y)=\frac{2e^{D\Re E(v_-)-a u_n(y)}}
                    {\sqrt{2\pi D|E''(v_-)|}} .
\] The principal argument applies throughout. Near zero \(\Re E''(v_-)\) is even, vanishes at zero and has quadratic coefficient tending to \(1/3\), by convergence to \(1-y\cot y\). Off zero the limit is positive. Moreover \(|E''(v_-)|\asymp y\). In the integral for \(L_a(-\lambda)\) consider the three multipliers \[
 1,\quad M_1(v)=-\frac{v-u_n(y)}{y},\qquad
 M_2(v)=-\frac{b(v)-\Re b(v_-)}{\beta(y)} .
\] The latter two have value \(i\) at \(v_-\) and \(-i\) at \(v_+\). Denote the three integrals by \(J_0,J_1,J_2\), respectively. For \(D y^3\) greater than a sufficiently large fixed constant, uniformly up to \(y_1\), \[
 \begin{aligned}
 J_0/N_a&=\cos G_a+O((D y^3)^{-1/2})+o(1),\\
 J_h/N_a&=-\sin G_a+O((D y^3)^{-1/2})+o(1),\quad h=1,2.
 \end{aligned}                                                     \tag{9}
\] On compact intervals away from zero this follows by the two Gaussian peaks in (5). Globally \(|M_h(u+it)|\ll(1+|t|)/y\) for bounded \(u\), by (6) and \(|b(u+it)|\le b(u)\). Thus (3) treats the tails since \(1/y=O(D^{1/3})\).

For the merging peaks, the uniform expansions are \[
 E''(v_+)=-i\kappa y+O(y^2),\quad E'''(v_+)=-\kappa+O(y),\qquad
 \lambda_n(y)=\lambda_c+\frac{\kappa}{2b_1}y^2+O(y^4).
\] The last follows from \(X'(u_c)=0,\ b_1X''(u_c)=-\kappa\). Replace the upper vertical for \(0\le t\le\epsilon\) by \(v=u_n(y)+\delta_0(y-t)+it,\ \delta_0=1/2\), join horizontally at \(\epsilon\), and reflect below. For \(h=t-y\ge-y\), \[
 \Re(E(v)-E(v_+))
 =\kappa h^2\left[-\delta_0 y-(3\delta_0-\delta_0^3)h/6
                       +O(y^2+y|h|+h^2)\right]
 \le -c h^2(y+|h|).
\] Take \(\epsilon\) small and then \(y\) sufficiently small compared to \(\epsilon\). On the connector the real derivative in the horizontal direction is positive, from \(\Re E'(v)=\kappa(\epsilon^2-(\Re v-u_c)^2)/2+
O(\epsilon^3+y^2)\) and \(|\Re v-u_c|\le(1/2+o(1))\epsilon\). The highest endpoint on the original vertical has a strict loss by the limiting fold inequality. The rest of the bounded vertical away from the peaks has a strict loss by the same inequality.

Both the exact and the quadratic exponentials relative to a peak are bounded on this segment by \(e^{-cDy h^2}\). Their difference costs \(O(D|h|^3)e^{-cDy h^2}\), hence a relative error \(O((Dy^3)^{-1/2})\) after integration. The row factor and the multipliers vary by \(O(|h|/y)\) from their peak values, with the same integrated error. Extension of the Gaussian beyond the meeting point costs \(O(e^{-cDy^3})\) relatively. The Gaussian orientation gives the principal square root, since \((1+i\delta_0)\sqrt{E''(v_+)}\) has positive real part. Adding the conjugate peak proves (9).

Fix a large integer \(I\) and take the cut \[
 D\kappa y_*^3=3\pi(I+1/4).
\] Since \(\Im E(v_-)=\kappa y^3/3+O(y^4)\) at the fold, \(G_a(y_*)=I\pi+o(1)\) uniformly. The Airy coordinate at the cut tends to \([3\pi(I+1/4)/2]^{2/3}\), strictly between \(\alpha_I\) and \(\alpha_{I+1}\) for large \(I\) by the \href{https://dlmf.nist.gov/9.9.iv}{indexed Airy zero expansion}, \(2\alpha_i^{3/2}/3=(i-1/4)\pi+o(1)\). Hence (7) supplies \(I\) distinct real roots below the cut.

By stationarity and (6), \[
       G_a'(y)=D\lambda_n'(y)\beta(y)+O(1/y)+a>0
                   \qquad(y_*\le y\le y_1)
\] on increasing \(I\). Here the curvature argument derivative is \(O(1/y)\) since its denominator has modulus \(\asymp y\). At the tuned endpoint the saddle agrees with the one in (5), so \(G_a=k\pi\) exactly. Choose \(I\) large enough that the errors in (9) are below \(1/4\). Starting at the cut, the successive hits of \((I+1)\pi,\ldots,k\pi\) now give \(k-I\) further distinct roots in the open intervals between test points. Together with the \(I\) Airy roots these exhaust the complex count. Thus all enclosed roots are simple and negative, each phase cell contains exactly one, and the Airy roots have their stated ranks. This also gives all intermediate circle counts.

\subsection{The row motion}

Take \(k=\lfloor(C+2)D_0\rfloor\) so that all needed cells lie strictly below each tuned endpoint. As \(a\) varies, the simple roots \(-\lambda_i(a)\) of \(L_a\) in these cells depend smoothly on \(a\) by implicit inversion and uniqueness in each cell. At a root in the range of (9), the constant multiples of \(J_0\) in the centered derivatives vanish. Exactly, \[
 \partial_a L_a(-\lambda)=yJ_1,\qquad
 \partial_\lambda[L_a(-\lambda)]=D\beta(y)J_2 .
\] At this root \(\cos G_a\) is small, so \(J_1,J_2\) have the same strict sign. For \(i\to\infty\) we have \(Dy^3\to\infty\), since \(\Im E(v_-)\asymp y^3\) by integrating \(\lambda_n'(y)\beta(y)\asymp y^2\) from zero. Consequently \(J_1/J_2=1+o(1)\) and (6) yields \[
 \frac{d}{da}\log\lambda_i(a)
 =-\frac{yJ_1}{D\lambda_i(a)\beta(y)J_2}
 =-\frac{1+o(1)}D.                                             \tag{10}
\] For fixed ranks the same formula follows from (8). For any fixed rank the cut index \(I\) may be increased first. By subsequences (10) holds uniformly over all required \(i,a\). Integration between \(a_0=(v-n)/j\) and \(a_1=(w-n)/j\) proves the first strict inequality and the relative estimate (1), since \(x_{m,i}=D\lambda_i((m-n)/j)/B(r)\) and \(D\sim D_0\). The derivative estimate controls the error relative to \(a_1-a_0\), even when \(w-v=1\).

Finally take the phase error at each root in a full cell below \((\pi-y_1)/4\), possible by (9) on increasing \(I\). At the old root of rank \(i\ge I+2\), \(G_{a_0}\) differs from \((i-1/2)\pi\) by at most this error, and \(G_{a_1}-G_{a_0}\) there equals \((a_1-a_0)y\le y_1\). At the later root of rank \(i+1\), \(G_{a_1}\) differs from \((i+1/2)\pi\) by at most the same error. Strict increase of \(G_{a_1}\) and \(\lambda_n\) therefore places the old root before that later root. For the remaining fixed ranks use the distinct limiting Airy locations in (7), with a larger fixed cut to identify their ranks. This proves the second inequality of (1).

The pre-fold positivity estimate in the earlier proof is optional here since exhaustion excludes any additional zero below the cut. Its discarded arcs obey (3) with \(m=0\). In the earlier growing Airy window \(X=1+\xi,\ X^{11/4}=o(q)\), the extra exponent costs \(O(qX)=o(D)\), and the derivative and scaled difference factors are \(O(q(1+|t|))\) by the exponential integral remainder. Thus those discarded terms also obey (3), after reducing the loss constant. No bound of the form \(D/\log n\to\infty\) is required.

\clearpage
\subsection{Fixed ranks at the deformed-exponential scale}

In this section replace \(j=o(\sqrt{n\log n})\) by the assumption that \(D_0\to D_*\in(0,\infty)\). The \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/priority-frontier/partitions/growing_threshold.md}{earlier coefficient limit} identifies the fixed-rank zeros of one row when \(D_0\to D_*\) with \(0<D_*<\infty\). We give the differentiated limit for the whole window. It independently checks the inner ranks of the \hyperref[ch:ordinary-transition-outer]{coefficient comparison}.

Set \(\delta=1/D_*\) and \(E_\delta(z)=\sum_{h\ge0} e^{-\delta h(h-1)/2}z^h/h!\). For either choice of \(\sigma\), the original imaginary axis gives \[
 L_a(s)\ \longrightarrow\
 \frac1{2\pi}\int_{\mathbb R}
       e^{-D_*t^2/2+D_*s e^{it}-iat}\,dt
 =\frac{e^{-a^2/(2D_*)}}{\sqrt{2\pi D_*}}\,
      E_\delta\!\left(D_*s e^{(a-1/2)/D_*}\right).
\] Convergence is uniform on compact complex \(s\)-sets and \(0\le a\le1\), including \(\partial_a,\partial_s\). Indeed (2) still holds. On the first range the bound with derivatives is \(O((1+|t|)e^{-c' t^2})\), and the second costs \(O(j^2 e^{-cn/r^2})\) in total. Expanding the marked exponential and integrating each Gaussian gives the displayed identity.

As in the earlier coefficient limit and its reference-circle argument, the zeros \(-\rho_i\) of \(E_\delta\) are simple and negative, with \(\rho_{i+1}>e^\delta\rho_i\). The strict gap also follows by Rolle\textquotesingle s theorem and \(E_\delta'(z)=E_\delta(e^{-\delta}z)\), since the successive derivative zeros are exactly interstitial by the genus-zero product. Change variables to \(z=D_*s e^{(a-1/2)/D_*}\) and divide by the positive prefactor. The limit is now independent of \(a\), with parameter derivative zero. Rouché on a fixed enclosing circle and small disjoint disks at the limiting zeros counts and isolates any fixed number of initial roots. Conjugation gives reality. Implicit differentiation in this variable gives \(o(1)\) velocity, so in the \(s\)-variable \[
 \lambda_i(a)=\frac{\rho_i}{D_*}e^{(1/2-a)/D_*}(1+o(1)),\qquad
 \frac{d}{da}\log\lambda_i(a)=-1/D_*+o(1).
\] In particular \(x_{n+j,i+1}/x_{n,i}\to e^{-\delta}\rho_{i+1}/\rho_i>1\). The derivative gives strict decrease throughout the window.

Combining this case with (1) by subsequences, whenever \((\log n)^{3/2}=o(j)\) and \(j=O(\sqrt{n\log n})\), all \(1\le i\le C(1+D_0)\) satisfy both strict inequalities in (1) and, uniformly over \(n\le v<w\le n+j\), \[
       \log\frac{x_{v,i}}{x_{w,i}}
             =(1+o(1))\frac{(w-v)j}{n(1+W(n))}.
\]

\clearpage
\chapterhead{ordinary-critical-window}{Strict interlacing at the critical threshold}{Strict interlacing at the critical threshold}
Write \(r=W(n)\), \(re^r=n\). For an integer \(j\ge2\) let \[
 P_{v,j}(c,t)=v![z^v]\exp\left(cz+\sum_{2\le h<j}z^h/h!
                         +t\sum_{h\ge j}z^h/h!\right).
\] Write \(x_{v,i}\) for the magnitudes of its negative roots, in increasing order, at fixed \(c,j\). In the ordinary case \(c=1\) put \[
 a_{v,k}=[y^k]P_{v,j}(1,1+y)/v!,\qquad R_{v,i}=a_{v,i-1}/a_{v,i}.
\]

\textbf{\color{sea}Local theorem.} Suppose \(c=1\), \(j/r^{3/2}\to b\in(0,\infty)\) and \(j/r\bmod1\to\alpha\) on the circle. Put \(\beta=\operatorname{dist}(\alpha,\mathbb Z)\). If \(b^2>\beta(1-\beta)\), eventually all rows from \(n\) to \(n+j\) have only simple negative roots. Every \(n\le v<w\le n+j\) satisfies \[
 x_{w,i}<x_{v,i}<x_{w,i+1},                                      \tag{1}
\] where each comparison is required when both indices exist. Uniformly over these pairs and every rank present in the older row, \[
 \log\frac{x_{v,i}}{x_{w,i}}
      =(1+o(1))\log\frac{R_{v,i}}{R_{w,i}}.                       \tag{2}
\] The same conclusions hold if \(j/r^{3/2}\to\infty,\ j=o(\sqrt n)\).

\textbf{\color{sea}Prefix theorem.} Put \[
 H_*=\frac{\pi^2}{6}-\frac14+\frac34\log\frac32,\qquad
 J_H(r)=\tfrac12 r^{3/2}-\tfrac38\sqrt r\log r+H\sqrt r.
\] For each fixed \(H>H_*\), all sufficiently large \(N\) and every integer \(J_H(W(N))\le j\le N\), all rows through \(N\) have exactly \(\lfloor v/j\rfloor\) simple negative roots and satisfy (1) at every distance \(1\le w-v\le j\), for every \(c\ge1\). At \(c=1\), (2) holds uniformly for \textbf{every} \(j\le v<w\le N\), without a restriction on \(w-v\).

The constant \(H_*\) in this uniform prefix assertion is sharp. The \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/row-cones-and-runner-thresholds/threshold/upper-envelope-next-constant.md}{upper-envelope theorem} gives nonreal last rows on a subsequence at every fixed constant below \(H_*\), up to integer rounding. To contradict a proposed smaller upper threshold choose an intermediate constant. In particular the prefix assertion holds with the simpler lower bound \(j\ge W(N)^{3/2}/2\). The local phase hypothesis alone concerns only the specified window.

We prove the assertions at \(c=1,\ j=o(\sqrt n)\) first. In addition to the local hypotheses we allow \(j\ge J_H(r)\) with fixed \(H>H_*\). The proof uses the \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/priority-frontier/partitions/coefficient_row_shifts.md}{two insertions} on both the central and the competing angular periods of the coefficient integral. The extra comparison at the old zero needs an error small relative to a row difference. Its required scale will be explicit below.

The prior \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/priority-frontier/partitions/logarithmic_window_interlacing.md}{window theorem} covers the two ends in the supercritical range. The \hyperref[ch:ordinary-transition-inner]{inner displacement theorem} also gives the inner motion there. The additions here are the motion at the outer ranks, control of the weighted differences where angular periods compete, and the sharp prefix constant.

\subsection{Two displacements and the inner ranks}

Let \(L=\log n,\ d_0=n(1+r)/j^2\). Throughout this part \(j\ge c_1 L^{3/2}\) for some fixed \(c_1>0\), and \(d_0/L\to\infty\). Work at the shifted magnitudes \(p_{v,i}=1+x_{v,i}\). We shall show \[
 \log(p_{n,i}/p_{n+1,i})\sim\log(R_{n,i}/R_{n+1,i})>0,\qquad
 p_{n+j,i+1}>p_{n,i}.                                           \tag{3}
\] For outer ranks \(i/d_0\to\infty\) the second comparison will also give \[
 \log(p_{n+j,i+1}/p_{n,i})\sim\log(R_{n+j,i+1}/R_{n,i})>0.        \tag{4}
\]

For \(i=O(d_0)\) we use the \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/priority-frontier/partitions/critical_lambert_inner.md}{critical inner theorem} and its \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/priority-frontier/partitions/lambert_inner_circles.md}{Lambert and Airy proof}. Here is the precise extension needed when \(b<1/2\). In units of \(n/r^2\) the limiting stationary height in period \(h\) at bounded mark amplitude \(a\) and phase \(\theta\) is \(-2\pi^2h^2+b^{-2}\Phi_a(\theta+2\pi h\alpha)\), with \(\Phi_a(\psi)=\Re(Z+Z^2/2),\ Z=W_0(ae^{i\psi})\). Since \(-\Phi_a'(\psi)=\Im Z\in(0,\psi)\) for \(0<\psi<\pi,\ a>0\), the advantage over the central period in the \(\Phi_a\) terms is at most \(2\pi^2\beta_h(1-\beta_h)\), where \(\beta_h=\operatorname{dist}(h\alpha,\mathbb Z)\). The \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/quartic-colouring/threshold/critical-phase.md}{phase inequality} gives \(\beta_h(1-\beta_h)\le |h|\beta(1-\beta)\). The resulting strict height gap on each compact amplitude interval is all that is needed in place of (2) of the critical inner theorem. Even at equality \(b^2=\beta(1-\beta)>0\) the bound on a positive advantage is strict at finite amplitude, so compactness over the finitely many relevant periods gives the gap. This applies in particular to the limiting half-integer phase at the prefix bound. If \(b=\infty\), the Lambert proof already gives the required remote-arc estimates.

The gap absorbs all polynomial factors from row insertions, also on the bounded contour deformations and for compact complex perturbations in the Airy coordinate. The cited inner proofs therefore give the absolute ranks, simplicity and both strict comparisons in (3). We record the displacement, including ranks growing up to \(O(d_0)\). Put \(B(z)=\sum_{h\ge j}z^h/h!\), \(g(v)=B(re^{v/j})/B(r)\) and \[
 f(v)=\{e^{re^{v/j}}-e^r-nv/j\}/d_0,\qquad E=f-a g.
\] Here \(p=d_0a/B(r)\) is the positive shifted radius on the negative axis. On compact complex sets \(f\to v^2/2,\ g\to e^v\) with derivatives. At fixed rank the \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/priority-frontier/partitions/growing_inner_airy.md}{Airy shift calculation} gives \(p_{n,i}-p_{n+1,i}\sim 1/(j B(r)g'(u_c))\) and \(p_{n,i}\sim d_0a_c/B(r)\), where the exact fold satisfies \(u_c\to1,\ a_c\to1/e\). Thus the logarithmic displacement is asymptotic to \(1/(jd_0)\).

For \(i\to\infty,\ i=O(d_0)\), use the lower saddle \(v_-=u(y)-\mathrm i y,\ 0<y\le y_1<\pi\), at the old root. In the notation of the Lambert proof its phase is \(G=d_0\Im E(v_-)-\arg E''(v_-)/2\). Then \(d_0 y^3\to\infty\) and \(G=(i-1/2)\pi+o(1)\). Indeed the count places the root in its \(i\)-th phase cell, the phase near the fold is \(O(1+d_0 y^3)\), and the cosine error there is \(O((d_0y^3)^{-1/2})+o(1)\). The limiting identities \(u=y\cot y,\ a e^u=y/\sin y\) give \(-a\Im g(v_-)/y=1+o(1)\), also for \(y\to0\) by differentiated convergence and conjugation.

Fix \(0<\epsilon<1/2\), take \(q=1\pm\epsilon\) and \(a_1=1/j\). Evaluating row \(n+1\) at \(1-p_{n,i}e^{-qa_1/d_0}\) amounts to inserting, up to a positive constant, \[
 M_q(v)=\exp\{-a_1 v+d_0 a(1-e^{-qa_1/d_0})g(v)\}
\] in the old integral. In a displaced period the row factor also carries the usual constant unit phase. Subtract \(\Re M_q(v_-)\) times the old integral, which vanishes. On dividing the insertion by \(a_1y\) its lower-saddle value becomes \(\mathrm i(1-q+o(1))\). Its variation near that saddle is \(O(|v-v_-|/y)\), since \(M_q'=O(a_1)\) on fixed disks. The conjugate saddle has the conjugate value. The centered sine test of the Lambert proof now gives the sign of \(-(1-q)\sin G+o(1)\). In detail, the Gaussian width \(O((d_0 y)^{-1/2})\) near the fold gives error \(O((d_0 y^3)^{-1/2})\), and the centered multiplier on the remote arcs is \(O(j/y)\), absorbed by the height gap. The new test radii belong to the same indexed phase cell of row \(n+1\). Indeed its phase at the old amplitude is \(G+a_1 y\), and changing \(\log a\) by \(O(a_1/d_0)\) costs \(o(1)\) in phase. The derivative is \(O(d_0+y^{-2})\) by stationarity and \(da/dy\asymp y\) near zero, and bounded by \(O(d_0)\) on compact intervals away from zero. The amplitude change is \(o(y^2)\), so these bounds hold throughout the change. Opposite test signs show \[
                  \log(p_{n,i}/p_{n+1,i})\sim 1/(jd_0).           \tag{5}
\]

\subsection{Coefficient radii and the end of the row}

With \(\mathcal D=z\,d/dz\), use \[
\begin{gathered}
 H_j(z)=\sum_{h\ge0}\frac{j!z^h}{(j+h)!},\qquad
 C(M,k)=[z^M]\exp(e^z-1)H_j(z)^k,\qquad
 a_{n,k}=\frac{C(n-jk,k)}{k!(j!)^k},\\
 \nu=\mathcal D\log H_j,\quad V=\mathcal D\nu,\quad
 k=i-1,\quad m=n-jk,\quad M=m-j,\\
 se^s+k\nu(s)=m,\qquad \sigma^2=s(1+s)e^s+kV(s),\qquad
 d=\frac{(j+\nu(s))^2}{\sigma^2},\\
 \lambda=\frac{d}{j+\nu(s)},\qquad
 \tau=\lambda\nu(s)+\frac1{k+1}.
\end{gathered}                                                   \tag{6}
\] For \(s\le r\), \(\nu(s),V(s)\sim s/(j+1)\) uniformly by the defining series. Thus \(m\ll\sigma^2\ll(1+s)m\). The sequences \(C(\cdot,k)\) and \(a_{n,\cdot}\) are log-concave, as in the \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/priority-frontier/partitions/growing_threshold.md}{coefficient inequalities}. At any real saddle of residual \(j/3\le M'\le n\) and \(K\) factors, write \(S,\sigma_{M',K}^2\) for its radius and variance. The ratio \[
 J(M',K)=C(M'+1,K)/C(M',K)
       =S^{-1}\left(1+O((1+S)/\sigma_{M',K}^2)\right)             \tag{7}
\] follows by the Gaussian insertion \(e^{-\mathrm i\theta}\). The odd linear term integrates to zero against the centered Gaussian. The error from multiplying that term by the cubic exponent remainder is \(O((1+S)\sigma_{M',K}^2)\) times the fourth Gaussian moment. Outside \(|\theta|\le c_0/(1+S)\) the Bell radial loss together with the zero and one masses of the \(H_j\)-tilt gives \(\gg M'/(1+S)^2\), which absorbs all powers of \(M'\) since \(S\le W(M')\). This proves (7), also for \(S\to0\).

Let \(m_a=j^2/(C_0L(1+\log j))\) for a sufficiently large absolute \(C_0\). Then \(m_a/j\to\infty\). When \(M\ge2m_a\), along the step \((m-jt,k+t),\ 0\le t\le1\), the log radius has derivative \(-(j+\nu)/\sigma^2\) at the moving saddle, with relative variation \(o(1)\) because \((1+\log(2+m))j/m=o(1)\). For the variance use the third cumulant \(O((1+s)\sigma^2)\). Equation (7) gives \[
 \log(R_{n,i}/R_{n+1,i})
      =\log\{J(M,i)/J(m,k)\}\sim\lambda.                          \tag{8}
\] Its errors divided by \(\lambda\) are \(O((1+s)/j)=o(1)\). At \(i=O(d_0)\), \(m\sim n,\ s\sim r,\ \sigma^2\sim n(1+r)\), so (8) and (5) give the first equivalence of (3).

If \(M\le2m_a\), use the end brackets in the \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/priority-frontier/partitions/logarithmic_window_interlacing.md}{logarithmic-window proof}. The required estimates there still hold at \(j\asymp L^{3/2}\). In each of the three rows, the adjacent coefficient-ratio gaps at the ranks in (3)--(4) are at least \(n^{30}\), wherever present. Indeed the integral of \((j+\nu)^2/\sigma^2\) against the triangular kernel of one step is \(\gg j^2/((M+4j)(1+\log j))\), exceeding \(40L\) for large enough \(C_0\). The \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/priority-frontier/partitions/uniform_outer_curvature.md}{entropy estimate} costs at most \(4L\), including at residual zero. Domination by the two neighboring terms and geometric tails therefore isolates these roots with relative error \(O(n^{-30})\) from their respective \(R\)\textquotesingle s. The ratio \(J\) decreases in its first argument and increases in the second by log-concavity and convolution with \(H_j\). Compare \(J(m,k)\) to \(J(M+\lfloor j/2\rfloor,k)\) using (7). Integration of \(\partial_{M'}\log S=1/\sigma_{M',k}^2\) gives \(\log(R_{n,i}/R_{n+1,i})\gg j/((M+j)(1+\log j))\), since \((1+\log j)^2/j=o(1)\). The other ratio \(R_{n+j,i+1}/R_{n,i}\ge1+1/i\) follows from the monotonicity of \(C(M',K+1)/C(M',K)\) in the two arguments as in the two-insertion proof. Both gaps dominate the bracket errors. This proves (3)--(4) also at the last rank.

\subsection{The outer interpolation with two row multipliers}

Take \(i/d_0\to\infty,\ M\ge2m_a\). Then \(kd\to\infty\) by \(\sigma^2\ll nL\), and \(d(\lfloor n/j\rfloor-k)\gg j/(1+s)\). Use a half-integer \[
 T=30/d+C_1\sqrt{L/d}+3+O(1)
\] rounded upward, with \(C_1\) large. Write \(w=1+\log(2+m)\). The disk for the complex coefficient displacement \(h\) can have radius any fixed multiple of \(T+2\pi/d\). Indeed \[
 T=o(k),\qquad jT/m=o(1),\qquad wjT/\sigma^2=o(1).
                                                                    \tag{9}
\] The last two left sides are \(O(w/j+j/m+\sqrt{wL/m})\) and \(O(w/j+wj/m+w\sqrt{L/m})\), respectively. At \(m=m_a\) the terms \(wj/m\) and \(w\sqrt{L/m}\) are \(O(L(1+\log j)^2/j)\), which tends to zero already at the critical scale. If \(m\ge n/2\) then \(\sigma^2\asymp nL\), so \(dL=o(1)\) and \(T=O(1/d)=o(k)\). Otherwise \(k\asymp n/j\) and \(\sqrt{L/d}/k\ll L/\sqrt n\), proving (9).

Let \(S(h)\) be the continuation of the positive saddle in (6) with \((m,k)\) replaced by \((m-jh,k+h)\). On \(|\theta|\le c_0/(1+s)\), use the coefficient integrand \[
 \frac{\exp(e^z-1)H_j(z)^{k+h} z^{-m+jh}}
      {2\pi\Gamma(k+h+1)(j!)^{k+h}},\qquad z=S(h)e^{\mathrm i\theta}.
\] Take the logarithms continued from the center and integrate in \(\theta\). Write \(A_0(h)=e^{f_0(h)}\) for this central piece, positive on the real interval for large \(n\). By the \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/priority-frontier/partitions/logarithmic_outer_circles.md}{local interpolation} and (9), \(\log(S(h)/s)=O(jT/\sigma^2)=o(1/w)\) and the variance has relative variation \(o(1)\) on the disk. The third angular derivative bound \(O((1+s)\sigma^2)\) permits the stated arc width for sufficiently small fixed \(c_0\). The logarithm of the angular Gaussian factor after subtraction of its constant main term is \(o(1)\) uniformly. Cauchy\textquotesingle s estimate on a smaller disk gives second derivative \(o(T^{-2})=o(d)\). The factorial costs \(O(1/k)=o(d)\). Consequently \[
 F(h)=f_0(h)-f_0(0)-f_0'(0)h,\qquad F''(h)=-d(1+o(1)).          \tag{10}
\]

The exact multipliers inside the integrand for row \(n+1\) at index \(k+h\) and row \(n+j\) at index \(k+1+h\) are, after positive normalizations, \[
 U_A(z,h)=s/z,\qquad
 U_B(z,h)=\frac{k+1}{k+1+h}\frac{H_j(z)}{H_j(s)}.                 \tag{11}
\] The normalizations are \(s\) and \((k+1)j!/H_j(s)\), respectively. Divide each central integral by \(A_0(h)\), obtaining \(W_A,W_B\). For either multiplier, with \(\omega_A=\lambda,\ \omega_B=-\tau\), \[
 W(h)=1+\omega h+o(|\omega|(1+|h|)),\qquad
 |\omega|T=o(1),\qquad |\omega|\gg n^{-2}.                        \tag{12}
\] In fact \(S'(h)/S(h)=-\lambda(1+o(1))\) and \(\nu(S(h))=\nu(s)(1+o(1))\), by (9) and the leading term of the series. The angular integration changes the center values of (11) by \(O((1+s)/\sigma^2)\) and \(O(\nu(s)(1+s)/\sigma^2)\), respectively. The odd linear term cancels even for the complex Gaussian, exactly as in (7). Dividing by the corresponding slope costs \(O((1+s)/j)\). These estimates prove (12) by integration in \(h\). They also show for any fixed real \(q\) that \[
 W(h)e^{-q\omega h}=1+(1-q)\omega h+o(|\omega|(1+|h|)).           \tag{13}
\] The factor on the left tests a new radius equal to the old one times \(e^{-q\omega}\), after removing the appropriate center power.

\subsection{Which angular remainders can be discarded absolutely}

For supported integer \(|h|\le T+2\) use the real circle of radius \(S(h)\). Both multipliers in (11) are bounded on the whole circle, and (13) introduces only a bounded factor. Outside the central arc the unmarked loss \(\mathcal L\) in log modulus, uniformly over these offsets, satisfies \[
 \mathcal L\gg \frac{m}{(1+s)^2},\qquad
 \mathcal L\gg\frac{\sigma^2}{(1+s)^3}.                           \tag{14}
\] The first estimate follows from the radial Bell loss and the first two \(H_j\) probabilities as in (7), and the second follows from the first. In particular \(\mathcal L/L\to\infty\), since \(m/(w^2 L)\gg j^2/(L^2(1+\log j)^3)\to\infty\). If \(j/r^{3/2}\to\infty\) or \(s/r\to0\), then \(d\mathcal L\to\infty\) as well. This handles all regimes of finite positive or infinite limiting \(d\), since a positive lower bound on \(s/r\) with bounded \(j/r^{3/2}\) would make \(d\) exponentially small.

Suppose now \(j\asymp r^{3/2},\ s\ge c_2 r\) with \(c_2>0\) fixed, and \(r-s\ge(9/4)\log r\). Then \(k\sim n/j\), \(kV(s)\asymp n/r^2\), \(\sigma^2=O(n/r^{5/4})\). The \(H_j\) factors alone give \(\mathcal L\gg kV(s)/s^2\) by their first two probabilities. Thus \(d\mathcal L\gg r^{1/4}\). In every case just treated the omitted arcs cost \(o(n^{-C}e^{-B/d})\) relative to the central coefficient for all fixed \(B,C>0\), including the normalizing Gaussian factor. This is the absolute error estimate used in the logarithmic-window proof.

\subsection{Retaining the frequencies on the strict real side}

We are left with \[
 j/r^{3/2}\to b\in(0,\infty),\qquad 0\le r-s\le(9/4)\log r .
                                                                    \tag{15}
\] Here \(d\) is exponentially small in \(r\), \(T=(30+o(1))/d\), \(\sigma^2\sim s^2e^s,\ de^s/s\to b^2,\ k/\sigma^2=O(r^{-1/4})\). Take any tilt \(\gamma=o(1)\) at radius \(e^{-f_0'(0)+\gamma}\) and \(0\le\theta\le\pi\). The central primary contribution is of size \(d^{-1/2}\exp(\Re E_\theta)\), with \[
 E_\theta=F(z_\theta)+(\gamma+\mathrm i\theta)z_\theta,\quad
 F'(z_\theta)+\gamma+\mathrm i\theta=0,\quad
 d\Re E_\theta=(\gamma^2-\theta^2)/2+o(1).
\] All sums here omit the center power and the common constant \(A_0(0)\). We compare errors to this single contribution even where two central terms cancel.

Use the arcs of the \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/row-cones-and-runner-thresholds/threshold/strict-real-region.md}{strict real-region proof} at \(\theta_\ell=2\pi\ell/s,\ |\ell|\le L_0\), of half-width \(c_0/(1+s)\), with \(L_0\) large and fixed. The complement costs \(\exp(-90/d)\) relative to the central coefficient at the required integers. Indeed the radial Bell loss outside the last periods can be made that large, and between the finitely many arcs the Bell loss is \(\gg e^s\). Write \(A_\ell^U(h)\) for an arc integral with multiplier \(1,U_A,U_B\) or a bounded linear combination, also allowing the factor \(e^{-q\omega h}\) on either insertion. For \(|h|\le100/d,\ \ell\ne0\), one has the holomorphic bound \[
 \left|\frac{A_\ell^U(h)e^{-\mathrm i j\theta_\ell h}}{A_0(h)}\right|
 \le\exp(-L_\ell+o(1/d)),\qquad
 dL_\ell\ge2\pi^2\ell^2 b^2+o(1).                                \tag{16}
\] Here \(L_\ell\) is the unweighted real loss at \(\theta_\ell\) when \(h=0\). To verify the transfer, all factors in (11) are holomorphic and bounded on the complex arcs since \(S(h)/s=1+O(1/j),\ |h|/k=o(1)\) and \(H_j(z)=1+O(s/j)\) on \(|z|\le2s\). After the indicated frequency is removed, changing the log integrand difference from \(h=0\) costs \(O_\ell(e^s/j+k/j^2+|h|/j)\). This uses the \(O_\ell(e^s)\) derivative in \(\log z\) of the difference of the two Bell terms, and \(O_\ell(1/j)\) for the difference of the \(H_j\) logarithms and its derivative. Completing the angular square around \(\theta_\ell\) costs \(O_\ell((e^s+k/j)^2/\sigma^2)\). Both bounds are \(o(1/d)\) by (15), as in (5)--(6) of the strict real-region proof. They are absolute bounds on the integrand after factoring out the unweighted action, so they also prove (16) for every multiplier listed above.

Restoring the angular factor of (16) gives the frequency \(\theta+j\theta_\ell\) modulo \(2\pi\) at integer \(h\). Choose its representative \(\xi\in[0,2\pi]\). Apply the residue kernel \((e^{2\pi\mathrm i h}-1)^{-1}\) to the product of the holomorphic ratio in (16) and \(\exp(F(h)+(\gamma+\mathrm i\xi)h)\). The vertical sides at \(\pm T\) have a fixed large scaled loss. At horizontal heights \(\xi/d+1,(\xi-2\pi)/d-1\), (10) and the extra \(e^{2\pi\Im h}\) from the lower kernel bound the log modulus of the sum above by \[
 -L_\ell+
 \frac{\gamma^2-\operatorname{dist}(\theta+j\theta_\ell,
                         2\pi\mathbb Z)^2+o(1)}{2d}.              \tag{17}
\] The lengths have logarithms \(O(r)\). Since \(j/s-j/r=O(\log r/\sqrt r)\), the maximum advantage in squared frequency over the central term is at most \(4\pi^2\beta_\ell(1-\beta_\ell)+o(1)\). Under the strict local hypothesis the gap from (16) is at least a fixed positive constant in scaled units by the phase inequality. Thus all secondary sums are \(o(n^{-C}e^{\Re E_\theta})\) for every fixed \(C\), including after subtraction of a bounded real multiple of the old row. In particular the loss from dividing by a row slope in (12) is harmless.

\subsection{The shrinking margin at the upper envelope}

For the prefix bound the remaining subsequences have \(b=1/2,\ j\ge J_H(r)\) and satisfy (15). Put \[
 t=r-s,\quad c'=t-\tfrac12\log r,\quad
 H_n=(j-\tfrac12r^{3/2}+\tfrac38\sqrt r\log r)/\sqrt r,\quad
 \rho=\psi'(k+1)/d,\quad K=d(1+\rho),
\] where \(\psi'\) is the trigamma function. Here \(\rho=o(1)\). Use only tilts \(\gamma=\gamma_0+O(K)\), where \(\Im E_\pi(\gamma_0)=0\) as a real equality, as required for the two endpoint circles below.

First suppose \(|c'|\to\infty\) or \(H_n\to+\infty\). For \(G_*=4K\sigma^2/s^3-1\) we have \[
 G_*\ge \rho+(1+\rho)
 \left(\frac{3c'+4H}{r}-O((\log r)^2/r^2)
                     +(4+o(1))\frac{H_n-H}{r}\right).
\] This follows by using \(j+\nu(s)\ge j\), expanding the fixed lower bound at \(H\) and then adding the increase in \(j^2\). Also \(\rho\gg e^{-c'}/r\) by \(\sigma^2\ge s(1+s)e^s,\ k\le n/j\). Hence \(G_*>0\) and \(r^{-1}+\rho^2=o(G_*)\), including when \(c'\to-\infty\).

Use (1)--(5) of the \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/priority-frontier/partitions/critical_endpoint_outer.md}{critical endpoint proof}. We give the error comparison to specify the extra precision for the row differences. At real \(u=Kh,\ |u|\le40\), the log of the omitted complementary integral divided in modulus by \(A_0(h)\), multiplied by \(K\), is at most \[
 -\tfrac{\pi^2}{2}(1+G_*)+O(r^{-1}+|u|/\sqrt r).
\] This uses the refined loss \(2\pi^2(1-O(r^{-1}))\sigma_h^2/S(h)^3\) and the variation \(O(|u|/\sqrt r)\) of its logarithm. The estimate holds with (11), (13) and bounded linear combinations, since all are bounded on the real circles and \(K\log n=o(r^{-1})\). On fixed complex disks, \[
 KF(u/K)=-u^2/2+c_3u^3+O((r^{-1}+\rho^2)|u|^2),\qquad
 c_3\in\mathbb R,\quad c_3=O(r^{-1/2}+\rho^2).
\] Consequently \(\gamma_0=O(r^{-1/2}+\rho^2)\), and \(K\Re E_\theta\ge-\pi^2/2-O(r^{-1}+\rho^2)\) for all the tilts in use. The real cubic at the imaginary leading saddle has zero real part. Summing absolute errors costs at most \(O(r^{-1}+\rho^2)\) more in scaled logarithm by maximizing \(-u^2/4+(|\gamma|+O(r^{-1/2}))|u|\) and allowing \(O(K\log(1/K))\) for the number of terms. The resulting margin \(\gg G_*/K\) in unscaled logarithm dominates every fixed multiple of \(\log n\).

It remains to take bounded \(c',H_n\), with \(\Delta=\{j/s\}-1/2\to0\), since phases away from \(1/2\) have the fixed gap of (17). We use the two successive analytic saddles of the \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/row-cones-and-runner-thresholds/threshold/upper-envelope-next-constant.md}{upper-envelope calculation}. For clarity, the following details justify using its unweighted action comparison for the row insertions at this precision.

For \(\ell=\pm1\), the exact angular saddle differs in \(\log z\) from \(\log S(h)+\mathrm i\theta_\ell\) by \(O((e^s+k/j)/\sigma^2)=O(r^{-2})\) on fixed scaled coefficient disks. The first derivative at the latter point is \(O(e^s+k/j)\), the second is \((1+o(1))\sigma^2\), and the third is \(O(r\sigma^2)\). Moving the arc to this saddle leaves connectors with loss \(\gg e^s\). The unweighted integral has a nonvanishing analytic Gaussian approximation there with relative error \(o(1)\). The weighted integral is bounded by a constant times the magnitude of that same Gaussian term, since (11) and the factors in (13) remain bounded on the moved arc and the absolute Gaussian width is \(O(1/\sigma)\). Thus \(A_\ell^U/A_\ell^1\) is holomorphic and uniformly bounded on smaller fixed scaled disks, including the disk needed for the residue rectangle. No division by a possibly vanishing weighted integral is needed.

After removing the frequency \(j\theta_\ell\), the unweighted scaled logarithm has second derivative \(-1+o(1)\) in \(u=dh\) by the angular saddle calculation. Apply the \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/priority-frontier/partitions/discrete_saddle_circles.md}{two-frequency rectangle} with heights \(\pm2\pi/d\) at the principal frequency, using conjugation for a negative frequency. The horizontal integral with that frequency can be moved through its unweighted stationary point. The real quadratic loss there bounds the weighted integral by a constant times the unweighted saddle modulus including its Gaussian width. The same bound holds for the neighboring frequency. Near \(\theta=\pi\) the first secondary frequencies \(\theta-\pi\pm2\pi\Delta\) are near zero and their neighbors have a fixed scaled loss. Vertical edges and kernel errors also have fixed losses, as in the two-frequency rectangle. Outside that neighborhood (17) already gives a fixed gap, as it does for all higher periods.

Write \(S_0,S_\ell\) for the corresponding stationary actions multiplied by \(d\). At \(\theta=\pi\) the upper-envelope calculation, equation (7), gives \[
 \frac{r}{2\pi^2}\Re(S_0-S_\ell)
 =H_n+\frac34c'+\frac12e^{-c'}
   +(\sqrt r\Delta-\sqrt r B_r)^2-\frac12-\frac{\pi^2}{6}+o(1),
 \qquad B_r=\frac{d e^s}{j+\nu(s)}.                               \tag{18}
\] Its tilt condition holds for \(\gamma_0\), and changing the tilt by \(O(K)\) changes scaled actions by \(O(K)=o(1/r)\) by stationarity and boundedness of the scaled saddles. The derivative of \(\Re(S_\ell-S_0)\) in \(\theta\) is \(\pi+o(1)\) near the endpoint. This follows by subtracting the two leading frequency derivatives, with the differentiated errors of the same analytic calculation. The right side of (18) is at least \(H-H_*+o(1)\), by minimizing \(3c'/4+e^{-c'}/2\) at \(c'=\log(2/3)\). The unscaled loss is therefore \(\gg 1/(rd)\), again dominating \(\log n\). This proves the required weighted error estimate also at the prefix bound.

The same proof yields a local refinement. If \(H_n\to H'\) and \(\sqrt r(\{j/r\}-1/2)+\tfrac14\log r\to\tau'\in\mathbb R\), the local theorem holds whenever \[
 H'>\frac12+\frac{\pi^2}{6}-
 \min_{u\in\mathbb R}\left\{\frac34u+\frac12e^{-u}
                  +(\tau'+u/2-1/2)^2\right\}.                   \tag{19}
\] Indeed \(\sqrt r\Delta=\tau'+c'/2+o(1)\) for bounded \(c'\), \(\sqrt r B_r\to1/2\), and the comparisons outside bounded \(c'\) only need a fixed lower bound on \(H_n\). The local result also holds for \(H_n\) bounded and \(|\sqrt r(\{j/r\}-1/2)+\tfrac14\log r|\to\infty\). For bounded \(c'\) either (17) separates the frequencies by a fixed margin or \(\Delta\to0\), in which case the square in (18) diverges. Indeed bounded \(\sqrt r\Delta\) would force the same bounded phase parameter by the expansion just used.

\subsection{Locating the two new roots}

At real offsets \(0,1\), the omitted arcs relative to the central piece are smaller than any fixed negative power of \(n\) by (14). Thus (12) gives \[
 \log(R_{n+j,i+1}/R_{n,i})=\log(W_B(0)/W_B(1))+o(\tau)
                         \sim\tau,                               \tag{20}
\] and the corresponding formula for \(A\) is (8). We verify the displacements using (13) with \(q=1\pm\epsilon\) and fixed \(0<\epsilon<1/2\). At a tilt \(\gamma\) in radius about \(e^{-f_0'(0)}\), the base summands after removal of the center power and normalization are \(\exp(F(h)+(\gamma+\mathrm i\theta)h)\) on the central arc. The test rows have center powers \(k\) and \(k+1\), respectively.

For \(d\to0\), choose \(\gamma_0,\gamma_1=o(1)\) with \(\Im E_\pi(\gamma_0)=0,\ \Im E_\pi(\gamma_1)=\pi\). By (10), \(z_\theta=(\gamma+\mathrm i\theta+o(1))/d\) and \(\partial_\gamma\Im E_\pi=\Im z_\pi=(\pi+o(1))/d\), so \(\gamma_1-\gamma_0\sim d\). The central two-frequency integral has the two leading terms \[
 \sqrt{2\pi/d}\left[e^{E_\theta}(1+o(1))
                   +e^{E_{\theta-2\pi}}(1+o(1))\right],
\] with errors negligible relative to the first modulus. At either endpoint tilt the second exponential is aligned with the first at \(\pi\), their phase difference modulo \(2\pi\) is \(o(1)\) for \(\pi-\theta=O(d)\), and their modulus ratio tends to zero for \((\pi-\theta)/d\to\infty\). Hence the usual right-half-plane comparison gives counts \(k,k+1\) for the base polynomial. By (12), \(W_A,W_B\) are \(1+o(1)\) on the same contours at the original endpoint radii. The angular remainder bounds give the same counts for \(A\), and \(k+1,k+2\) for \(B\). The one root in each annulus is simple and real by conjugation and is negative by positivity. At the old root the tilt \(\gamma_*\) has \(\Im E_\pi(\gamma_*)=\pi/2+o(1)\), so the test radii \(p_{n,i}e^{-q\omega}\) lie inside the same annulus because \(|\omega|/d=o(1)\).

At \(\gamma_*\) subtract the real part of \(W(z_\pi)e^{-q\omega z_\pi}\) times the old sum, which vanishes. By (13) the centered multiplier at the upper Fourier saddle is \[
              \mathrm i\pi(1-q)\omega/d+o(|\omega|/d).
\] Its normalized Gaussian integral has the same value to that precision. Cauchy\textquotesingle s bound on a disk of radius a fixed multiple of \(1/d\) gives derivative \(O(|\omega|)\), and the integration width is \(O(1/\sqrt d)\). The lower frequency is conjugate. As \(\sin(\Im E_\pi(\gamma_*))\to1\), the sign of the new centered sum at the test radius is \(-\operatorname{sgn}((1-q)\omega)\).

For the error at this smaller scale, the centered multiplier is \(O(|\omega|(1/d+|h|))\) on the residue rectangle by (13). The horizontal kernel errors and the part of the shifted integrals outside the saddle neighborhoods acquire at most polynomial factors in \(1/d\) after removing \(|\omega|/d\), by the real Gaussian bound from (10). Their fixed exponential losses persist. The vertical sides and genuine coefficient tails in all three rows cost \(O(e^{-100/d}n^{-10})\) in the common normalization for sufficiently large \(C_1\). At the cutoffs the real weight loss is \((1+o(1))d T^2/2-O(T)\), and the next outward ratios are at most \(e^{-20}\) by (10). The true ratios have the same bound with slack by (12) and (14), and log-concavity bounds the remaining tails, including the extra left term for row \(B\). The vertical edges satisfy the same estimate using \(|\Im h|\le2\pi/d\). In (15) the secondary errors were bounded relative to a single primary modulus by \(o(n^{-C})\) for every fixed \(C\). Elsewhere the absolute estimate following (14) suffices after summing positive weights, bounded by \(O((1+1/d)\exp((\gamma_*^2/2+o(1))/d))\) by (10). Thus (12) permits division by the slope throughout.

For \(d\to d_*\in(0,\infty)\), at tilts \(0,d_*\) the central bilateral limit is \[
     \sum_{h\in\mathbb Z}e^{-d_*h^2/2+(\gamma+\mathrm i\theta)h}.
\] It is positive at tilt zero by Poisson summation and a positive constant times \(e^{\mathrm i\theta}\) times that function at tilt \(d_*\). At \(\theta=\pi\) the unique zero between the tilts is simple at \(d_*/2\) with negative derivative by the Jacobi triple product, as in the two-insertion proof. This gives the same endpoint counts and locates the old tilt at \(d_*/2+o(1)\). At the old zero subtract 1 from (13) and divide by \((1-q)\omega\). The resulting sum tends to this negative derivative by Gaussian domination, since the divided multiplier is \(O_\epsilon(1+|h|)\) up to \(T\) and the true tails are \(O(n^{-10})\) before division.

For \(d\to\infty\), the terms \(h=0,1\) have equal magnitude at radius \(R_{n,i}\). At \(0.9 R_{n,i},1.1 R_{n,i}\) they give the same endpoint counts by monomial dominance. The neighbors cost \(O(e^{-c_3'd})\) with \(c_3'>0\), by (10), and (12) preserves the comparison. Hence \(p_{n,i}/R_{n,i}\to1\). At the old zero subtract the value at 0 of (13) and divide by \((1-q)\omega\). The \(h=1\) multiplier tends to 1 and its alternating term tends to \(-1\) in units of the \(h=0\) base term. The other nonzero offsets through \(T\) are bounded in those units by \(O_\epsilon(1+|h|)\exp(-c_4'd|h|\,|h-1|)\) for some \(c_4'>0\) by (10). In these last two regimes the tails are \(O(n^{-10})\) before division by the choice of \(T\) and log-concavity, and the angular errors are negligible by (14).

In every case the two test signs are opposite. Their radii bracket the unique new root in the indexed annulus. Letting \(\epsilon\) decrease to zero proves \[
 \log(p_{n,i}/p_{n+1,i})\sim\lambda,\qquad
 \log(p_{n+j,i+1}/p_{n,i})\sim\tau
\] in the outer range \(M\ge2m_a\). Equations (8) and (20) finish (3)--(4). This argument uses the sign of a centered insertion at the old zero, so a relative estimate on a sum of two possibly canceling saddle contributions is never required.

\clearpage
\subsection{Exhaustion and passage to prefixes}

Every sequence of ranks has a subsequence with \(i=O(d_0)\) or \(i/d_0\to\infty\). In both cases the old rank is counted among all shifted roots with multiplicity. Thus eventually every rank is simple and negative. In the original variable every real zero is strictly negative by positivity for \(t\ge0\). The Airy estimate for the first rank gives \(p_{n,1}\sim d_0/(eB(r))\to\infty\). Thus replacing \(\log p\) by \(\log x\) in a displacement changes it by a factor \(1+o(1)\), by the mean value theorem.

All local hypotheses persist on changing the base row by \(O(j)\). Indeed \(W(n+O(j))-r=O(j/n)\), and the strict gaps persist, using a slightly smaller fixed \(H>H_*\) if necessary for a threshold at the prefix bound. This also preserves the finite limits in (19), and also the alternative of an escaping phase by applying the same observation in reverse to any bounded subsequence of the new phase parameter. Apply (3) at the same rank for consecutive rows from \(v\) to \(w\), then at rank \(i+1\) from \(w\) to \(v+j\) whenever that rank exists at \(w\). The distance-\(j\) comparison in (3) gives (1). Summing the positive adjacent displacements gives (2) with uniform relative error. This proves the local theorem.

For the prefix theorem \(J_H(r)\) is eventually increasing. An offending adjacent pair at \(c=1\) with lower row \(n\ge j\) would have \(n\to\infty,\ j\ge J_H(W(n))\). Pass to a subsequence where \(j=o(\sqrt n)\) or \(j\ge a\sqrt n\) for some fixed \(a>0\). The first case has just been proved. The second is the \hyperref[ch:ordinary-transition-outer]{square-root transition theorem} with upper endpoint \(n+1\) and constant \(a/\sqrt2\). In that case its (4)--(5) also imply, for \(M=n-ij\), \[
 \log(R_{n,i}/R_{n+1,i})
 =\log\frac{W(M+1+j)}{W(M+1)}+O_a(1/(M+1)).
\] The displayed main term dominates the error uniformly. For \(M+1<L^2\) it tends to infinity, and otherwise the relative error is \(O_a(L/j+L/(M+1))\) by integrating \((\log W)'\). The displacement theorem there thus gives (2) on adjacent pairs in this range as well. All rows below \(j\) are constant and row \(j\) is linear. The \hyperref[ch:ordinary-new]{prefix and singleton theorem} now extends adjacency at \(c=1\) to every distance through \(j\) and every \(c\ge1\). At \(c=1\) summation of the positive adjacent log differences gives (2) on the entire prefix. The asymptotic displacement assertions here do not involve changes of \(c\).

\clearpage
\chapterhead{ordinary-first-window}{Two first failures and their ratio}{Two first failures and their ratio}
Fix the ordinary row weight \(c=1\). Let \(N_{\rm nr}(j)\) be the first row with a nonreal zero, and \(N_{\rm win}(j)\) the first upper endpoint of a prefix failing simplicity or a strict directed comparison at a distance through \(j\). Take \(+\infty\) if there is no such index. If \(N_{\rm win}\) is finite then \(N_{\rm win}<N_{\rm nr}\). Indeed the \hyperref[ch:ordinary-new]{Pascal reduction} guarantees the next row\textquotesingle s simplicity and real-rootedness as long as all previous adjacent comparisons hold. Thus the first failure involves the new adjacent comparison, even though the individual row is good.

Write \(r=W(N)\), and set \[
 H_N=\frac{j}{\sqrt r}-\frac r2+\frac38\log r,\qquad
 \tau_N=\sqrt r(\{j/r\}-1/2)+\frac14\log r .
\] Use the function \[
 h(t)=\frac12+\frac{\pi^2}{6}-
 \min_{c\in\mathbb R}\left\{\frac34c+\frac12 e^{-c}
               +(t+c/2-1/2)^2\right\}.
\] This is the \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/row-cones-and-runner-thresholds/threshold/upper-envelope-next-constant.md}{single-row boundary}. The new question is whether an earlier row or an earlier pair has already failed.

\textbf{\color{sea}Theorem.} Along \(N\to\infty\) with \(H_N\to H\) finite the following hold.

\begin{itemize}
\tightlist
\item
  If \(\tau_N\to t\in\mathbb R\) and \(H>h(t)\), then eventually \(N<N_{\rm win}(j)\). If \(H<h(t)\), then eventually \(N\ge N_{\rm nr}(j)\).
\item
  If \(|\tau_N|\to\infty\), then eventually \(N<N_{\rm win}(j)\).
\end{itemize}

In the success cases the full prefix assertion also holds at every singleton weight at least one. If \(\tau_N\to t\in\mathbb R\), put \[
 D=\frac{\pi^2}{6}+\frac5{16}+\frac32t-H .
\] If \(D>0\), put \(w=\sqrt{1+4D}-1\). Then \[
 \frac{N_{\rm win}(j)}{N},\quad\frac{N_{\rm nr}(j)}{N}
    \longrightarrow \frac{\exp(2t+1/2-w)}{w}.                    \tag{1}
\] For finite \(t\) with \(D\le0\), both ratios tend to infinity. In particular equality \(H=h(t)\) locates the first failure to relative error \(o(1)\); it need not decide the given row.

\subsection{Transporting the boundary}

For \(u\) in a fixed compact interval and \(W(v)=r-u\), \[
 H_v=H_N+\tfrac34u+o(1),\qquad
 \tau_v=\tau_N+\tfrac12u+o(1)                                   \tag{2}
\] when \(\tau_N\) is bounded. These follow by expanding the powers of \(r-u\), with the fractional part staying inside one branch. If \(|\tau_N|\to\infty\), then \(|\tau_v|\to\infty\) uniformly, since a bounded subsequence would allow (2) in reverse.

With \(w_u>0\) determined by \(w_u+\log w_u=2t+u+1/2\), substitution gives \[
 h(t+u/2)-\tfrac34u
  = \frac{\pi^2}{6}+\frac5{16}+\frac32t
                          -\frac{w_u}{2}-\frac{w_u^2}{4}.          \tag{3}
\] Indeed the objective is strictly convex and coercive. Its minimizer is \(c=-\log w_u\), by the derivative equation. The right side decreases strictly on the whole real line.

Suppose that a sequence of prefixes fails in a proposed success case. At weight one it suffices to test adjacency, by the \hyperref[ch:ordinary-new]{Pascal reduction}. Take a failing adjacent pair with lower index \(v\ge j\), so \(v\to\infty\). It is enough to treat \(u=r-W(v)=O(1)\). Indeed for any fixed \(H_0>H_*\), the increasing threshold \(J_{H_0}\) of the \hyperref[ch:ordinary-critical-window]{critical window theorem} satisfies \[
 J_{H_0}(r)-J_{H_0}(W(v+1))\gtrsim
      \sqrt r\,\min(u,r/2)
\] if \(u\to\infty\), by integration over the portion above \(r/2\). Since \(j-J_{H_0}(r)=O(\sqrt r)\), its prefix theorem then rules out the offending pair. For bounded \(u\), pass to a limit. By (2) and (3) the strict local condition (19) of the same theorem persists, or the phase escapes while the height stays bounded. Both give adjacent strict interlacing, a contradiction. The Pascal reduction also extends this successful prefix to all singleton weights at least one. The implication for \(H<h(t)\) is the cited single-row nonreal theorem.

For each fixed real \(u\) consider \(v=\lfloor(r-u)e^{r-u}\rfloor\), so \(v/N\to e^{-u}\) and \(W(v)=r-u+o(1)\). Apply the prefix test just proved to \(v\). If \(D>0\), the right side of (3) crosses \(H\) at \(u_*=w+\log w-2t-1/2\). For every fixed \(\epsilon>0\), \(u_*+\epsilon\) gives a successful prefix and \(u_*-\epsilon\) a nonreal last row. This squeezes both indices as in (1). For finite \(t\) with \(D\le0\), every fixed \(u\) gives a successful prefix. Letting \(u\) tend to minus infinity proves the claim. The same argument for escaping phase gives both ratios tending to infinity whenever \(|\tau_N|\to\infty\) and \(H_N\) is bounded, by taking subsequences with a limiting \(H\).

All pairs \(H,t\) in this statement are attainable. For half-integers \(q\to\infty\) solve \[
              r/2-q\sqrt r-\tfrac18\log r=t-H
\] near \(4q^2\). The derivative is asymptotic to \(1/4\) throughout a neighborhood of width \(O(\log q)\), and an interval of that size with a sufficiently large constant brackets the value. Round \(r e^r\) and \(\sqrt r(r/2-\tfrac38\log r+H)\) to the nearest integers. These roundings change the target parameters by \(o(1)\), since the unrounded phase tends to a half-integer.

\subsection{Leading order away from the upper envelope}

If \(j/r^{3/2}\to b\in(0,1/2)\), then every sufficiently late prefix contains a nonreal row. Take the least half-integer \(q>j/r\), put \(r'=j/q=r-O(\sqrt r)\), and take \(v=\lfloor r'e^{r'}\rfloor\le N\). The limiting phase there is \(1/2\), so the \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/quartic-colouring/threshold/critical-phase.md}{angular competition theorem} applies. In particular the prefix may already have failed when the last window strictly interlaces. Such sequences exist by taking \(j\) to be the nearest integer to \(r\lfloor b\sqrt r\rfloor\), with limiting phase zero.

Together with the upper envelope this recovers the leading order for the first nonreal row from \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/papers/editions/growing-blocks/growing-blocks.tex}{Corollary 7 of the growing-threshold paper} and gives the same order for the first failure of a strict window. \[
 W(N_{\rm win}(j))\sim W(N_{\rm nr}(j))\sim (2j)^{2/3}
                       \quad(j\to\infty).
\] Indeed choose row numbers with Lambert coordinates \((1\pm\epsilon)(2j)^{2/3}+o(1)\) and let \(\epsilon\downarrow0\). The leading order also covers prefixes with \(j\to\infty\) and \(\limsup j/W(N)^{3/2}<1/2\), since \(W(N_{\rm nr})<W(N)\) eventually. It does not control the ratio of the original row numbers. Formula (1) gives that stronger precision in the specified two-parameter regime. \(\square\)

\clearpage
\chapterhead{ordinary-resonance}{Early failures near odd cubes}{Early failures near odd cubes}
Let \(X_j\) be either the \hyperref[ch:ordinary-first-window]{first failed strict window or the first nonreal row} at ordinary weight one. For every sufficiently large cutoff both indices are finite. Put \[
 z=(2j)^{1/3},\qquad A_j=2j\exp(z^2),\qquad
 T_j=\frac{2j-p^3}{6p},
\] where \(p\) is a positive odd integer nearest to \(z\), taking the smaller in case of a tie. For real \(T\) define \[
 D(T)=\frac{\pi^2}6+\frac5{16}+\frac32T,\qquad
 F(T)=\frac{\exp((w-1/2)^2/3-2\pi^2/9)}{w},\qquad
 w=\sqrt{1+4D(T)}-1
\] when \(D(T)>0\). Put \(F(T)=+\infty\) otherwise.

\textbf{\color{sea}Theorem.} For \(j\to\infty\) along any sequence with \(T_j\to T\) finite, \(X_j/A_j\to F(T)\). If \(|T_j|\to\infty\), then \(X_j/A_j\to\infty\). In particular the set of finite subsequential limits for either index is exactly \[
 [C_*,\infty),\qquad
 C_*=\frac23\exp(1/3-2\pi^2/9)=\exp(-4H_*/3),
\] where \(H_*\) is the third \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/row-cones-and-runner-thresholds/threshold/upper-envelope-next-constant.md}{upper-envelope constant}.

For \(C>C_*\), write \(T_-<T_+\) for the two solutions of \(F(T)=C\). Then \[
 \#\{2\le j\le J:X_j\le C A_j\}
       \sim\frac34 (T_+-T_-)(2J)^{2/3}.                            \tag{1}
\] At \(C=C_*\) the count is \(o(J^{2/3})\), and below \(C_*\) it is bounded. Thus \(X_j/A_j\) tends to infinity in natural density. An early failure at any fixed multiple of this scale requires \(|2j-p^3|=O_C(p)\) for an odd \(p\).

\textbf{Proof.} Put \(R=z^2,\ r_0=R+\tfrac12\log R\) and \(N=\lfloor r_0e^{r_0}\rfloor\). Then \(N\sim A_j,\ W(N)=r_0+O(1/N)\). In the notation of the \hyperref[ch:ordinary-first-window]{first failure theorem}, Taylor expansion yields \[
 H_N=o(1),\qquad
 j/W(N)=z/2-\frac{\log R}{4z}
                  +O\big((\log R)^2/z^3\big).
\] Indeed \(j/\sqrt{r_0}=R/2-\tfrac18\log R+o(1)\). If \(T_j\) stays bounded, then \(z-p=O(1/z)\), so \(j/W(N)\) is near the odd half-integer \(p/2\) and \[
 \tau_N=z(z-p)/2+o(1)=T_j+o(1).
\] The second equality follows from \(T_j-z(z-p)/2=(z-p)^3/(6p)\). Conversely if \(\tau_N\) stays bounded, the expansion of \(j/W(N)\) forces \(z\) to lie within \(O(1/z)\) of the corresponding odd integer. That integer is then uniquely nearest and \(T_j\) stays bounded. Thus \(|T_j|\to\infty\) forces escape of \(|\tau_N|\). The first failure theorem applies in all cases. When \(D(T)>0\) its exponent simplifies by \[
         2T+1/2-w=(w-1/2)^2/3-2\pi^2/9.
\]

Every finite \(T\) occurs as a limit by taking \(p\) odd tending to infinity and rounding \(p^3/2+3pT\) to the nearest integer. In terms of \(w>0\) the derivative of the logarithm of \(F\) is \((2w-3)(w+1)/(3w)\). Since \(F\) tends to infinity at both ends, the unique minimum is at \(w=3/2\) with value \(C_*\). This proves the limit-set assertion. More precisely, the minimum is approached if and only if \(T_j\to T_*=2/3-\pi^2/9\), or equivalently \[
                    j=p^3/2+(2-\pi^2/3)p+o(p).
\] Here necessity follows by taking subsequences in the extended real line. At the minimum \(dw/dT=3/(w+1)\); the second derivative in \(w\) of \(\log F\) is \(2/3+1/w^2\). Consequently \[
 \log(F(T)/C_*)=\tfrac45(T-T_*)^2+O(|T-T_*|^3).
\]

For fixed \(C>C_*\) and sufficiently small \(\epsilon>0\), all sufficiently large indices with \(X_j\le C A_j\) have \(T_j\in[T_--\epsilon,T_++\epsilon]\). Conversely all those with \(T_j\in[T_-+\epsilon,T_+-\epsilon]\) satisfy the bound. Both statements follow by taking subsequences, using escape at infinity and the strict inequalities on the respective limits. For any fixed bounded interval \([a,b]\) of positive length, the indices with \(T_j\in[a,b]\) at a sufficiently large odd \(p\) are precisely the integers in \[
                  [p^3/2+3pa,\ p^3/2+3pb].
\] These intervals are disjoint and their associated odd integers are uniquely nearest for large \(p\). Each contributes \(3p(b-a)+O(1)\). Put \(Y=(2J)^{1/3}\). The endpoint truncation affects at most a bounded number of intervals with \(p=Y+O(1)\), hence costs \(O(Y)\). Summing with \(\sum_{p\le Y,\ p\ {\rm odd}}p=Y^2/4+O(Y)\) and letting \(\epsilon\) decrease proves (1). At equality shrink the outer interval to the single minimizing argument. Below the minimum no infinite sequence can satisfy the bound. The Taylor expansion gives \(T_+-T_-\sim\sqrt{5\log(C/C_*)}\) as \(C\downarrow C_*\) after the limit in (1).

There is also a uniform comparison on this scale. Define \(G=1/F\), with \(1/\infty=0\). Then \(G\) is continuous on the extended real line with value zero at both ends. Compactness and the sequential limits give \(A_j/X_j=G(T_j)+o(1)\) along all integers. For each fixed \(C>0\), on the cutoffs with \(N_{\rm win}\le C A_j\) one therefore has \(N_{\rm nr}/N_{\rm win}=1+o(1)\) uniformly. The count of \(j\le J\) with \(N_{\rm win}\le C A_j<N_{\rm nr}\) is \(o(J^{2/3})\), by subtracting the counts. \(\square\)

\clearpage
\grouphead{V}{The distribution of real and nonreal zeros}
\chapterhead{bulk}{The full critical band in the ordinary model}{The full critical band in the ordinary model}
Let \(P_{n,j}(t)\) count set partitions of an \(n\)-set by the number of blocks of size at least \(j\). Put \(r e^r=n\), \(r>0\), and suppose \[
 b_n=j/r^{3/2}\longrightarrow b>0,\qquad j/r=M_n+\alpha_n,\quad
 M_n\in\mathbb Z,\qquad \alpha_n\longrightarrow\alpha.
\] One may choose the lift locally. Put \(D=\lfloor n/j\rfloor\). All proportions below use the full degree \(D\), with multiplicities.

The \href{https://hexagonmath.org/2612.00873v1}{growing-threshold paper}, the \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/quartic-colouring/threshold/critical-phase.md}{angular competition}, the \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/wide-board-interlacing/threshold/half-integer-count.md}{half-integer count} and the \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/row-cones-and-runner-thresholds/threshold/strict-real-region.md}{strict real side} give the background. Here we count roots across a positive fraction of all ranks. We work directly with the exponential generating function. A large marked term localizes the integral near a lattice of angles. The unmarked term selects which of these angles contribute.

\subsection{Two laws}

Define the periodic lower envelope \[
 C(y)=\min_{h,m\in\mathbb Z}\{ b^2h^2+(y+m-h\alpha)^2\}.
 \tag{1}
\] Each open interval of dominance has a center \(h\alpha-m\). Merge identical quadratics. At each switch put mass equal to the increase in center, counting on the real line with period one. This gives a probability \(\omega\) on \(\mathbb R/\mathbb Z\). Indeed the slopes after subtracting \(y^2\) are nonincreasing, and the centers gain one over a period. Only \(|h|\le1/(2b)\) can contribute, by comparison with \(h=0\).

\textbf{\color{sea}Theorem 1 (all zeros).} Write \(B(z)=\sum_{i\ge j}z^i/i!\). For each zero \(t\), set \(x=t-1\) and \[
 V=\frac{\log |x|-\log((n/j)/B(r))}{b_n\sqrt r},
 \qquad y=-\arg(x)/(2\pi)\pmod1.
\] The empirical distribution of \((V,y)\) tends weakly to \[
                  {\bf1}_{v>0}e^{-v}\,dv\,\omega(dy).               \tag{2}
\] Replacing \(x\) by \(t\) preserves the limit. The mass at \(1/2\) includes any nonreal roots approaching the negative direction.

\textbf{\color{sea}Theorem 2 (roots exactly on the line).} For \(y=1/2\), identify \((h,p)\) with \((-h,-p)\), where \(p=m+1/2\). Let \(\mathcal A\) be the finite set of minimizing classes in (1) and put \(d=p-h\alpha\). If the class is unique, the real-root proportion tends to \[
                          2|d|=1-2\|h\alpha\|.                       \tag{3}
\] The norms here are distances to the nearest integer. In particular the nonreal proportion tends to one at a half-integer phase with \(0<b<1/2\). The proportion of multiple real roots, counted with multiplicity, tends to zero.

Here is the rule on every tie. Pass to any subsequence along which the following nonnegative offsets converge in the extended half-line: \[
 \gamma_{h,p}=\lim\sqrt r\left[
 b_n^2 h^2+(p-h\alpha_n)^2-
 \min_{(k,q)\in\mathcal A}\{b_n^2 k^2+(q-k\alpha_n)^2\}\right].
\] At almost every \(v>0\) select the unique class minimizing \[
       \gamma_{h,p}+2bhd(1-v)-\frac{d^2}{b(e^v-1)}.                  \tag{4}
\] The real roots, in the same normalization as (2), converge along that subsequence to \[
                 2|d(v)|e^{-v}\,dv\,\delta_{1/2}(dy).               \tag{5}
\] Again multiple real roots have negligible mass. Thus the difference of (2) and (5) is the distribution of the nonreal roots, even at a tie. Distinct minimizing classes have distinct \(|d|\): equality forces equal \(|h|\), and a tie of two nearest half-integers at \(h\ne0\) would cost more than \(1/4\). The difference of two finite scores in (4) has strictly signed second derivative. We exclude the finitely many radii at which any two finite scores are equal, including tangencies without a change of minimizer.

For the generic formula no subsequence extraction is needed. At a tie the offset rule describes all subsequential limits by further extraction. The angular mass at \(1/2\) is \(2\max_{\mathcal A}|d|\), from the two one-sided derivatives in (1). In particular the angular law alone cannot decide how many zeros are exactly real.

\subsection{Positive radii and angular localization}

Write \(F(x)=P_{n,j}(1+x)/n!=[z^n]\exp(e^z-1+xB(z))\). Throughout the proof \(v\) ranges in a fixed compact subinterval of \((0,\infty)\). Use the exact positive saddle \[\begin{gathered}
 s=r-v,\quad H(z)=j!B(z)/z^j,\quad \nu=sH'(s)/H(s),\\[2pt]
 k=\frac{n-se^s}{j+\nu},\quad Q=e^s/s,\quad u=\log(k/B(s)),\quad
 \Lambda=e^s-1+k-n\log s .
\end{gathered}\] Write \(b_s=j/s^{3/2}\). We have \[
 \begin{aligned}
 &k/D=1-e^{-v}+O(r^{-1}),\qquad Q/k=\frac{b_n}{\sqrt r(e^v-1)}+O(r^{-3/2}),\\
 &u'(v)= b_n\sqrt r+O(1),\qquad
 u=\log((n/j)/B(r))+b_n\sqrt r\,v+O(1),\\
 &\Lambda_u=k,\qquad \Lambda_{uu}= (1+o(1))Q/b_s^2.                \end{aligned}\tag{6}
\] Indeed the coefficient ratios of \(H(s)\) after weighting by \(s^i\) are at most \(s/(j+1)=O(r^{-1/2})\), so every fixed positive order logarithmic derivative of \(\log H\) is \(O(r^{-1/2})\) at \(s\) and in a fixed relative neighborhood. Differentiate the displayed formulas, using \(k'(v)/D=e^{-v}+O(r^{-1})\) and the saddle equation. In particular \(u\) increases and tends to infinity there (use \(j!\ge(j/e)^j\) in \(B(r)\)).

On \(|z|=s\) with \(z=se^{i\theta}\) put \(x=e^{u-2\pi i y}\). After extracting \(e^\Lambda\), the exponent is \[
 A(\theta)=e^{s e^{i\theta}}-e^s-i se^s\theta+
 k\left[e^{ij\theta-2\pi i y}\frac{H(se^{i\theta})}{H(s)}
                       -1-i(j+\nu)\theta\right].                      \tag{7}
\] The integral uses \(d\theta/(2\pi)\). Both real losses are nonnegative. For any fixed large \(T\), a total loss \(\le TQ\) requires \(|\theta|=O_T(1/s)\) on \([-\pi,\pi]\), by the factor \(\exp(-s(1-\cos\theta))\) in the unmarked term. Its cosine then requires \(s\theta=2\pi h+O_T(s^{-1/2})\) for bounded integer \(h\). The zeroth term in the positive \(H\)-tilt requires \(j\theta-2\pi y\) to lie within \(O_T((Q/k)^{1/2})\) of \(2\pi\mathbb Z\). Consequently only finitely many pairs \(h,m\) are needed, uniformly for \(0\le y\le1\). Write \[
 L=2\pi h,\quad w=j(\theta-L/s),\quad
 w_0=2\pi(y+m-h(j/s-M_n)).
\] Here the integer in the marked phase is \(m+hM_n\). The relevant \(w_0\)\textquotesingle s are bounded. Include all such pairs in a fixed finite box, enlarged to include every limiting minimizer. Use disjoint intervals \(|w-w_0|<\eta\) of sufficiently small fixed radius. The remainder is \(O(e^{-TQ})\) after normalization. We may take \(T\) larger than any possible minimal leading loss divided by \(Q\), with a fixed margin, by the central competitor.

\subsection{Local integrals and the tie correction}

We give the error estimates because the dominant pair can change within one row. Regard \(A\) as a function of \(w\), and set \(Z(w)=k e^{i(w-w_0)}H(se^{i\theta})/H(s)\). This is the multiplier for differentiation with respect to \(u\) on the fixed coefficient circle. Up to purely imaginary constants the first three terms of (7), divided by \(Q\), are \[
 -\frac{L^2}{2}-\frac{w^2}{2b_s^2}
 -\frac{Lw}{b_s\sqrt s}
 -\frac{i}{\sqrt s}\left(\frac{w^3}{6b_s^3}+\frac{L^2w}{2b_s}\right)
 +O(r^{-1}).                                                        \tag{8}
\] Indeed \(s(e^{i\theta}-1)=iL+iw s/j-L^2/(2s)-Lw/j+O(r^{-2})\). Expand the exponential and subtract \(is\theta\) before multiplying by \(s\). The estimates hold on fixed bounded complex \(w\)-disks, also after a fixed number of differentiations on smaller disks. The marked part of (7) is, up to an imaginary constant, \[
             k(e^{i(w-w_0)}-1-i(w-w_0))+O(Q/r),
\] since the \(H\)-ratio differs from one by \(O(r^{-3/2})\) and \(\nu\theta=O(r^{-3/2})\).

There is a saddle \(w_*\) near \(w_0\), with \[
 w_*-w_0=-\frac Qk\frac{w_0}{b_s^2}+O(r^{-1}),\qquad
 A''(w_*)=-k+O(Q).
\] This follows by the simple zero of the limiting derivative divided by \(k\) and Taylor expansion. Move each interval to the horizontal segment through its saddle, centering its ends at \(w_*\pm\eta\). The connecting segments have loss \(\gg k\) since \(\eta\) is fixed. On the segment the real second derivative is \(\le-k/2\). For \(|w-w_*|\le k^{-1/2}\log k\), the cubic remainder is \(O(k^{-1/2}\log^3 k)\), and the Gaussian tail outside is smaller than every inverse power of \(k\) relative to the central Gaussian integral. Thus for \(F\) and its \(u\)-derivative the contributions of this interval, including the normalizing factor, are respectively \[
 \begin{aligned}
 &G(1+O(k^{-1/2}\log^3 k)),\\
 &G(Z(w_*)+O(k^{1/2}\log^3 k)),\qquad
 G=\frac{\exp(\Lambda+A(w_*))}{j\sqrt{2\pi}\sqrt{-A''(w_*)}} .          \end{aligned}\tag{9}
\] The square root has positive real part. The derivative estimate uses \(Z'=O(k)\) in the disk, with derivative here in \(w\). The omitted part of the original contour costs at most an extra factor \(k\) for the derivative. Gaussian and endpoint errors are uniform on the stated compact intervals.

For \(p=y+m\), \(d_n=p-h\alpha_n\), define \(\mathcal C=-b_s^2\Re A(w_*)/(2\pi^2 Q)\). The quadratic completion adds \(Q^2 w_0^2/(2kb_s^4)+O(Q/r)\) to the real exponent at \(w_0\). Since \(w_0/(2\pi)=d_n-h b_n v/\sqrt r+O(r^{-3/2})\), we get \[
 \mathcal C=b_n^2 h^2+d_n^2+
 \frac{2b_n h d_n(1-v)-d_n^2/(b_n(e^v-1))}{\sqrt r}
 +O(r^{-1}).                                                        \tag{10}
\] This is the source of (4). For the real-axis count we also need \[
 \frac{\Im Z(w_*)}{Q}=
 -\frac{2\pi}{b_s^2}
 \left(d_n+\frac{h b_n(1-v)}{\sqrt r}\right)
 +O(|d_n|/\sqrt r+r^{-1}).                                          \tag{11}
\] In fact the real part of the marked derivative at the saddle is \(-\Im Z(w_*)+O(k r^{-1/2}/j)\). In the real part of the unmarked derivative from (8), replace \(w_*\) by \(w_0\) at a cost \(O(Q(|d_n|/\sqrt r+r^{-1}))\). Their sum is zero.

\subsection{Reading off the angular distribution}

Take a further subsequence on which \(\sqrt r(\alpha_n-\alpha)\to\tau\) in the extended real line. Outside the finitely many angular switches, distinct pairs can give the same winning quadratic on an interval only for opposite indices \(h,-h\) with \(h\ne0\) and \(2h\alpha\) integral. The two limiting displacements then agree. For displacement \(d\ne0\), (10) gives a scaled cost difference, after multiplication by \(\sqrt r\), tending to \(4hd[b(1-v)-\tau]\) for finite \(\tau\); for infinite \(\tau\) the leading displacement difference dominates. Thus for any fixed \(v_*>0\) except possibly \(1-\tau/b\), and any \(v\to v_*\), almost every fixed angle has one contribution separated from the others by at least a positive constant times \(Q/\sqrt r\) in real exponent. For all angles the sum in (9) gives the upper bound \[
 \log|F(e^{u-2\pi i y})|
 \le \Lambda-\frac{2\pi^2 Q}{b_s^2}C(y)+o(Q)
\] uniformly, with equality up to \(o(Q)\) at these almost-everywhere angles. The additive errors in the exponent from (9) are \(O(\log n)\) away from cancellation, negligible even on the finer tie scale.

To obtain the zero count on a fixed log-radius interval take a sequence of centers \(u_0=u(v_0)\), \(v_0\to v_*\) as above. Denote the corresponding quantities by subscript zero. For \(z=a+i\theta\) the subharmonic functions \[
 \frac{b_{s_0}^2}{Q_0}
 [\,\log|F(e^{u_0+z})|-\Lambda_0-k_0 a\,]
 \longrightarrow U(z)=\frac{a^2}{2}-2\pi^2 C(-\theta/(2\pi))          \tag{12}
\] converge in local \(L^1\). Indeed \(v-v_0=O(1/\sqrt r)\) on compact sets, so (6) gives the real quadratic term by Taylor\textquotesingle s formula with integral remainder. We have a locally uniform upper bound \(U+o(1)\) and convergence on a dense set of full measure. To see the \(L^1\) claim, cover a compact set by \(O(\epsilon^{-2})\) disks of radius \(\epsilon\) centered at convergence points. The sub-mean inequality bounds the mean deficit on each disk by the oscillation of \(U\) there plus \(o(1)\), and the positive excess tends to zero uniformly. Take the upper limit first and then let \(\epsilon\) decrease to zero.

Apply \(\Delta/(2\pi)\) in (12). Away from angular switches \(U\) is harmonic. Each jump of its angular derivative is \(2\pi\) times the increase in center, in the direction of increasing \(y\) for the centers. The normalized zero measures therefore converge locally to \(da\,\omega(dy)\) on the log cylinder. In particular any unit interval in \(a\), taken half open, gives the angular measure \((Q_0/b_{s_0}^2)(\omega+o(1))\) weakly; the limiting measure does not charge its ends. By the sequential statement this is uniform on closed \(v\)-intervals avoiding the possible exceptional value. Sum over unit log-radius intervals. The incomplete intervals at the ends cost \(O(Q)\) by the same local convergence, and \[
       \frac{Q}{D b_s^2}u'(v)\ \longrightarrow\ e^{-v}.             \tag{13}
\] This proves (2) on the indicated intervals by Riemann sums. Exhaust the positive \(v\)-axis omitting the possible exceptional point. The limiting mass is one, so there is no missing contribution at that point, at the ends, or outside the range. By (6) the coordinates \(v\) and \(V\) differ by \(o(1)\) on the compact intervals and \(|x|\to\infty\) there. This proves the claim for both markings. The subsequence parameter \(\tau\) does not occur in (2).

\subsection{Counting genuine real zeros}

At \(y=1/2\) work on a compact \(v\)-interval away from all ties of finite scores in (4), including tangencies. One conjugate pair dominates by (10), with a gap at least a positive constant times \(Q/\sqrt r\) to every other term. The map \((h,m,w)\mapsto(-h,-m-1,-\bar w)\) interchanges them, and the positive-real-part square roots in (9) are conjugate. Write \(\phi=\arg G\) continuously for one member. The derivative of its full exponent along \(u\) is \(Z(w_*)\): in the variable \(z=s e^{i\theta_*}\) the exponent is \(e^z-1-e^u B(z)-n\log z\), stationary in \(z\). The logarithmic derivative of the Gaussian prefactor is \(O(1)\). For detail, the second derivative in \(w\) equals \(-[(z+z^2)e^z-e^u(z\partial_z)^2 B(z)]/j^2\). The differentiated saddle equation gives \(|d\log z/du|=O(1/j)\), since the denominator has size \(\asymp k j^2\) and the numerator is \(O(kj)\). The third logarithmic derivative of the exponent has size \(O(s^3 e^s+kj^3)=O(kj^3)\), by the same \(H\)-bounds. These estimates prove the prefactor claim. Hence \(\phi'=\Im Z(w_*)+O(1)\), with prime in \(u\).

If \(d\ne0\), (11) gives a fixed sign for \(\phi'\) and magnitude asymptotic to \(2\pi Q|d|/b_s^2\). If \(d=0\), take a further subsequence with \(\sqrt r\,d_n\) converging in the extended line. Here \(h\ne0\). Omitting at most one more value of \(v\), namely the zero of \(\lim\sqrt r\,d_n+h b(1-v)\) when the limit is finite, (11) gives fixed sign, magnitude \(\gg Q/\sqrt r\), and \(o(Q)\). The omitted value has zero mass by (2).

By (9), \(f=F(-e^u)/(2|G|)\) satisfies, uniformly on each such interval, \[
 f=\cos\phi+O(k^{-1/2}\log^3 k),\qquad
 f'=-\phi'\sin\phi+O(k^{1/2}\log^3 k).
\] Here \((\log |G|)'=\Re Z(w_*)+O(1)=O(k)\), so the normalization does not enlarge the stated error order. The derivative error is \(o(Q/\sqrt r)\). Each complete passage within \(\pi/6\) of an odd multiple of \(\pi/2\) has exactly one zero, simple by the derivative bound. Outside those passages there are none. Thus the count differs from \(\int|\phi'|du/\pi\) by \(O(1)\). Use (13), then exhaust the line as for (2). The all-root law bounds every omitted interval, including neighborhoods of all ties. The constant coefficient of \(P\) is positive for large \(j\), and positive coefficients exclude nonnegative zeros. This proves (3)--(5).

\subsection{The real/nonreal boundary}

For \(0<\alpha<1\) let \(b^2=\alpha(1-\alpha)\). At \(y=1/2\) only \(h=0\) and \(h=1\) contribute up to conjugation, with representative \(p=1/2\) in each class. Indeed the possible saving of index \(h\) is \(\|h\alpha\|(1-\|h\alpha\|)\le |h|\alpha(1-\alpha)\), by subadditivity of distance and monotonicity up to \(1/2\). If \(|h|\|\alpha\|\ge1/2\) the right side is already at least \(1/4\). Write \[
 c=\lim\sqrt r\, [b_n^2-\alpha_n(1-\alpha_n)],\qquad
 g(v)=b(1-2\alpha)(1-v)+\frac{b}{e^v-1}.
\] For any extended limit \(c\), the \textbf{nonreal proportion} tends to \[
            2\|\alpha\|\int_{\{v>0:\ c+g(v)<0\}}e^{-v}\,dv.           \tag{14}
\] This follows by subtracting the two scores in (4), or directly from (10) when \(c\) is infinite.

\begin{itemize}
\tightlist
\item
  For \(\alpha<1/2\), \(g\) decreases from \(+\infty\) to \(-\infty\). Every finite \(c\) gives the tail beyond a single crossing. The \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/row-cones-and-runner-thresholds/threshold/first-half-boundary-constant.md}{first failure scale} has a logarithmic shift and lies beyond this positive-proportion scale.
\item
  At \(\alpha=1/2\) the answer for finite \(c\) is \(-2c/(1-2c)\) if \(c<0\), and zero otherwise.
\item
  For \(\alpha>1/2\), \(g\) has a unique minimum at \(v_*\), with \((2\alpha-1)(e^{v_*}-1)^2=e^{v_*}\). Write \(c_*=-g(v_*)\). This is the constant in the \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/row-cones-and-runner-thresholds/threshold/first-half-boundary-constant.md\#the-next-constant-on-the-second-half}{second-half boundary theorem}. Below it a single bounded interval contributes for each finite \(c\). As \(c\uparrow c_*\) the proportion is asymptotic to \[
            4\|\alpha\|e^{-v_*}\sqrt{2(c_*-c)/g''(v_*)}.
  \] This is a statement about the limiting proportion as a function of the scaled parameter.
\end{itemize}

All values in \([0,2\|\alpha\|]\) occur at the \textbf{same} limiting \((b,\alpha)\). Indeed (14) is continuous from the extended parameter line onto this interval. To realize finite \(c\), take \(T=m+\alpha\) for positive integers \(m\to\infty\), \(j\) nearest to \(T^3/b^2-cT^2/b^3\), \(r_0=j/T\), and \(n\) nearest to \(r_0 e^{r_0}\). Then \(r-r_0=O(e^{-r_0})\), \(j/r=T+o(r^{-1})\), and \(b_n^2=T^3/j+o(r^{-1})\), giving the required limit. Replace the second term in the rounding prescription by \(\mp T^{5/2}\) for \(c=\pm\infty\). A vanishing proportion alone does not decide whether the row has any nonreal zeros.

\subsection{Residual real roots at a half-integer phase}

Let \(\alpha=1/2,\ 0<b<1/2\), \(\epsilon_n=1/2-\alpha_n\). The nonreal proportion tends to one, yet the number of simple negative roots is \[
                   \Omega_b\big(D(|\epsilon_n|+r^{-1/2})\big).
\] In fact write \(R_n(K)\) for the simple real roots counted in the exact log-radius interval \(u(K)\) for a compact interval \(K\subset(0,\infty)\). If \(\sqrt r\,\epsilon_n\to\lambda\) is finite and \(1+\lambda/b\notin K\), then \[
          \frac{\sqrt r}{D}R_n(K)\ \longrightarrow\
               2\int_K |\lambda+b(1-v)|e^{-v}\,dv.
\] If \(\sqrt r|\epsilon_n|\to\infty\), then for every such compact interval \(R_n(K)/(D|\epsilon_n|)\to2\int_K e^{-v}\,dv\), without an exclusion. The sole minimizing class has \(h=1,p=1/2\). Insert (11) in the phase count with its bounded endpoint error and use (13). For the lower bound one may take either of two disjoint intervals of positive length, for instance \([1,2]\) and \([3,4]\). If the ratio in the lower bound could tend to zero, extract a subsequence with a finite or infinite scaled offset. At least one interval has a strictly positive limiting ratio, a contradiction. These local counts do not give a matching upper bound for the entire row.

\subsection{Exact examples}

At \(b^2=1/100,\ \alpha=2/7\), the unique minimizing class on the negative axis has \(h=2\); the limiting nonreal fraction is \(6/7\). At \(b^2=2/147\) with the same phase the two possible local real weights are \(1/7\) and \(3/7\). At \(b=\alpha=1/2\), the limiting directions are concentrated on the negative axis, but \(c=-1/2\) gives a nonreal fraction of \(1/2\). The \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/partition-zeros/ordinary/check_bulk.py}{rational verifier} constructs the lower envelope by line intersections after subtracting \(y^2\) and computes the jumps and bank classes. The \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/partition-zeros/verification/bulk.log}{receipt} concerns the limiting formulas.

\subsection{All attainable proportions at every internal tie}

In fact every tie in Theorem 2 has \textbf{exactly two} classes. The four parity classes in \(\mathbb Z^2\) each contain at most one minimizing pair \((h,m)\): two distinct points of the same parity would have an integral midpoint of strictly smaller cost, since \(b>0\) makes the quadratic strictly convex in the two variables. Conjugation pairs up the minimizers without fixed points. Thus four points give two classes.

Write the classes as \((h_i,p_i)\), \(d_i=p_i-h_i\alpha\) with \(|d_1|<|d_2|\), and \(\Delta=h_1^2-h_2^2>0\). The set of limiting real proportions at this fixed \((b,\alpha)\) is exactly \[
                             [2|d_1|,2|d_2|].
\] Indeed the difference of the scores is an arbitrary additive shift of a fixed strictly convex function of \(v\), by (4). All its level sets have zero measure for \(e^{-v}dv\). As the shift varies along the extended line, the mass selecting the smaller weight is continuous and nonincreasing, with limits one and zero. The shift \(c\) is realized by the rounding construction above with \(c/\Delta\) in place of \(c\): the difference of the two unscaled leading costs changes by \(\Delta(b_n^2-b^2)+o(r^{-1})\). For the two infinite limits the same signed larger perturbations work. Conversely (5) keeps every subsequential limit in the displayed interval.

\clearpage
\chapterhead{phase-mass}{Real mass at the square-root logarithmic scale}{Real mass at the square-root logarithmic scale}
For integers \(j\ge2\) and shapes \(\kappa_j>0\), let \(N_{n,j,\kappa}\) count nonreal zeros with multiplicities of \[
 n![w^n]\left(1-\frac{X_j(w)+xY_j(w)}{\kappa}\right)^{-\kappa},
 \qquad X_j=\sum_{m=1}^{j-1}w^m/m!,\qquad Y_j=e^w-1-X_j .
\] Write \(F_j(a,w)\) for the generating function inside the coefficient extraction with \(\kappa=\kappa_j\), normalized to one at zero. Take \(j\to\infty\), \(\rho=\log(1+\kappa_j)\sim c\sqrt j\) with \(0<c<\infty\), and \(e^{2\pi i j/\rho}\to e^{i\theta}\). Set \[
 B=2\pi^2/c^2,\quad \phi_k=\operatorname{dist}(k\theta,2\pi\mathbb Z),
 \quad\beta=\phi_1,\quad a=-xY_j(\rho)/(e^\rho\rho/j).
\] We use the \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/gamma-phase-diagram/ordered/log-shape-phase-diagram.md}{logarithmic shape theorem} for the limiting measure \(\mu\) in this variable and its sharp criterion for real support. It also evaluates the nonreal mass at the opposite phase. We determine the mass at every phase, count actual real zeros before the outer limit and classify the support of the \textbf{restriction} of \(\mu\) to the real axis.

The \href{https://hexagonmath.org/2612.00306v1}{earlier Gamma paper} and its \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-ten/ordered/finite-shape-nonreal-expansion.md}{detailed proof of Theorem 4.1} also study nonreal proportions at large shape, with the cutoff fixed. Here the logarithm of the shape grows with the cutoff.

\subsection{A finite formula}

Write \(v_\phi(t)\) for the largest solution of \(v-t\sin v=\phi\) in \([0,\pi]\), \(t>0\), and put \[
 F_\phi(t)=\log t-t\cos v_\phi(t),\quad D_t(\phi)=F_\phi(t)-F_0(t),\quad
 h(\phi)=D_1(\phi)=1-\cos v_\phi(1).
\] Take the maximum \[
 \log A(t)=\max_{0\le k\le\lfloor\sqrt{2/B}\rfloor}
                  \{F_{\phi_k}(t)-k^2B\}.                                      \tag{1}
\] The indices here are nonnegative integers. Divide \(0<t<\infty\) at 1 and at ties for the maximum. For each resulting interval \(I=(l,r)\) write \(k(I)\) for its unique maximizing index. Use \(v_\phi(0)=\phi,\ v_\phi(\infty)=\pi\).

\textbf{\color{sea}Theorem 1.} The real restriction of \(\mu\) on \(A(I)\) is \(dv_{\phi_{k(I)}}/\pi\) in coordinate \(t\). These finitely many pieces account for its entire real mass. In particular, with \(d=\lfloor n/j\rfloor\), \[
 \begin{aligned}
 \lim_{j\to\infty}\limsup_{n\to\infty}N_{n,j,\kappa_j}/d
 &=\lim_{j\to\infty}\liminf_{n\to\infty}N_{n,j,\kappa_j}/d
 =\mu(\mathbb C\setminus\mathbb R)\\
 &=1-\frac1\pi\sum_{I=(l,r)}
 \big[v_{\phi_{k(I)}}(r)-v_{\phi_{k(I)}}(l)\big].                              \end{aligned}\tag{2}
\] The inner limits run with \(j,\kappa_j\) fixed. This includes zero fraction in the real region and on its boundary. It allows a vanishing proportion of exceptional roots.

\emph{Proof.} The cited theorem gives the potential, with Laplacian divided by \(2\pi\), \[
 U(a)=\max_{k\in\mathbb Z,\ z e^{-z}=a e^{k^2B+ik\theta}}
                    (-\Re z-k^2B).
\] For \(a\ne0\) this is \(\log|a|\) minus the log of the smallest solution modulus. At positive \(a\) and radius \(t\) the largest attainable \(a\) for the signed pair \(\pm k\) is \(\exp(F_{\phi_k}(t)-k^2B)\). It increases strictly from zero to infinity as established in the radial comparison there. The bound \(D_t(\phi)\le h(\phi)\le2\) excludes larger \(k\) than in (1). Thus \(A\) is a homeomorphism and the minimal modulus at \(A(t)\) is \(t\). The same radial comparison gives, for \(t\ne1\), \[
 \partial_t F_\phi=\frac2t+\frac{t^2-1}{t(1-t\cos v_\phi)} .                   \tag{3}
\] As \(\phi\) increases the angle increases strictly. For distinct angles the difference of the larger-phase and smaller-phase functions increases strictly up to 1, then decreases strictly. This proves finiteness of the subdivision. Equal phases at different indices always favor the smaller index. Index zero wins near both ends, since the differences tend to zero there. At infinity use \(0\le\pi-v_0(t)=O(1/t)\), from \(v_0=t\sin v_0\).

For a winning phase strictly between zero and \(\pi\), choose the sign of \(k\) giving \(k\theta\equiv\phi_k\pmod{2\pi}\). There is exactly one upper-angle minimizing solution \(z=t e^{iv_{\phi_k}}\) for this sign and its conjugate for the opposite sign. Indeed equal modulus and equal real part force these two possibilities, and their image arguments differ. For phase zero only index zero can win. It gives the same pair above \(t=1\) and a single real solution below it. At phase \(\pi\) both signs give the identical negative real solution and the identical local harmonic function. All these solutions are simple away from the excluded fold. They exhaust the local candidates by isolation and compactness, since bounded solution modulus and \(|a|\) bounded away from zero bound \(|k|\).

For the pair, along the positive axis, \[
 \Im z=v_\phi-\phi,\qquad
 v'_\phi(t)=\frac{\sin v_\phi(t)}{1-t\cos v_\phi(t)}>0.                        \tag{4}
\] The two harmonic functions agree on the axis and have opposite normal derivatives there by the Cauchy--Riemann equations. Their maximum has derivative jump \(2\,d\Im z/da\), proving the claimed density. The single-function cases are harmonic. For \(a<0\) the unrotated argument already gives angle \(\pi\) and strictly wins. Continuity of the potential rules out point masses, including at zero and every excluded switch or fold.

It remains to justify (2) for actual polynomials. Weak convergence alone could lose real roots. Fix a closed subinterval \([l',r']\subset I\) where (4) holds. For the indicated signed \(k\), put \(\delta=\rho/j\). The minimizing pair lifts to simple denominator zeros \(w_j,\overline{w_j}\) with \[
 w_j=\rho+2\pi i k+\delta z_j(a),\qquad z_j\to z,\qquad z'_j\to z'
\] uniformly on the corresponding \(a\)-interval. In fact the denominator zero equation, after scaling, has analytic limit \(z-a\exp(z+k^2B+ik\theta)=0\) by (2)--(4) of the logarithmic shape theorem. Rouché\textquotesingle s theorem on local disks and Cauchy\textquotesingle s formula on smaller parameter neighborhoods give both convergences on a finite cover. The pair alone has minimum modulus for all sufficiently large \(j\) on this interval. Otherwise a sequence of extra minimizers or closer solutions would have bounded signed indices and bounded local coordinates by the same theorem\textquotesingle s compactness argument. Any subsequential limit would be one of the two isolated simple solutions with its prescribed signed index, contradicting local uniqueness. For each such fixed \(j\) the next modulus has a uniform relative gap on the interval, by compactness. Conjugation gives exact equality of the first two moduli.

With a continuous angle \(\gamma_j=\arg w_j\) (possibly negative), \[
 j\,d\gamma_j/da
   =\Im\!\left(\frac{z'_j(a)}{1+2\pi i k/\rho+z_j(a)/j}\right)
   \longrightarrow d\Im z/da>0.
\] For this fixed large \(j\), the \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-ten/ordered/high-cutoff-typical-pareto.md\#counting-actual-real-zeros-before-taking-the-shape-limit}{two-singularity sign count} applies on the compact interval. Here and throughout this step \(j\) is fixed before taking \(n\) large. In detail, after dividing \([w^n]F_j(a,w)\) by \(2(\kappa_j)_n |C_j(a)|\,|w_j|^{-n}/n!\) the expression is \(\cos(n\gamma_j-\arg C_j)+O_j(1/n)\). Here \(C_j\ne0\) is the leading singular factor of the branch normalized at zero, with bounded argument derivative. Uniformity follows by local factorization on radially slit disks enlarged within the gap, using a finite cover. At consecutive multiples of \(\pi\) in this increasing phase the signs alternate. This gives at least \(n\Delta\gamma_j/\pi-O_j(1)\) distinct real zeros there. Dividing by \(d\), then taking the row liminf followed by the cutoff liminf gives at least \(\Delta v_\phi/\pi\). Sum and exhaust the finitely many open intervals of positive density.

Conversely the row limsup of the real fraction is bounded by the real mass of the fixed-cutoff limiting law, by weak convergence and closedness of \(\mathbb R\). The limsup of these upper bounds is at most \(\mu(\mathbb R)\) by the same argument. This proves (2), also giving convergence of those intermediate real masses. \(\square\)

\subsection{When the real restriction has a gap}

\textbf{\color{sea}Theorem 2.} If \(B\ge h(\beta)\), the real support is \([e^{-1},\infty)\). Otherwise let \(t_-<1<t_+\) be the two solutions of \(D_t(\beta)=B\). Index zero loses strictly exactly on \((t_-,t_+)\). If a positive integer \(q\) with \(\phi_q=\pi\) exists take the least such integer and put \[
 G=\min_{0\le m<q}\frac{2-h(\phi_m)}{q^2-m^2}.
\] If there is no such integer put \(G=0\). For \(G\le B<h(\beta)\) the support of \(\mu|_{\mathbb R}\) is \([A(t_-),\infty)\). For \(0<B<G\) the index \(q\) wins strictly on one interval \((u,v)\) containing 1. The support is \[
 \begin{cases}
 [A(t_+),\infty), & q=1,\\
 [A(t_-),A(u)]\ \cup\ [A(v),\infty), & q>1 .
 \end{cases}                                                                  \tag{5}
\] In particular two components occur only at rational phases with an even reduced denominator in \(\theta/(2\pi)\).

\emph{Proof.} The first regime is the earlier theorem. At each fixed \(t\), \(D_t(\phi)/\phi^2\) decreases strictly on \(0<\phi\le\pi\). Indeed for \(t\le1\), writing \(v=v_\phi(t)\), it equals \[
 \frac{2t}{[v/\sin(v/2)-2t\cos(v/2)]^2},
\] whose positive denominator increases. For \(t>1\), \(D_t\) is strictly increasing and strictly concave in the open interval, since its second derivative is \(t(\cos v-t)/(1-t\cos v)^3\), and \(D_t(0)=0\). Thus \(D_t(\phi_k)<k^2 D_t(\beta)\) for \(k>1,\ \beta>0\), using \(\phi_k\le k\beta\) and treating \(\phi_k\le\beta\) directly. This proves the asserted endpoints by (3) and gives strict victory of index 1 just inside each endpoint (only finitely many indices compete).

Only phase \(\pi\) can remove an open piece of positive density inside this interval. Its cheapest representative \(q\) beats all larger indices. Its advantage over each smaller one is strictly maximal at 1 and strictly monotone on each side, again by (3). Hence it wins strictly somewhere exactly when \(B<G\), and then wins on a single interval about 1. The endpoints coincide with \(t_-,t_+\) for \(q=1\), and both are strictly internal for \(q>1\). Isolated ties have no effect on the support. Formula (5) follows from Theorem 1. \(\square\)

\subsection{Opening of the nonreal region}

\textbf{\color{sea}Theorem 3.} Fix \(0<\beta\le\pi\), let \(\nu=v_\beta(1)\), and let \(\epsilon=h(\beta)-B\downarrow0\) from above. The fraction in (2) is \[
 \frac{\sqrt{6\epsilon}}{\pi}
 -\frac{3}{2\pi}\cot(\nu/2)\epsilon+O_\beta(\epsilon^{3/2}).                    \tag{6}
\] The expansion is pointwise in phase.

\emph{Proof.} No \(k\ge2\) can win for \(B>h(\beta)/2\) since \(D_t(\phi_k)\le h(\phi_k)\le k h(\beta)\) by concavity of \(h\). Thus (2) times \(\pi\) is exactly \(v_0(t_+)-v_\beta(t_+)+v_\beta(t_-)\). The positive branch is given by \(t=v_0/\sin v_0\), analytic in \(v_0^2\) at zero with derivative \(1/6\). Hence \(v_0(t)=\sqrt{6(t-1)}+O((t-1)^{3/2})\) from the right. The one-sided derivatives of \(F_0\) at 1 are 0 and 3, with analytic one-sided extensions. For \(F_\beta\) the derivative is 2 by (3), and \(v'_\beta(1)=\cot(\nu/2)\) by implicit differentiation. Consequently \(t_-=1-\epsilon/2+O_\beta(\epsilon^2)\) and \(t_+=1+\epsilon+O_\beta(\epsilon^2)\). Substitution proves (6). \(\square\)

The \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/partition-zeros/ordered/check_phase_mass.py}{interval script} illustrates both topologies at one non-antipodal phase. Its \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/partition-zeros/verification/phase-mass.log}{receipt} uses directed balls. For \(\theta=\pi/2\), \(G\in(0.10879,0.10880)\). At \(B=1/2\) the real restriction has one component and the nonreal fraction lies in \((0.53196,0.53197)\). At \(B=1/16\) it has two components and the nonreal fraction lies in \((0.84162,0.84163)\). No numerical example enters the proofs.

\subsection{Rational phases as the cost vanishes}

\textbf{\color{sea}Theorem 4.} Let \(P(B,\theta)\) denote the real fraction given by the sum in (2) divided by \(\pi\). It is jointly continuous for \(B>0\). As \(B\downarrow0,\ \theta\to\theta_0\), it tends to zero whenever \(\theta_0/(2\pi)\) is irrational or has even reduced denominator. For odd reduced denominator \(Q\), set \[
 \phi_*=\pi-\pi/Q,\qquad
 \alpha=\lim \operatorname{dist}(\theta-\theta_0,2\pi\mathbb Z)/\sqrt B .
\] When this last limit exists the limiting real fraction is \(1/Q\) at \(\alpha=0\), zero at \(\alpha=\infty\), and, for \(0<\alpha<\infty\), \[
 \mathcal P_Q(\alpha)=\frac1\pi\int_0^\infty
       \left.\partial_t v_\phi(t)\right|_{\phi=\psi(t)}\,dt,\quad
 \psi(t)=\arg\max_{\phi_*\le\phi\le\pi}
       \left\{ F_\phi(t)-\frac{(\phi-\phi_*)^2}{\alpha^2}\right\}.             \tag{7}
\] This is a partial derivative with the angle held fixed. In particular the pointwise limit for fixed phase is discontinuous at every odd-denominator rational. The cost limit in this theorem follows the two limits of Theorem 1.

\emph{Proof.} For fixed \(B>0\) use (2) as the integral of the selected partial derivative. It has an integrable majorant, independently of the selection. For \(t<1\) maximize \(\sin v/(1-t\cos v)\) in \(v\), giving \(1/\sqrt{1-t^2}\). For \(t>1\) that quotient decreases on the allowed interval \(v_0(t)\le v\le\pi\), so \(v'_0(t)\) is a majorant. One can drop \(t=1\). On a neighborhood of any positive cost only finitely many indices can win. Away from the finitely many limiting ties the winner persists, proving joint continuity by dominated convergence.

As \(B\downarrow0\), the winning value at fixed \(t\) asymptotically dominates each fixed index at the limiting angle with its cost set to zero. In the first two cases of the theorem the supremum of their angles is \(\pi\), hence the winning phase tends to \(\pi\). For odd \(Q\) that supremum is \(\phi_*\). Every limiting winning phase \(\phi\) therefore satisfies \(\phi\ge\phi_*\). Along a convergent subsequence of \(s=k\sqrt B\in[0,\sqrt2]\) for the winner, the circle distance inequality gives \(\phi-\phi_*\le\alpha\lim s\) for finite \(\alpha\). This proves phase convergence to \(\phi_*\) when \(\alpha=0\). Integration then gives \((\pi-\phi_*)/\pi=1/Q\).

For \(\alpha>0\) let \(\Delta\) represent \(\theta-\theta_0\) near zero. For any target \(\phi\in[\phi_*,\pi]\) take a nonnegative integer \(k=(\phi-\phi_*)/|\Delta|+O(Q)\) in a residue class with \(k\theta_0\equiv\operatorname{sgn}(\Delta)\phi_*\pmod{2\pi}\). Its phase tends to the target and its cost tends to \((\phi-\phi_*)^2/\alpha^2\), zero if \(\alpha=\infty\). We may compare against all indices in (1) before cutting off those of cost above 2. This proves the claim for infinite detuning, and shows for finite positive detuning that every limit of winning phases maximizes (7).

To see uniqueness, \(\partial_\phi F_\phi=t\sin v/(1-t\cos v)\) is positive in the interior. Its ratio to \(\phi\) decreases strictly. For \(t>1\) this follows from strict concavity. For \(t\le1\) the ratio is \[
 \frac{t(\sin v/v)}{(1-t\cos v)(1-t\sin v/v)} .
\] The same strict decrease holds after dividing the derivative by \(\phi-\phi_*\) instead, by multiplication by \(\phi/(\phi-\phi_*)\). Hence the derivative of the objective changes sign at most once, from positive to negative. The left endpoint may maximize when \(Q=1\). Dominated convergence completes the proof. \(\square\)

\clearpage
\chapterhead{fast-shape}{Resonances of odd denominator}{Resonances of odd denominator}
Use the rows, rescaled mark \(a\), zero counts \(N_{n,j,\kappa}\), functions \(F_\phi,v_\phi\) and fraction \(\mathcal P_Q\) of the \hyperref[ch:phase-mass]{finite-cost analysis}. In particular \(N\) counts \textbf{nonreal} zeros. Here let \[\begin{gathered}
 \sqrt j=o(\rho),\qquad \rho=\log(1+\kappa_j)=o(j),\\[2pt]
 b=\pi\sqrt{2j}/\rho,\qquad
 2\pi j/\rho\equiv\theta_0+\Delta_j\pmod{2\pi},\qquad\Delta_j\to0 .
\end{gathered}\] Take the row limit first for each \(j\). The vanishing cost \(b^2\) now occurs \emph{during} the cutoff limit. There can be an unbounded number of competing indices.

\textbf{\color{sea}Theorem.} If \(\theta_0/(2\pi)\) is irrational or has even reduced denominator, the real fraction tends to zero. For odd reduced denominator \(Q\), suppose \(|\Delta_j|/b\to\alpha\in[0,\infty]\). Then \[
 \lim_{j\to\infty}\liminf_{n\to\infty}\left(1-\frac{N_{n,j,\kappa_j}}{\lfloor n/j\rfloor}\right)
 =\lim_{j\to\infty}\limsup_{n\to\infty}\left(1-\frac{N_{n,j,\kappa_j}}{\lfloor n/j\rfloor}\right)
 =\mathcal P_Q(\alpha),                                                       \tag{1}
\] with \(\mathcal P_Q(0)=1/Q,\ \mathcal P_Q(\infty)=0\) and (7) there for the interior. In the zero cases in the first sentence both limits are likewise meant. For irrational limiting angle the rescaled measures have a rotationally invariant weak limit. For rational limiting angle they converge weakly if and only if \(|\Delta_j|/b\) converges in \([0,\infty]\). In particular the real fraction at an even denominator does not require convergence of this additional parameter. Formula (2) describes all subsequential weak limits.

\subsection{The limiting potential}

Pass to subsequences where \(\lambda_j=\Delta_j/b\) has a signed limit \(\lambda\) in the extended real line whenever necessary. Call the following pairs \((s,\omega)\) admissible, with angles taken modulo \(2\pi\): * For a rational angle of reduced denominator \(Q\) and finite \(\lambda\), take \(s\in\mathbb R,\ \omega=r\theta_0+\lambda s\), \(r\in\mathbb Z/Q\mathbb Z\). * For irrational angle or infinite \(|\lambda|\), it suffices to take \(s=0\) and every angle \(\omega\).

The limiting measure is \(\Delta U/(2\pi)\), where \[
 U(a)=\max\{-\Re z-s^2:\ z e^{-z}=a\exp(s^2+i\omega),\
                                (s,\omega)\text{ admissible}\}.                \tag{2}
\] Reflection \(s\mapsto-s\) shows independence from the sign of \(\lambda\). In the second case \(U=W(|a|)\), where \(W\) is the positive inverse of \(t e^t\), extended by zero. The radial cumulative distribution then equals \(W(R)/(1+W(R))\).

To prove (2), put \(\delta=\rho/j,\ \eta=\sqrt{2/j},\
\tau=Y_j(\rho)/(e^\rho\delta)\). For an integer \(k\), set \(s=b k\) and \[
 w=\rho+2\pi i k+\delta z=\rho(1+i\eta s+z/j),\qquad
 Y_j(w)=\frac{w^j}{j!}H_j(w).
\] The denominator equation is \[
 \frac{e^{\delta z}-1}{\delta}=(a+\tau)
 \exp\{L_j(s,z)+2\pi i k j/\rho\}\frac{H_j(w)}{H_j(\rho)},\qquad
 L_j(s,z)=j\log(1+i\eta s+z/j)-i\sqrt{2j}\,s .                                \tag{3}
\] Uniformly on compact complex \(s,z\) sets, \(L_j=z+s^2+O(j^{-1/2})\) by Taylor expansion. Also \(H_j(w)=1+O(\delta)\) by the geometric bound on successive terms, and \(\tau\to0\) by \(j!\ge(j/e)^j\). For real \(s\), \(\Re L_j=j\log|w/\rho|\). The \(k=0\) equation gives a root with \(|w|\le\rho+O(\delta)\) by Rouché, also for varying \(a_j\to a\). Conversely, every denominator root within this bound has \(|Y_j(w)/Y_j(\rho)|=O(1)\) by positivity. Thus \(e^{w-\rho}=1+O(\delta)\), forcing \(w=\rho+2\pi i k+O(\delta)\). Squaring the radius bound gives \(k^2=O(\rho\delta)\), precisely \(s=O(1)\), and \(z\) stays bounded.

In the rational finite case the limiting pairs arise exactly by passing to residue classes and rounding \(s/b\) within each class. For irrational angle, fixed indices approximate every direction arbitrarily well with vanishing cost. For infinite detuning at rational angle, choose one class and round a required signed angular displacement divided by \(\Delta_j\) within it. This gives \(s\to0\) at every direction. Additional pairs cannot improve on the unrestricted zero-cost family, since for \(a\ne0\) the objective equals \(\log|a|-\log|z|\) and \(|z|e^{|z|}\ge|a|\), with equality attainable by \(z=-W(|a|)\). The compactness just proved and Rouché for each approximating solution give local uniform convergence of the normalized potentials \(-j\log(\min |w|/\rho)\) to (2). For clarity, the limiting minimum modulus at \(|a|>0\) is the inverse at \(|a|\) of the strictly increasing radial function \[
 t\longmapsto\exp\max_{s,\omega}
 \{ F_{\operatorname{dist}(\arg a+\omega,2\pi\mathbb Z)}(t)-s^2\}.             \tag{4}
\] This uses the \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/gamma-phase-diagram/ordered/log-shape-phase-diagram.md}{Lambert radial comparison}; one may restrict to \(|s|\le\sqrt2\) since phase gains are at most 2. In particular the inverse varies continuously. At \(a=0\) the potential is zero and continuity also follows from the bounds by the unrotated zero-cost potential and \(W(|a|)\).

The \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-ten/ordered/fixed-cutoff-zero-measure.md}{fixed-cutoff theorem} and distributional convergence now give vague convergence of the row laws. Both bounding potentials have growth \(\log|a|-\log\log|a|+O(1)\) at infinity, so the limit has mass one by the circular-mean formula, hence convergence is weak. The continuous potential excludes atoms. In the rotational case the radial law follows by \(R\,dW(R)/dR\), giving zero mass on the line. For even \(Q\) and finite detuning, \(s=0\) already gives the negative Lambert argument on the positive axis. The same holds for every \(Q\) on the negative axis. In each such case the potential has no line mass there: the maximizing root is negative and simple, and for nonzero detuning the optimum over \(s\) at zero is strictly quadratic (the phase gives a maximum and the cost adds strict curvature). The implicit function theorem gives smoothness across the axis. For zero detuning the optimum is simply \(s=0\) in each class.

\subsection{The two limiting branches along the positive axis}

Suppose henceforth that \(Q\) is odd and \(\lambda\) finite. Write \(\phi_*=\pi-\pi/Q\). For \(a>0\), the function in (4), denoted by \(A(t)\), equals \(e^{F_{\phi_*}(t)}\) when \(\lambda=0\). Otherwise its log is the maximum in (7) of the finite-cost analysis. Indeed the shortest rotation from the \(Q\) directions to a larger absolute angle \(\phi\) has length \(\phi-\phi_*\); smaller angles cannot improve on the zero-cost choice. Let \(\psi(t)\) be the unique optimal absolute angle, set to \(\phi_*\) in the zero-detuning case. For nonzero detuning the maximizer lies below \(\pi\), since the derivative of \(F_\phi\) there vanishes. If \(Q>1\) it lies strictly above \(\phi_*\). For \(Q=1,\ \lambda\ne0,\ t<1\), the optimum is zero precisely when \(t/(1-t)^2\le2/\lambda^2\), by the strict derivative ratio in the proof of (7). For \(t>1,\ \lambda\ne0\) the right derivative at zero is positive, so the optimum is positive.

Exclude \(t=1\) and any equality point in this last threshold test. Where \(\psi=0,\ t<1\), a unique real solution gives a smooth local potential. Everywhere else there are two conjugate maximizing choices, distinguished by the sign of \(\Im z\). For the upper choice, \(z=t e^{iv_{\psi(t)}(t)}\), the residue \(r\) has \(r\theta_0\equiv\phi_*\), and the optimizer \(s_0\) equals \((\psi-\phi_*)/\lambda\) if \(\lambda\ne0\), zero otherwise. These prescriptions include \(Q=1,\lambda=0,t>1\), with both roots in the same class. Shortest rotation is unique for this choice, as \(\psi<\pi\).

Each maximum in (4) is nondegenerate on its selected branch. For nonzero detuning and an interior angle, the ratio \(\partial_\phi F_\phi/(\phi-\phi_*)\) has strictly negative derivative by the differentiation in the proof of (7), giving negative second derivative of the penalized objective at its stationary point. For zero detuning this second derivative in \(s\) is \(-2\). In the smooth zero-angle case strictness follows from the threshold test. By implicit inversion using \(\partial_t F_\phi>0\), the corresponding cost \[
 f(s,a)=s^2+\Re z(s,a)
       =\log |z(s,a)|-\log a,\qquad
 z e^{-z}=a\exp(s^2+i r\theta_0+i\lambda s),                                  \tag{5}
\] has \(f_{ss}>0\) at the chosen minimum. All these are local statements on a simple solution. The same minima continue smoothly for nearby complex marks, with \(\log a\) replaced by \(\log|a|\).

The jump in normal derivative of \(U\) is the difference of the partial normal derivatives with \(s\) frozen, since the derivative in \(s\) vanishes. The upper branch gives normal derivative \(\partial_a\Im z\) with \(s\) fixed by the Cauchy--Riemann equations. Also \(d\log A/dt=\partial_t F_\psi\) with the angle frozen, again by stationarity. Thus on the line \[
 \frac{d\mu}{da}=\frac{1}{\pi}\partial_a\Im z(s_0,a)
       =\frac{1}{\pi A'(t)}\left.\partial_t v_\phi(t)\right|_{\phi=\psi(t)}.     \tag{6}
\] Here \(d\mu/da\) refers to the restriction to the positive real axis. The formula follows by integration by parts on both sides of the smooth interface, where the two opposite derivatives are nonzero. This proves the asserted limiting real masses, including \(1/Q\) by integration at \(\lambda=0\).

\subsection{Rays and area density}

The description extends to the whole plane. For a rational limiting angle of any denominator \(Q\), first take \(|\lambda|<\infty\). The \(Q\) rays \[
         \arg a\equiv \pi+\pi/Q\pmod{2\pi/Q}
\] bisect the directions of the zero-cost negative arguments. On each such ray the phase set after rotation is symmetric, with largest absolute angle \(\pi-\pi/Q\). The maximization and derivative jump in (6) give the same radial line law as there, with real variable \(|a|\). Each ray carries mass \(\mathcal P_Q(|\lambda|)\), defining this function also for even \(Q\) by the same integral. For \(Q=1\) the line law starts at the threshold in the zero-angle test, namely \(a=t_c e^{-t_c}\), where \(t_c=1\) at zero detuning and \(t_c/(1-t_c)^2=2/\lambda^2,\ 0<t_c<1\) otherwise.

Away from the rays and zero, set \(d=\operatorname{dist}(\arg a-\pi,
(2\pi/Q)\mathbb Z)\). For \(0<d<\pi/Q\) the closest direction to the negative argument is unique. The same optimization starts at absolute angle \(\pi-d\), with a unique shortest rotation to any strictly larger angle below \(\pi\). For \(d=0\) the optimum is already the negative root \(z=-t,\ s=0\), with \(f_{ss}=2/(1+t)+\lambda^2t/(1+t)^3>0\). Thus the selected solution is simple and the minimizing parameter is smooth locally throughout this region. In (5) take \(a\) complex and the appropriate class. At fixed \(s\), \(f\) is harmonic in \(a\). Twice differentiating \(U=-f(s_0(a),a)\) using \(f_s=0\) gives the area density \[
 \frac{1}{2\pi}\Delta U
  =\frac{|\partial_a\partial_s z|^2}{2\pi f_{ss}},\qquad
 \partial_a\partial_s z=\frac{z(2s+i\lambda)}{a(1-z)^3}.
\] Indeed the squared norm of the real gradient of \(f_s\) equals the squared modulus of the displayed holomorphic derivative. These smooth regions and the rays exhaust the measure since there are no atoms. At \(\lambda=0\) the area density vanishes and each ray has mass \(1/Q\). For \(Q\ge2\) the support then consists of the \(Q\) closed rays. At finite nonzero detuning the area density is strictly positive, giving full planar support and \(0<\mathcal P_Q(|\lambda|)<1/Q\). Strict positivity of the line component follows from (6) for \(t>1\). At infinite detuning the radial potential instead gives only area density \(W(|a|)/(2\pi|a|^2(1+W(|a|))^3)\) away from zero.

Finally distinct detuning magnitudes give distinct laws. On a bisector at any fixed \(t>1\), (4) increases strictly with \(|\lambda|\) from zero detuning through infinity: every finite positive optimum is strictly interior and its quadratic penalty strictly decreases as the magnitude increases. The zero-detuning endpoint is strict by the positive right phase derivative at \(\pi-\pi/Q\), and the unrestricted endpoint attains angle \(\pi\) at zero cost. Thus inverse radii, hence potentials, differ. If the measures were equal, the potential difference would be entire harmonic and bounded by the common growth estimate. It would vanish since both potentials agree at zero. Compactness of the extended detuning interval now proves the weak-convergence criterion.

\subsection{Excluding persistent lattice ties}

Fix a compact subinterval of a positive-density piece of (6), avoiding the excluded points. For all sufficiently large \(j\) depending on the subinterval, at most finitely many marks there have more than a single minimizing conjugate pair. Work locally in \(a\), on a slightly enlarged compact subinterval. In (3) replace \(2\pi k j/\rho\) by \(r\theta_0+\lambda_j s\), now allowing \(s\) to vary continuously. At \(s\in b(r+Q\mathbb Z)\) this is exact. Analytic continuation near the upper choice gives \(z_j(s,a)\to z(s,a)\) with all fixed derivatives, by Rouché and Cauchy\textquotesingle s formula. Therefore \[
 f_j(s,a)=\Re L_j(s,z_j(s,a))\to f(s,a)
\] with derivatives on real compact neighborhoods. All minimizing denominator roots are from this neighborhood and its conjugate by the compactness argument for (3). Here upper choice refers to the local coordinate \(z\), regardless of the sign of \(\Im w\). The two neighborhoods give distinct actual roots: for \(k\ne0\) the offset \(2\pi k\) dominates \(\delta\Im z_j\), and for \(k=0\) the imaginary local coordinate stays away from zero.

By strict convexity the upper minimum on the lattice can be attained twice only at neighboring sites \(s_1,s_2=s_1+Qb\), both tending to \(s_0\) along any converging subsequence of such ties. For \(\lambda\ne0\), \(f_{sa}(s_0,a)\ne0\). Indeed in the interior the derivative of the stationarity equation for \(\psi\) involves \[
 \partial_t\partial_\phi F_\phi
 =\frac{(1-t^2)\sin v_\phi}{(1-t\cos v_\phi)^3},                               \tag{7}
\] which is nonzero away from \(t=1\). Thus \(ds_0/da\ne0\) and differentiation of \(f_s(s_0,a)=0\) proves the assertion. At every such lattice tie the \(a\)-derivative of the divided difference is consequently nonzero for large \(j\). The equalities are isolated.

When \(\lambda=0\) this argument loses a factor. At the limiting upper solution \(z=z(0,a)\) put \[
 C=\Re\frac1{1-z}>0,\qquad
 D=\Im\frac{z}{1-z}>0 .
\] As \(s,\lambda_j\to0\), on the same neighborhoods, \[
 \partial_s f_j(s,a)
   =2s(C+o(1))-\lambda_j(D+o(1))+O(j^{-1/2}),                                 \tag{8}
\] also with one \(a\)-derivative. To see the size of the remainder, differentiate (3) in \(s\) at fixed \(z\) on the right before implicit solution. The exponential has logarithmic derivative \(2s+i\lambda_j+O(j^{-1/2})\). The \(H_j\) factor contributes \(O(\eta\delta)\), since \(H'_j(w)=O(1/j)\) by the geometric series estimate. Explicitly, with \(T=(e^{\delta z}-1)/\delta,\ h=H'_j(w)/H_j(w)\), at \(z=z_j\) \[
 z_{j,s}=\frac{T(L_{j,s}+i\lambda_j+i\rho\eta h)}
                    {e^{\delta z}-T(L_{j,z}+\delta h)},\qquad
 L_{j,s}=\frac{2s-i\eta z}{1+i\eta s+z/j}.
\] The multiplier of the parenthesis tends to \(z/(1-z)\). Finally \(L_{j,z}\to1\) and \(L_{j,s}=2s+O(j^{-1/2})\). The estimates hold on fixed smaller complex \(a\)-neighborhoods before taking real parts.

Integrate (8) across two neighboring sites and divide by \(Qb\). The difference quotient equals, with the indicated remainder in \(C^1\) in \(a\), \[
 (s_1+s_2)C-\lambda_j D+o(|s_1+s_2|+|\lambda_j|).
\] Indeed \(|s_1+s_2|=|2k+Q|b\ge b\) by oddness, so both \(|s_i|\) are \(O_Q(|s_1+s_2|)\), and \(j^{-1/2}=o(b)\) since \(\rho=o(j)\). The function \(D/C=\partial_\phi F_\phi(t)|_{\phi=\phi_*}\) has nonzero derivative in \(a\) by (7), using the right derivative at phase zero for \(t>1\). The leading two coefficients and their derivatives therefore form an invertible two by two matrix. A tie with vanishing derivative along a subsequence is impossible after division by \(|s_1+s_2|+|\lambda_j|\). This proves isolation also at zero detuning. For fixed \(j\) only finitely many sites occur, so compactness in the enlarged neighborhoods gives finiteness.

\clearpage
\subsection{Real zeros before the cutoff limit}

On a closed subinterval of positive density as above, outside these finitely many switches, write \(w\) for the minimizing root chosen by its upper local coordinate. On subintervals where \(k\) is constant, \[
 j\,\partial_a\arg w
 =\Im\frac{\partial_a z_j(s,a)}{1+i\eta s+z_j/j}
 \longrightarrow \partial_a\Im z(s_0,a).
\] The derivative on the right holds \(s\) fixed. Convergence is uniform even up to one-sided endpoints: any minimizing lattice site approaches the limiting optimizer by compactness, and the analytic estimates are uniform nearby. This limit is positive. For fixed sufficiently large \(j\), exhaust each open interval between switches by compact intervals and apply the \hyperref[ch:phase-mass]{two-singularity count} there, where a strict modulus gap holds. The row liminf of the real fraction is at least the integral of \(j\,\partial_a\arg w/\pi\) on the original subinterval. The number of switches need not be bounded uniformly in \(j\). Pass to the cutoff liminf and then exhaust (6). The opposite inequality follows from the closed real line under the two weak limits as in the finite-cost analysis. In the zero-mass cases that inequality alone suffices. This proves (1). \(\square\)

\clearpage
\grouphead{VI}{Simultaneous changes of cutoff, shape and row}
\chapterhead{variance-drift}{The gap at a full shift}{The gap at a full shift}
Use \(R_{n,j}^{(\kappa)}(t)\) as in the \hyperref[ch:unit-theorem]{unit theorem}, allowing arbitrary \(\kappa>0\) and the ordinary limit \(\kappa=\infty\). For root comparisons hold \(j,\kappa\) fixed across the rows. Let \(d=\lfloor n/j\rfloor\). For \(0\le k<d\) set \[
 m=n-kj,\quad p=\kappa+k,\quad
 m=\frac{p r e^r}{1+\kappa-e^r},\qquad
 S_k^2=m(1+r)+\frac{m^2}{p}.
\] The saddle \(0<r<\log(1+\kappa)\) is unique. At infinity \(m=r e^r,\ 1/p=0,\ \kappa/p=1\). Our variance includes the conditional Poisson contribution \(m\). Write \(x_{n,i}\) for the increasing moduli of the zeros in the \textbf{translated} variable \(t-1\).

\textbf{\color{sea}Theorem.} Suppose \(d\to\infty,\ S_0/j=O(1)\) and \(1\le k<d,\ \liminf S_k/j>0\). The row indices, cutoff, rank and shape may all vary. For all integer shifts \(1\le e\le j\), eventually \[
 x_{n+e,k}<x_{n,k}<x_{n+e,k+1},\qquad
 \log\frac{x_{n,k}}{x_{n+e,k}}=(1+o(1))\frac{ej}{S_k^2}.              \tag{1}
\] If in addition \(k\to\infty\), the remaining gap at the full shift satisfies \[
 \log\frac{x_{n+j,k+1}}{x_{n,k}}
     =(1+o(1))\left(\frac1k+\frac{jm}{p S_k^2}\right).               \tag{2}
\] More generally, at such diverging ranks, uniformly in the same shifts, \[
 \log\frac{x_{n+e,k+1}}{x_{n,k}}
 =(1+o(1))\left(\frac{(j-e)j}{S_k^2}+\frac1k+\frac{jm}{p S_k^2}\right).
\] The same conclusions hold in the original variable, replacing \(x\) by \(x-1\).

The \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/gamma-phase-diagram/ordered/bounded-variance-gamma.md}{earlier bounded-variance theorem} gives simple negative roots and their limiting local spacing. A full shift by \(j\) amounts to one whole local spacing in the bilateral theta limit. Its leading term cannot determine the strict sign of the second inequality in (1). Formula (2) separates the effect of changing the index factorial and the effect of adding one unit of Gamma shape. The ordinary case of same-rank motion for every shift overlaps the \hyperref[ch:ordinary-transition-outer]{square-root transition}. Here we include Gamma sequences, arbitrary small relative row shifts and the first correction across a full shift.

\subsection{Common radius and scale}

We prove the assertions along subsequences, writing \(S=S_k\) and passing to \(S/j\to s>0\) and either constant or diverging \(k\). The assumptions give \(\kappa\gtrsim d^2\), \(r\le r_0\le W(n)\), where \(r_0\) is the saddle at zero index, and \(r_0\to\infty\). In particular \(j\gtrsim\sqrt{n r_0}\), \(d r_0/j=O(1)\) and \(S^2/S_0^2\le m/n\). Thus \(m\asymp n\), \(d-k\to\infty\), \(r\to\infty\), \(S\asymp j\), \(S/m=O(1/d)\) and \(r/S=O(1/d)\). The earlier theorem applies: its variance differs by the negligible term \(m\). This applies to the later rows too. Increasing \(n\) by at most \(j=o(n)\) changes the index-zero saddle by a factor \(1+o(1)\), since the logarithmic derivative of the defining right side is at least one. Thus \(S_0\) changes by a factor \(1+o(1)\). Implicit constants may depend on the variance ratio bounds in the theorem.

Put \(U(z)=\sum_{l\ge0}j!z^l/(j+l)!\), \(H(z)=1-(e^z-1)/\kappa\). For integers \(h\ge0\) use the probability generating function \[
 \chi_h(z)=
 \left(\frac{H(r)}{H(rz)}\right)^{\kappa+h}
                  \left(\frac{U(rz)}{U(r)}\right)^h,\qquad
 P_h(l)=[z^l]\chi_h(z).
\] At the ordinary endpoint take the first factor to be \(\exp(e^{rz}-e^r)\) and interpret \(H\) alone as 1. Negative indices have probability zero. With \(a_{v,h}=[y^h]R_{v,j}^{(\kappa)}(1+y)/v!\), the common-radius formula is \[
 a_{v,h}=\frac{(\kappa)_h}{h!\,\kappa^h(j!)^h}
              r^{jh-v} U(r)^h H(r)^{-\kappa-h} P_h(v-jh).            \tag{3}
\] At infinity take \((\kappa)_h/\kappa^h=1\) and \(H(r)^{-\kappa-h}=\exp(e^r-1)\). Divide out the factors at \(h=k\), other than \(P_k\), and use the translated variable \(-Z w\), where \[
 Z=\frac{k\kappa j! H(r)}{p r^j U(r)}
   =\frac{k j!e^r r^{1-j}}{m U(r)} .
\] This scale tends to infinity since \(j\gtrsim\sqrt{nr_0}\), \(r\le\log n\), \(U(r)=1+O(r/j)\). With offset \(i=h-k\) the remaining prefactor ratios \(D_i\) satisfy \[
 D_0=1,\qquad \frac{D_{i+1}}{D_i}
          =\frac{p+i}{p}\frac{k}{k+i+1}.
\] The first factor is one in the ordinary case. Thus \(D_i\le2\) eventually for all \(i\ge-k\), since the ratios decrease and the one at \(-1\) is \(1-1/p\). For \(0\le e\le j\) write \[
 F_e(w)=\sum_{i=-k}^{d+1-k}D_i(-w)^i\, S P_{k+i}(m-ij+e).           \tag{4}
\] This is a positive constant times the translated row divided by \((-w)^k\). Its positive zeros are \(x_{n+e,l}/Z\).

\subsection{Local probabilities with row differences}

Write \(\varphi(t)=e^{-t^2/2}/\sqrt{2\pi}\) and \(\Delta P(l)=P(l+1)-P(l)\). Uniformly on compact standardized ranges \(t=(l-m)/S\), for any fixed admissible offset \(i\), \[
 S^{1+q}\Delta^q P_{k+i}(l)=\varphi^{(q)}(t)+o(1),
                         \qquad q=0,1,2.                             \tag{5}
\] For each fixed \(B>0\) and the same three orders there is also a uniform bound for \(0\le h\le d+2\), all integral \(l\): \[
 S^{1+q}|\Delta^q P_h(l)|\le C_B e^{-B|l-m|/S}.                       \tag{6}
\]

Here are details of the Fourier estimates. The first factor of \(\chi_h\) for \(h=k\) is \[
 [1+u(1-\exp(r(z-1)))]^{-p},\qquad u=m/(pr).
\] For \(h\ne k\) change only the exponent to \(-p-(h-k)\). At \(z=\exp(v/S)\) and bounded complex \(v\) its logarithm is \[
                    m v/S + m(h-k)v/(p S) + v^2/2+o(1)
\] uniformly for \(0\le h\le d+2\). Indeed the linear coefficient before scaling is \(m(1+(h-k)/p)\) and the quadratic coefficient is \(S^2(1+(h-k)/p)/2\). The linear correction after scaling can be of order one for remote \(h\), but tends to zero at fixed offset. The quadratic correction tends to zero uniformly. To verify the Taylor remainder expand \(e^{r(z-1)}\) through degree two in \(v/S\), then the logarithm. The error is \[
 O_B\left(\frac{m(1+r)^2+m^2(1+r)/p+m^3/p^2}{S^3}\right)=o(1).
\] Here \(m/(pS)=O(1/d)\). The second factor of \(\chi_h\) has logarithm \(O_B(h r/(j S))=o(1)\) by the geometric tail. At infinity use the same estimates with \(1/p=0\).

On the unit circle, for \(|\theta|\le1/r\) the squared modulus of the denominator \(1+u(1-\exp(r(e^{i\theta}-1)))\) is at least \(1+c(u+u^2)r^2\theta^2\) with \(c>0\) absolute. This follows by separating \(1-\Re \exp(r(e^{i\theta}-1))\) and \(|1-\exp(r(e^{i\theta}-1))|^2\), using \(r\to\infty\). Thus the first factor at \(\theta=v/S\) is bounded by \((1+c'v^2/p)^{-p/4}\), and by a Gaussian at infinity. Since \(p\to\infty\), this is bounded by any fixed inverse power of \(1+|v|\), with a corresponding constant. Outside the central arc the bound is \((1+c m/(p r^2))^{-p/2}\), using \(1-e^{-r(1-\cos\theta)}\gtrsim1/r\). Here the modulus of the denominator itself is at least \(1+u(1-|\exp(r(e^{i\theta}-1))|)\) and the power is \(\kappa+h\ge p/2\). The resulting bound is smaller than any fixed inverse power of \(n\): \(m\asymp n,\ r\le\log n\), and one may split at \(p=\sqrt n\) using monotonicity of \(p\log(1+C/p)\). The same holds at infinity.

These estimates apply also after exponential tilt by \(z_0=\exp(\pm B/S)\), on dividing by \(\chi_h(z_0)\). In the first factor \(r\) becomes \(rz_0\), and \(u\) becomes \(u e^{r(z_0-1)}/(1+u(1-e^{r(z_0-1)}))=u(1+o(1))\). All tilts are inside the convergence disk. The tilted second factor has modulus at most one. The difference multiplier \((z^{-1}-1)^q\), \(z=z_0e^{i\theta}\), is bounded by \(C_B(1+|v|)^q/S^q\) for \(v=S\theta\). The Taylor estimate gives \(e^{\mp Bm/S}\chi_h(z_0)=O_B(1)\). Cauchy\textquotesingle s coefficient integral with either sign of the tilt proves (6). At \(z_0=1\), dominated convergence with the multiplier \((-iv)^q\) in the limit proves (5).

\subsection{Strict motion at every small shift}

For fixed \(i\) let \(\delta_i=\lim D_i\), so \(\delta_i=1\) at diverging \(k\) and \(\delta_i=k! k^i/(k+i)!\) at fixed \(k\). In the latter case start the sum at \(-k\). Set \[
             F(w)=\sum_i\delta_i(-w)^i\varphi(-i/s).
\] If \(e/j\to\theta\in[0,1]\), then \[
 F_e(w)\longrightarrow
            e^{-\theta^2/(2s^2)} F(e^{\theta/s^2}w) .                  \tag{7}
\] Convergence is locally uniform on the punctured plane by (5) and (6), choosing \(B\) as large as needed on any given compact annulus. For fixed \(k\) the convergence also holds through zero after removing the pole. In particular all fixed derivatives converge there on the corresponding domains.

For diverging \(k\), the Jacobi product for this bilateral theta series gives simple consecutive zeros \(w_-=\exp(-1/(2s^2)),\ w_+=\exp(1/(2s^2))\) on either side of the unit circle. That circle has winding number zero under \(F\), by the same product or by the positive Poisson sum there. Thus \(F_0\) has \(k\) zeros inside, counting its pole of order \(k\) separately. The two zeros converging to \(w_\pm\) are exactly ranks \(k,k+1\): on a slightly larger closed annulus about that circle containing just these two model zeros there is exactly one root near each, by uniform convergence. Apply the identical count on the rescaled circle in (7) to label the two roots of \(F_e\).

For fixed \(k\), \(F\) up to a nonzero constant and the pole is the deformed exponential \[
 \mathcal E_q(-k q^{1/2-k}w),\qquad
 \mathcal E_q(z)=\sum_{h\ge0}q^{h(h-1)/2}z^h/h!,\qquad
 q=e^{-1/s^2}.
\] Use its \href{https://arxiv.org/abs/1709.04357}{known simple negative zeros} and their strict geometric separation as in the \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/priority-frontier/partitions/growing_threshold.md}{reference-circle argument}. For a direct verification, \(f(x)=\mathcal E_q(-x)\) satisfies \(f'(x)=-f(qx)\). An eventual constant sign, taken positive, would give a decreasing function there and \(f(x/q)\le[1-(1/q-1)x]f(x)<0\) for large \(x\). Thus there are infinitely many roots. Negative reality also follows by taking the locally uniform limit of the finite \hyperref[ch:ordinary-transition-outer]{deformed binomials} with input \(1+z/N\) and degree \(N\). Their ratio gap survives weakly, giving simplicity by Hurwitz, and equality would force a multiple zero by the derivative identity. The ratio of consecutive root moduli is therefore greater than \(1/q\). Applying (7) on bounded disks after multiplication by \(w^k\) identifies the ranks directly. In particular along the chosen subsequence at fixed rank \(x_{n+j,k+1}/x_{n,k}\) tends to a number strictly greater than one.

Equation (7) gives the first displacement in (1) if \(\theta>0\). For \(e=o(j)\), sum the first differences in (5) from \(0\) to \(e-1\), using (6) to dominate their Laurent series. This gives \[
          \frac{j}{e}(F_e-F_0)\ \longrightarrow\
          \frac1{s^2}\mathcal D F,\qquad \mathcal D=w\partial_w .
\] Here \(\varphi'(-i/s)=(i/s)\varphi(-i/s)\). At the old simple limiting root, divide by the nonzero limiting derivative, or apply the real mean value theorem between the two scaled roots. This proves (1)\textquotesingle s logarithmic displacement also for \(e/j\to0\). This argument did not use the second inequality in (1).

\subsection{The full shift at a diverging rank}

It remains to treat \(k\to\infty\). Compare ranks \(k\) and \(k+1\), so the residual \(m\) is identical. Multiply \(F_j(w)\) by \(1/(D_1(-w))\) to give a new Laurent function \(G(w)\). At index \(i\ge-k\) its term is \[
 D_i(-w)^i A_i\, S P_{k+i+1}(m-ij),\qquad
 A_i=\frac{D_{i+1}}{D_i D_1}
            =\frac{1+i/p}{1+i/(k+1)} .
\] Define \[
             g=\frac1k+\frac{jm}{p S^2}\asymp\frac1k .
\] Indeed \(m/(pS)=O(1/d)\) and \(S\asymp j\). For each fixed \(i\), \(A_i-1=-i/k+o(1/k)\). Uniformly over the support \(k|A_i-1|\lesssim |i|(1+|i|)\) by the formula, since for negative \(i\) one has \((k+1)/(k+1+i)\le1+|i|\). The additional term at \(i=-k-1\) is exponentially small on compact annuli even after division by \(g\), by (6) and \(D_{-k}/D_1\le4\).

For the probability difference let \(T\) be the extra independent summand whose generating function is \(\chi_{h+1}/\chi_h\). Its mean is \(m/p+\nu,\ \nu=rU'(r)/U(r)=O(r/j)\). Uniformly for fixed \(B>0\), \[
 \mathbb E[T^2 e^{BT/S}]
 \lesssim_B (1+r)m/p+(m/p)^2+r/j .
\] Indeed the tilted first factor has shape one and the tilted parameters used after (6), so its second moment is the sum of \((1+rz_0)rz_0 u'\) and \(2(rz_0 u')^2\), with \(u'=u(1+o(1))\). This factor is constant at infinity. For the second factor sum the geometric majorant. The tilting normalization is bounded by the same expansion. The first two terms on the right of the moment estimate sum to \(S^2/p\), with \(1/p=O(1/d^2)\). Consequently \[
 \frac{\mathbb E[T^2 e^{BT/S}]}{S^2}=o(1/d),\qquad
 \frac{\nu}{S}=o(1/d).
\] For the latter use \(d r/j=O(1)\). Apply the discrete Taylor formula to \(P_h(l-T)\), with first term \(-T\Delta P_h(l)\). The difference from \(P_h(l)-T\Delta P_h(l)\) is at most \(T(T+1)/2\) times the largest second difference in the intervening range from \(l-T\) through \(l\). Thus (6) gives \[
 S\{P_{h+1}(l)-P_h(l)\}
       =-\frac{m}{pS}\,S^2\Delta P_h(l)
           +o_B(1/d)\,e^{-B|l-m|/S}.                               \tag{8}
\] We used \(T\le T^2\) on integer values.

Together (5), (6), (8) give locally uniformly \[
                  G-F_0=-g\,\mathcal D F+o(g).
\] In fact for fixed \(i\), the contribution from (8) before division by \(g\) is \(-i\,jm/(pS^2)\) times the limiting term of \(F\), up to \(o(1/d)\). Uniform summation follows from the polynomial bounds on the prefactor differences and the arbitrary exponential decay in (6). The pole of \(G\) has order \(k+1\), so its zero near \(w_-\) is rank \(k+1\), by the same unit-circle count. The real mean value theorem now gives (2), including its sign.

To deduce the second inequality in (1) for all intermediate shifts, rank \(k+1\) moves strictly to the right in the original mark at every single step up to row \(n+j\). Indeed along those steps its residual lies in \([m-j,m]\) with ratio to \(m\) tending to one. The exponent \(p\) changes by one. The defining equation for the saddle in logarithmic form is increasing with derivative at least one in \(\log r\), so the new \(r\) is relatively \(1+o(1)\) times the old one. The same argument applies at index zero. Thus the hypotheses of the first displacement just proved hold uniformly at those steps. Comparison with the full shift finishes (1). For diverging \(k\), add (2) to the logarithmic displacement of rank \(k+1\) from row \(n+e\) to row \(n+j\). The latter is zero at \(e=j\) and otherwise asymptotic to \((j-e)j/S^2\), with the same sign as (2). This proves the remaining uniform gap estimate. Finally \(Z\to\infty\) and the limiting scaled roots used above are strictly positive. Subtracting one from each root modulus therefore preserves both inequalities and all relative logarithmic asymptotics. \(\square\)

\clearpage
\chapterhead{variance-tail}{Vanishing local variance}{Vanishing local variance}
Use the \hyperref[ch:variance-drift]{variance notation}, including the ordinary endpoint and root moduli \(x_{v,k}\) in the variable \(y=t-1\). Suppose \[
 n\to\infty,\qquad 2\le j\le n,\qquad
 \kappa\to\infty,\qquad S_0(n)/j=O(1).                               \tag{1}
\] The cutoff and shape are held fixed across the compared rows. The degree \(d=\lfloor n/j\rfloor\) may stay bounded.

\textbf{\color{sea}Theorem.} Under (1) all sufficiently late windows from row \(n\) through row \(n+j\) consist of simple negative rows with pairwise strict interlacing, the later rightmost root farther right. For \(v\in[n,n+j]\) and \(1\le k\le\lfloor v/j\rfloor\), write \(m=v-jk\). If \(m\) stays bounded or \(S_k(v)/j\to0\), then \[
 \log\frac{x_{v,k}}{x_{v+1,k}}
    \sim\log\frac{r(m+1+j)}{r(m+1)},\qquad
 M=\frac{\kappa r(M)e^{r(M)}}{1+\kappa-e^{r(M)}} .                  \tag{2}
\] Extend the formula defining \(S_k(v)\) to the top rank when \(m>0\), and put \(S_k(v)=0\) at residual zero. At the ordinary endpoint \(r(M)=W(M)\). Along subsequences with \(\liminf S_k(v)/j>0\) the right side of (2) is asymptotic to \(j/S_k(v)^2\), so (2) in fact holds at every rank. At the full shift, if \(S_k(v)/j\to0\) or \(k\to\infty\), put \(B=U/H\) as below, \(r(0)=0\). Then \[
 \log\frac{x_{v+j,k+1}}{x_{v,k}}\sim
 \log(1+1/k)+\log\frac{B(r(m+j))}{B(r(m))}.                       \tag{2a}
\] Both formulas also hold in the original mark, with \(x\) replaced by \(x-1\). The corresponding ordinary case of (2) was already covered by the \hyperref[ch:ordinary-transition-outer]{square-root transition}.

The \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/gamma-phase-diagram/ordered/bounded-variance-gamma.md}{bounded-variance theorem} already gives simple negative roots throughout. It also gives a uniform lower bound strictly greater than one for consecutive coefficient ratios of ratios when the degree diverges. In bounded degree use \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-ten/ordered/all-shapes-proportional.md}{the diverging-shape comparison} for that assertion. These facts apply to all rows through \(n+2j\) starting at \(n\), by the logarithmic derivative of the saddle equation and \(n+2j\le3n\). A subsequence argument allows arbitrary variation of the degree. We prove the new comparisons.

\subsection{Ratios at a single residual}

Use the coefficients \[
 C(M,h)=[z^M]H(z)^{-\kappa-h}U(z)^h,\qquad
 a_{v,h}=\frac{(\kappa)_h C(v-jh,h)}{h!\kappa^h(j!)^h},
\] where \(H(z)=1-(e^z-1)/\kappa,\ U(z)=\sum_{l\ge0}j!z^l/(j+l)!\). At infinity \(H^{-\kappa-h}=\exp(e^z-1)\). Define \[
 u(M,h)=\frac{C(M-1,h)}{C(M,h)},\qquad
 I(M,h)=\frac{C(M,h+1)}{C(M,h)},\qquad
 R_{v,k}=\frac{a_{v,k-1}}{a_{v,k}} .
\] Take \(h\) a nonnegative integer. Only use ratios with the indicated indices in their supports. Write \(r_h(M)\) for the saddle with \(\kappa+h\) in the numerator in place of \(\kappa\), and put \[
 w(M)=1+r(M)+M/\kappa,\quad V(M)=M w(M),\quad
 L(M)=\log\frac{r(M+j)}{r(M)}=\int_M^{M+j}\frac{dt}{V(t)}
 \quad(M>0).
\] All estimates below hold uniformly in the indicated ranges. The single-residual estimates may be used for \(1\le M\le n+C_0j,\ 0\le h\le d+C_0\) for any fixed \(C_0>0\). Use a larger fixed constant when a comparison includes \(M+j\). The implicit constants may depend on \(C_0\) and the bound in (1). We have \(d^2=O(\kappa)\), \(d r(n)=O(j)\), \(r(n)\to\infty\). The function \(w\) is increasing with \(w(b)/w(a)\le b/a\) for \(b\ge a>0\), by the integral formula. The exact relation \[
 r_h(M)=r\big(M\kappa/(\kappa+h)\big)
\] shows that \(1+r_h(M)+M/(\kappa+h)\sim w(M)\) and \(V(M)\lesssim j^2\). These saddle comparisons allow real \(h\) in range. Use integer \(h\) for the coefficient and probability arguments. At the ordinary endpoint set \(r_h=r\).

For \(M\to\infty\) the common-radius formula gives \[
\begin{aligned}
 \log u(M,h)&=\log r_h(M)+o(V(M)^{-1/2}),\\
 I(M,h)&=\frac{U(r_h(M))}{H(r_h(M))}
 \left[1+O\left(\kappa^{-1/2}+
                  \frac{r_h(M)}{j\sqrt{V(M)}}\right)\right].        \end{aligned}\tag{3}
\] For completeness, take the probability \(P_h\) of the \hyperref[ch:variance-drift]{local difference estimates} at the center \(r_h(M)\). Here \(r_h(M)\to\infty\), \(r_h(M)\le\log(2M)\) eventually, and \(\sigma^2=M(1+r_h(M))+M^2/(\kappa+h)\sim V(M)\). At this center the Fourier proof of (5) there gives \(\sigma P_h(M)\to\varphi(0)>0\), \(\sigma^2\Delta P_h(M-1)=o(1)\) and \(\sup_l|\Delta P_h(l)|=O(\sigma^{-2})\). To check the scope, the exponent is exactly the central one, the extra mean \(O(h r_h(M)/j)\) from \(U\) is bounded, and \(\sigma/M\to0,\ r_h(M)/\sigma\to0,\ M/((\kappa+h)\sigma)\to0\). Thus the central Taylor remainder still tends to zero. The same inverse-power bound off the central arc applies with \(M\) replacing \(n\), since \(\kappa+h\to\infty\). This use needs no lower bound on \(\sigma/j\). It gives the first part of (3). Adding one independent summand of mean \(M/(\kappa+h)+O(r_h(M)/j)\) and using the supremum bound gives the second. When \(M\) stays bounded, \(u(M,h)\) is bounded above and away from zero and \(I(M,h)\to1\) (including \(M=0\) for \(I\)). Indeed \(h/\kappa\to0,\ h/j\to0\), so on fixed disks the generating functions converge to \(\exp(e^z-1)\).

Two consequences will be used repeatedly. First, \[
 \eta(M,k)=\log\frac{u(M+j,k-1)}{u(M,k)}=(1+o(1))L(M)
                                      \qquad(M\ge1,\ k\ge1).         \tag{4}
\] For \(M\to\infty\), integration with the same shape index gives \((1+o(1))L(M)\), uniformly by comparison of \(w\)\textquotesingle s. The unit change in the shape index at \(M+j\) costs \(O(1/(\kappa w(M+j)))=o(L(M))\), since \(L(M)\ge j/V(M+j)\) and \((d+4)/\kappa\to0\). For \(M\ge j\) use \(L(M)\gtrsim j/V(M)\gtrsim1/\sqrt{V(M)}\) to absorb (3). For \(M<j\) use \(L(M)\gtrsim1/w(M)\) by integrating to \(2M\), and \(w(M)=o(M)\) when \(M\to\infty\). For bounded \(M\), \(L(M)\to\infty\) and the formula follows directly from the bounds just obtained.

Second, for \(M'\ge M\ge0\), \[
 I(M',k-1)/I(M,k)\ge1-o(1).                                       \tag{5}
\] Indeed the saddle is larger at \((M',k-1)\), \(U/H\) is increasing, and for bounded \(M\) use \(I(M,k)\to1\) and \(I(M',k-1)\ge1\). Whenever \(M\to\infty,\ M\ge j\), \[
 \log\frac{I(M+j,k-1)}{I(M,k)}
       \le O\left(\frac{j}{M}+\frac1d\right).                      \tag{6}
\] The relative error in (3) is \(O(1/d)\). The derivative of \(\log(U/H)\) in log radius is \(O(r_h(M)/j)+M/(\kappa+h)\) at the saddle, bounded by a constant times \(1+r_h(M)+M/(\kappa+h)\). Integrate in \(\log M\) and then in \(\log(\kappa+h)\), using the saddle identity.

\subsection{An exact monotonicity}

For every integer \(h\ge1\), every finite positive shape and the ordinary limit, the sequence \(C(M,h)\) is log-concave in \(M\). For finite shape write \(b_i(p)=[z^i]H(z)^{-p}\). Its log-concavity criterion is a special case of \href{https://doi.org/10.1017/S0269964823000293}{Xia and Lv, Proposition 4.3}. Indeed tilt by \(0<s<\log(1+\kappa)\). Then \(H(sz)^{-p}/H(s)^{-p}\) is a compound negative-binomial generating function with shape \(p\), failure probability \(q=e^s/(1+\kappa)\) and Poisson jump probabilities \(f_i=e^{-s}s^i/i!\). The condition \((p-1)q f_1^2\ge2(1-q f_0)f_2\) reduces to \(p\ge\kappa+1\). Here is a short direct proof of sufficiency. We prove log-concavity simultaneously for all real \(p\ge\kappa+1\). In the exact derivative formula \[
 l b_l(p)=\frac{p}{\kappa}\sum_{s=1}^l\frac{b_{l-s}(p+1)}{(s-1)!}
\] let \(E_l\) denote expectation under the normalized summands. Since \(p(1+1/\kappa)H^{-p-1}=pH^{-p}+(H^{-p})'\), separating the first summand at index \(l+1\) and solving gives \[
 \frac{b_{l+1}(p)}{b_l(p)}
  =\frac{p/\kappa+(1+1/\kappa)l E_l(1/s)}{l+1}.
\] Assume log-concavity through \(l\) for all the exponents. For \(l\ge2\), by the hypothesis at \(p+1\), the ratio of the weights at \(l\) to those at \(l-1\) increases weakly in \(s\), with the extra endpoint at \(l\). Thus \(E_l(1/s)\le E_{l-1}(1/s)\). The displayed expression decreases weakly in \(l\) even at fixed expectation in \([0,1]\), because \(p\ge\kappa+1\). This includes the first step from \(b_1/b_0=p/\kappa\). Induction proves the claim for \(b\). Convolve with \(h\) copies of the log-concave coefficients of \(U\), as in the \hyperref[ch:ratio-window]{coefficient-ratio proof}. At infinity take a limit for fixed indices.

Consequently \(I(M,h)\) increases weakly in \(M\) for \(h\ge1\): it is a positive combination of \(C(M-l,h)/C(M,h)\). Also \(I(M,h+1)\le I(M,h)\) for \(h\ge1\), by convolving \(C(M,h) I(M,h)\le C(M,h) I(M_0,h)\) for \(M\le M_0\) with \(U/H\) and evaluating at \(M_0\). Thus the left side of (5) is at least one for \(k\ge2\). In particular at \(m=v-kj\), \[
 \frac{R_{v+j,k+1}}{R_{v,k}}=
 \frac{(k+1)(\kappa+k-1)}{k(\kappa+k)}
 \frac{I(m+j,k-1)}{I(m,k)}
                 \ge 1+\frac{1}{2k}                              \tag{7}
\] eventually, including \(k=1\) by (5). At infinity take the shape quotient to be one.

\subsection{The spacing product}

We use \(q_{v,k}=R_{v,k+1}/R_{v,k}\) when both ratios exist, with missing gaps assigned \(+\infty\). For \(m=v-kj\ge j\), \[
 q_{v,k}=
 \frac{(k+1)(\kappa+k-1)}{k(\kappa+k)}
 \frac{I(m,k-1)}{I(m-j,k)}
               \exp\left(\sum_{b=m-j+1}^m\eta(b,k)\right).             \tag{8}
\] This follows by telescoping the two products of \(u\). For \(M=m+1\) the adjacent ratio satisfies \(R_{v,k}/R_{v+1,k}=\exp(\eta(M,k))\). Thus if the next rank occurs in the successor, \[
 \frac{R_{v+1,k+1}}{R_{v,k}}
 \ge (1-o(1))\exp\left((1-o(1))\sum_{b=M-j+1}^{M-1}L(b)\right).       \tag{9}
\] All errors in the exponent are relative, using positivity in (4).

Consider a sequence of ranks with \(V(m+j)=o(j^2)\), allowing \(m=0\). This is equivalent to vanishing local variance ratio: \(V(m+j)\lesssim V(m)+V(j)\), \(V(j)=o(j^2)\). Every existing gap in (8) at these ranks or one index earlier tends to infinity, for either of the rows \(v,v+1\). Indeed the sum is bounded below by a constant times \(j^2/V(m+3j+1)\to\infty\), and (5) applies. The same assertion holds at the aligned rank \(k+1\) in row \(v+j\).

We need a stronger version of (9). For \(M\ge j\) it gives \[
 \frac{R_{v,k}}{R_{v+1,k+1}}
 \left(1+\min\left\{\frac1{\eta(M,k)},
               \frac{\eta(M-j,k+1)}{\eta(M,k)}\right\}\right)=o(1),  \tag{10}
\] where the second argument of the minimum is omitted at \(M=j\). For \(M\ge2j\), \(L(M-j)/L(M)\) is bounded since \(V(M+j)/V(M-j)\le9\). The same reasoning applies if \(M-j\) is a positive fraction of \(j\). If \(t=M-j=o(j)\), then for \(t\ge1\) we have \(L(t)/L(M)\le V(M+j)/V(t)\le(3j/t)^2\). For \(t=0\) use \(1/L(M)\le V(2j)/j=O(j)\). On the other hand, along these last subsequences, \[
 \sum_{b=t+1}^{M-1} L(b)\gtrsim\sum_{b=t+1}^{j-1}\frac1{w(b)},
 \qquad
 \frac{\sum_{b=t+1}^{j-1}1/w(b)}{\log(j/(t+1))}\longrightarrow\infty .
\] Indeed \(b/w(b)\) exceeds any fixed constant for all sufficiently large \(b\) and \(\kappa\), by \(r(b)\le W(b)\). Discard a fixed number of terms and compare with the harmonic sum. Thus the exponential in (9) dominates every fixed power of \(j/(t+1)\). This proves (10), even when \(j\) grows faster than every power of the shape.

\subsection{The smallest shift}

At any rank \(k\) in the vanishing case just considered, the \(k\)-th root of the old translated row has modulus \(X=R_{v,k}(1+o(1))\). Indeed both neighboring gaps tend to infinity. At radii \((1\pm\epsilon)R_{v,k}\) with any small fixed \(\epsilon>0\), terms \(k-1,k\) dominate all others by log-concavity and those gaps. The larger of the two dominates the entire remaining sum, giving counts \(k-1,k\). The same argument gives \(X'=x_{v+1,k}=R_{v+1,k}(1+o(1))\). If \(\eta=\eta(m+1,k)\) stays bounded away from zero, \(\log(X/X')=\eta+o(1)\) suffices.

Suppose \(\eta\to0\). Write \(f,g\) for the translated rows divided by the respective label factorials, \(a_i=a_{v,i},\ b_i=a_{v+1,i},\ r_i=b_i/a_i\), \(\lambda_i=R_{v,i},\ \mu_i=R_{v+1,i}\), and \(\eta_i=\log(r_i/r_{i-1})=\eta(v+1-ij,i)>0\). At \(y=-X\) compare \(g-r_k f\) to \(b_k y^k\). The contribution at \(k-1\) is \[
                   (\lambda_k/X)(1-e^{-\eta})\sim\eta .
\] All lower terms together cost \(o(\eta)\). Indeed at \(k-h\) the relative coefficient change is \(1-r_{k-h}/r_k\le
\sum_{l=k-h+1}^k\eta_l\lesssim h\eta\) by (4) and decreasing \(L\). The old terms decrease geometrically from \(k-1\) outwards with ratio at most \(\lambda_{k-1}/X=o(1)\) if that side exists.

For the upper terms use the \hyperref[ch:ratio-window]{opposite-tail comparison}. The size at \(k+1\) divided by the size at \(k-1\) is bounded by \[
 \frac{X^2}{\lambda_k\mu_{k+1}}
 \left(1+\min\{1/\eta_k,\eta_{k+1}/\eta_k\}\right)=o(1)
\] by (10). If this is a new top degree, omit the second argument of the minimum. Likewise the successive outward ratios at \(l+1,l\) for \(l>k\) are bounded by \[
 \frac{X}{\mu_{l+1}}
 \left(1+\min\{1/\eta_l,\eta_{l+1}/\eta_l\}\right)=o(1).
\] Indeed \(X\le(1+o(1))\lambda_l\), and all these ranks still have vanishing variance ratio. Thus the estimates are uniform and the entire upper side is \(o(\eta)\). Empty tails cost zero.

Consequently \(g(-X)/(b_k(-X)^k)\sim\eta>0\). Both \(X,X'\) are asymptotic to \(\mu_k\). Throughout the interval between them, the derivative of \(g(-z)/(b_k(-z)^k)\) in \(\log z\) is \(\mu_k/z+o(1)=1+o(1)\). This follows by the same geometric bounds beyond the two dominant terms, now with a factor equal to the distance from \(k\). The mean value theorem gives (2) and its strict sign. In the complementary case where \(V(m)/j^2\) is bounded away from zero, \(m/j\to\infty\), since \(w(Cj)=o(j)\) for fixed \(C\). The degree diverges and \(L(m+1)\sim j/V(m)\). Use \hyperref[ch:variance-drift]{the positive-variance displacement}. This completes the adjacent comparison for all ranks.

\subsection{One whole cutoff}

We now show \(x_{v+j,k+1}>x_{v,k}\) in the vanishing case. Let \(Q\) be the minimum of the two neighboring gaps \(q_{v,k-1},q_{v,k}\) and the two aligned gaps \(q_{v+j,k},q_{v+j,k+1}\) (missing ones count as infinite). Thus \(Q\to\infty\). The two dominant terms as above locate each of these two roots to relative error \(O(1/Q)\), by using radii \((1\pm 10/Q)\) times the corresponding ratio. In particular (7) suffices if \(Q/k\to\infty\).

Pass to the remaining case \(Q=O(k)\), so \(k\to\infty\). Equation (8) and monotonicity of \(V\) imply \[
 \log Q\gtrsim j^2/V(m+3j),\qquad
 m\gtrsim n/\log Q .
\] In fact for \(M\le n+3j\), \(V(M)\lesssim Mj^2/n\) by (1) and \(w(n+3j)\le4w(n)\). Thus \(m+3j\gtrsim n/\log Q\), and \(j=o(n/\log Q)\). In particular for \(|h|\le H_0=\lceil4\log k\rceil\) the new residual \(m-jh\) is asymptotic to \(m\), and both rows contain all the indicated terms.

Put \(A_l=a_{v+j,l+1}/a_{v,l}\) for the common range of aligned indices. Then \[
 \delta_l=\log(A_{l-1}/A_l)=\log(R_{v+j,l+1}/R_{v,l}).
\] By (6) and (7), throughout \(|l-k|\le H_0\), \[
                 c/k\le\delta_l\lesssim (1+\log Q)/k               \tag{11}
\] for a fixed \(c>0\). At the old root \(y=-X\), compare \[
                  \frac{F_{v+j}(y)}{A_k y}-F_v(y),\qquad
                  F_v(y)=\sum_l a_{v,l}y^l ,
\] dividing by \(a_{v,k}y^k\). The term \(k\) cancels. The term at \(k-1\) is \(-(\lambda_k/X)(e^{\delta_k}-1)\le-c'/k\) with \(c'>0\). For \(1\le|h|\le H_0\), (11) gives \[
                  |A_{k+h}/A_k-1|\lesssim |h|(1+\log Q)/k
\] since \(H_0(1+\log Q)/k=o(1)\). The other terms in this range are therefore \(O((1+\log Q)/(kQ))=o(1/k)\) in total. Indeed both tails beyond the terms \(k-1,k\) of the old row decrease geometrically by factors at most \(2/Q\). The omitted tails of \textbf{both} rows cost \(o(1/k)\) even without subtraction. By (11), \(X/R_{v+j,k+1}\to1\), so the same geometric bounds hold for the aligned new row, including its possible term of power \(-1\) after division by \(y\). The center at \(k\) has the same size by definition of \(A_k\).

We conclude \(F_{v+j}(-X)/[A_k a_{v,k}(-X)^{k+1}]\sim-\delta_k\). Throughout the interval between the two roots the log-radius derivative of the same normalized expression is \(1+o(1)\), by the two dominant terms and the same geometric bound as for the adjacent comparison. Thus \(\log(x_{v+j,k+1}/X)\sim\delta_k>0\). This holds also when \(Q/k\to\infty\) by the location error \(o(1/k)\) and (7). When the variance ratio stays positive use the \hyperref[ch:variance-drift]{nondegenerate full shift}.

\clearpage
\subsection{Explicit full-shift gap}

To replace the coefficient ratios in (7), strengthen (3) to \[
                 I(M,h)=B(r_h(M))(1+o(1/d)).                       \tag{12}
\] For \(M\to\infty\) the same Fourier estimates used in (3) give \(\Delta P_h(M)=o(\sigma^{-2})\) and \(\sup_l|\Delta^2 P_h(l)|=O(\sigma^{-3})\). Indeed a second difference inserts a factor bounded by the squared angle. Let \(T\) have probability generating function \(B(r_h(M)z)/B(r_h(M))\). Then \[
 \frac{{\bf E}T}{\sigma}=O(1/d),\qquad
 \frac{{\bf E}T^2}{\sigma^2}
   =O\left(\frac1{\kappa+h}+\frac{r_h(M)}{j V(M)}\right)=o(1/d).
\] For the \(1/H\) summand its mean is \(M/(\kappa+h)\) and variance \(\sigma^2/(\kappa+h)\). For the \(U\) summand the second moment is \(O(r_h(M)/j)\) by its series. Use \(d^2=O(\kappa)\), \(d/j=O(1/r(n))\) and \(r_h(M)\le w(M)\) for the little-oh. Discrete Taylor expansion of \({\bf E}P_h(M-T)/P_h(M)\) proves (12). At bounded \(M\), the positive-degree coefficients of \(B\) through that order are \(O_M(1/\kappa+1/j)=o(1/d)\). The fixed-order bounds following (3) and boundedness of the radii give (12) there too, since \(B(r_h(M))=1+O_M(1/\kappa+1/j)\).

Write \(F(s)=\log B(r(s))\). For \(0<s\le n+3j\) and \(0\le z\le r(n+3j)=o(j)\), \[
 D(s)=s F'(s)=\frac{s/\kappa+\nu(r(s))}{w(s)},\qquad
 \nu(z)=zU'(z)/U(z)=\frac{z}{j+1}(1+O(z/j)).
\] This derivative with respect to \(\log s\) is bounded. In (12) the replacement of \(r_{k-1}(m+j)\) by \(r_k(m+j)\) therefore costs \(O(1/\kappa)=o(1/d)\) in the logarithm. Put \(c=\kappa/(\kappa+k)\to1\), taking \(c=1\) at infinity. Both \(r(cs)/r(s)\) and \(w(cs)/w(s)\) lie in \([c,1]\). Hence \(D(cs)/D(s)\to1\) uniformly for \(0<s\le n+3j\). Integrate the positive quantity \(D(cs)/s\) from \(m\) to \(m+j\); at zero its continuous limit is \(c(1/\kappa+1/(j+1))\). This replaces \(F(c(m+j))-F(cm)\) by \((1+o(1))(F(m+j)-F(m))\). The shape factor in (7) costs another \(O(1/\kappa)\). Since \(\log(1+1/k)\gtrsim 1/d\), this proves (2a) for vanishing variance ratios.

If \(S_k(v)/j\) stays bounded below and \(k\to\infty\), then \(m\asymp n,\ V(m)\sim S_k(v)^2\). In the integral for the difference of \(F\), the \(\nu\) part contributes \(O(1/m)=o(1/k)\), and the remaining part is \((1+o(1))jm/((\kappa+k)S_k(v)^2)\), interpreted as zero at infinity. This agrees with the nondegenerate formula and proves (2a). Passing to subsequences covers oscillations of the variance ratio.

For any pair \(v<w\le v+j\), same-rank monotonicity gives \(x_{w,k}<x_{v,k}\) and, if rank \(k+1\) exists at \(w\), \(x_{w,k+1}\ge x_{v+j,k+1}>x_{v,k}\). The estimates apply also to the intervening adjacent steps up to \(n+2j\): starting at any such row preserves (1) since it is at most \(3n\). This proves both inequalities. Summation of (2) gives the corresponding same-rank displacement at every intermediate distance with uniform relative error. To transfer the asymptotics back, use Viète\textquotesingle s formula and (3) to bound the reciprocal of the least modulus by \[
 \frac{a_{v,1}}{a_{v,0}}
 =\frac{I(v-j,0)}{j!}\prod_{l=0}^{j-1}u(v-l,0)
 \le O(n)\frac{(C\log(2n))^j}{j!}=o(1).
\] Here \(1/H(r(M))=(1+M/(\kappa r(M)))/(1+1/\kappa)\) for \(M>0\), with the continuous interpretation at zero, and \(j\gtrsim\sqrt n\). Replacing \(x\) by \(x-1\) now changes every log displacement by a relative \(o(1)\), by the mean value theorem. \(\square\)

\clearpage
\chapterhead{variance-compact}{A root entering at an integer length}{A root entering at an integer length}
Use the \hyperref[ch:unit-theorem]{Gamma rows} \(R_{n,j}^{(\kappa)}(t)\). Write \(d_n=\lfloor n/j\rfloor\) and \(x_{n,i}\) for the increasing root moduli in \(y=t-1\), with the empty list for a constant. Keep \(j,\kappa\) fixed across compared rows.

\textbf{\color{sea}Theorem.} Given finite \(A,D\ge1\), there exist \(J\ge2\) and \(c>0\), depending only on \(A,D\), such that for \[
 j\ge J,\qquad 0<\kappa\le A,\qquad 0\le n\le Dj,\qquad 1\le e\le j
\] both rows \(n,n+e\) have their full numbers of simple negative roots and strictly interlace. In fact \[
 \log\frac{x_{n,i}}{x_{n+e,i}}\ge c\,\frac ej
 \quad(1\le i\le d_n),\qquad
 \log\frac{x_{n+e,i+1}}{x_{n,i}}\ge c
 \quad(1\le i<d_{n+e}).                                             \tag{1}
\] Both bounds hold also for the original root moduli \(x_{n,i}-1\).

For the ordered point see \href{https://doi.org/10.5281/zenodo.24575152}{Schubr, Theorem 1.3} and \href{https://github.com/AlexZander-666/ordered-partition-large-blocks/blob/69edf9c331d7f73a16e5b61c1e949685f5baf1a3/bounded-window/README.md}{Zuo\textquotesingle s bounded window}, including the treatment of roots escaping at integer lengths. The \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-nine/ordered/proportional-cutoffs.md}{bounded-shape proportional theorem} and its \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-ten/ordered/all-shapes-proportional.md}{all-shape extension} give the individual rows. The \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-ten/ordered/rod-exponent-strip.md}{independent exponent strip} gives full windows for a sufficiently small scale at each fixed cutoff. The \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/partition-zeros/ordered/gamma-finite-delay.md}{bounded-mark comparison} uses a length difference in the continuum model. The \hyperref[ch:unit-theorem]{unit theorem} gives all windows through shape one, and the \hyperref[ch:above-unit]{extension beyond one} includes all sufficiently large cutoffs up to shape \(101/100\) on the diagonal. Here the translated coefficients also control the last root at the moment a new degree appears, through the whole bounded shape range.

\subsection{Coefficients and one-step ratios}

Put \[
 R=\log(1+\kappa),\qquad H(z)=1-(e^z-1)/\kappa,\qquad
 U(z)=\sum_{l\ge0}j!z^l/(j+l)!,
\] \[
 h=(1+\kappa)R/\kappa,\qquad L=\frac{(1+\kappa)R\,j!}{j R^j}.
\] For \(p=\kappa+k\) and integer \(m\), write \[
 \begin{aligned}
 B_{m,k}&=R^m[z^m]H(z)^{-p}U(z)^k
        =[w^m]J_k(w)(1-w)^{-p},\\
 J_k(w)&=U(Rw)^k\left(\frac{H(Rw)}{1-w}\right)^{-p},
 \end{aligned}
\] with negative indices zero. Expanding in \(t-1\) gives \[
 \begin{aligned}
 P_n(s)&=\frac{\Gamma(\kappa)h^\kappa R^n}{n!j^{\kappa-1}}
           R_{n,j}^{(\kappa)}(1+Ls)
       =\sum_k \alpha_{n,k}s^k,\\
 \alpha_{n,k}&=\frac{\Gamma(p)h^p B_{n-jk,k}}{k!j^{p-1}} .
 \end{aligned}                                                         \tag{2}
\] Thus the positive moduli in the \(s\) coordinate are \(\xi_{n,i}=x_{n,i}/L\).

Throughout, \(k\) ranges over a fixed finite set, say \(0\le k\le D+3\). As \(m\to\infty\), uniformly in these indices, \(j\ge2\) and \(0<\kappa\le A\), \[
 \begin{aligned}
 \Gamma(p) B_{m,k}&=J_k(1)m^{p-1}(1+O(1/m)),\\
 v_{m,k}:=\frac{B_{m+1,k}}{B_{m,k}}
     &=1+\frac{p-1}{m+1}+O((m+1)^{-2}).
 \end{aligned}                                                         \tag{3}
\] Indeed \(J_k\) is uniformly analytic and bounded on a fixed closed disk of radius \(r>1\). The other zeros of \(H(Rw)\) are \(1+2\pi i l/R\) for nonzero integers \(l\), and \(H(Rw)/(1-w)\) tends to one on that disk as \(\kappa\downarrow0\). Take the logarithm vanishing at zero. In particular \(J_k(1)=U(R)^k h^{-p}\) stays bounded away from zero. For \(k=0\) the coefficients of positive index \(l\) are \(O(\kappa r^{-l})\).

Let \(b_m(p)=(p)_m/m!\). In \(B_{m,k}/b_m(p)\) the factor \(b_{m-l}(p)/b_m(p)\) for \(l\le m/2\) equals \(1+O(l/m)\) and changes by \(O(l/m^2)\) at the next step by the exact binomial ratio. The tail in either sum is exponentially small. In fact for \(q\ge1\), \(\Gamma(p)b_q(p)=q^{p-1}(1+O(1/q))\) by uniform Stirling estimates, and at \(q=0\) the possible pole of \(\Gamma(p)\) is canceled by the extra \(\kappa\) in the coefficient of \(J_0\). Thus the quotient is \(J_k(1)+O(1/m)\) with first difference \(O(1/m^2)\), giving (3).

For \(k\ge1\) and every \(m\ge0\) we have \[
 B_{m,k}\asymp (m+1)^{p-1},\qquad
 1\le v_{m,k}\le 1+\frac{C}{m+1},
\] \[
 v_{m,k}\ge1+\frac{c_0}{m+1}\quad\text{if }p-1\ge1/2.                \tag{4}
\] For bounded \(m\) the first estimate follows from uniform boundedness and the contribution \(b_m(p)(R/\kappa)^m\) of singleton terms. By \hyperref[ch:variance-tail]{log-concavity in the residual}, \(v_{m,k}\) is nonincreasing in \(m\) and by (3) tends to one. When \(p-1\ge1/2\), (3) gives the last bound for all \(m\) beyond a fixed index. Monotonicity propagates a positive lower bound on \(v_{m,k}-1\) back over the finite initial interval.

\subsection{Roots at finite continuum positions}

It suffices to prove a uniform positive lower bound on \(j\log(\xi_{n,i}/\xi_{n+1,i})\) for \(j\le n\le(D+1)j\) and on \(\log(\xi_{n+j,i+1}/\xi_{n,i})\) for \(j\le n\le Dj\). We work along arbitrary sequences with \(j\to\infty\), passing to \(\kappa\to a\in[0,A]\), \(n/j\to x\ge1\), and a fixed rank. The individual-row theorem cited above applies throughout these bounded length ranges, including all intermediate rows.

For \(x>1\), (2)--(4) give coefficientwise convergence \[
 P_n(s)\longrightarrow E_a(x,s)
     =\sum_{0\le k<x}\frac{(x-k)^{a+k-1}}{k!}s^k .
\] Indeed \(U(R)\to1\), and the possible term \(k=x\ge2\) is \(O(((m+1)/j)^{p-1})=o(1)\) for \(m=n-jk\ge0\). The \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-nine/ordered/proportional-cutoffs.md\#a-weighted-interval-of-hard-rods}{continuum theorem} gives simple negative zeros, strict directed interlacing from \(x\) to \(x+1\), and for \(Y_a(x,s)=x^{1-a}E_a(x,s)\) the identity \[
 \partial_xY_a(x,s)=s w_a(x)Y_a(x-1,s),\qquad
 w_a(x)=\frac{(x+a-1)(x-1)^{a-1}}{x^a},
\] with \(Y_a=1\) through length one. The identity at an integer \(x\ge2\) uses the common one-sided derivative when it exists. For every \(1\le i<x\), \(-\xi_{n,i}\) therefore converges to the \(i\)-th zero \(r_i\) of \(E_a(x,\cdot)\) from the right. This follows by taking small disjoint disks around the simple zeros and using coefficient convergence on every compact disk. The zero of rank \(i+1\) at \(n+j\) likewise has a finite limit at length \(x+1\). Strict continuum interlacing makes the limiting full-shift log gap positive.

For the adjacent step, except at \((x,a)=(2,0)\), \[
              j(P_{n+1}-P_n)\longrightarrow\partial_xE_a(x,\cdot).
                                                                         \tag{5}
\] For \(k<x\) multiply the coefficient in (2) by \(j(v_{m,k}-1)\) and use (3). For \(k=x\ge2\), (4) bounds the scaled difference by \(O(((m+1)/j)^{p-2})\) when \(m\ge0\), and at \(m=-1\) the bound is \(O(j^{2-p})\). Both tend to zero outside the exception. By the real mean value theorem at the two converging roots, \[
 j(\xi_{n+1,i}-\xi_{n,i})\longrightarrow
 \frac{\partial_x E_a(x,r_i)}{\partial_s E_a(x,r_i)}
 =r_i w_a(x)\frac{Y_a(x-1,r_i)}{\partial_sY_a(x,r_i)}<0 .             \tag{6}
\] The last quotient is positive by directed interlacing, or by linearity when \(1<x\le2\).

At \((2,0)\) the limiting polynomial is \(1/2+s\). In (5) the constant and linear coefficients tend to \(-1/4\) and zero. With \(m=n-2j\) the quadratic coefficient is \[
 \frac{\Gamma(\kappa+2)h^{\kappa+2}}{2j^\kappa}
       [w^{m+1}]J_2(w)(1-w)^{-1-\kappa}.
\] It is bounded with limsup at most \(1/2\). For \(m+1\to\infty\) use the same binomial transfer as in (3) and \(((m+1)/j)^\kappa\le1\) eventually. For bounded nonnegative \(m+1\), use \(J_2\to1\) and \(j^{-\kappa}\le1\). Negative indices give zero. At the converging root the scaled difference thus has limsup at most \(-1/4+1/8=-1/8\), and the limiting derivative in \(s\) is one. In every case \(i<x\), \[
 |\xi_{n+1,i}-\xi_{n,i}|=O(1/j),\qquad
 \liminf j\log(\xi_{n,i}/\xi_{n+1,i})>0.                            \tag{7}
\]

\subsection{The root entering at an integer length}

The remaining rank is \(i=x=k\ge1\), so \(n=kj+m\) with \(0\le m=o(j)\). Define \[
 T_n=\frac{\alpha_{n,k-1}}{\alpha_{n,k}},\qquad
 S_n=\sum_{1\le i<k}\xi_{n,i}.
\] Here \(k\) is the top degree, also in row \(n+1\). By Viète\textquotesingle s formula and (2)--(4), \[
 \xi_{n,k}=T_n-S_n,\qquad
 T_n\asymp\left(\frac{j}{m+1}\right)^{\kappa+k-1},\qquad
 \frac{T_{n+1}}{T_n}=\frac{v_{m+j,k-1}}{v_{m,k}}.                    \tag{8}
\] In fact \(\alpha_{n,k-1}\to1/(k-1)!\), including \(k=1\). For \(k\ge2\), \(T_n\to\infty\), \(S_n=O(1)\), and by (7) \(S_{n+1}-S_n=O(1/j)\). For \(k=1\) the sum is empty and \(\xi_{n,1}=T_n\) even if \(\kappa\downarrow0\) so fast that \(T_n\) stays bounded. Applying (8) at the next integer length with the same residual \(m\) gives \[
       \frac{\xi_{n+j,k+1}}{\xi_{n,k}}\asymp\frac{j}{m+1}
            \longrightarrow\infty.                                \tag{9}
\]

For \(k\ge2\) put \(q=T_{n+1}/T_n=1+O(1/(m+1))\). Then \[
 \frac{\xi_{n+1,k}}{\xi_{n,k}}-q
     =\frac{(q-1)S_n-(S_{n+1}-S_n)}{T_n-S_n}
     =O\!\left(\frac{1}{(m+1)T_n}\right)=O(1/j).
\] For \(k=1\) the difference is zero. As \(v_{m+j,k-1}=1+O(1/j)\), if \(\kappa+k-1\ge1/2\) then \[
 \log\frac{\xi_{n,k}}{\xi_{n+1,k}}
 =\log v_{m,k}+O(1/j)\ \gtrsim\ \frac{1}{m+1}
\] by (4) and \(m=o(j)\). In the remaining case \(k=1,\ \kappa<1/2\), (3) gives \(v_{m+j,0}\le1-1/(3j)\) eventually, whereas \(v_{m,1}\ge1\). The exact ratio in (8) supplies the required strict bound even at this corner.

Every sequence of ranks thus has a subsequence on which both required lower limits are positive. This proves uniform positive bounds by contradiction. Summing the one-step logarithms gives the first inequality in (1). When rank \(i+1\) exists at \(n+e\), its modulus decreases from there through \(n+j\), so the full-shift bound gives the second. Rows \(n<j\) have no old ranks. The scale \(L\) cancels from each ratio. Finally, subtracting one from two ordered moduli greater than one increases the larger-to-smaller ratio, proving the assertion in the original mark. \(\square\)

\clearpage
\chapterhead{variance-window}{Quantitative interlacing for every shape}{Quantitative interlacing for every shape}
For \(0<\kappa\le\infty\) put \[
       \mathcal V_\kappa(n)=n(1+W(n))+\frac{n^2}{1+\kappa}.
\] Use the \hyperref[ch:unit-theorem]{Gamma rows} with the ordinary endpoint at infinity, and denote their root moduli in \(t-1\) by \(x_{v,i}\) in increasing order. All comparisons fix the cutoff and the shape.

\textbf{\color{sea}Theorem.} Given any finite \(B>0\), there are \(J_B\ge2\) and \(c_B>0\) such that if \[
       j\ge J_B,\qquad N\ge0,\qquad \mathcal V_\kappa(N)\le B^2 j^2 ,
\] the whole prefix through \(N+j\) has only simple negative roots, in the full numbers \(\lfloor v/j\rfloor\). For \(0\le v<v+e\le N+j,\ 1\le e\le j\), \[
 \begin{aligned}
 \log\frac{x_{v,i}}{x_{v+e,i}}&\ge c_B\frac ej,\\
 \log\frac{x_{v+e,i+1}}{x_{v,i}}&\ge
                  c_B\left(\frac{j-e}{j}+\frac1i\right).
 \end{aligned}                                                     \tag{1}
\] Each bound applies whenever both ranks exist. Both hold also in the original variable \(t\). In particular every bounded degree range \(N\le D j\) is covered simultaneously for all shapes. The constants are existential.

\textbf{Proof.} We prove the same-rank lower bound \(c_B/j\) at one step and the crossing lower bound \(c_B/i\) at a full step from any starting row \(v\le N+j\). The comparison may use rows through \(N+2j\). It suffices to consider \(v\ge j\), since earlier rows are constants. The row \(j\) is linear with positive coefficients. As \(j\to\infty\), \(\mathcal V_\kappa(N+2j)=O_B(j^2)\) uniformly. For \(N\ge j\) this follows from \(N+2j\le3N\) and \(W(3N)\le3W(N)\). For \(N<j\) use \(N+2j\le3j\).

If a required assertion fails along a sequence, allowing the scaled positive gaps to tend to zero, pass to a subsequence. If the shapes stay bounded then \(N/j\) stays bounded. The \hyperref[ch:variance-compact]{bounded-shape theorem} proves both bounds directly. Otherwise take \(\kappa\to\infty\). In the \hyperref[ch:variance-tail]{variance notation} one has \[
 V(s)=s(1+r(s))+s^2/\kappa\le2\mathcal V_\kappa(s)
                      \qquad(\kappa\ge1).
\] Indeed \(r(s)\le W(s)\). Conversely \(\log s=r(s)+\log(r(s)+s/\kappa)-\log(1+1/\kappa)\) for \(s>0\), so \(1+W(s)\le 2(1+r(s)+s/\kappa)\) by splitting at \(s=e\). Thus for shapes at least one the variance condition is equivalent up to constants to a bound on the complete saddle variance.

Now \(S_0(v)^2=V(v)=O_B(j^2)\). The \hyperref[ch:variance-tail]{all-rank comparison} gives simplicity, and with \(m=v-ij\), the one-step log gap is asymptotic to \[
         \int_{m+1}^{m+1+j}\frac{ds}{V(s)}
                    \ge \frac{j}{V(v+j)}\gtrsim_B\frac1j.
\] For the full shift take a subsequence with \(S_i(v)/j\) converging. When the limit is zero or \(i\to\infty\), (2a) there gives a gap at least \((1-o(1))\log(1+1/i)\), by positivity of the coefficients of \(U/H\). In bounded degree this can also be seen directly from the two dominant terms in each row and the coefficient ratio in (7). If the limit is positive and \(i\) is fixed, the degree diverges, since \(V(Cj)=o(j^2)\) for each fixed \(C\) along \(\kappa\to\infty\). The fixed-rank limit in the \hyperref[ch:variance-drift]{positive-variance theorem} gives a full-shift ratio strictly above one. This exhausts the subsequences and proves both lower bounds with a common positive constant.

Sum the adjacent gaps through \(e\) steps at rank \(i\). For the crossing comparison add to the full gap the \(j-e\) adjacent gaps at rank \(i+1\) from \(v+e\) to \(v+j\). The ranks exist throughout those sums. This proves (1). All translated moduli exceed one by positivity of the rows on \(t\ge0\). Subtracting one increases each larger-to-smaller ratio. Finally, \(\mathcal V_\kappa(Dj)/j^2\le D^2+o_D(1)\) uniformly in shape. \(\square\)

Fix \(a,b>0\). Whenever \(j\ge a\sqrt{N(1+W(N))}\) and \(\kappa\ge b(N/j)^2\), the theorem applies for large \(N\) with \(B^2=a^{-2}+b^{-1}\). This permits simultaneous changes of all three parameters. In contrast, the \hyperref[ch:phase-mass]{limiting shape diagrams} first let the row grow at fixed cutoff and shape.

\clearpage
\chapterhead{book-notes}{Sources, computations and open questions}{Sources, computations and open questions}
\subsection{The scope of the classification}

The unit-shape theorem holds simultaneously for all cutoffs and all rows. The neighborhood from Chapter 12 has a common but unspecified width. Its explicit scale bound of \(1.01\) applies to the eventual statement. At the ordinary endpoint we use the prior classification for the unweighted rows. Chapter 17 identifies an angular criterion with exactly the same threshold. It does not deduce reality of every row from that criterion. A short induction proving the fixed-cutoff classification from the signs attainable in the recurrence remains open. The two examples in Chapter 20 show how a partly specified history can pass local tests and give the wrong sign. Chapter 21 excludes the rightmost root as the sole cause of a first failure at cutoff three. Chapter 22 treats every rank under an explicit large-cutoff inequality. The contact argument with free singleton weights is uniform for sufficiently large rows. It leaves the starting index implicit.

For a fixed pair of row and cutoff, the coefficients are polynomial in the inverse shape. Each multiple-root parameter is therefore a zero of a discriminant. The unit theorem ensures this polynomial is not identically zero whenever the row has degree at least two. Its positive roots split the parameter axis into finitely many intervals of constant real-root count. Determining a particular interval still requires counting roots, and a collision in a single cluster can occur within a region already containing nonreal zeros. For finite examples with exact certificates see \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-nine/ordered/gamma-collisions.md}{local collisions} and \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-nine/ordered/disconnected-shapes.md}{disconnected shapes}.

The large-order results in Chapters 28--30 give proportions. The distinction between a vanishing nonreal proportion and the absence of every nonreal root is essential at a boundary. On the ordinary side, \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/row-cones-and-runner-thresholds/threshold/strict-real-region.md}{the strict real region} and \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/row-cones-and-runner-thresholds/threshold/upper-envelope-next-constant.md}{the third upper-envelope term} give additional information in particular regimes. A complete pointwise criterion on the critical equality and a description of all intermediate-shape components remain open.

\subsection{How to check the computation}

The \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/partition-zeros/README.md}{research archive} contains the theorem register, the proof notes, the executable checks and the raw verification transcripts. Chapter 2 locates the checks for each range. The starting rows of Chapters 5, 7 and 8 are handled by exact finite arithmetic. The integer certificates of Chapter 8 verify an inductive step with an unbounded row index. A numerical optimizer was used to find the coefficients of separating inequalities. Verification is independent of its feasibility decisions. The interval proof in Chapter 10 computes its own multipliers and encloses all coefficients by integer arithmetic with directed rounding. The accompanying \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/partition-zeros/verification/SHA256SUMS}{source manifest} fixes the version used in this manuscript.

For the first ordinary failure at threshold nine, the \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-ten/lean/Row18420PureKernel.lean}{Lean endpoint} establishes nonsplitting of row 18420. The earlier rows were verified by the outward-rounded Arb interval calculation in the fixed-cutoff paper. The \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/partition-zeros/lean/README.md}{formal prefix} contains a general criterion for propagating a splitting certificate back through the Graeffe transform and its application to the initial rows. The snapshot in the reproduction archive covers rows 0 through 35 in Lean. The \href{https://github.com/F1Justin/MathLab/tree/09b68f92ca114d1f4f04b8a0332b66e65dc926df/research/phase-eleven/partition-zeros/lean}{separate range certificate} extends this through row 100. Rows 101 through 18419 remain inputs to the formal first-failure implication. Formal verification of the entire preceding interval remains open. The unit-shape proof in Part I is a separate mathematical argument with reproducible computational certificates.

\clearpage
\subsection{Navigating the verification archive}

The reproduction archive contains an independent entry point, \texttt{replay.py}, alongside a copy of the research directory. Use Python 3.11 or later with python-flint 0.9.0. The replay needs no optimization software. The following commands are run from the directory containing the entry point.

{ 
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\linewidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Command
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Scope
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\texttt{python3\ -B\ replay.py\ manifest} & Hashes of the entry point, notes, scripts, data and receipts \\
\texttt{python3\ -B\ replay.py\ unit} & Common positivity, small resultants, sign histories and multipliers \\
\texttt{python3\ -B\ replay.py\ further} & Later bounds, circle comparisons, displacements and phase identities \\
\end{longtable}
}

The two computational groups are run in series by \texttt{python3\ -B\ replay.py\ all}. The archive keeps the discovery code for the separating inequalities separate from their verification. A verifier reads an integer certificate and reconstructs the inequality it implies. The same certificate can therefore be checked independently of the algorithm that found it. The archived transcripts include host resource measurements. The mathematical comparisons concern exact inequalities and coefficient identities. Wall time and memory use may vary.

\subsection{Bibliographical notes}

\begin{itemize}
\tightlist
\item
  P. Alexandersson, \href{https://www.symmetricfunctions.com/realRootedOpenProblems.htm\#openProblemsSetPartitions}{The Symmetric Functions Catalog, open problems on set partitions}. The ordered question asks for interlacing of consecutive sizes. The \href{https://github.com/PerAlexandersson/RealRooted/issues/1773}{discussion of ordinary partitions} records root-sign methods and distinctions between hypotheses.
\item
  For the ordered point the \href{https://www.symmetricfunctions.com/realRootedSetPartitions.htm}{Symmetric Functions Catalog} describes K. Abdelli\textquotesingle s \href{https://doi.org/10.5281/zenodo.24835198}{proof at cutoff two}. See also \href{https://research.luminaryoddities.org/all-research?edition=1&paper=interlacing-windows-ordered-set-partitions-large-blocks}{Schubr on interlacing windows} and B. Zuo\textquotesingle s papers on thresholds \href{https://github.com/AlexZander-666/ordered-partition-threshold-two}{two}, \href{https://github.com/AlexZander-666/ordered-partition-threshold-three}{three} and \href{https://github.com/AlexZander-666/ordered-partition-threshold-four}{four}. \href{https://github.com/ProgramComputer/open-math-research/tree/1bbb9d75ce0c8d1917d1b019fa155a6e85e948df/topics/ordered-large-blocks}{ProgramComputer\textquotesingle s archive} includes uniform eventual adjacent interlacing and the sharp lower edge. Chapter 2 specifies the relationship to these results.
\item
  C. Fang, \href{https://hexagonmath.org/2611.01129v4}{fixed thresholds for ordinary partitions}, \href{https://hexagonmath.org/2612.00306v1}{Gamma-weighted partitions} and \href{https://hexagonmath.org/2612.00873v1}{growing thresholds}. The linked versions record the preceding results. Links inside each chapter point to the particular lemmas used.
\item
  The log-concavity criterion used in Chapter 32 follows from Xia and Lv, \href{https://doi.org/10.1017/S0269964823000293}{Log-concavity and relative log-concave ordering of compound distributions}, Proposition 4.3. Chapter 32 supplies an elementary derivation for this particular family.
\item
  The \href{https://github.com/F1Justin/MathLab/blob/853efcbed71c21fa7e5a94cc2535f875a3b29c24/research/phase-eleven/gamma-phase-diagram/ordered/log-shape-phase-diagram.md}{logarithmic-shape analysis} proves the limiting potential used in Chapter 29. In its notation the rescaled mark is \(-tY_j(\rho)/(e^\rho\rho/j)\), so the negative physical axis maps to the positive real axis.
\end{itemize}

\clearpage
\grouphead{VII}{Fixed thresholds and finite shapes}
\chapterhead{branches}{Independence of the moving singularities}{Independence of the moving singularities}
For fixed \(j\ge2,\ \kappa>0\), put \(p=j-1\) and \[
 X(w)=\sum_{h=1}^p w^h/h!,\quad Y(w)=e^w-1-X(w),\quad
 D_t(w)=1-(X(w)+tY(w))/\kappa .
\] A branch is a holomorphic solution \(w\) of \(D_t(w)=0\), taken as a germ at a regular parameter, or on a common local parametrization with \(t\) nonconstant. A constant solution is called fixed. It obeys \(X(w)=\kappa,\ Y(w)=0\). A moving branch is nonconstant. The \href{https://github.com/F1Justin/MathLab/blob/458a1d7b592f87041e135d529ff733e067d9965a/research/phase-ten/ordered/fixed-cutoff-zero-measure.md}{fixed-shape measure theorem} already excludes two moving branches having the same modulus on a planar open set. Real-axis counting requires excluding extra ties on intervals, which can have planar area zero.

For the differential-transcendence background see \href{https://annals.math.princeton.edu/1971/93-2/p03}{Ax}. \href{https://arxiv.org/pdf/2510.26248\#page=44}{Jaoui and Kirby, §5.4, Corollaries 5.12 and 5.13} treat the independence of solutions for Lambert\textquotesingle s equation and Kepler\textquotesingle s equation. Here the polynomial on the right in (1) depends on the marking.

\textbf{\color{sea}Theorem 1.} Any finite list of distinct moving branches is algebraically independent over \(\mathbb C(t)\).

\textbf{Proof.} The only transcendence result needed is the differential theorem of Ax, in its one-variable power-series form \href{https://arxiv.org/pdf/1801.08765\#page=8}{Ax, as stated in Kirby, Theorem 5.2}. For \(m\) analytic germs \(u_i\) linearly independent over \(\mathbb Q\) modulo constants, the transcendence degree over \(\mathbb C\) of the germs and their exponentials together is at least \(m+1\). One subtracts the constant terms before applying the power-series statement. There is one independent variable and at least one nonconstant germ. The identities below are in the field of meromorphic germs. Even at a base point with marking 0 or 1, the parameter germ is nonconstant.

Choose a maximal such sublist \(u_1,\ldots,u_m\) from a nonempty list of moving branches. For all these germs \[
              e^w=P_t(w),\qquad
 P_t(W)=1+\kappa/t+(1-1/t)X(W)\in\mathbb C(t)[W].                 \tag{1}
\] The field \(\mathbb C(t,u_1,\ldots,u_m)\) therefore has transcendence degree exactly \(m+1\), so its listed generators are algebraically independent. Any remaining branch would be \(w=c+\sum a_i u_i\), with rational \(a_i\), some nonzero. For a common positive denominator \(d\), the relation \[
        P_t(c+\textstyle\sum a_i u_i)^d
            =e^{dc}\prod_i P_t(u_i)^{da_i}
\] is an identity of rational functions of independent variables. Comparing pole orders at infinity in each active variable gives \(pd=pda_i\) since \(\deg P_t=p>0\). Hence every nonzero \(a_i\) equals 1. Comparing total degrees leaves only one such variable. Now \(P_t(c+u_i)=e^c P_t(u_i)\). Comparing leading coefficients gives \(e^c=1\), and a nonconstant polynomial in characteristic zero has no nonzero translational period. Thus the branch coincides with \(u_i\), a contradiction. \(\square\)

\subsection{Real intervals}

On a real parameter interval away from branch points, use the same letter for each branch and its holomorphic continuation. Write \(w^*(t)=\overline{w(\bar t)}\). If two moving branches have the same modulus throughout a subinterval, then \(ww^*=vv^*\) as germs. Theorem 1 forces equality of the two unordered pairs, with multiplicities. Thus a persistent moving tie consists precisely of a conjugate pair. No moving branch can have constant modulus on such an interval. Nor can a nonreal moving branch have constant argument, since that would make \(w/w^*\) constant. These assertions apply also to nonminimal branches.

\clearpage
\chapterhead{physical}{Counting nonreal roots at every finite shape}{Counting nonreal roots at every finite shape}
Use the notation of \hyperref[ch:branches]{branch independence}. For \(a,\kappa>0\), \(j\ge2\), put \[
 P_n(t)=[w^n]D_t(w)^{-a},\qquad d_n=\lfloor n/j\rfloor,\qquad
 r_\kappa(t)=\min\{|w|:D_t(w)=0\}.
\] The Gamma rows have \(a=\kappa\). Each row has degree \(d_n\) and positive coefficients through this degree. Write \(N_n\) for the number of nonreal roots with multiplicity. The \href{https://hexagonmath.org/pdf/2612.00306v1\#page=4}{earlier Gamma theorem, §4} and its \href{https://github.com/F1Justin/MathLab/blob/458a1d7b592f87041e135d529ff733e067d9965a/research/phase-ten/ordered/fixed-cutoff-zero-measure.md}{fixed-cutoff measure proof} give the weak limit on the complex plane for fixed parameters, \[
                \mu_\kappa=-\frac j{2\pi}\Delta\log r_\kappa .
\] Counting actual real zeros requires a lower bound for roots lying exactly on the real line.

\subsection{The angle formula}

At real \(t<0\) retain the points where the smallest singularities are exactly one simple moving conjugate pair \(w,\bar w\), \(\Im w>0\), and \[
       \theta'(t)=\Im\frac{w'(t)}{w(t)}
         =-\Im\frac{Y(w)}{w(X'(w)+tY'(w))}\ne0,
       \qquad \theta=\arg w\in(0,\pi).
\] Let \(\mathcal I_\kappa\) be the connected intervals of this open set. Angles at their endpoints denote limits from within. Define \[
 \boxed{\displaystyle
    F_j(\kappa)=1-\frac j\pi
        \sum_{I=(l,r)\in\mathcal I_\kappa}
             |\theta(r-)-\theta(l+)|.}                          \tag{1}
\]

\textbf{\color{sea}Theorem 1.} For every fixed \(j\) the sum is finite. For all \(a,\kappa>0\), \[
 \lim_{n\to\infty} N_n/d_n=F_j(\kappa)
       =\mu_\kappa(\mathbb C\setminus\mathbb R).
\] Convergence is uniform for \((a,\kappa)\) in any compact subset of the positive quadrant. The number of multiple real roots, counted with all their multiplicities, is \(o(d_n)\) uniformly there. More precisely the empirical measures restricted to the real line and to its complement separately converge weakly on the plane to the corresponding restrictions of \(\mu_\kappa\). This holds along any \(a_n\to a>0,\ \kappa_n\to\kappa>0\), with the limiting restrictions at \(\kappa\).

\textbf{\color{sea}Theorem 2.} The fraction \(F_j\) is continuous. On each compact positive shape interval its graph is globally subanalytic. It has a finite subdivision there into real analytic pieces and has convergent one-sided Puiseux expansions at internal endpoints. In particular each zero-to-positive transition has a positive rational leading exponent. The set \[
                        \{\kappa>0:F_j(\kappa)=0\}
\] has finitely many connected components on the full positive axis. It contains \((0,101/100]\), contains a ray at infinity for \(j\le5\), and is bounded for \(j\ge6\). For \(j=2\) it is the entire positive axis. These assertions concern the limiting fraction. They do not decide an exceptional pair in an individual row.

\subsection{A finite subdivision of the real marking axis}

On any compact set in \((\kappa,t)\) with \(\kappa>0\) the minimum \(r_\kappa(t)\) is continuous, positive and bounded. Existence and continuity in the marking are proved in the fixed-cutoff measure theorem. Its disk argument using Rouché\textquotesingle s theorem works unchanged with \(\kappa\) varying. We include the uniform bounds near the two ends of the marking axis.

Near \(t=0\) the unique minimum root is the positive simple solution of \(X(w)=\kappa\) continued analytically. The linear coefficient and equality in the triangle inequality give uniqueness at zero, including \(p=1\). At every \(t>0\) the same argument uses all the positive coefficients. For \(t=-h^{-j}\) with \(h\downarrow0\), rescale \(w=hW\). The equation \[
                    X(hW)-h^{-j}Y(hW)=\kappa
\] extends analytically to \(h=0\). The \(j\) roots at that point are simple. With \(u=(\kappa j!)^{1/j}\) and \(\omega^j=-1\) they continue as \[
 W=u\omega\left(1-\frac{u\omega}j
            (1/\kappa+1/(j+1))h+O(h^2)\right).
\] The two choices with angles \(\pm\pi/j\) alone minimize the modulus for small positive \(h\), with the two choices exhausting the list at \(j=2\). There are no other roots of bounded rescaled modulus on any fixed larger enclosing circle by Rouché. The angle of the upper root has nonzero derivative in \(h\) at zero. The two end descriptions are uniform for \(\kappa\) in compact positive intervals.

Fix \(\kappa\) and a remaining compact real marking interval. All possible minima are in a fixed \(w\)-disk. The critical markings of moving branches there are finite, by applying the meromorphic function \((\kappa-X)/Y\) as in the fixed-cutoff measure theorem. At a common zero of numerator and denominator the quotient has a removable singularity because \(Y'(w)=w^p/p!\ne0\) there. Such a fixed root can be multiple at only one marking. Away from these exceptions use a local finite list of simple analytic branches containing all minima. By \hyperref[ch:branches]{Theorem 1 of Chapter 36 and its real-interval consequence}, the only persistent ties among moving minima are conjugate pairs, with nonconstant angle. A fixed level cannot tie persistently with a moving one. Two different fixed roots of one modulus form a conjugate pair, since \(w=\log(1+\kappa)+2\pi i k\). On an interval with only fixed minima their modulus is constant also in a complex neighborhood of each interior point.

For finiteness, including at exceptional markings, we use \href{https://guillaume-valette.u.matinf.uj.edu.pl/images/articles/subanalytic.pdf}{globally subanalytic cell decomposition and one-variable preparation, Valette, Theorems 1.2.3 and 1.8.2 and Proposition 1.8.4}. On the bounded disk and parameter box the equation \(D_t=0\) uses restricted analytic functions of real coordinates. Minimality is expressed by excluding a solution of smaller modulus in the same disk. Cardinalities, conjugacy, simplicity, fixed roots and the angle derivative condition are therefore definable in \(\mathbb R_{\rm an}\). On the open upper half-plane the argument is definable using finitely many sectors and restricted arctangents. The end coordinates just given are also restricted analytic on finitely many charts for a compact shape interval. Consequently the exceptional sets on each real fiber are finite unions of points and intervals. The analytic branch arguments exclude intervals of any unaccounted type. Thus apart from finitely many points each real marking is in a retained interval, a simple unique-minimum region or a constant-minimum region.

On a retained interval the fixed-cutoff jump formula gives density \(j|\theta'(t)|/\pi\). The potential is harmonic near every simple unique minimum and locally constant in a fixed-minimum region. The fixed-cutoff measure has no atoms, so the exceptional points contribute no mass. Integration on each strictly monotone interval proves (1) for the measure. This argument uses finiteness of the fibers, not a bound on the number of competing branches independent of \(j\).

\subsection{Weak convergence as the parameters move}

We give details because an exactly fixed conjugate pair in the limiting denominator could split at an arbitrarily small rate along a sequence. Use \(a_n\to a>0,\ \kappa_n\to\kappa>0\). On a patch where only simple singularities \(w_i(t)\) are relevant, with all remaining roots separated on a slightly larger disk, the coefficient formula, with the current parameters, is \[
 \frac{P_n(t)}{b_n(a_n)}
     =\sum_i w_i^{-n}\bigl(c_i(t)+O(n^{-1})\bigr)
         +O((r_{\kappa_n}(t)+\delta)^{-n}),\quad
 b_n(a_n)=\frac{(a_n)_n}{n!},
 \quad c_i=(-w_i D_t'(w_i))^{-a_n}.                              \tag{2}
\] The last prime differentiates in \(w\). The amplitudes use the branches continued from the inner disk. Errors may equivalently be taken as \(O(n^{-1}\sum|w_i|^{-n})\) in the first sum. Use (2) only on sufficiently small patches where the listed singularities have distinct directions. For uniformity factor off \(1-w/w_i\) at each one and Taylor expand the analytic multiplier there. Its constant gives the displayed binomial coefficient. The other finitely many powers \(l-a_n\), \(l\ge1\), contribute \(O(n^{-l})\) relative to \(b_n(a_n)\) by binomial coefficient ratios, including integer exponents by continuity. After more than \(\sup a_n+2\) terms, the cut remainder is bounded by integration of \(s^{l-a_n}(1+s)^{-n-1}\) from 0 on a short radial slit, with the same relative bound for the first omitted power. The outer contour is exponentially smaller. All local analytic bounds are uniform after shrinking the patch. This is the usual \href{https://github.com/F1Justin/MathLab/blob/458a1d7b592f87041e135d529ff733e067d9965a/research/phase-ten/ordered/fixed-cutoff-exterior.md}{uniform singularity argument} on separated disks.

Almost everywhere in the plane the limiting minimum is either unique and simple or a simple fixed conjugate pair. Indeed moving ties have area zero by analyticity and branch independence. At a unique simple minimum (2) gives \(\log|P_n(t)|/n\to-\log r_\kappa(t)\). Consider an open patch with a fixed pair \(w_1,w_2\) at the limiting shape. Let \(\delta_n=\kappa_n-\kappa\) and use their analytic continuations at \(\kappa_n\). On smaller patches, \[
 \begin{aligned}\log(w_{1,n}/w_{2,n})&=\log(w_1/w_2)+\delta_n H(t)+O(\delta_n^2),
 \\
 H(t)&=\frac1{w_1(X'(w_1)+tY'(w_1))}
       -\frac1{w_2(X'(w_2)+tY'(w_2))}.\end{aligned}
\] The two affine denominators have distinct zeros as proved in the \href{https://github.com/F1Justin/MathLab/blob/458a1d7b592f87041e135d529ff733e067d9965a/research/phase-ten/ordered/fixed-cutoff-zero-measure.md\#a-possible-fixed-tie}{fixed-pair argument}. Briefly, equality would require \(w_1^p=w_2^p\), making \(w_1/|w_1|\) a root of unity. Then \(\Im X(w_1)=0\) is a nonzero polynomial equation for \(|w_1|\) with algebraic coefficients. Its imaginary coordinate would be algebraic despite being a nonzero integral multiple of \(2\pi\). Hence \(H\) has two simple poles and is nonconstant.

From any subsequence extract one on which \(n\delta_n\) has a limit in the extended real line and \((w_1/w_2)^n\) converges for every possible limiting fixed pair. There are only finitely many pairs. If \(|n\delta_n|\to\infty\), one term in (2) dominates wherever \(\Re H\ne0\), hence almost everywhere in the patch. For finite limit \(b\), multiplying the two-term expression by \(w_{1,n}^n\) gives a limiting analytic function \(c_1+\xi e^{bH}c_2\), \(|\xi|=1\), where \(c_i\) now denote the limiting amplitudes. It cannot vanish identically. Indeed the logarithmic derivative of \(c_1/c_2\) is a nonzero rational function with only simple poles, while \(bH'\) has double poles for \(b\ne0\) and is identically zero for \(b=0\). Thus the same logarithmic limit holds almost everywhere after extraction, using a countable patch cover.

The subharmonic functions \(n^{-1}\log|P_n|\) are locally bounded above by Cauchy\textquotesingle s estimate on a small common zero-free disk in \(w\). The almost-everywhere subsequential limits just proved exclude local uniform escape to \(-\infty\). Subharmonic compactness in \(L^1_{\rm loc}\) and uniqueness of the limit therefore give \(L^1_{\rm loc}\) convergence to \(-\log r_\kappa\) for the full sequence. Indeed every subsequence admits the extraction above, and each further \(L^1_{\rm loc}\) limit agrees almost everywhere with that same function. Taking distributional Laplacians, then using \(n/d_n\to j\), gives vague convergence of the probability measures to \(\mu_\kappa\). It is a probability measure by the fixed-cutoff theorem, so the convergence is weak.

\subsection{Counting actual real roots}

On a closed subinterval of a retained interval with endpoints strictly inside it, the simple conjugate pair and the strict gap to all other singularities persist under the perturbation. The angle derivative remains bounded away from zero. In (2), on the real interval choose the amplitudes by conjugation. After removing positive factors the expression is \[
      \cos(n\theta_n(t)-\arg c_n(t))+O(1/n)
\] with \(c_n\ne0\) denoting the upper amplitude. The arguments can be chosen continuously with bounded derivative. Consecutive integer multiples of \(\pi\) of the displayed phase give opposite signs. The number of distinct real roots on that interval is therefore at least \[
       n\,|\theta_n(t_2)-\theta_n(t_1)|/\pi-O(1).
\] The inequality uses no assumption on multiplicities. Take finitely many disjoint such subintervals, then exhaust the retained intervals. The lower bound tends after normalization to all the real mass in (1). Weak convergence and the closed-set inequality on the real line give the matching upper bound with multiplicities. The excess of multiplicity over distinct count is therefore \(o(d_n)\), which also bounds the mass of multiple real roots up to a factor two.

For clarity, weak convergence of the two restricted measures follows as well. Every subsequential limit of the real restriction is supported on the real line and dominated by \(\mu_\kappa\). It has the entire mass of the real restriction, so it must equal that restriction. Subtraction gives the other convergence.

\subsection{Continuity and the shape intervals}

For any \(\kappa_m\to\kappa>0\) choose \(n_m\ge m\) so large that at \(a=1,\kappa_m\) the nonreal fraction differs from \(F_j(\kappa_m)\) by at most \(1/m\). The moving-parameter assertion gives convergence of the same fractions to \(F_j(\kappa)\). This proves continuity. Compact uniformity now follows by taking convergent subsequences of any proposed exceptions.

Over any compact positive shape interval the cell decomposition above gives a uniform finite bound on the number of intervals in each fiber. Their endpoints and the one-sided limits of the bounded angles are definable, for example by ordered enumeration of the interval components and the limit criterion. Thus (1) is a finite sum of globally subanalytic functions on a finite partition. One-variable analytic cell decomposition and the Puiseux theorem give the stated regularity. In particular a positive side adjacent to a zero has a first nonzero Puiseux term of positive order and positive coefficient in the one-sided distance. The zero locus is a finite union of intervals and points on each compact subinterval.

The \href{https://github.com/F1Justin/MathLab/blob/458a1d7b592f87041e135d529ff733e067d9965a/research/phase-eleven/partition-zeros/ordered/above-unit.md}{uniform eventual theorem} gives the initial interval through \(101/100\), using \(a=1,\lambda=\kappa\), \(w=\kappa z,\ y=t\kappa^{j-1}/j!\) and independence of the limiting fraction from the exponent. For \(j=2\) use \href{https://github.com/F1Justin/MathLab/blob/458a1d7b592f87041e135d529ff733e067d9965a/research/phase-ten/ordered/quadratic-bounded-shapes.md}{all fixed shapes at two}. For \(3\le j\le5\) the \href{https://github.com/F1Justin/MathLab/blob/458a1d7b592f87041e135d529ff733e067d9965a/research/phase-ten/ordered/large-fixed-shape-small-cutoffs.md}{large fixed shapes} give the terminal real ray. For \(j\ge6\) the \href{https://github.com/F1Justin/MathLab/blob/458a1d7b592f87041e135d529ff733e067d9965a/research/phase-ten/ordered/finite-shape-nonreal-expansion.md}{positive nonreal fraction} at every sufficiently large shape excludes that ray from the zero locus. This proves global finiteness and completes the proof.

In particular the inner lower and upper limits of the actual fractions in the \href{https://github.com/F1Justin/MathLab/blob/458a1d7b592f87041e135d529ff733e067d9965a/research/phase-eleven/partition-zeros/ordered/phase-mass.md}{logarithmic phase theorem} are both ordinary limits. This observation preserves the order of the two limits, with the row tending to infinity first.

The supplementary archive contains a finite algebra check of the inverse branches, the fixed-pair poles and the exterior expansion. The compactness argument and the counting of actual real roots above are analytic.
\end{document}